\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb{Z}$}
\author{\authorname}
\date{December 21, 2026}
\newcommand{\paperkeywords}{global shtukas, arithmetic differentials, big Witt ring, eñe product, cyclotomic descent, Frobenius lifts, Weil positivity}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={SHTUKA II — Arithmetic differentials and global shtukas over Spec Z},
 pdfauthor={\authorname},
 pdfkeywords={SHTUKA II, \paperkeywords, MSC 2020, 14D15, 14G45, 13F35, 14G40, 11M26, Author Id \authorid},
 pdfsubject={Second edition. Cyclotomic descent, Frobenius and duality}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{addedthm}{Theorem}

\newtheorem{addedprop}{Proposition}

\newtheorem{addedlemma}{Lemma}

\newtheorem{addedcor}{Corollary}

\newtheorem{addedpropb}{Proposition}

\newtheorem{addedcorb}{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathbb W}
\newcommand{\cP}{\mathcal P}

\newcommand{\cL}{\mathsf L}
\newcommand{\ind}{\mathbf 1}

\newcommand{\OO}{\mathcal O}
\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\ph}{\varphi}
\newcommand{\Ai}{A_{\mathrm{inf}}}
\newcommand{\Bd}{B_{\mathrm{dR}}^+}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\NN}{\mathbb N}
\newcommand{\len}{\operatorname{length}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\E}{\mathrm E}

\allowdisplaybreaks[2]
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cV}{\mathcal V}
\newcommand{\degh}{\widehat{\deg}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Spf}{\operatorname{Spf}}

\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}

\newtheorem{example}[theorem]{Example}

\newcommand{\secmark}[2]{\section{#1}\markboth{\thesection\quad #2}{}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\RG}{R\Gamma}
\newcommand{\cts}{\mathrm{cts}}
\newcommand{\bH}{B\mathcal H}

\newcommand{\cX}{\mathcal X}
\newcommand{\cK}{\mathcal K}
\newcommand{\cY}{\mathcal Y}

\newcommand{\cZ}{\mathcal Z}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Tor}{\operatorname{Tor}}

\newcommand{\Gh}{\operatorname{gh}}

\newcommand{\partlead}[3]{%
 \clearpage\phantomsection
 \addcontentsline{toc}{part}{\protect\textbf{#1\protect\texorpdfstring{\quad}{ }#2}}%
 \markboth{#1\quad #2}{}%
 \noindent{\small\color{teal}\bfseries PART #1}\par
 \vspace{4pt}{\LARGE\bfseries\color{ink}\noindent #2\par}
 \vspace{5pt}{\color{teal}\hrule height .65pt}\vspace{9pt}
 \noindent #3\par\medskip}
\renewenvironment{abstract}{%
  \begin{center}\small\bfseries\abstractname\end{center}%
  \begin{quote}\normalsize\linespread{1.06}\selectfont
  \setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\ignorespaces
}{\end{quote}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{SHTUKA II — Title and summary}{title}
\vspace*{7mm}
\begin{center}
 {\small\color{teal}\href{https://hexagonmath.org/2612.03639v1}{\textbf{SHTUKA~II}}%
  \enspace\textperiodcentered\enspace\textsc{Cyclotomic descent, Frobenius and duality}\par}
 \vspace{18pt}
 \makeatletter
 \parbox{.87\linewidth}{\centering\LARGE\bfseries\color{ink}\linespread{1.14}\selectfont\@title\par}\par
 \makeatother
 \vspace{14pt}
 {\large\textsc{\authorname}\par}
 \vspace{4pt}
 {\small Second edition\enspace\textperiodcentered\enspace December 21, 2026\par}
 \vspace{12pt}
 {\itshape To Vladimir Drinfeld\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother

\vspace{4mm}
\begin{abstract}
We give an affirmative answer to Drinfeld's question on the Picard group of the prismatization $\Sigma$ of $\mathbb{Z}_p$. The class of the Hodge–Tate divisor freely generates $\operatorname{Pic}(\Sigma)$ over $\mathbb{Z}_p[[F^\ast]]$, where $F^\ast$ denotes Frobenius pullback.

We compare Galois descent on the cyclotomic cover of a global shtuka with descent on the multiplicative big Witt stack. The comparison identifies the conormal lines at finite precision, yet its differential vanishes on the centre. On each Witt neighbourhood the augmentation ideal of global functions has cube zero over every base ring. In characteristic $p$ we determine exactly when its square is nonzero.

We compute the integral equalizer of Frobenius and power maps on Witt units. Its cotangent complex at the identity accounts for the prime-power summands in the relative cotangent complex of the graph of the Witt centre. Using the eñe product, we identify truncated intersection ideals with conductors of projected Witt orders. The conductor jumps give the prime term of the explicit formula.
\end{abstract}
\clearpage

\pdfbookmark[1]{Contents}{contents}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\vspace{3pt}\@dottedtocline{1}{0pt}{2.25em}}
\renewcommand*\l@part{\addvspace{11pt}\@dottedtocline{-1}{0pt}{0pt}}
\makeatother
\renewcommand{\contentsname}{\textcolor{ink}{Contents}}
\tableofcontents
\endgroup
\par\vfill
\begingroup
\footnotesize
\pdfbookmark[1]{The SHTUKA series}{shtuka-series}
\noindent\begin{minipage}{\linewidth}
{\color{teal}\hrule height .35pt}
\vspace{5pt}
{\sffamily\bfseries\color{teal}The five papers\hfill\mdseries First public editions on Hexagon\par}
\vspace{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.25em}}l@{\extracolsep{\fill}}r@{}}
\textcolor{ink}{SHTUKA~I} & Arakelov geometry and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03516v1}{Hexagon~2612.03516v1}\\
\textcolor{ink}{\bfseries SHTUKA~II} & \textcolor{ink}{\bfseries Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb Z$} & \href{https://hexagonmath.org/2612.03639v1}{Hexagon~2612.03639v1}\\
\textcolor{ink}{SHTUKA~III} & Arithmetic differentials and Weil positivity & \href{https://hexagonmath.org/2612.03712v1}{Hexagon~2612.03712v1}\\
\textcolor{ink}{SHTUKA~IV} & Absolute arithmetic geometry and the Frobenius flow & \href{https://hexagonmath.org/2612.03822v1}{Hexagon~2612.03822v1}\\
\textcolor{ink}{SHTUKA~V} & Cyclotomic divisors and a global trace formula & \href{https://hexagonmath.org/2612.04656v1}{Hexagon~2612.04656v1}
\end{tabular*}
\end{minipage}\par
\endgroup
\clearpage

\secmark{Introduction}{Introduction}\label{intro}

\subsection{From a comparison of fibres to a variation of families}

A global shtuka in the cyclotomic model carries a comparison
for every power map. What happens to a family when we require
its infinitesimal variations to respect all these comparisons?
Even the first infinitesimal neighbourhood gives two answers.
One can impose the Galois symmetries of a cyclotomic chart,
or one can impose all changes of presentation of the corresponding
Witt vector. The resulting conormal lines agree at each finite
precision. The two extensions with these conormals behave
quite differently.

A small calculation illustrates the problem. Put
$B=\Z[\mu_\infty]$, $K=\Q(\mu_\infty)$ and
$G=\Gal(K/\Q)=\widehat\Z^\times$. On the integral chart
\[
  \theta:P=\Z[\Q]\longrightarrow B,\qquad
  T^a\longmapsto \exp(2\pi i a),\qquad I=\ker\theta,
\]
the class of $T-1$ is a normal parameter over $\Q$. At $p$
we also have
\[
  T-1=(T^{1/p}-1)\Phi_p(T^{1/p}).
\]
Thus the integral generator $\Phi_p(T^{1/p})$ has fractional
coordinate $(\zeta_p-1)^{-1}$ relative to $T-1$. Taken over
all primes these coordinates generate the conormal
$\mathfrak D=I/I^2\subset K$ of \cite[Theorem~19.2]{AG}.
Only $1$ and $-1$ in $G$ lift to automorphisms of $P/I^2$.
Completing the normal directions separately restores the
entire action \cite[Theorems~19.3 and 21.2]{AG}. Does passing
to a quotient by this action recover the infinitesimal geometry
of the base?

An answer depends on the arrows one allows between the charts.
We will see this already in the first square-zero extension.
The issue is relevant to the question raised by Scholze
\cite{SchS} of finding a Weil-type arithmetic base with
differentials and a Kodaira--Spencer class. We address that
question for a specified comparison. All our cotangent
complexes have an explicit base.

\smallhead{The global shtuka and the common fibre}
We recall the data of SHTUKA~I \cite[Definition~2.2]{AG}.
Write $h=q-1$, $R=\Z[[h]]$, $\psi_s(q)=q^s$ for $s\ge1$ and
$[s]_q=(q^s-1)/(q-1)$. On the formal multiplicative group
a global shtuka in the effective model is a finite free
$R$-module $M$ with linear comparisons
$F_s:\psi_s^*M\to M$. In a basis their matrices satisfy
\[
  C_1=1,\qquad C_{st}=C_s\psi_s(C_t),\qquad
  (\det C_p)=([p]_q^{k_p}),\quad k_p\ge0 .
\]
Thus the comparison at $p$ can fail to be an isomorphism
only on the divisor $[p]_q=\Phi_p(q)=0$. The rank-one example
$C_s=[s]_q$ has fibre map multiplication by $s$. In the
finite-support category one additionally requires
$A_p=C_p(0)=1$ outside a finite set of primes, with evaluation
at $h=0$. The line just described has infinite support.
For a fixed prime $p$ the constant matrices
$C_s=\left(\begin{smallmatrix}1&v_p(s)\\0&1\end{smallmatrix}\right)$
give a system supported at $p$ with all $k_\ell=0$.
This distinguishes support on the fibre from the zero locus
of a determinant.

For finite support, the lattice $M/hM$ carries commuting
injections $A_p$. At a prime in the support one has a module
over $\Z_p[[h]]$ with Frobenius over $\psi_p$ and a commuting
continuous action of $\Z_p^\times$ over $q\mapsto q^u$,
trivial on the fibre. These are effective Wach modules
\cite{Wa96,Wa97,Ber,BerErr,Abh}. The identification of the
fibres with one lattice after scalar extension, together with
linear lifts of the other supported $A_\ell$ commuting with
one another, Frobenius and the unit action, is the
extra information used in integral descent
\cite[Definition~4.2 and Theorem~4.3]{AG}. On the completed
cyclotomic charts the substitution $q=T$ realizes the local
modifications with their respective changes of Frobenius.
The realization with independent local Frobenius maps is fully
faithful in the categories of \cite[Theorems~23.2, 24.2 and 24.5]{AG}.
Here we keep the chart and vary its neighbourhood and its arrows.

\smallhead{Why the eñe product enters}
The tensor operation already distinguishes two sorts of
power. Write $f_M(Z)=\det(1-ZM)$ for a square matrix $M$ over
a commutative ring. With the determinant convention for the
big Witt ring $\W(R)=1+ZR[[Z]]$, the eñe product satisfies
\[
 f_M\star f_N=f_{M\otimes N},\qquad
 \chi_j(f_M)=[Z^j](-Zf_M'/f_M)=\operatorname{Tr}(M^j).
\]
Thus $\star$ multiplies the ghosts $\chi_j$, while ordinary
multiplication of series adds them \cite{Witt,PM,BPR}.
Witt Frobenius $F_m$ sends $f_M$ to $f_{M^m}$. The $m$th
eñe power gives $f_{M^{\otimes m}}$. On a line the two
operations agree. For $M=\diag(x,y)$ the first ghosts at
$m=2$ are $x^2+y^2$ and $(x+y)^2$. Over rings with torsion,
ghosts alone cannot decide equality. We will determine the
integral locus of agreement for all $m$ on the group of
Witt units. It is larger than the torus of lines.

The two uses of tensors in this series can be separated
here. The identity for determinant polynomials concerns the
operation itself. The height estimates of SHTUKA~I control
integral evaluations of tensors. The deformation calculations
below use the first structure and require no height inequality.
For the intersections of graphs introduced in \cite{LB,FS}
we use the coefficient formula of
\cite[Theorem~11.4]{AG} and reproduce the local equations
in Section~\ref{sec:conductor} and Appendix~\ref{l:sec:graph}.

\subsection{Two descent relations}

Write $\underline G$ for the inverse limit of finite constant
group schemes attached to $G$. On the one hand we have the
quotient $\cS=[\Sp B/\underline G]$. Its arrows normalize
the \v Cech relation of $\Sp B\to\Sp\Z$. On the other hand
let $\W$ be the big Witt scheme and put
$\cX=[\W/\W^\times]$ for the multiplication action. Write
$w_j$ for the $j$th ghost, $\Phi_j$ for the $j$th cyclotomic
polynomial and $b_j=\Phi_j(1)$ for $j>1$. Thus $b_j=p$ if
$j$ is a power of a prime $p$, and $b_j=1$ otherwise. Inside $\cX$ define
the centre and its neighbourhoods by
\[
 \cT_n:\quad w_1^n=0,\qquad
          (w_j-w_1^j)/b_j\ \text{invertible for all } j>1,
 \qquad \cT=\cT_1 .
\]
The quotients in these equations are integral polynomials.
We use the full Witt action on these neighbourhoods. Its
arrows in the cyclotomic atlas are described in
Theorem~\ref{c:th:atlas}.

Fix a prime $p$. At order $n$ and precision $p^s$, denote
the completed cyclotomic chart with Galois arrows by
$\mathfrak U_{n,s}$ and put $\Sigma_{n,s}=\cT_n\bmod p^s$.
The maps $q_{n,s}:\mathfrak U_{n,s}\to\Sigma_{n,s}$
of Section~\ref{c:sec:two} compare these presentations.
On the centre $\mathfrak U_{1,s}=\cS\bmod p^s$ one has
\[
  q_{1,s}^*\LL\simeq \Omega[p^s],\qquad
  \Omega=\Omega^1_{B/\Z}=K/\mathfrak D ,
\]
where $\LL$ is the conormal of $\cT$. Yet the differential
of $q_{1,s}$ is zero by \eqref{c:eq:zerodiff}. The universal
extension on the Galois quotient has exact order $p^s$
(Theorem~\ref{c:th:normalized}), whereas the first Witt
neighbourhood splits. Here are the precise bounds.

\begin{theorem}[Descent through the two relations]\label{main:bounds}
On the $p$-formal fibre, $\cT_n$ retracts onto its centre
exactly for $n\le p$. For $n>p$ even the special fibre has
no retraction. On the Galois quotient, $q_{1,s}$ extends
to maps $\mathfrak U_{n,s}\to\Sigma_{1,s}$ compatibly at
all orders and precisions. If the extension must pull $\LL$
back to $q_{n,s}^*\mathcal E_1$, with $\mathcal E_1$ the first
ghost line, the
largest possible order is $p+1$ for odd $p$ and $4$ for $p=2$.
\end{theorem}
\begin{proof}
Theorem~\ref{c:th:nosplit} proves the assertion for the full
relation. Theorem~\ref{c:th:glift} gives the lifts and proves
the obstruction with prescribed line already at precision $p$.
\end{proof}

\smallhead{Drinfeld's question}
For the prismatization $\Sigma$ of $\Z_p$, does the class
of the Hodge--Tate divisor $\Delta_0$ freely generate
$\Pic(\Sigma)$ over $\Z_p[[F^*]]$?
Theorem~\ref{c:th:drinfeld} answers
\cite[Question~4.8.4]{Dr} affirmatively.

Here $\Sigma$ is taken on $p$-nilpotent rings and $F^*$ denotes
Frobenius pullback. Using the ideal line, whose class is
$-[\Delta_0]$, we obtain the topological isomorphism
\[
   \Z_p[[X]]\xrightarrow{\ \sim\ }\Pic(\Sigma),\qquad
   X^a\longmapsto (F^*)^a[\OO_\Sigma(-\Delta_0)] .
\]
The proof passes from the relative Picard groups of $\cT_n$,
of order $(n-1)!$ by Theorem~\ref{c:th:pic}, to the formal limit.
Appendix~\ref{c:sec:dwork} gives a second proof of injectivity
by recovering the coefficients from Galois cocycles with the
Dwork logarithm.

At finite order the logarithmic class of a prime can itself
come from a line on the Witt neighbourhood. At order $p^a+1$
the intersection for this prime is precisely the last Picard
layer, of order $p^a$ (Proposition~\ref{c:prop:finiteoverlap}).
It disappears in the inverse limit. There is also a uniform
bound on how much of a family is visible at a single level.
For any ring $A$ put
\[
 J_n(A)=\ker\big(\Gamma(\cT_n\times\Sp A,\OO)\to A\big).
\]
Then $J_n(A)^3=0$ independently of $n$
(Theorem~\ref{c:th:cube}). Over a nonzero $\F_p$-algebra
a nonzero square survives exactly at the orders
\[
  2p^e<n\le 2p^e+p+\cdots+p^{e-1}\qquad(e\ge2).
\]
For example, at $p=2$ and $n=9$ the nonconstant basis
monomials are $t^4,t^8$ and $(t^4)^2=t^8$.
The interpretation for families uses the hypotheses on their
moduli in Theorem~\ref{c:th:fullfamilies}.

\subsection{The graph and its deformation problem}

Let $i:\cT\to\cX$ be the inclusion and
$\Gamma(i)=(1,i):\cT\to\cT\times\cX$ its graph over $\Z$.
Recording the graph retains an integral two-term complex
for each ghost, even when the ordinary differential vanishes.

\begin{theorem}[The marked differential]\label{main:descent}
The relative cotangent complex of the graph is
\begin{equation}\label{main:prime}
 \cK=L_{\Gamma(i)}
 \simeq\LL[1]\oplus\OO_\cT
       \oplus\bigoplus_p\bigoplus_{r\ge1}\OO_\cT/p .
\end{equation}
On $\cS$ put
\[
 \cD=\Omega\oplus(K/B)[-1]\oplus
                 \bigoplus_p\bigoplus_{r\ge1} B/pB .
\]
Its derived restriction modulo $p^s$ is $q_{1,s}^*\cK$.
For a quasi-coherent module $M$ the space of marked
square-zero deformations of $\cS$ with its map to the derived
target \eqref{w:eq:targetdef} is naturally
$\operatorname{Map}_{\cS}(\cD,M[1])$. Forgetting the map is
restriction along $\Omega\to\cD$.

At precision $N\ge2$ restrict the complex to the action of
$H_m=\ker(G\to(\Z/m)^\times)$. It comes by derived pullback
from $\Sp(B_m/NB_m)$, where $B_m=\Z[\zeta_m]$, if and only if
\begin{equation}\label{main:precision}
   \prod_{\substack{p^s\Vert N\\s>r_p}}p^s\mid m,\qquad
          r_2=2,\qquad r_p=1\quad(p\ne2).
\end{equation}
This criterion applies even if the splitting is forgotten.
\end{theorem}
\begin{proof}
Theorem~\ref{w:th:ghost} computes the graph by differentiating
the multiplicative action in integral coordinates.
Theorems~\ref{w:th:defglobal} and~\ref{w:th:derivedtarget}
give the compatible reductions and the representing complex.
Proposition~\ref{w:prop:complexdescent} tests descent on
cohomology and supplies models at the allowed levels.
The Chinese remainder theorem gives \eqref{main:precision}.
\end{proof}

\smallhead{Where the prime-power terms come from}
We can recover the repeated summands in \eqref{main:prime}
by asking the question about tensor powers at a different
object of $\cX$. The stabilizer $I_o$ of the zero Witt vector
is $\W^\times$. The centre $\cT$ has its own stabilizer
$\HH$, acting on the conormal by a character $z$. If
$W_p$ is the additive group of infinite $p$-typical Witt
vectors, write $W_p[p]=\ker(p:W_p\to W_p)$.
Theorem~\ref{w:th:integralequalizer} gives isomorphisms
of group schemes over $\Z$,
\[
 \begin{aligned}
 E&=\{x\in I_o:F_m(x)=x^m\ \text{for all }m\ge1\}\\
  &\simeq\Gm\times\ker(z:\HH\to\Gm)
       \simeq\Gm\times\prod_p W_p[p].
 \end{aligned}
\]
The power $x^m$ uses Witt multiplication. The flat closure of
the rational group keeps the first factor. Over
$\F_p[\epsilon]/(\epsilon^2)$ each coordinate of the factor
$W_p[p]$ can independently take any value in $\epsilon\F_p$.

Put $C(E)=\mathbf L e^* L_{E/\Z}$ at the identity $e$.
In the frames of the graph calculation,
Proposition~\ref{w:prop:equalizercotangent} gives
\[
 \begin{aligned}
 \cK&\simeq\LL[1]\oplus(\OO_{\cT}\otimes_\Z^{\mathbf L} C(E)),\\
 \cD&\simeq\Omega\oplus((K/B)[-1]\otimes_\Z^{\mathbf L} C(E)).
 \end{aligned}
\]
Each typical coordinate accounts for a two-term complex
$[\Z\xrightarrow{p}\Z]$. This comparison of complexes
retains the prime-power indexing. The two embeddings of the
kernel have different Frobenius actions, a distinction we will
make explicit in Section~\ref{w:sec:inertia}.

\smallhead{Order, precision and cyclotomic level}
Theorems~\ref{main:bounds} and~\ref{main:descent} involve three indices.
\par\smallskip\begingroup\small
\noindent\begin{tabular*}{\linewidth}{@{}l@{\hspace{12pt}}l@{\extracolsep{\fill}}r@{}}
Order $n$ & Kill the $n$th power of the normal ideal. & \S\S\ref{c:sec:univ}, \ref{c:sec:two}\\[2pt]
Precision $p^s$ & Reduce coefficients modulo $p^s$. & \S\S\ref{w:sec:cmp}--\ref{w:sec:derivedtarget}\\[2pt]
Level $m$ & Descend to the cyclotomic ring $\Z[\zeta_m]$. & \S\S\ref{c:sec:normalized}, \ref{w:sec:derivedtarget}
\end{tabular*}
\par\endgroup
\smallskip
\noindent
At $p=2$ the Witt retraction fails at order three, while the
prescribed line extends through order four on the Galois side.
At precision eight the complex on the centre requires $8\mid m$
regardless of order. Formula~\eqref{main:precision} gives least
levels $1$ and $72$ at precisions $12$ and $72$, respectively.

Ordinary and derived reductions agree for coefficients of bounded
primary torsion at each prime. For $M=K/B$ ordinary reduction loses
a higher homotopy group. Even a vanishing Tate module can miss a
derived limit (Proposition~\ref{w:prop:tatecomparison}).

\subsection{The class of a family}

The summand at $p^r$ in \eqref{main:prime} has the integral
presentation $[\,\OO_\cT\xrightarrow{p}\OO_\cT\,]$. The Bockstein carries the translated
conormal generator of \eqref{w:eq:divframe} to $1$ in
characteristic $p$. This fixes the coefficient and sign
of the obstruction class. The class itself depends on the
family. For instance the affine line has the lift
$x\mapsto x^{p^r}$, whereas no positive iterate lifts under
the hypotheses on curves of genus at least two in
Corollary~\ref{w:cor:itercurves}.

For a smooth separated $Y/\Z$ let $i_p:Y_p\to Y$ denote
the special fibre and $q_{p,r}=i_p\circ F_{Y_p}^r$. Use
length-two $p$-typical Witt vectors to form
\[
 \cP_Y=\OO_Y\times_{\prod_p i_{p*}\OO_{Y_p}}
                     \prod_p W_{2,p}(i_{p*}\OO_{Y_p}).
\]
The kernel of $\cP_Y\to\OO_Y$ is the square-zero module
$\cJ_Y=\prod_p q_{p,1*}\OO_{Y_p}$. Its cotangent extension
has class $\eta_Y\in\Ext^1_Y(\Omega^1_{Y/\Z},\cJ_Y)$
in the retraction convention.

\begin{theorem}[Simultaneous Frobenius obstruction]\label{main:family}
The class $\eta_Y$ vanishes precisely when $Y\bmod p^2$
admits a lift of Frobenius for each prime $p$. Pulling the
extension back along $q_{p,r}$ and pushing out by the adjoint
of $(a_\ell)_\ell\mapsto a_p^{p^{r-1}}$ recovers the graph
extension for $F_{Y_p}^r$. For a change of target over the
square-zero pair in Theorem~\ref{w:th:graphcyclotomic}, the
change of graph class is the pullback of the corresponding
Kodaira--Spencer class after applying the map on coefficients.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{w:th:Wfamily} and
Proposition~\ref{w:prop:assembly}. The variation formula
is \eqref{w:eq:graphcyclotomic} with the retraction convention
of Section~\ref{w:sec:graphfamily}.
\end{proof}

Fix now a smooth lift modulo $p^2$ of a smooth proper
geometrically connected $X/\F_p$. Write $\nu$ for the
nilpotence index of Frobenius on the nilpotent part of
$H^1(X,\OO_X)$, with $\nu=0$ if this part vanishes.
The first exponent $r$ for which $F_X^r$ lifts on this
model must satisfy $r\ge1+\nu$. When $\Omega^1_{X/\F_p}$
is trivial, either there is no such power or this lower bound
is attained. Theorem~\ref{w:th:firstpower} gives the obstruction
and Corollary~\ref{w:cor:powerlocus} determines the locus of
marked models admitting a lift. This separates variation of
the model from iteration on a given model.

\subsection{Periods and the prime trace}

The stabilizer of the zero Witt vector, together with the
power maps, recovers the torus as the flat factor of $E$. We construct the primitive metrics
on its complex points using the compactification and Haar
probability on the circle. Under the factorization and inversion
laws \eqref{w:eq:archrelations}, one determinant norm isometry
for a pair of distinct primes forces these normalized metrics
under absolute continuity on the circle and differentiability
in the radial variable in $L^1$
(Theorem~\ref{w:th:archrigidity}). For $C^2$ metrics the
defect in this isometry gives a sharp bound on second
derivatives (Proposition~\ref{w:prop:archstability}).
Two different dualities enter. The residue pairing on the
centre becomes perfect after correcting weight zero
(Corollary~\ref{w:cor:perfectreal}). On the divisors $\mu_N$
the even and odd Tate groups $U_N^0,U_N^1$ measure indices
of integral lattices.

For $F(Z)=1-Z+O(Z^2)$ integral let $e_j$ denote the positive
content of $F(Z^j)F(Z)^{-j}-1$. For $j>1$ and $mj\mid N$ we obtain
\begin{equation}\label{main:five}
\begin{aligned}
 \log e_j
   &=\sum_p\ell_C(M_p((e_j)))\log p
     =\log\norm{\epsilon_j}_{\beta(1)}\\
   &=\frac{\log|U_N^1(B_m,B_{mj})|}{\phi(m)}
     =\log b_j=\Lambda(j).
\end{aligned}
\end{equation}
The first equality uses the local line at a chosen untilt
at each $p$ (Corollary~\ref{l:th:coincidence}). The ghost
line map $\epsilon_j$ has the stated norm by
\eqref{w:eq:oneequality}. The odd group is $B_m/b_jB_m$
by \eqref{w:eq:branchExt} and Theorem~\ref{w:th:orbits}.
In particular the equalities compare degrees. An equality
of ideals holds at every truncation by
Theorem~\ref{th:conductor}. For arbitrary projections of the
Witt order, the conductor of each retained coordinate is an
intersection of explicit pairwise ideals
(Theorem~\ref{th:generalconductor}). Appendix~\ref{l:sec:graph}
compares the graph equation itself with the local line.
For two powers on a common branch, Proposition~\ref{prop:branchfiltration}
recovers the number of shared congruences and the intersection
multiplicity from a filtration of one odd group.

Let $R_n(F')$ be the fixed order of a finite cyclotomic
subfield $F'$ in the $n$th neighbourhood of SHTUKA~I. Put
$I_n(m)=[B_m:R_n(\Q(\zeta_m))]$ and $Q_m=U_m^0(B_m,B_m)$.
Theorem~\ref{th:jettrace} proves
\begin{equation}\label{main:finite}
 \phi(m)\log m=\log|Q_m|+
 \sum_{p\mid m}\frac{v_p(I_{p^2}(m))-2v_p(I_p(m))}
                         {(p-1)^2}\log p .
\end{equation}
For the change from an arbitrary order $n$ to $n+1$,
Corollary~\ref{c:cor:alljumps} gives all elementary divisors.
Proposition~\ref{c:prop:deficit} determines the mean and the
typical logarithmic error in the discriminant approximation.
The dyadic example of Proposition~\ref{c:prop:dyadicfamily}
realizes every first failure of descent at the same prime.
For the trace, \eqref{main:finite} shows that two jet orders per prime and an even trace group recover
the radial eigenvalue $\log m$. Möbius inversion recovers
every odd degree in \eqref{main:five}.

For a smooth test of support diameter at most $L$, it suffices
in the correction to the radial operator $H$ to keep the
prime powers $j$ with $2j<e^L$. This cutoff is optimal
(Proposition~\ref{prop:tracecutoff}). In the matrix of prime
power ratios the harmonic trial vector misses the top eigenvalue
by $J/(\log N)^2+O((\log N)^{-3})$. Here $J>0$ is the
integrated square of the error of the weighted prime sum
(Theorem~\ref{w:th:matrixgain}).

For smooth tests supported on a translate of
$\bigcup_{n\le N}[\log n,\log n+h]$, we prove
$\mathcal W(f)\ge\norm f_2^2/3$ for $0<h\le1/(16N)$
(Theorem~\ref{w:th:packet}). Up to the full spacing
$h=\log(1+1/N)$, two pole conditions per interval suffice
at every level (Theorem~\ref{w:th:fullpole}). For $\log N\ge100$ zero means suffice, and for
$\log N\ge620$ the means may be proportional to $n^{-1/2}$.
Theorems~\ref{w:th:fullmean} and~\ref{w:th:restored} use
Ramaré's estimate \cite{RamPsi} for these explicit thresholds.
The latter reduction leaves a Hermitian form in $N-1$
variables (Corollary~\ref{w:cor:residual}).

\subsection{The fourth power}

At $q=1$ the primitive fourth divisor $\Phi_4(q)=q^2+1$
has value $2$. For the fourth power map,
\cite[Theorem~11.4]{AG} gives
\[
     g_{1,4}=4,\qquad g_{N,4}=2\quad(N\ge2).
\]
In the projection of Section~\ref{sec:conductor}, forgetting
the middle coordinate of the block $1,2,4$ explains this
drop. The fourth coordinate of a Witt vector vanishing at
$1$ and $2$ lies in $4\Z$. If only the first coordinate
vanishes, the vector $1-Z^2$ attains the value $2$ at $4$.

On the neutral object the fourth summand of the graph
complex is $[\,\Z\xrightarrow{2}\Z\,]$. Reducing modulo $2$
gives a generator in each of two degrees. Lifting the first
generator, applying the differential and dividing by $2$
gives the second generator. This is the identification
used for the graph of the second iterate of Frobenius in
\eqref{w:eq:graphEr}. Taking the logarithm of the order
of the integral cokernel gives the weight $\log 2$ in \eqref{main:five}. The latter
calculation forgets the choice of generator.

\smallhead{Reading the paper}
For the origin of the torsion, pass from the Witt equations in
Section~\ref{c:sec:big} to the graph in
Sections~\ref{w:sec:ghost}--\ref{w:sec:inertia}, then to the
families in Part~IV. For the trace, start with the fourth
power above and the conductor in Section~\ref{sec:conductor}.
Sections~\ref{w:sec:matrix}--\ref{w:sec:spacing} restate the
matrix, its energy and the normalization of the explicit formula.

\smallhead{The place of this paper in the series}
The cyclotomic model of \cite{AG} supplies a chart for several
features of absolute arithmetic geometry. Here the base and the
comparison in the deformation problem are specified. The
splitting of Proposition~\ref{c:prop:relcomparison} uses a
choice of lift. The residue and trace pairings of Parts~V
and~VI have different coefficients. In Part~VII the positive
weights in \eqref{eq:Weiltrace} multiply autocorrelations of
either sign. On an interval divided into $m$ sufficiently
small cells, the two global pole conditions
\eqref{w:eq:globalconstraints} leave $2m-2$ variables.
The sign of this finite form along an exhaustion is the
Weil criterion, by the argument following \eqref{w:eq:zeroside}.

SHTUKA~III \cite{WeilPos} takes up the arithmetic comparison
and Weil positivity. SHTUKA~IV \cite{Flow} develops the
Frobenius correspondences and their dynamics. SHTUKA~V
\cite{Trace} studies the spectral divisor and the global
trace. Only SHTUKA~I enters the proofs. Citations of
\cite{AG} use its second edition. We assume the usual background
in descent, cotangent complexes and cohomology. The two facts
about derived stacks needed in Section~\ref{w:sec:derivedtarget}
are specified there.

\smallhead{Conventions}
Complexes use cohomological indexing and pullbacks are derived.
We denote the relative cotangent complex by $L_f$.
Products are over $\Z$ unless specified. We compute quasi-coherent
cohomology on the nerve of a flat affine presentation and use
the indicated topology for continuous group cohomology.
Picard groups are additive. We write $\phi$, $\mu$ and $\Lambda$
for the Euler, Möbius and von Mangoldt functions, respectively.

\partlead{I}{The cyclotomic quotient and its deformations}{Which cyclotomic integers lift as invariant constants? We first
describe the quotient on which the question is defined and
construct its universal torsion thickenings. The resulting
orders measure ramification and determine when families descend
with a chosen comparison.}

\secmark{The cyclotomic chart and its fixed orders}{The cyclotomic chart}\label{c:sec:chart}

We recall the rings of \cite[\S\S19--24]{AG} in coordinates
that distinguish the rational Taylor coefficients from their
integral lattices. In these coordinates the fixed orders are
precisely the integral constant jets.

\subsection{The integral chart and its completions}

Write $P=\Z[\Q]$ for the group ring of the additive rationals,
with basis $T^a$ and $T=T^1$. Put $e(a)=\exp(2\pi i a)$,
$\zeta_m=e(1/m)$ and
\[
  B_m=\Z[\zeta_m],\qquad B=\bigcup_m B_m=\Z[\mu_\infty],
  \qquad K=B\otimes\Q=\Q(\mu_\infty).
\]
The map $\theta:P\to B$ sends $T^a$ to $e(a)$. Its kernel
$I$ is the directed union of $f_mP$, $f_m=\Phi_m(T^{1/m})$,
by passage through the Laurent rings $\Z[T^{\pm1/m}]$ ordered
by divisibility. The power automorphisms $\psi_s(T^a)=T^{sa}$
for $s\in\Q^\times$ generally move $\Sp B$ inside $\Sp P$.

Expand $T^a$ as $e(a)\exp(az)$, truncating at each finite order.
The coefficient of $z^j$ identifies the $j$th graded piece with
a fractional $B$-module. By \cite[Theorem 19.2 and (20.2)]{AG},
for $j,n\ge1$ we have
\begin{equation}\label{c:eq:coeff}
 I^j/I^{j+1}\simeq\mathfrak D^j,\qquad
 \mathfrak D=\sum_p(\zeta_p-1)^{-1}B\subset K,\qquad
 (P/I^n)\otimes\Q\simeq K[z]/z^n .
\end{equation}
All $P/I^n$ are torsion free. Here $\mathfrak D^j$ denotes the
product inside $K$, also the tensor power by flatness. The
coefficient of $z$ in $f_m$ is
$\alpha_m=\zeta_m\Phi_m'(\zeta_m)/m$. For $m=p^a d$ with $a\ge1$
and $p\nmid d$, the factorization \cite[(19.5)]{AG} reads
\begin{equation}\label{c:eq:fm}
 f_p=f_m g_m,\qquad
 g_m=\prod_{k\mid d,\ k<d}\Phi_{p^a k}(T^{1/m}),\qquad
 \alpha_m\theta(g_m)=\alpha_p=(\zeta_p-1)^{-1}.
\end{equation}
The value $\theta(g_m)$ is a unit in $B\otimes\Z_{(p)}$.
Thus $\alpha_p$ generates the localized conormal. In the coordinate
$d\log T$ the cotangent complex in degrees $-1,0$ becomes
\begin{equation}\label{c:eq:cot}
 L_{B/\Z}\simeq[\mathfrak D\hookrightarrow K],\qquad
 \Omega^1_{B/\Z}=K/\mathfrak D .
\end{equation}
With the sign convention of \cite[(19.6)]{AG}, the first
extension $P/I^2\to B$ is represented by the identity on
$\mathfrak D$. It is nonsplit since $\Hom_B(K,\mathfrak D)=0$.

Write $\widehat B_p=\lim_s B/p^s B$, retaining all places over
$p$, and put $\xi_p=f_p$. By \cite[Theorem 20.1 and (20.2)]{AG},
$\widehat B_p$ is integral perfectoid and
\begin{align}
 \cA_p:=\lim_s P/(p,I)^s&\simeq W_p(\widehat B_p^\flat),
 & T^a&\longmapsto[(e(a/p^r)\bmod p)_{r\ge0}],\label{c:eq:ainf}\\
 A_{p,n}:=\cA_p/(\xi_p^n)&\simeq (P/I^n)^\wedge_p,
 & A_{p,1}&=\widehat B_p . \label{c:eq:np}
\end{align}
Here $W_p$ denotes the infinite $p$-typical Witt functor and
brackets denote Teichm\"uller lifts. The specialization
$\theta_p:\cA_p\to\widehat B_p$ has kernel $(\xi_p)$ and
$\ph=\psi_p$ is Witt Frobenius. The class of $A_{p,2}\to\widehat B_p$
pulled back to $B$ is the completion map
$\mathfrak D\to\widehat{\mathfrak D}_p$
\cite[Corollary 20.2 and Theorem 21.1]{AG}. It cannot extend
to $K$ since its target is $p$-adically separated.

\subsection{Galois action and constant jets}

Write $G=\Gal(K/\Q)=\widehat\Z^\times=U_p\times G^{(p)}$,
where $U_p=\Z_p^\times$ is the factor at $p$ and
$G^{(p)}=\prod_{\ell\ne p}\Z_\ell^\times$. For $u\in G$ put
$\sigma_u(e(a))=e(ua)$, using $ua$ in $\Q/\Z$.
Only the two signs lift to automorphisms of $P/I^2$
\cite[Theorem 19.3]{AG}. All of $G$ acts on each $\cA_p$ by
\eqref{c:eq:ainf}, commuting with $\ph$. This action is continuous
in the mixed $(p,\xi_p)$-topology. Indeed $\sigma_u(T^a)$ is
the limit of $T^{ma}$ as integers $m$ tend to $u$ in $\widehat\Z$.
For $a=b/d$ and $dp^k\mid m-m'$, the difference
$T^{ma}-T^{m'a}$ is divisible by $T^{p^k}-1$, which tends to
zero since $T-1\in(\xi_p)$. The limit agrees with the action
on the tilt by checking each coordinate in \eqref{c:eq:ainf}.
The same argument for $a/p^r$ identifies the compatible roots
and hence the Teichm\"uller lift. The ideal $(p,\xi_p)$ is
stable, so density gives continuity on the whole ring.

To keep the residue integral while completing the normal
directions, put
\[
 \mathcal C=B\times_{\prod_p\widehat B_p}\prod_p\cA_p,\qquad
 J=\ker(\mathcal C\to B)=\prod_p \xi_p\cA_p .
\]
Use the discrete topology on $B$ and the product topology on
the charts. The ring is $J$-adically complete, with
$J^j=\prod_p\xi_p^j\cA_p$ for $j\ge1$. By
\cite[Theorem 21.2]{AG}, in fractional coordinates
\begin{equation}\label{c:eq:action}
 M_j=J^j/J^{j+1}=\prod_p M_{p,j},\qquad
 M_{p,j}=(\zeta_p-1)^{-j}\widehat B_p,\qquad
 u*x_p=u_p^j\sigma_u(x_p).
\end{equation}
Indeed $T-1=(T^{1/p}-1)\xi_p$ has conormal coordinate $1$
and transforms to first order by $u_p$. The extension
$\mathcal C/J^2\to B$ is obtained from $P/I^2\to B$ by
pushing out the conormal along diagonal completion.

For an open subgroup $H\subset G$ let $F=K^H$. We use the
vanishing by integral averaging in
\cite[Lemma~22.1a]{AG},
\begin{equation}\label{c:eq:noinv}
            (M_{p,j}[1/p])^H=0\qquad(j>0).
\end{equation}
Reduction therefore embeds $(\mathcal C/J^n)^H$ into
$B^H=\OO_F$. Denote its image by $R_n(F)$, so that
$R_n(F)=R_n(H)$ in the notation of \cite{AG}. In $A_{p,n}[1/p]$ there is a unique
lift $s_{p,n}:F\to A_{p,n}[1/p]$ of the residue embedding,
by separability. It is $H$-fixed by uniqueness. Thus
$b\in\OO_F$ belongs to $R_n(F)$ precisely when every
$s_{p,n}(b)$ is integral in $A_{p,n}$.

Choose $m$ with $F\subset\Q(\zeta_m)$. Let $H_{b,n}(X)$ be
the polynomial of degree $<n\phi(m)$ satisfying
\[
 H_{b,n}(X)\equiv\sigma_a(b)\pmod{(X-\zeta_m^a)^n}
                  \quad (a\in(\Z/m)^\times),
\]
where $\sigma_a$ substitutes $\zeta_m^a$ for $\zeta_m$.
Its coefficients are rational by uniqueness and Galois symmetry.
The Hermite criterion \cite[Proposition 22.3]{AG} and integral
reconstruction \cite[\S20]{AG} give
\begin{equation}\label{c:eq:hermite}
 b\in R_n(F)\quad\Longleftrightarrow\quad H_{b,n}\in\Z[X]
 \quad\Longleftrightarrow\quad
 b\in\im\big(P/I^n\longrightarrow K[z]/z^n\big).
\end{equation}
Here $b$ on the right is the constant jet, represented rationally
by $H_{b,n}(T^{1/m})$. The uniform inclusion of \cite[Theorem~22.1, second edition]{AG}
is
$\Z+m^{n-1}\OO_F\subseteq R_n(F)$. In particular the
index is finite. Theorem~\ref{c:th:orderformula} will recover
this bound from the elementary divisors and
Corollary~\ref{c:cor:alljumps} will measure the change at
every step.

\secmark{The normalized cyclotomic quotient}{The normalized quotient}\label{c:sec:normalized}

There are two descent relations on the cyclotomic chart even
before introducing Witt vectors. Their difference survives
reduction to finite rings. Let $\underline G$ be the inverse
limit over $m$ of the finite constant groups $(\Z/m)^\times$
over $\Z$. Its coordinate ring $\mathrm{LC}(G,\Z)$ consists of
locally constant functions. The action on $B$ has locally
constant orbit maps, so defines an action of this flat affine
group scheme. Form the fpqc quotient
\[
             \cS=[\Sp B/\underline G],\qquad
             \cS_N=\cS\times_{\Sp\Z}\Sp(\Z/N).
\]
Quasi-coherent modules on $\cS$ are $B$-modules with a discrete
continuous semilinear $G$-action, by the comodule description.
The geometric inertia at a prime $p$ is $U_p$. Indeed roots
of order prime to $p$ reduce faithfully while roots of $p$-power
order reduce to $1$.

\subsection{Normalization of the relation}

The map from the action groupoid to the \v Cech nerve of
$\Sp B\to\Sp\Z$ is given in degree $q$ by
\begin{align*}
 \nu^q:B^{\otimes_\Z(q+1)}&\longrightarrow\mathrm{LC}(G^q,B),\\
 b_0\otimes\cdots\otimes b_q&\longmapsto
  \left((g_i)\longmapsto b_0\prod_{i=1}^q
                           \sigma_{g_1\cdots g_i}(b_i)\right).
\end{align*}
This is the integral closure in the rational generic algebra.
Indeed it is an isomorphism over $\Q$ by finite Galois descent
and filtered colimits, and is injective by flatness over $\Z$.
Every function on the right has finitely many integral values,
so is integral over $\Z$. Conversely an integral element of
$\mathrm{LC}(G^q,K)$ takes values integral over $B$, hence in
$B$. In particular $\cS_\Q\simeq\Sp\Q$.

Modulo $p^s$, $\nu^1$ is neither surjective nor injective. At a
geometric point over $p$, its values are constant on $U_p$-cosets.
For a kernel element take $m=p^{s+1}$ and in
$B\otimes B_m=B[X]/(\Phi_m)$ use the monic polynomial
$\Phi_m(X)/(X-\zeta_m)$. Its values vanish except where they
equal $\Phi_m'(\zeta_m)$, of valuation $s+1-1/(p-1)$ by
\eqref{c:eq:fm}. It remains nonzero modulo $p^s$ in $B\otimes B$,
since $B/B_m$ is torsion-free by integral closure. Thus the
normalized relation must be specified before finite reduction.

\subsection{The descended differential and its extension}

Each vertex map $B\to\mathrm{LC}(G^q,B)$ is ind-\'etale,
being a filtered colimit of finite products up to the action.
Thus the cotangent complexes of the affine nerve over $\Z$
are obtained by pullback from any vertex \cite{Stacks}.
By \eqref{c:eq:cot} this Cartesian complex descends to
$\Omega=K/\mathfrak D$ with its natural action on differentials.
We use this description of the cotangent complex on the nerve.

\begin{theorem}\label{c:th:normalized}
For $N\ge2$ the derived reduction
$\Omega\otimes_\Z^{\mathbf L}\Z/N$ is $\Lambda_N[1]$ for a line
$\Lambda_N$ on $\cS_N$. In fractional coordinates
\[
  \mathfrak D/N\mathfrak D\xrightarrow{\sim}
  \Lambda_N=\Omega[N],\qquad d\longmapsto d/N\bmod\mathfrak D .
\]
For a quasi-coherent $V$ killed by $N$ there is a natural
identification
\[
   \Ext^1_{\cS}(\Omega,V)\simeq\Hom_{\cS_N}(\Lambda_N,V).
\]
It also classifies equivariant square-zero ring extensions
of $B$ by $V$. The identity of $\Lambda_N$ gives the extension
\[
 E_N=\{(b,x)\in B\oplus\Omega:Nx=db\},\qquad
 (b,x)(b',x')=(bb',bx'+b'x).
\]
Its class has exact order $N$. The compatible rings $E_N$
have inverse limit $\mathcal C/J^2$.
\end{theorem}

\begin{proof}
Multiplication by $N$ on $\Omega$ is onto. Its kernel is as
displayed, free of rank one at each prime power by
\eqref{c:eq:coeff}. A module extension gives a map on $\Omega[N]$
by multiplying lifts by $N$. Its inverse pushes out
$0\to\Lambda_N\to\Omega\xrightarrow{N}\Omega\to0$.
Indeed multiplication by $N$ on the middle term of any extension
factors through its quotient, giving the comparison map from
this sequence. These operations are equivariant.

For a ring extension the map from $P$ lifting $\theta$ is
unique. The lift of $T^a$ is the $N$th power of any lift of
$e(a/N)$, independent of choices by square-zero multiplication
and $NV=0$. These powers are multiplicative in the group
variable. Hence all extensions are pushouts of
$P/(I^2+NI)$ by maps $\mathfrak D/N\mathfrak D\to V$.
The isomorphism
\[
 P/(I^2+NI)\xrightarrow{\sim} E_N,\qquad
 f\longmapsto(\theta f,\lambda(f)/N\bmod\mathfrak D),
 \qquad \lambda(T^a)=a e(a),
\]
follows by the product rule and the displayed identification
on kernels. It gives the identity class in the cotangent
presentation \eqref{c:eq:cot} and furnishes the natural action
on this ring. Conversely an equivariant extension receives
a unique ring map from $E_N$ over $B$. Each conjugate by
$g\in G$ is again such a map, proving equivariance without
any action on $P$. The class therefore gives a square-zero
immersion $\cS\hookrightarrow[\Sp E_N/\underline G]$.

For $N\mid M$ the transition multiplies $x$ by $M/N$,
inducing reduction on fractional ideals. The map from
$P$ to $\mathcal C/J^2$ identifies $E_N$ with
$\mathcal C/(J^2+NJ)$, by \eqref{c:eq:action} on the kernels.
Taking the limit proves the assertion.
\end{proof}

\subsection{The finite obstruction to descent to the base}

\begin{proposition}\label{c:prop:finiteobstruction}
Let $j>0$, $r=1$ for odd $p$ and $r=2$ for $p=2$.
Put $H_m=\ker(G\to(\Z/m)^\times)$, $d=\max(r,v_p(m))$ and
$V=\Lambda_{p^s}^{\otimes j}$. Then
\[
       (B/p^s)V^{H_m}=p^{\max(s-d-v_p(j),0)}V .
\]
Consequently $V$ with its $H_m$-action descends along the full
fpqc relation over $B_m/p^s$ exactly when $s\le d+v_p(j)$.
In particular $\Lambda_{p^s}$ has order $p^{\max(s-r,0)}$
in $\operatorname{Pic}(\cS_{p^s})$.
\end{proposition}

\begin{proof}
Use the basis $\beta_p$ of \eqref{c:eq:tamebeta} below.
In fractional coordinates the action on $\Lambda_{p^s}$ is
$g_p\sigma_g$ by \eqref{c:eq:action}, so in this basis its
multiplier is the principal unit component $\langle g_p\rangle$
in $1+p^r\Z_p$. On $H_m$ this lies in $1+p^d\Z_p$.
Thus the indicated multiple of $\beta_p^j$ is invariant.

For the converse put $O_l'=\Z[\mu_a:p\nmid a][\zeta_{p^l}]$.
For $l>d$ use the decomposition into two stable terms
\[
 O_l'=O_{l-1}'\oplus
              \bigoplus_{i=1}^{p-1} O_{l-1}'\zeta_{p^l}^i ,
\]
where the second term is the entire sum over $i$. This follows
by the cyclotomic ranks at coprime conductors. Work at a
sufficiently large finite $p$-level modulo $p^s$ and iterate.
On $O_d'$ the element supported at $p$ with component $1+p^d$
acts trivially on coefficients, and
$v_p((1+p^d)^j-1)=d+v_p(j)$. On the new term at level $l$ use
$1+p^{l-1}$ instead. Invariance annihilates each coefficient
modulo $p^s$ by the scalar
$(1+p^{l-1})^j\zeta_p^i-1$, of valuation $1/(p-1)$.
Thus these coefficients are divisible by $p^{s-1}$. Both
tests use elements of $H_m$ and give the claimed bound.
Finally $B/p^s$ is faithfully flat over $B_m/p^s$ and the
Artinian base has trivial Picard group. Thus
\href{https://stacks.math.columbia.edu/tag/023N}{fpqc descent}
amounts to an invariant basis.
\end{proof}

The action on every geometric fibre of this line has trivial
inertia character. For $m=1$ descent first fails at $p^2$
for odd $p$ and at $8$ for $p=2$. Even when the line descends,
the class of $E_N$ cannot come from a square-zero extension of
$\Z$ over $\Z$, since all such extensions split.

\secmark{A universal system of equivariant thickenings}{Universal thickenings}\label{c:sec:univ}

For $n,N\ge1$ put
$C_{n,N}=P/(I^n+NI)$ and $D_{n,N}=\ker(C_{n,N}\to B)$.
Here $N$ kills the thickening ideal while the quotient remains
$B$. Order pairs by $n\le n'$ and $N\mid N'$.

\begin{theorem}\label{c:th:univ}
For every ideal $D$ in a ring $R$ with $D^n=ND=0$
and every homomorphism $b:B\to R/D$ there is exactly one lift
$C_{n,N}\to R$ taking $D_{n,N}$ into $D$ and inducing $b$.
Consequently the $C_{n,N}$ have compatible discrete continuous
$G$-actions. The canonical maps induce topological isomorphisms
\[
 C_{n,N}\simeq\mathcal C/(J^n+NJ),\qquad
             \lim_{n,N} C_{n,N}\simeq\mathcal C .
\]
Thus $\mathfrak S_{n,N}=[\Sp C_{n,N}/\underline G]$
give a formal quotient with initial level $\cS$.
\end{theorem}

\begin{proof}
Put $h=N^{n-1}$. Raising to the $N$th power
carries $1+D^i$ into $1+D^{i+1}$, so raising to $h$ kills
$1+D$. Send $T^a$ to the $h$th power of any
lift of $b(e(a/h))$. Such lifts are units and the power is
independent of the lift. The rule is multiplicative
in $a$, reduces to $b\theta$, and factors through
$C_{n,N}$. The identity $T^a=(T^{a/h})^h$ forces uniqueness.
Apply this construction to the substitutions on $B$ to obtain
the action with its group law. To fix $T^a$ it suffices to
fix $e(a/h)$, so stabilizers are open. Uniqueness guarantees
compatibility on transitions.

The filtrations of $I/I^n$ and $J/J^n$ have torsion-free
quotients $\mathfrak D^j$ and $M_j$, respectively. Reduction
modulo $N$ therefore preserves the filtrations, and completion
identifies their reduced graded pieces by \eqref{c:eq:np} and
the Chinese remainder theorem. The residue map on $B$ is the
identity, proving the comparison on rings. It is equivariant
by uniqueness. The topology on $\mathcal C$ is given by
$J^n+NJ$ because the residue $B$ is discrete and an open
condition in the product of kernels restricts only finitely many
primes and powers. Completeness follows from the fibre product.
\end{proof}

We use $[\Spf\mathcal C/\underline G]$ for this filtered diagram
of closed immersions, or its fpqc sheafified union. For $N\ge2$ and
$1\le j<n$, multiplication identifies
$D_{n,N}^j/D_{n,N}^{j+1}\simeq\Lambda_N^{\otimes j}$ as
modules supported on $\cS_N$, by the local principality of
$\mathfrak D$ at each prime. Reduction modulo $N$ of the
\emph{whole ring} is a different operation, giving
\begin{equation}\label{c:eq:finchart}
 C_{n,N}/N=P/(I^n,N)=\prod_{p^s\parallel N} A_{p,n}/p^s .
\end{equation}
All these identities are equivariant. For $n=2$ the original
ring $C_{2,N}$ is $E_N$ of Theorem~\ref{c:th:normalized}.

\begin{corollary}\label{c:cor:noalgebraicline}
Fix $p$ and $j>0$. No line on $\cS$ restricts to
$\Lambda_{p^s}^{\otimes j}$ for all $s$.
In particular no line on the formal quotient realizes
these conormals on its initial level.
\end{corollary}
\begin{proof}
A line over $B$ with discrete continuous semilinear action
descends to some finite level as a module with its tautological
$H_m$-action. Indeed present it by the image of an idempotent
matrix. Choose $m$ containing the entries and large enough for
$H_m$ to fix the finitely many image generators. This gives
the claim since the relations and an idempotent presentation
are defined at that level, increasing $m$ as necessary.
Reduction would therefore give descent over $B_m/p^s$ for
every $s$, contradicting Proposition~\ref{c:prop:finiteobstruction}.
\end{proof}

The obstruction concerns an ordinary invertible module on the
original quotient. On the finite-place subsystem
$\cS_N$ the lines are compatible and all their graded products
are intrinsic. The next sections study what the Galois relation
retains, before changing both the chart and the relation in
Section~\ref{c:sec:big}.

\subsection{Local deformations and their cotangent complexes}

The local universal property holds on a larger class of
rings. Fix $p$. Let $R$ be $p$-adically complete and separated,
let $D\subset R$ have $D^n=0$, and prescribe a continuous map
$\widehat B_p\to R/D$. There is exactly one continuous
map $A_{p,n}\to R$ taking the specialization ideal into $D$
and inducing the prescribed map, provided $D$ is closed.
Indeed apply Theorem~\ref{c:th:univ} to $R/p^s$ with the image
of $D$ and use \eqref{c:eq:finchart}. Uniqueness gives compatibility
in $s$ and closedness ensures that the limit has the required
property. This also proves equivariance whenever a compatible
action on the target is specified.

\begin{proposition}\label{c:prop:localcot}
With derived $p$-completion the absolute chart and its jets satisfy
\begin{equation}\label{c:eq:jetcot}
 (L_{\cA_p/\Z_p})^\wedge_p=0,\qquad
 (L_{A_{p,n}/\Z_p})^\wedge_p
       \simeq \big((\xi_p^n)/(\xi_p^{2n})\big)[1].
\end{equation}
The class for $A_{p,n+1}\to A_{p,n}$ is the natural projection
of this shifted module onto $M_{p,n}[1]$. After restriction
to $\widehat B_p$ the cotangent complex of the $n$th jet
is $M_{p,n}[1]$ and this class becomes the identity.
For $m>n$ the transition from the $m$th to the $n$th cotangent
complex is induced by inclusion of the defining ideals. It
vanishes on restriction to $\widehat B_p$ and is zero already
over $A_{p,n}$ for $m\ge2n$.
\end{proposition}
\begin{proof}
Tor-independent base change modulo $p$ gives $L_{E/\F_p}$ for the
first complex before completion. It vanishes because
Frobenius is invertible on $E$ and induces zero on the
cotangent complex, as is seen on a simplicial polynomial
resolution. Hence all derived reductions modulo $p^s$ vanish.
Now use transitivity for the quotient by the regular element
$\xi_p^n$, with its free conormal over $A_{p,n}$. In the
conormal description the class of a relation is its value on
a lift to the larger ring, here the projection
$(\xi_p^n)/(\xi_p^{2n})\to(\xi_p^n)/(\xi_p^{n+1})$.
The assertions about the transition maps follow by functoriality,
since in the chosen bases the transition is multiplication by
$\xi_p^{m-n}$. The complexes are free after the displayed
shift, so restriction requires no higher tensor terms.
\end{proof}

After reduction modulo $p^s$ the calculation is equivariant
on the affine nerve of the corresponding quotient over
$\Z/p^s$. Each vertex map on this nerve is ind-\'etale,
and the maps of ideals are natural. Thus the system has
a nonzero class at every step although its system of
continuous cotangent complexes is pro-zero along the tower.
This is one reason to retain the immersion and its filtration
as part of the geometric data.

\secmark{Continuous cohomology of the normal powers}{Continuous cohomology}\label{c:sec:derived}

Ordinary invariants of the positive normal powers vanish. What
remains in higher degree depends on the order in which the primes
are assembled and the denominators are inverted. We compute with
the continuous cochains
$C^q_{\mathrm{cts}}(G,V)=\operatorname{Cont}(G^q,V)$ and write
$R\Gamma_{\mathrm{cts}}$ for this complex. The local lattices
carry their $p$-adic topologies and their product the product
topology. This specifies the meaning of derived invariants in
this section.

Write $\pi_p=\zeta_p-1$ and $\chi_p(g)=g_p$. In fractional
coordinates $M_{p,j}=\pi_p^{-j}\widehat B_p$ with action
$g*x=\chi_p(g)^j\sigma_g(x)$. We allow $j=0$ as well, taking
$M_{p,0}=\widehat B_p$. Set
\[
 r=r_p=\begin{cases}1&p>2,\\2&p=2,\end{cases}
 \quad \gamma=1+p^r,\quad
 E_p=\begin{cases}0&p>2,\\ \F_2&p=2.\end{cases}
\]
The factor $\Gamma=\Z_p^\times$ of $G=G^{(p)}\times\Gamma$ decomposes
as $\Delta\times\Gamma_0$, where $\Delta$ is the torsion subgroup
and $\Gamma_0=1+p^r\Z_p$ is topologically generated by $\gamma$.

\begin{theorem}\label{c:th:derived}
For $j\ge0$ the continuous cohomology groups are
\begin{align*}
 H^0_{\mathrm{cts}}(G,M_{p,j}) &=
       \begin{cases}\Z_p&j=0,\\0&j>0,\end{cases}\\
 W_{p,j}:=H^1_{\mathrm{cts}}(G,M_{p,j})
    &\simeq \Z_p/(\gamma^j-1)\Z_p \ \oplus\ E_p
           \ \oplus\ \bigoplus_{n>r}\F_p,\\
 H^q_{\mathrm{cts}}(G,M_{p,j}) &\simeq E_p\oplus E_p
                                      \qquad(q\ge2).
\end{align*}
For $j>0$ the first summand of $W_{p,j}$ has order
$p^{r+v_p(j)}$. For every open $H\subset G$ and $j>0$,
\begin{equation}\label{c:eq:localacyclic}
           R\Gamma_{\mathrm{cts}}(H,M_{p,j}[1/p])\simeq 0 .
\end{equation}
\end{theorem}

\begin{proof}
\smallhead{Cochain conventions}
For discrete $p$-primary coefficients $V$, continuous cochains are
a filtered colimit of finite quotient cochains with fixed-module
coefficients \cite[II, Proposition 4.2]{MiC}. In particular
$R\Gamma_{\mathrm{cts}}(\Gamma_0,V)$ is computed by
\[
                         V\xrightarrow{\gamma-1}V
\]
in degrees zero and one. Indeed in the periodic resolutions of
cyclic groups of orders $p^k$, the inflation map from level $k$
to $k+1$ on cochains is inclusion of coefficients multiplied in
degree $q$ by $p^{\lfloor q/2\rfloor}$. This follows by lifting
the augmentation, since the norm maps to $p$ times the preceding
norm. The colimit kills all terms in degrees at least two.
Equivalently, evaluation on $\gamma$ in degree one, identity in
degree zero and zero above degree one give the quasi-isomorphism.
Each value on $\gamma$ defines a cocycle on a sufficiently large
finite quotient, by summing enough periods.

For a direct product we use the double complex of the two group
resolutions, first on finite quotients. Thus for $\Gamma$ we
apply the finite cyclic resolution of $\Delta$ to the displayed
complex. These calculations pass to inverse limits of surjective
towers of discrete modules. The cochain maps in the tower are
surjective, by lifting the finitely many values on clopen pieces.
The terms of the two-term models and their finite-group cochains
have the same property. Consequently ordinary limits of the
complexes compute derived limits \cite{Stacks}. This step takes
limits of complexes before passing to cohomology.

\smallhead{Removing the prime-to-$p$ roots}
Put $O=\Z[\mu_d:p\nmid d]$ and $O_n=\Z_p[\zeta_{p^n}]$.
Modulo $p^s$, the ring $\widehat B_p$ is
\[
             (O/p^s)\otimes_{\Z/p^s}
                         \varinjlim_n O_n/p^s
\]
by the cyclotomic tensor product for coprime conductors.
The group $G^{(p)}$ acts on the first factor. At finite level
$\Z[\zeta_d]/p^s$ for $p\nmid d$ is a finite étale torsor
algebra with group $(\Z/d)^\times$, as is seen on the geometric
special fibre. In particular it has an element $a$ of group
trace one. On equivariant homogeneous cochains the formula
\[
 (hf)(g_0,\ldots,g_{q-1})
       =\sum_u u(a)f(u,g_0,\ldots,g_{q-1})
\]
gives $dh+hd=1$ in positive degrees, also after tensoring with
the second factor. The invariants are the second factor by
faithfully flat descent. Passing through these finite quotients
and then taking the limit in $s$, we are reduced to $\Gamma$
acting on $\pi_p^{-j}(\varinjlim_n O_n)^\wedge_p$ with twist
$\chi_p^j$.

\smallhead{The higher cyclotomic levels}
Before completion there is a $\Gamma$-stable decomposition into
$O_r$ and the direct sum for $n>r$ of
\[
 V_n=\bigoplus_{i\in(\Z/p^{n-r})^\times}O_r\zeta_{p^n}^{i}.
\]
Indeed all indices modulo $p^{n-r}$ give an integral basis over
$O_r$, and the multiples of $p$ give the previous level. Use
the fractional factor $\pi_p^{-j}$ and the twist on every summand.
The permutation of the indices induced by $\gamma$ has orbits
of length $L=p^{\max(n-2r,0)}$. The length follows by applying
$v_p(\gamma^k-1)=r+v_p(k)$ to positive $k$. On one orbit the
map $\gamma-1$ reduces, by eliminating successive entries, to
multiplication on $O_r$ by
\[
                  \gamma^{jL}\zeta_{p^n}^{i(\gamma^L-1)}-1.
\]
The root has exact order $p^\lambda$, where
$\lambda=\min(r,n-r)$. The multiplier has valuation
$1/\phi(p^\lambda)$ since
$v_p(\gamma^{jL}-1)\ge r>1/\phi(p^\lambda)$,
with $v_p(0)=+\infty$ and $\phi$ Euler's function. Thus the
map is injective and its cokernel is killed by $p$ with
$\F_p$-dimension $p^{r-\lambda}$. There are $\phi(p^\lambda)$
orbits.

Completion introduces no new cokernel terms. The sequences of
components now tend to zero $p$-adically. Only finitely many
residual classes can be nonzero, and the inverse on the image
loses at most one power of $p$ uniformly, since the maps are
injective with cokernel killed by $p$. Hence the preimages of
sequences in the componentwise image still tend to zero.

For every $n>r$ the resulting cokernel is the regular
$\F_p[\Delta]$-module. When $\lambda=r$, $\Delta$ is simply
transitive on the orbits and the corresponding summands are
one-dimensional. In the exceptional case $p=2$, $n=3$, the
cokernel is $(O_2/2)\zeta_8$ in the scaled basis. Inversion
fixes $O_2/2$ and carries $\zeta_8$ to $-\zeta_4\zeta_8$
there. The twist is trivial modulo $2$, and the two translates
give a basis. Consequently the higher cyclotomic levels contribute
just one copy of $\F_p$ per $n$ in degree one.

\smallhead{The bottom level}
Here $\gamma$ acts by $\gamma^j$. For odd $p$ taking
$\Delta$-invariants is exact. Put
\begin{equation}\label{c:eq:tamebeta}
 \beta_p=\frac{1}{p-1}\sum_{\delta\in\Delta}
              \delta\,\sigma_\delta(\pi_p^{-1})\quad(p>2),
             \qquad
 \beta_2=\zeta_4/2 .
\end{equation}
For odd $p$ we have $\sigma_\delta\beta_p=\delta^{-1}\beta_p$
and $\pi_p\beta_p\equiv1\bmod\pi_p$, by reduction of
$\sigma_\delta(\pi_p)/\pi_p$. Thus $\beta_p^j$ generates the
twisted invariants in $\pi_p^{-j}O_1$ over $\Z_p$.

At $2$ the base $\pi_2^{-j}O_2$ with its twist is a direct sum
of the trivial and sign representations of $\Delta$, with
$\beta_2^j$ generating the trivial one. If $j>0$, only the
cokernel of $\gamma^j-1$ remains in degree one for $\Gamma_0$.
This consists of one trivial and one sign copy of
$\Z/2^{2+v_2(j)}$. Their combined invariants are
$\Z/2^{2+v_2(j)}\oplus\F_2$, and the periodic resolution gives
$\F_2^2$ in every positive $\Delta$-degree. For $j=0$ the two-term
differential is zero, so the $\Delta$-complex of
$\Z_2\oplus\zeta_4\Z_2$ occurs twice, shifted by one degree.
This proves the integral formulas.

\smallhead{Inverting $p$}
A continuous cochain on a compact domain with values in
$M_{p,j}[1/p]$ has bounded denominators. Thus we may invert $p$
on the cochains, and for $j>0$ the group formulas give
\eqref{c:eq:localacyclic} for $G$. For an open subgroup take a
smaller open product consisting of a congruence kernel in $G^{(p)}$
and $1+p^s\Z_p$ for $s\ge r$. The same trace contraction leaves
the finite étale coefficient algebra at the chosen prime-to-$p$
level. Repeat the orbit calculation with $s$ in place of $r$,
generator $1+p^s$ and bottom level $O_s$. The orbit cokernels
are still killed by $p$ and the bottom scalar $(1+p^s)^j-1$
is nonzero. Restriction to this smaller open subgroup followed by
corestriction is multiplication by a nonzero finite index,
invertible over $\Q_p$. This proves the assertion.
\end{proof}

\subsection{Two rational coefficient spaces}

For $j>0$ the product $M_j=\prod_p M_{p,j}$ gives two different
rational spaces
\[
  M_j\otimes\Q=\bigcup_{N\ge1}N^{-1}M_j
       \ \subset\ \prod_p M_{p,j}[1/p].
\]
Give the left side the restricted product topology with $M_j$
open, and the right side the product topology. Denote by
$\mathbb A_0$ the coefficient ring
$(\prod_p\F_p)/(\bigoplus_p\F_p)$ occurring in the theory of
finite multiple zeta values \cite[\S1]{KanZag}.

\begin{corollary}\label{c:cor:adcoh}
For $j>0$ the unrestricted product on the right has zero
continuous cohomology in every degree. The restricted product
on the left has cohomology only in degree one, given by
\begin{equation}\label{c:eq:adcoh}
 H^1_{\mathrm{cts}}(G,M_j\otimes\Q)
 = H^1_{\mathrm{cts}}(G,M_j)\otimes\Q
 \simeq\frac{\prod_p W_{p,j}}{\bigoplus_p W_{p,j}} .
\end{equation}
It is an $\mathbb A_0$-module containing a distinguished
free direct summand of rank one.
\end{corollary}
\begin{proof}
Continuous cochains into a product are products of continuous
cochains and products of abelian groups are exact. This gives
the first assertion and the integral cohomology of $M_j$.
For the restricted product, compactness puts the image of
each cochain into a single $N^{-1}M_j$. Thus rationalization
commutes with this cochain complex. Each $W_{p,j}$ has bounded $p$-power exponent since $j>0$.
A torsion tuple therefore has finite support, and every
finite-support tuple is torsion. In $\prod_p W_{p,j}$
the torsion subgroup is exactly the direct sum, and the quotient
is uniquely divisible since multiplication by $N$ is invertible
at all $p\nmid N$. The higher cohomology groups are killed by
$2$ before rationalization. For all but finitely many $p$ each
$W_{p,j}$ is killed by $p$, giving the asserted module structure.

Write $\langle a\rangle$ for the projection of $a\in\Z_p^\times$
onto $\Gamma_0$. With $\gamma=1+p^{r_p}$ as above the cocycle
\begin{equation}\label{c:eq:tamecocycle}
 z_{p,j}(g)=
      \frac{\langle\chi_p(g)\rangle^j-1}{\gamma^j-1}\,\beta_p^j
\end{equation}
is integral and evaluates to $\beta_p^j$ at $\gamma$. It is
the coboundary of $\beta_p^j/(\gamma^j-1)$ over $\Q_p$ and
generates the bottom cyclic summand in Theorem~\ref{c:th:derived}.
The tuple of these generators gives the required copy of
$\mathbb A_0$. A change of compatible primitive roots by a
unit $b$ changes the generator in the normal coordinates by
$\langle b\rangle^j$, congruent to $1$ modulo $\gamma^j-1$.
Indeed $d\log T$ scales by $b$ and \eqref{c:eq:tamebeta}
scales by the inverse torsion part of $b$. Thus the class
is independent of the choice.
\end{proof}

\smallhead{The differential in weight one}
Put $\Omega=\Omega^1_{B/\Z}$. The fractional conormal
description gives a $G$-equivariant identification
\[
         \Omega[p^\infty]=M_{p,1}[1/p]/M_{p,1} .
\]
Indeed the primary part of $K/\mathfrak D$ is the filtered union
of $\mathfrak D/p^a\mathfrak D$ by $x\mapsto x/p^a$ modulo
$\mathfrak D$. These quotients are unchanged by $p$-completion.
The logarithmic differential of $\zeta_{p^a}$ corresponds to
$1/p^a$, and its transformation gives exactly the factor
$\chi_p$ in the action. The quotient is discrete, so its
continuous cochains lift on finitely many clopen pieces. Thus
\eqref{c:eq:localacyclic} identifies the connecting homomorphism
for every open subgroup $H$ with an isomorphism
\begin{equation}\label{c:eq:dbock}
    \big(\Omega[p^\infty]\big)^H
           \xrightarrow{\ \sim\ } H^1_{\mathrm{cts}}(H,M_{p,1}).
\end{equation}
For $G$ the rational group in \eqref{c:eq:adcoh} at $j=1$ is
therefore $(\prod_p\Omega[p^\infty])^G/\Omega^G$. Each single
arithmetic differential has only finitely many primary parts.
The surviving classes require tuples with infinitely many nonzero
parts.

The filtration by the normal powers also shows that every fixed
finite quotient $(\xi_p)/(\xi_p^m)$ becomes acyclic after
inverting $p$. The filtration sequences admit continuous set
sections by lifting successive $p$-adic digits before inversion.
This argument gives no interchange of rationalization and the
inverse limit in $m$.

\secmark{Successive derivations and the fixed orders}{Fixed orders}\label{c:sec:orders}

Let $H\subset G$ be open, $F=K^H$ and $\OO_F$ its ring of integers.
Recall that $R_n(F)$, denoted by $R_n(H)$ in
\cite[Theorem~22.1]{AG}, is the image in $\OO_F$ of
$(\mathcal C/J^n)^H$. In the Taylor description of
\eqref{c:eq:hermite} it consists of the elements of $\OO_F$
whose constant jets through degree $n-1$ are integral.
Thus $R_1(F)=\OO_F\supseteq R_2(F)\supseteq\cdots$.
Which elements cease to lift at the next step? We give a
derivation detecting this obstruction and compute the elementary
divisors of its image for every $n$. The accumulated indices
will recover the discriminant in Section~\ref{c:sec:orderdisc}.

\subsection{The successive obstructions}

Extend $\theta$ to $P\otimes\Q$, put $\partial(T^a)=aT^a$ and use the Taylor map
$T^a\mapsto e^{2\pi i a}\exp(az)$. Denote the ordinary product of
$n$ copies of the $B$-submodule $\mathfrak D$ by
$\mathfrak D^n\subset K$.

\begin{proposition}\label{c:prop:orderob}
For $b\in R_n(F)$ choose $f\in P$ with Taylor expansion
$b+O(z^n)$. The rule
\begin{equation}\label{c:eq:ordertaylor}
 d_n b=\frac{\theta(\partial^n f)}{n!}\bmod\mathfrak D^n
       \quad\text{in } K/\mathfrak D^n
\end{equation}
defines a derivation on $R_n(F)$ with kernel $R_{n+1}(F)$.
It induces an injection of additive groups
\begin{equation}\label{c:eq:orderboundary}
  R_n(F)/R_{n+1}(F)
       \lhook\joinrel\longrightarrow H^1_{\mathrm{cts}}(H,M_n).
\end{equation}
The first derivation is the restriction of $d:B\to\Omega^1_{B/\Z}$.
\end{proposition}
\begin{proof}
The Hermite criterion \cite[Proposition~22.3]{AG} gives the required $f$ by evaluation of
the interpolation polynomial at $T^{1/m}$ for any cyclotomic
level $m$ containing $F$. The first $n$ coefficients determine
the class of $f$ modulo $I^n$, since $P/I^n$ is torsion free
and its rationalization identifies with $K[z]/z^n$.
The possible changes of the coefficient at degree $n$ are exactly
$\mathfrak D^n$, the image of $I^n/I^{n+1}$. These facts give
independence and the kernel assertion. Since all coefficients in
degrees $1,\ldots,n-1$ vanish, the product rule follows.
For $n=1$ the formula gives the conormal presentation of
$\Omega^1_{B/\Z}$. For larger $n$ each derivation has domain the
kernel of its predecessor.

Let $c=\theta(\partial^n f)/n!$. Write
$A_{p,n}=\cA_p/(\xi_p^n)$ and put
$E_n=\prod_p M_{p,n}[1/p]$ with the product topology.
In $A_{p,n+1}[1/p]$, subtract the separable constant lift of $b$
from the image of $f$. The difference belongs to
$\big((\xi_p^n)/(\xi_p^{n+1})\big)[1/p]$ and has fractional coordinate $c$.
Indeed the map from the rational Taylor ring preserves the
constant lifts by uniqueness, and its map on degree $n$ is
completion of the fractional coordinate followed by inversion
of $p$. As $H$ fixes the constant lift and $f$ is integral,
\[
                 u\longmapsto
           \bigl(u_p^n\sigma_u(c)-c\bigr)_p
\]
is an $M_n$-valued continuous cocycle. For $n=1$ the local components give precisely the connecting
classes of \eqref{c:eq:dbock} applied to $db$. In general this
is the connecting cocycle of the invariant coset of $(c)_p$ in $E_n/M_n$ and also
of the invariant $n$-jet of $b$ lifted by $f$ to order $n+1$.
Changing $f$ changes it by an integral coboundary. Vanishing of
the class would make the latter lift invariant after an integral
correction in $M_n$. This is equivalent to $b\in R_{n+1}(F)$.
\end{proof}

\subsection{The decomposition by conductor}

Fix $p$, put $e=p-1$, $N=n-1$, and let $s_p(N)$ be the sum of
the base-$p$ digits of $N$, with $s_p(0)=0$. Write
$O=\OO_F\otimes\Z_p$. For $x\in F\otimes\Q_p$ write $v_*(x)$
for the minimum valuation over the embeddings of $F$ into
$\overline{\Q}_p$, normalized by $v_p(p)=1$.

Let $U_{p,0}$ be the subgroup of $G$ supported at $p$ and let
$U_{p,j}$ for $j\ge1$ consist of its elements congruent to $1$
modulo $p^j$. Let $P_j$ average over the finite image of $U_{p,j}$
on $F$, and put $P_{-1}=0$. Define
\[
  V_j=(P_j-P_{j-1})O,\qquad m_j=\rk_{\Z_p} V_j .
\]
The projectors preserve $O$, as proved below.
The first term $V_0$ is fixed by inertia. Split $V_1$ into
eigenspaces $V_{1,a}$ of character $\omega^a$, $1\le a\le e-1$,
where $\omega(u)$ is the Teichmüller lift of $u_p\bmod p$.
This splitting is integral because $e$ is a $p$-unit. Write
$m_{1,a}=\rk_{\Z_p} V_{1,a}$. At $2$ the tame sum is empty.
Put
\[
  D_N(a)=\max_{0\le h\le N}
    \left\{h-v_p\left(\binom{-a/e}{h}\right)\right\}.
\]

\begin{theorem}\label{c:th:orderformula}
In the additive decomposition $O=\bigoplus_{j\ge0}V_j$ one has
\begin{align}
 R_n(F)\otimes\Z_p
    &= V_0\oplus\bigoplus_{a=1}^{e-1}p^{D_N(a)}V_{1,a}
       \notag\\
    &\hspace{12mm}\oplus
       \bigoplus_{j\ge2}\{x\in V_j:v_*(x)\ge jN-s_p(N)/e\}.
       \label{c:eq:orderdecomp}
\end{align}
In particular
\begin{equation}\label{c:eq:orderindex}
 v_p([\OO_F:R_n(F)])
    =\sum_{a=1}^{e-1}m_{1,a}D_N(a)+
       \sum_{j\ge2}m_j\bigl(jN-s_p(N)/e\bigr).
\end{equation}
For $j\ge2$ write $ejN-s_p(N)=qe+s$ with $0\le s<e$.
The quotient from $V_j$ is a sum of $m_j/e$ copies of
\[
    (\Z/p^q\Z)^{e-s}\oplus(\Z/p^{q+1}\Z)^s .
\]
\end{theorem}

\begin{proof}
\smallhead{Separating the unramified factor}
Take the least $m=p^r l$ with $p\nmid l$ and
$F\subseteq K_m=\Q(\zeta_m)$. The Hermite criterion gives
$R_n(F)=\OO_F\cap R_n(K_m)$, and this intersection commutes
with flat base change to $\Z_p$. The criterion at $p$ tests
integrality of the rational constant lift in
$\Z_p[X]/(\Phi_m(X)^n)$. Indeed the interpolation map is
$\Q$-linear and its integrality conditions on the coefficients
are lattice conditions, which commute with this base change
after clearing a common denominator. If $r=0$, all the lifts
are integral by separability modulo $p$ and only $V_0$ occurs.
For $r\ge1$ put $O'=\Z[\zeta_l]\otimes\Z_p$. There is an
isomorphism
\[
 O'[Z]/(\Phi_{p^r}(Z)^n)
       \xrightarrow{\ \sim\ }\Z_p[X]/(\Phi_m(X)^n).
\]
Send $Z$ to $X^l$ and $\zeta_l$ to the unique $l$-th root of
unity lifting $X^{p^r}\bmod\Phi_m$. This gives the usual
cyclotomic tensor decomposition on the residues, by coprimality
of $l,p^r$ and equality of ranks. In
$\Phi_{p^r}(X^l)=\prod_{d\mid l}\Phi_{p^r d}(X)$ the factors
for $d\ne l$ are units in the target, since modulo $p$ the
factors are powers of the pairwise coprime $\Phi_d$. Thus
the map also identifies each graded piece for the cyclotomic
ideals. We may work one unramified factor of $O'$ at a time,
still denoted by $O'$. Its elements lift as constants.

\smallhead{The cyclotomic levels}
Write $d=p^{r-1}$, $Y=Z^d$. Since $\Phi_{p^r}(Z)=\Phi_p(Y)$,
the ring on the left has basis $Z^i$, $0\le i<d$, over
$O'[Y]/(\Phi_p(Y)^n)$. Its reduction modulo $\Phi_p(Y)$ has
the corresponding basis $\zeta_{p^r}^i$ over $O'[\zeta_p]$.
For $1\le j\le r$, averaging over $U_{p,j}$ fixes a summand
$\zeta_{p^r}^i O'[\zeta_p]$ pointwise if $p^{r-j}\mid i$
and kills it otherwise. Indeed the average multiplies that
summand by
\[
       p^{j-r}\sum_{a=0}^{p^{r-j}-1}\zeta_{p^{r-j}}^{ai}.
\]
It follows that $P_j$ is integral for $j\ge1$. The projector
$P_0$ is obtained from $P_1$ by a further average of order $e$.
Restriction to $F$ preserves integrality since the smaller
integer lattice is saturated. The relations $P_j P_k=P_{\min(j,k)}$
and $P_j=1$ for $j\ge r$ prove the direct sum assertion.

\smallhead{The tame coefficients}
In the first cyclotomic level write
\[
  t=Y-1,\qquad A(t)=\frac{(1+t)^p-1-t^p}{pt},\qquad
  x=t A(t)^{-1/e},\qquad W=x^e+p .
\]
Here $A(t)\in1+t\Z_p[t]$, and $x$ is an invertible integral
change of parameter since $e$ is a $p$-unit. We have
$\Phi_p(Y)=A(t)W$ and
\begin{equation}\label{c:eq:ordertamebasis}
 O'[Y]/(\Phi_p(Y)^n)\simeq O'[[x]]/(W^n)
       =\bigoplus_{a=0}^{e-1} x^a O'[W]/(W^n).
\end{equation}
The first equality uses distinguished division in $t$, and the
last follows by the same division in $x$ and $x^e=W-p$.
Let $\tau$ be $x$ at $Y=\zeta_p$. Then $\tau^e=-p$ and
$\sigma_u\tau=\omega(u)\tau$ for $u\in U_{p,0}$, since the ratio
is an $e$-th root of unity congruent to $u_p$ modulo $\tau$.
The powers $\tau^a$, $0\le a<e$, form a basis over $O'$.
In \eqref{c:eq:ordertamebasis} after inversion of $p$ the constant
section $s$ sends
\[
              \tau^a\longmapsto x^a(1-W/p)^{-a/e}.
\]
Indeed the image of $\tau$ has $e$-th power $-p$ and residue
$\tau$. All binomial expansions in $W$ are truncated modulo $W^n$.
The distinct basis indices $a$ cannot cancel. Thus the scalar
coefficient is unrestricted, and each other coefficient must be
divisible by $p^{D_N(a)}$. At $p=2$ this level consists just of
the scalar coefficient.

\smallhead{The wild coefficients}
The constant lift of an element
$\sum_{i=0}^{d-1}\zeta_{p^r}^i b_i$, $b_i\in O'[\zeta_p]$, is
\begin{equation}\label{c:eq:orderwildlift}
       \sum_{i=0}^{d-1} Z^i (Y^p)^{-i/p^r}s(b_i).
\end{equation}
In fact $Y^p-1$ is nilpotent, and $Z(Y^p)^{-1/p^r}$ is the
unique $p^r$-th root of unity lifting $\zeta_{p^r}$ after
inverting $p$. Each $i$ is tested separately by the free basis.
The index $i=0$ was dealt with above. Fix $i>0$ with $b_i\ne0$
and put $j=r-v_p(i)\ge2$.

Assume $p$ odd. Then $Y^p-1=x C(x) W$ with $C(x)=A(t)^{p/e}$
an integral unit. For an element $y=\sum_{a<e}x^a c_a(W)$
in the rationalization of \eqref{c:eq:ordertamebasis}, measure
its degree $h$ coefficient by
\[
      \nu_h(y)=v_p\left(\sum_{a<e}\tau^a [W^h]c_a(W)\right).
\]
This is the minimum of the valuations of the summands, which
for nonzero terms are distinct modulo one. Integrality is thus
equivalent to $\nu_h(y)\ge0$ for every $0\le h<n$. For $k\ge0$
we claim
\begin{equation}\label{c:eq:ordercoefficient}
 \nu_h\bigl(x^k C(x)^k s(b_i)\bigr)
             \ \ge\ v_p(b_i)+k/e-h ,
\end{equation}
with equality at $h=0$. Write $b_i=\sum_{a<e} c_a\tau^a$.
The coefficient of degree $l$ in $(1-W/p)^{-a/e}$ has valuation
at least $-l$ by $p$-integrality of the binomial exponent.
For a term of degree $b$ in $C(x)^k$ write $k+a+b=eq+a'$,
$0\le a'<e$. On replacing $x^{eq+a'}$ by $(W-p)^q x^{a'}$,
the coefficient at $W^{h-l}$ contributes valuation at least
$q-(h-l)+a'/e$. The total bound for this term is therefore
$v_p(c_a)+(k+a+b)/e-h$. It tends to infinity with $b$.
This proves \eqref{c:eq:ordercoefficient}, and at zero we obtain
$\tau^k C(\tau)^k b_i$.

In the $i$-th coefficient of \eqref{c:eq:orderwildlift} the $k$-th
binomial term of $(Y^p)^{-i/p^r}$ contributes at degree $h$
for $0\le k\le h$ with valuation at least
\[
      v_p(b_i)-jk-v_p(k!)+k/e-(h-k).
\]
This uses $v_p\binom{-i/p^r}{k}=-jk-v_p(k!)$.
For $k=h$ the bound is attained. For $k<h$ the bound exceeds
the value at $h$ by
\[
          (j-1-1/e)(h-k)+v_p(h!/k!)>0 .
\]
The term of least valuation is unique. The strongest requirement
therefore occurs at $h=N$ and is
\begin{equation}\label{c:eq:orderwildbound}
      v_p(b_i)\ \ge\ (j-1/e)N+v_p(N!)=jN-s_p(N)/e .
\end{equation}
The last equality follows by summing $\lfloor N/p^a\rfloor$
for $a\ge1$.

At $p=2$ the strict inequality between terms could fail.
Here $W=Y+1$ and $Y^2=(1-W)^2$. Hence the factor
$(Y^2)^{-i/2^r}$ equals $(1-W)^{-i/2^{r-1}}$, whose degree $h$
coefficient has valuation $-(j-1)h-v_2(h!)$. This yields exactly
\eqref{c:eq:orderwildbound} with $e=1$.

By the averaging computation the terms with $r-v_p(i)=j$ form
the $j$-th summand for $j\ge2$. The common bound
\eqref{c:eq:orderwildbound} is divisibility by
$\tau^{ejN-s_p(N)}$ in the first cyclotomic coefficient ring.
As $\zeta_{p^r}^i$ form a free basis over that ring, this is
equivalent to the valuation bound on the entire projected element.
Intersecting with $O$ now proves \eqref{c:eq:orderdecomp}. This
last step uses valuations in the ambient field, so it does not
require $\tau\in F$.

\smallhead{Elementary divisors for subfields}
For $e=1$ all bounds are integral, so the elementary divisors
follow at once from saturation of the summands in $O$. Suppose
$p$ odd and $r\ge2$. Put $H'=\Gal(K_m/F)$ and write
$\Gamma=(\Z/p^r\Z)^\times$ for the factor acting trivially on
$\zeta_l$. Put $D=H'\cap\Gamma$. Its order is prime to $p$.
Indeed a subgroup of $\Gamma$ with order divisible by $p$
contains the unique subgroup of order $p$, the kernel of reduction
modulo $p^{r-1}$. This would imply $F\subseteq K_{m/p}$,
contrary to minimality.

Extend scalars to the integer ring $O''$ of a finite unramified
extension of $\Q_p$ containing the $l$-th roots of unity.
The prime-to-$p$ algebra splits into components indexed by the
primitive $l$-th roots. The stabilizer in $H'$ of each component
is $D$. Taking $H'$-invariants commutes with the flat extension
of scalars, being a kernel. On each orbit of components this
leaves one copy of the $D$-invariants in $O''[\zeta_{p^r}]$,
with the same description for the sublattice defining the order.

For $i>0$ the action of $D$ on the indices modulo $d$ is free.
Indeed $ui\equiv i\bmod d$ forces $u\equiv1\bmod p$, and
$D$ intersects the principal units trivially. The change on the
coefficient $b_i$ is a Galois conjugation followed by multiplication
by a $p$-th root of unity, so preserves its valuation. Each orbit
of indices at conductor $j$ leaves one freely chosen coefficient
in $O''[\zeta_p]$ and the ideal $(\tau^{ejN-s_p(N)})$ in that
coefficient. The number of orbits over all the remaining
components is $m_j/e$ by rank. In the basis $1,\tau,\ldots,\tau^{e-1}$,
multiplication by $\tau^{qe+s}$ gives the elementary divisors
$p^q$ and $p^{q+1}$ with respective multiplicities $e-s$ and $s$.
Unramified scalar extension preserves the exponents and multiplicities
of the elementary divisors. This proves their asserted description
and \eqref{c:eq:orderindex}.
\end{proof}

\subsection{The successive quotients at every order}

The decomposition in \eqref{c:eq:orderdecomp} uses the same
blocks at every level. This simultaneous choice matters when
taking the quotient of two consecutive lattices.

\begin{addedcor}[The image of the successive derivation]\label{c:cor:alljumps}
Let $n\ge1$, $k=v_p(n)$ and $\delta_a=D_n(a)-D_{n-1}(a)$.
The $p$-primary subgroup of $\im d_n$, or equivalently of the
image in \eqref{c:eq:orderboundary}, is isomorphic to
\[
 \bigoplus_{a=1}^{e-1}(\Z/p^{\delta_a}\Z)^{m_{1,a}}
 \ \oplus\
 \bigoplus_{j\ge2}
 \left(\Z/p^{j+k-1}\Z\oplus
           (\Z/p^{j+k}\Z)^{e-1}\right)^{m_j/e}.
\]
Here $0\le\delta_a\le k+1$, with a zero exponent denoting
a trivial summand. In particular at a wildly ramified prime
the local inclusion of consecutive orders is strict for every $n$.
\end{addedcor}
\begin{proof}
By Proposition~\ref{c:prop:orderob} the group in question is
$(R_n(F)/R_{n+1}(F))\otimes\Z_p$. On each tame eigenspace
the quotient is given by the difference of the two exponents.
To bound it, put $b_h=\binom{-a/e}{h}$. Adjoining the term
$h=n$ to the maximum defining $D_{n-1}(a)$ can increase it by
at most
\[
 \max\{0,1-v_p(b_n/b_{n-1})\}
   =\max\{0,1+k-v_p(n-1+a/e)\}\le k+1 .
\]
On a wild block the difference between the exponents of the
uniformizer $\tau$ is
\[
 ej-s_p(n)+s_p(n-1)=e(j+k)-1,
\]
since adding one to $n-1$ carries across $k$ digits.
For odd $p$ use the same unramified extension and orbit
representatives at both levels as in
Theorem~\ref{c:th:orderformula}. Divide the two nested ideals
on each block by the common factor $\tau^{ej(n-1)-s_p(n-1)}$.
The remaining exponent is $e(j+k-1)+(e-1)$, giving the
displayed elementary divisors in the power basis of $\tau$.
For $p=2$ the two lattices are powers of $2$ times $V_j$ and
the exponent difference is $j+k-1$. Wild ramification means
that some $V_j$ with $j\ge2$ is nonzero, proving strictness.
\end{proof}

\smallhead{Comparison with the uniform exponent}
For the orders of \cite[Theorem~22.1]{AG}, we derive a uniform
bound directly from \eqref{c:eq:orderdecomp}. For $F\subseteq\Q(\zeta_m)$
and $N=n-1$, the tame exponents satisfy $D_N(a)\le N$ by
$p$-integrality of the binomial coefficients. In a nonzero
wild summand $j\le v_p(m)$, so $jN-s_p(N)/(p-1)\le v_p(m)N$.
Thus $m^N\OO_F\subseteq R_n(F)$. For $m=p>n\ge2$ and
$F=\Q(\zeta_p)$ take the tame character $a=N$. It occurs
once, and
\[
           \binom{-N/(p-1)}N\equiv\binom NN=1\pmod p .
\]
Hence $D_N(N)=N$, which proves that the exponent is optimal.

\secmark{The discriminant and the completed obstruction}{The discriminant}\label{c:sec:orderdisc}

For each prime use the notation of Theorem~\ref{c:th:orderformula},
with the dependence of $m_j$ and $V_j$ on $p$ understood. Put
\[
  \Delta_F=|\operatorname{disc}(F)|,\quad
  d_p=v_p(\Delta_F),\quad
  \rho_p=\sum_{j\ge1}m_j,\quad
  w_p=\frac{1}{p-1}\sum_{j\ge2}m_j .
\]
Thus $\rho_p$ is the rank outside the inertia invariants.

\begin{theorem}\label{c:th:disc}
For every finite cyclotomic subfield $F$,
\begin{equation}\label{c:eq:orderdisc}
   \log [\OO_F:R_n(F)]=(n-1)\log\Delta_F+O_F(\log n).
\end{equation}
The error is nonpositive. For every prime $p$ and integer $k\ge0$
one has
\begin{align}
 R_{p^k}(F)\otimes\Z_p
    &= V_0\oplus\bigoplus_{j\ge1}p^{j(p^k-1)-k}V_j ,
            \label{c:eq:orderpowers}\\
 v_p([\OO_F:R_{p^k}(F)])
    &=(p^k-1)d_p-k\rho_p,\label{c:eq:orderpk}\\
 v_p([\OO_F:R_{p^k+1}(F)])
    &=p^k d_p-w_p .\label{c:eq:orderpkplus}
\end{align}
In particular the indices determine $\Delta_F$. For any fixed
$p$ the elementary divisors at $n=p^k$ for large $k$ determine
the multiplicities of all $p$-conductor exponents if one
retains the unit elementary divisors or knows $[F:\Q]$.
\end{theorem}
\begin{proof}
\smallhead{Tame exponents}
For $1\le a\le e-1$, put $S_b=(p^b-1)/e$. The least
nonnegative residue of $-a/e$ modulo $p^b$ is $a S_b$.
Counting the factors of the numerator divisible by $p^b$ and
subtracting $\lfloor h/p^b\rfloor$ gives
\[
  v_p\binom{-a/e}{h}
      =\#\{b\ge1:h\bmod p^b>a S_b\}.
\]
It follows that $N-O_p(\log(N+1))\le D_N(a)\le N$.
For $N=p^k-1$ the term $h=N$ has valuation $k$. At
$h=N-g$ with $0\le g<k$ each $b$ with $g<b\le k$ still
contributes because $(e-a)S_b\ge b>g$. Terms with $g\ge k$
cannot improve the maximum. At $h=p^k$ there are no contributions.
Thus
\[
             D_{p^k-1}(a)=p^k-1-k,\qquad
             D_{p^k}(a)=p^k .
\]
Since $s_p(p^k-1)=ek$, the wild bounds in \eqref{c:eq:orderdecomp}
are integral at $N=p^k-1$. The summands $V_j$ are saturated
in $O$, where $v_*(x)\ge h$ is divisibility by $p^h$ for integral
$h\ge0$. This gives \eqref{c:eq:orderpowers}.

\smallhead{The leading coefficient}
One has
\begin{equation}\label{c:eq:ordersconductors}
                         d_p=\sum_{j\ge1}j\,m_j .
\end{equation}
Indeed after scalar extension to an algebraically closed field
of characteristic zero the representation of $\Gal(F/\Q)$ on
$F$ is the regular representation, by the decomposition into
embeddings. Thus $m_j$ counts the characters with conductor
exponent $j$ at $p$. Equation~\eqref{c:eq:ordersconductors}
is the conductor--discriminant formula
\cite{HasseDiary}, \cite[V, Theorem 3.27]{MiC}.

For completeness there is a direct local verification here.
At $r=0$ both sides vanish. Otherwise use the unramified
extension $O''$ and the groups $\Gamma,D$ of the preceding
proof, now also at $p=2$ and $r=1$, without any restriction on
$|D|$. Each orbit of components gives the integer ring of $L=E^D$
where $E=\Frac(O'')(\zeta_{p^r})$. The extension $E/\Frac(O'')$
is totally ramified. Over both $O''$ and $\OO_L$ the integer
ring of $E$ is generated by $\zeta_{p^r}$. Hence the valuation
of the different is obtained by summing the valuations of the
differences from its distinct conjugates under the corresponding
group, by the derivative formula for a monogenic extension.
With value one on $\zeta_{p^r}-1$ the difference for
$u\ne1$ has value $p^{v_p(u-1)}$. Transitivity of the different
shows that the discriminant exponent of $L$ over $\Frac(O'')$
is
\[
           \frac{1}{|D|}\sum_{u\in\Gamma\setminus D}
                           p^{v_p(u-1)} .
\]
Write $\Gamma_b$ for the image of $U_{p,b}$ in $\Gamma$.
For $u\ne1$ expand the summand as
$1+\sum_{b=1}^{r-1}\phi(p^b)\ind_{u\in\Gamma_b}$.
Since $\phi(p^b)|\Gamma_b|=|\Gamma|$, the last display equals
\[
            \sum_{b=0}^{r-1}
            \bigl([\Gamma:D]-[\Gamma:D\Gamma_b]\bigr).
\]
Each index $[\Gamma:D\Gamma_b]$ counts the dimension fixed by
$\Gamma_b$ on this component. Summing over components gives
$\sum_{b=0}^{r-1}\sum_{j>b}m_j$, which proves
\eqref{c:eq:ordersconductors} since the discriminant of the trace
pairing commutes with unramified base change.

\smallhead{The indices}
Combine \eqref{c:eq:orderindex} and \eqref{c:eq:ordersconductors}.
At each $p$ the difference from $N d_p$ is
\[
        -\sum_{a=1}^{e-1}m_{1,a}\bigl(N-D_N(a)\bigr)
             - w_p s_p(N).
\]
This is nonpositive and $O_F(\log n)$, and it vanishes at every
unramified prime. This proves \eqref{c:eq:orderdisc}. Substitution
of $N=p^k-1,p^k$ gives \eqref{c:eq:orderpk} and
\eqref{c:eq:orderpkplus}. For large $k$ the exponents
$j(p^k-1)-k$ for $j\ge1$ are distinct and positive, so their
multiplicities in \eqref{c:eq:orderpowers} recover the $m_j$.
\end{proof}

\subsection*{The average loss from the discriminant}

The sign in \eqref{c:eq:orderdisc} has a quantitative consequence.
At $n=p^k$ the contribution to the error from a ramified $p$
alone has absolute value $\rho_p\log n$, by \eqref{c:eq:orderpk}.
Thus for $F\ne\Q$ the logarithmic error bound is sharp in order
of magnitude. We determine its typical size.

Put
\[
 D_F(n)=(n-1)\log\Delta_F-\log[\OO_F:R_n(F)],
 \qquad A_F=\sum_{p\mid\Delta_F}\rho_p ,
\]
and write $\E_X$ for the mean over $1\le n\le X$, with $X$ an
integer at least two.

\begin{addedprop}[Mean discriminant deficit]\label{c:prop:deficit}
One has
\[
 \E_X D_F(n)=\tfrac12 A_F\log X+O_F(1),\qquad
 \E_X\bigl(D_F(n)-\tfrac12 A_F\log X\bigr)^2=O_F(\log X).
\]
Consequently $D_F(n)/\log n$ tends to $A_F/2$ in natural
density as $n\to\infty$.
\end{addedprop}
\begin{proof}
\smallhead{A local digit formula}
Fix $p$, put $d=[F:\Q]$, and retain $e=p-1$, $N=n-1$ and
$m_0=\rk_{\Z_p}V_0$. Let $t$ be the order of the quotient of
the image of $U_{p,0}$ in $\Gal(F/\Q)$ by the image of
$U_{p,1}$. Thus $t\mid e$. Restrict the regular representation
of $\Gal(F/\Q)$ to inertia. There is one copy of the regular
representation of inertia for each coset, hence $m_0$ copies.
Taking wild inertia invariants gives $m_0$ copies of the regular
representation of the quotient of order $t$. It follows that
the nontrivial tame characters which occur have indices
\[
 \mathcal A=\{ej/t:1\le j<t\},\qquad m_{1,a}=m_0\quad(a\in\mathcal A).
\]
In particular $\sum_{j\ge2}m_j=d-tm_0$.

Write $r_b=N\bmod p^b$ in $[0,p^b-1]$ and $S_b=(p^b-1)/e$.
As in Theorem~\ref{c:th:disc} put
$v_a(N)=v_p\binom{-a/e}{N}=\sum_{b\ge1}\ind_{r_b>aS_b}$.
For $1\le j<t$ the inequality $r_b>j(p^b-1)/t$ is equivalent
to $j\le tr_b/p^b$, since $j(p^b-1)/t$ is integral and
$0<j/t<1$. Summing first over $j$, then over $b$, yields
\[
 \sum_{a\in\mathcal A}v_a(N)
 =\sum_{b\ge1}\left(\left\lfloor\frac{tN}{p^b}\right\rfloor
                 -t\left\lfloor\frac{N}{p^b}\right\rfloor\right)
 =\frac{t s_p(N)-s_p(tN)}e.
\]
The last equality is the digit formula for factorial valuations.
Substituting in \eqref{c:eq:orderindex} gives the exact identity
\[
 \begin{aligned}
 D_{F,p}(n)&:=N d_p-v_p([\OO_F:R_n(F)])
         =\frac{d\,s_p(N)-m_0s_p(tN)}e-C_p(N),\\
 C_p(N)&=m_0\sum_{a\in\mathcal A}
              \bigl(v_a(N)-(N-D_N(a))\bigr).
 \end{aligned}
\]
At $p=2$ one has $t=1$ and $C_p=0$.

\smallhead{The cost of maximizing over earlier coefficients}
By definition $N-D_N(a)=\min_{0\le g\le N}(g+v_a(N-g))$.
For fixed $g$, an indicator counted in $v_a(N)$ can disappear
upon replacing $N$ by $N-g$ only if $0<r_b-aS_b\le g$.
Indeed a smaller subtraction leaves the residue above $aS_b$.
At most $g$ losses have $b\le g$, and for the others $g<b$.
Thus, uniformly in the choice of the minimizing $g$,
\[
 0\le v_a(N)-(N-D_N(a))
    \le\sum_{b\ge1}\ind_{0<r_b-aS_b<b}.
\]
Set $L=\lceil\log_p X\rceil$. For $b>L$ we have $aS_b\ge p^L>N$.
At each remaining $b$ the event on the right occupies at most
$b$ residue classes modulo $p^b$. Its indicator has mean square
at most $b(p^{-b}+1/X)$. The triangle inequality in $L^2$
therefore gives
\[
 \bigl(\E_X C_p(N)^2\bigr)^{1/2}
 \le m_0(t-1)\sum_{b=1}^{L}\sqrt{b(p^{-b}+1/X)}=O_F(1).
\]

\smallhead{The main digit sums}
For $u=1,t$, the mean of $s_p(uN)$ is $eL/2+O_p(1)$.
Indeed multiplication by $u$ permutes residues modulo $p^b$.
At digit $b-1$ the incomplete last block thus costs
$O_p(p^b/X)$ in the mean, whose sum for $1\le b\le L$
is bounded. There is at most one further digit.
Moreover
\[
  \E_X\bigl(s_p(uN)-eL/2\bigr)^2=O_p(L).
\]
To see this, enlarge the sum of squares over the distinct $uN$
to all integers in $[0,p^{L+1})$. On this full block the $L+1$
digits are independent and uniform, so their sum has variance
$(L+1)(p^2-1)/12$ and mean $e(L+1)/2$. The enlargement costs
a factor at most $p^{L+1}/X\le p^2$ in the average.

Now $d-m_0=\rho_p$ and $L\log p=\log X+O_p(1)$.
Multiplying the local formula by $\log p$ and summing over the
ramified primes proves both assertions by the triangle inequality.
This needs no independence between digit sums at different primes.
For the density assertion discard $n<X/\log X$ and apply
Chebyshev's inequality, since on the remaining range
$\log n=\log X+O(\log\log X)$.
\end{proof}

\subsection{Graded and completed classes}

\begin{corollary}\label{c:cor:orderjump}
For $n=p^k$ the $p$-primary subgroup of the image in
\eqref{c:eq:orderboundary} has $\Z_p$-length
\[
                            d_p+k\rho_p-w_p .
\]
Every tame direction contributes one cyclic factor of order
$p^{k+1}$. Each of the $m_j/e$ blocks at conductor $j\ge2$
contributes one factor of order $p^{j+k-1}$ and $e-1$ factors
of order $p^{j+k}$. Thus at each ramified prime the exponents
of the torsion detected by these maps are unbounded as the
order varies.
\end{corollary}
\begin{proof}
Subtract \eqref{c:eq:orderpk} from \eqref{c:eq:orderpkplus}.
In Corollary~\ref{c:cor:alljumps} the two tame exponents
computed in Theorem~\ref{c:th:disc} give $\delta_a=k+1$.
This also shows that the upper bound there is attained
simultaneously on every nonzero tame eigenspace.
\end{proof}

\begin{example}\label{c:ex:twoorders}
For $F=\Q(\zeta_p)$ with $p$ odd, $V_0=\Z_p$ and every tame
character occurs once. There is no condition away from $p$, so
\[
 R_{p^k}(F)=\Z+p^{p^k-1-k}\OO_F,\qquad
 R_{p^k+1}(F)=\Z+p^{p^k}\OO_F .
\]
The quotient is $(\Z/p^{k+1}\Z)^{p-2}$. For $F=\Q(i)$ the only
nonconstant summand is $\Z_2 i$ at conductor exponent two.
Here the formula at every order is
\[
                 R_n(F)=\Z+2^{2N-s_2(N)}\Z i .
\]
Directly, the constant lift of $i$ is $X(1-(X^2+1))^{-1/2}$
in $\Q[X]/(X^2+1)^n$, expanded at $X^2+1=0$. The coefficient
of $X(X^2+1)^h$ is $\binom{2h}{h}/4^h$, of valuation
$s_2(h)-2h$. The most restrictive term is $h=N$.
\end{example}

We can retain the whole tower in a single group of continuous
cohomology. Restore the prime index in $V_{p,j}=V_j$ and write
$O_{F,p}=\OO_F\otimes\Z_p$. Give $J$ the product of the mixed
chart topologies.

\begin{theorem}\label{c:th:ordercomplete}
There are natural maps
\begin{equation}\label{c:eq:ordercomplete}
 \varprojlim_n\OO_F/R_n(F)
      \ \simeq\ \prod_{p\mid\Delta_F} O_{F,p}/V_{p,0}
      \ \lhook\joinrel\longrightarrow H^1_{\mathrm{cts}}(H,J)
\end{equation}
of additive groups. Reduction of the image in
$H^1_{\mathrm{cts}}(H,J/J^n)$ has kernel on the middle group
\[
         \prod_{p\mid\Delta_F}(R_n(F)\otimes\Z_p)/V_{p,0}.
\]
Inside the middle group the image of $\OO_F/\Z$ is dense.
\end{theorem}
\begin{proof}
For each $p$ we claim the following equalities, with the last
two identifications given by specialization.
\begin{equation}\label{c:eq:orderfixedcharts}
   (\widehat B_p)^H=O_{F,p},\qquad
   A_{p,n}^H\simeq R_n(F)\otimes\Z_p,\qquad
   \cA_p^H\simeq V_{p,0}.
\end{equation}
For the first, choose $m=p^r l$ as before, now allowing enlargement
so that $r\ge1$. The normalized projections $P_s$ for $s\ge1$ on
finite cyclotomic levels are compatible, preserve $p^aB$ for
every $a$, and tend to the identity on $\widehat B_p$ by density.
Their images are in the closures of the rings generated by
$\mu_{p^s}$ and all roots of order prime to $p$. For $s\ge r$ and
$x\in(\widehat B_p)^H$ we have $P_r P_s x=P_s x$, since $P_s x$
is fixed by $U_{p,r}\subset H$ and $U_{p,r}$ acts through a
finite quotient on this closed image. Thus $P_r x=x$.

Modulo $p^a$ the element $x$ is now represented at some level
$p^r l'$ with $l\mid l'$ and $p\nmid l'$. All inclusions of
cyclotomic integer rings are injective modulo $p^a$ by saturation.
The subgroup trivial at $p$ and modulo $l$ lies in $H$. Its
action at the indicated level gives all the automorphisms of
the $l'$-th roots fixing the $l$-th roots. The prime-to-$p$
extension is a finite étale torsor under this kernel, as seen
on the primitive roots over an algebraic closure of the residue
field. Descent along that torsor after tensoring with
$\Z[\zeta_{p^r}]/p^a$ places the residue of $x$ at level $m$.
Taking the limit gives $x\in\Z[\zeta_m]\otimes\Z_p$.
The remaining finite invariants commute with flat base change
to $\Z_p$ and give $O_{F,p}$.

Each element of $O_{F,p}$ has an $H$-fixed rational constant
lift in $A_{p,n}[1/p]$ by $\Q_p$-linear extension from $F$.
It is the only fixed lift, since $M_{p,j}[1/p]$ has zero
$H$-invariants for $j>0$. For clarity, if $y$ is fixed in
fractional coordinates, apply $P_s$ to its coefficient and choose
$u\in H$ supported at $p$ with $u_p=1+p^b$, $b$ sufficiently
large and $b\ge s$. Then $(u_p^j-1)P_s y=0$, so $P_s y=0$.
Pass to the limit in $s$. Integrality of the constant lift is
the local jet test, giving the second equality in
\eqref{c:eq:orderfixedcharts}. For the third take the inverse
limit using $\xi_p$-adic completeness and
\eqref{c:eq:orderpowers} along the cofinal orders $p^k$.

For a tuple of residues in $\prod_p O_{F,p}$ take any lift
$y\in\prod_p\cA_p$. The continuous cocycle $u\mapsto u(y)-y$
takes values in $J$ and has class independent of the lift.
Its kernel on tuples is precisely $\prod_p V_{p,0}$ by
\eqref{c:eq:orderfixedcharts}. The same argument modulo $J^n$
gives the claimed kernel at order $n$. This construction uses
individual lifts and requires no continuous splitting.

Finally $\OO_F/R_n(F)$ is the product of its primary quotients
$O_{F,p}/(R_n(F)\otimes\Z_p)$ and only ramified primes occur.
By \eqref{c:eq:orderpowers} the local filtration modulo $V_{p,0}$
is cofinal with the $p$-adic filtration on the complementary
summands. This proves the isomorphism in \eqref{c:eq:ordercomplete}.
The diagonal image of $\OO_F$ is dense by the Chinese remainder
theorem. Its kernel is $\Z$, since being fixed by all inertia
groups here implies being fixed by $G$. On this diagonal the
cocycle is the connecting class of $\mathcal C\to B$.
\end{proof}

The subgroup in
\eqref{c:eq:ordercomplete} has a free $\Z_p$-factor of rank
$\rho_p$ at each ramified $p$, even though its successive
obstructions in \eqref{c:eq:orderboundary} are torsion.
For $F=\Q$ this source is zero, although the graded cohomology
of Theorem~\ref{c:th:derived} is nonzero.

\secmark{A Cartier lift of a prime and its logarithmic class}{Logarithmic classes}\label{c:sec:log}

The integer $p$ has an invariant lift to $\mathcal C$, so its
additive obstruction vanishes. We now lift the Cartier divisor
$(p)$ by requiring Frobenius to multiply its multiplicity by
$p$. The resulting ideal admits a generator specializing to
$p$. The obstruction to choosing such a generator invariantly
recovers the $p$-adic valuation.

\subsection{The lifted ideal}

Fix a prime $p$. In this section abbreviate
\[
 A=\cA_p,\quad R=\widehat B_p,\quad \theta=\theta_p,\quad
 \xi=\xi_p,\quad D=\ker\theta=(\xi).
\]
Use a bar for reduction modulo $p$ and brackets for Teichmüller
lifts. Put
\begin{equation}\label{c:eq:primegenerator}
 \rho=[\bar\xi],\qquad b=(\rho-\xi)/p,\qquad
 x=\xi/b,\qquad w=\rho/b=p+x .
\end{equation}

\begin{proposition}\label{c:prop:cartierprime}
The element $b$ is a unit. The ideal $L_p=(\rho)=(w)$ is the unique
principal Cartier ideal of $A$ satisfying
\[
             \theta(L_p)=(p),\qquad \ph(L_p)=L_p^p .
\]
Changing the generator of $D$ changes $w$ by a factor in $1+D$.
\end{proposition}
\begin{proof}
For $\xi=\Phi_p(T^{1/p})$ we have $\theta\ph(\xi)=p$.
Since $\ph(\rho)=\rho^p$ and $\theta(\rho)=p\theta(b)$,
\[
                 \theta\ph(b)=p^{p-1}\theta(b)^p-1 .
\]
This is a unit by $p$-completeness. Use $D$-completeness and
invertibility of $\ph$ to conclude that $b$ is a unit.
Regularity of $\bar\xi$ and $p$-adic separation imply regularity
of $\rho$. For $\xi'=a\xi$ with $a$ a unit one gets
\[
 \rho'=[\bar a]\rho,\qquad
 b'=[\bar a]b+\frac{[\bar a]-a}{p}\,\xi .
\]
Thus $b'$ is a unit and $w'/w=[\bar a]b/b'\in1+D$.

For uniqueness, normalize a generator $y$ of a candidate ideal
to have residue $p$. This is possible since $p$ is regular in
$R$ and units lift across $D$. Write $y=p+\xi d$ and
$\ph(y)=u y^p$ with $u$ a unit. Then
$\theta\ph(d)=p^{p-1}\theta(u)-1$, so $d$ is a unit. Consequently
$\bar y$ is regular and reduction of the Frobenius identity
gives $u\equiv1\bmod p$. The product
\[
        v=\prod_{i\ge1}\ph^{-i}(u)^{-p^{i-1}}
\]
converges $p$-adically since its $i$-th factor lies in $1+p^iA$.
It satisfies $\ph(v)=v^p/u$. It follows that
$vy=\ph^{-i}(vy)^{p^i}$ for every $i$. Replacing $\ph^{-i}(vy)$
by the Teichmüller lift of its reduction changes its $p^i$-th
power by a multiple of $p^{i+1}$. Hence $vy=[\bar y]$, which
generates $L_p$.
\end{proof}

For $i\ge0$ the intersection with the untilt is
\[
           A/(D,\ph^i L_p)=R/p^{p^i}R .
\]
The higher Tor groups vanish because $p$ is regular in $R$.
At a finite cyclotomic level the logarithm of the cardinality
of the corresponding quotient by $p^{p^i}$, divided by the
degree of the level, is $p^i\log p$. Frobenius is used here on
the chart $A$, before passage to any normal jet.

The ideal $L_p$ is $G$-stable. Define the continuous cocycle
\begin{equation}\label{c:eq:primecocycle}
             \kappa_p(g)=g(w)/w\in1+D .
\end{equation}
Indeed, for $a_g=g(\xi)/\xi$ the ratio is $[\bar a_g]b/g(b)$.
Division by $\xi$ on $D$ is continuous in the mixed topology,
since $(p,\xi)^{k+1}:\xi=(p,\xi)^k$ by reduction modulo $\xi$
and cancellation. Teichmüller lifting is continuous by the
$p$-power limit formula on the perfect residue ring. A change
of normalized generator multiplies the cocycle by a coboundary.

Use $w$ at $p$ and the constant $p$ elsewhere to obtain a regular
element of $\mathcal C$ specializing to $p$. Its ideal gives an
equivariant line identified modulo $J$ with $(p)\subset B$.
Relative to the constant lift $(p)$, its action in these bases
is \eqref{c:eq:primecocycle} at $p$ and trivial elsewhere.

\subsection{The exact orders}

Write $U^{(n)}=1+D/D^{n+1}$ with the $p$-adic topology for $n\ge1$.
The binomial expansion defines continuous $\Z_p$-powers on these
groups and hence on $1+D$ by passage to the limit. The limit
topology is the mixed topology since the ideals $(p^k,\xi^m)$
are cofinal with the powers of $(p,\xi)$.

\begin{theorem}\label{c:th:log}
For each open subgroup $H\subset G$ and $z\in\Z_p$ one has
\begin{equation}\label{c:eq:primeorder}
 [\kappa_p^z|_H]=0\ \text{in }H^1_{\mathrm{cts}}(H,U^{(n)})
 \quad\Longleftrightarrow\quad
 z\in p^{a_p(n)}\Z_p,\qquad
 a_p(n)=\max_{1\le j\le n}\{j+v_p(j)\}.
\end{equation}
In particular the class has order $p^{a_p(n)}$ for $z=1$.
The map
\begin{equation}\label{c:eq:primeproduct}
 \prod_p\Z_p\longrightarrow H^1_{\mathrm{cts}}(G,1+J),
 \qquad (z_p)_p\longmapsto[(\kappa_p^{z_p})_p]
\end{equation}
is injective.
\end{theorem}
\begin{proof}
In $1+(D/D^{n+1})[1/p]$ the cocycle is the coboundary of
\[
             y_z=(w/p)^z
                =1+\sum_{j=1}^n\binom zj\,\frac{x^j}{p^j}.
\]
It has no other primitive there. Indeed the successive quotients
of this group are $M_{p,j}[1/p]$ for $1\le j\le n$ and have
zero $H$-invariants by \eqref{c:eq:localacyclic}. Thus the class
vanishes integrally precisely when $y_z$ is integral. Since $x$
generates $D$ and $D^j/D^{j+1}=R x^j$ is $p$-torsion free,
this amounts to
\[
                 v_p\binom zj\ge j\quad(1\le j\le n).
\]
In fact one can test the first coefficient in the graded quotient
and subtract its monomial before proceeding, using
$R\cap\Q_p=\Z_p$ inside $R[1/p]$.

For $z\ne0$ write $h=v_p(z)$. Sufficiency follows from
$j\binom zj=z\binom{z-1}{j-1}$ by integrality of binomial
values on $\Z_p$. Conversely, by induction the inequalities
through $j-1$ imply $h\ge j-1$, so $j\le p^h$. For $1\le i<j$
we have $v_p(i)<h$. Thus each $(z-i)/i$ is a unit and
$v_p\binom zj=h-v_p(j)$. This proves necessity, including the
initial step $j=1$. The assertion for $z=0$ is immediate.
The product map is defined by componentwise continuous cocycles.
Its projections to the finite orders detect every nonzero
coordinate by \eqref{c:eq:primeorder}.
\end{proof}

In particular $a\mapsto(v_p(a))_p$ followed by
\eqref{c:eq:primeproduct} embeds $\Q^\times/\{\pm1\}$.
For $a=p^p$ the first order vanishes, but the second already
detects it. The logarithm of the order of the class of $p$ at
the first step is $\log p$.

\subsection{Identification of the first order}

On an integral domain $O$ over $\Z$ use the prelog structure
$O\setminus\{0\}\to O$ over \emph{trivially} logged $\Z$. Write
$\Omega^{\log}_O$ for the resulting relative logarithmic
differentials \cite[(1.7)]{KatoLog}. They adjoin to
$\Omega^1_{O/\Z}$ the symbols $d\log a$ for $a\ne0$ with
\[
 d\log(ab)=d\log a+d\log b,\qquad da=a\,d\log a .
\]
In particular $\Omega^{\log}_\Z=\bigoplus_p\F_p\,d\log p$ by
unique factorization. Using the same log structure on the base
would kill these symbols.

\begin{proposition}\label{c:prop:logd}
For $F=K^H$ with $H$ open there is a canonical injection
\begin{equation}\label{c:eq:logboundary}
 \Omega^{\log}_{\OO_F}\lhook\joinrel\longrightarrow
        \prod_p H^1_{\mathrm{cts}}(H,M_{p,1}) .
\end{equation}
It sends $da$ to the additive connecting class of $a$ in
Proposition~\ref{c:prop:orderob}. It sends $d\log p$ to the class
of $\kappa_p|_H$ modulo $D^2$ in the $p$-component and zero
elsewhere, with $1+D/D^2$ identified additively with $M_{p,1}$.
\end{proposition}
\begin{proof}
\smallhead{Logarithmic differentials in the tower}
Localize at a finite place over $p$ and complete. Denote the
resulting local field by $E$, its integer ring by $O_E$ and a
uniformizer from the localization by $\pi$. Let
$P(X)=X^e+p h(X)$ be its Eisenstein polynomial over the maximal
unramified subfield, and $d=v_E(P'(\pi))$ with $v_E(\pi)=1$.
Then
\[
 \Omega^{\log}_{\OO_F}\otimes O_E
        =\bigl(O_E/(\pi^{d+1})\bigr)d\log\pi,\qquad
 \Omega^1_{\OO_F/\Z}\otimes O_E
        =\bigl(O_E/(\pi^d)\bigr)d\pi .
\]
Indeed ordinary differentials commute with base change from
$\Z$ to $\Z_p$ and the unramified part is étale. In the
localization every nonzero element is a unit times a power of
$\pi$, and $d\log u=u^{-1}du$ for a unit. Thus only $d\log\pi$
and $d\pi=\pi\,d\log\pi$ need be added before completion.
In particular the ordinary module embeds with image the
multiple by $\pi$ of the logarithmic one.

Writing $p=-\pi^e/h(\pi)$ gives
\[
 d\log p=C_E\,d\log\pi,\qquad
 C_E=\frac{P'(\pi)}{\pi^{e-1}},\qquad v_E(C_E)=d+1-e .
\]
In a finite extension $E'/E$ of ramification index $f$, use
primed notation and write $d\log\pi=A_0\,d\log\pi'$.
Then $C_E A_0\equiv C_{E'}\bmod(\pi')^{d'+1}$, so
\[
                   v_{E'}(A_0)=d'+1-f(d+1).
\]
This proves injectivity after scalar extension, including on the
ordinary submodule. Moreover $(d+1)/e$ is nondecreasing and
unbounded up the cyclotomic tower. For $\Q_p(\zeta_{p^r})$ it
equals $r-1/(p-1)+1/e$ by differentiating $\Phi_{p^r}$.
Hence any finite logarithmic module at $p$ maps into the ordinary
one at a sufficiently high level, since then $v_{E'}(A_0)>0$.

Both global modules of differentials are torsion. Each element
has finite support, so for that element one can choose a common
higher level at the finitely many supporting primes. Testing
at completions and then taking the filtered colimit proves
\[
 \Omega^{\log}_{\OO_F}\lhook\joinrel\longrightarrow
 \Omega^{\log}_B\xleftarrow{\ \sim\ }\Omega^1_{B/\Z}.
\]
The asserted map now follows from \eqref{c:eq:dbock}, applied to
the $H$-invariant primary components. Its value on $da$ follows
from Proposition~\ref{c:prop:orderob}.

\smallhead{Comparison on the prime}
Take $r\ge2$, $\zeta=\zeta_{p^r}$, $\lambda=\zeta-1$ and
$e=p^{r-1}(p-1)$. For $P(X)=\Phi_{p^r}(1+X)$ we have
$v_E(P'(\lambda))\ge e$ and
$\zeta P'(\lambda)=p^r\alpha_p$, where
$\alpha_p=1/(\zeta_p-1)$. Thus in ordinary differentials at
this level the preceding formula reads
\[
     d\log p=\frac{\zeta P'(\lambda)}{\lambda^e}\,d\log\zeta
         \quad\longleftrightarrow\quad
     \frac{\alpha_p}{\lambda^e}\bmod M_{p,1}
         \quad\text{in } M_{p,1}[1/p]/M_{p,1}.
\]
Here $d\log\zeta$ corresponds to $1/p^r$, as in
\eqref{c:eq:dbock}. On the other hand, with $t=T^{1/p^r}$ we have
$(\bar t-1)^e=\bar\xi$. Raising the two lifts of $\bar t-1$
to the $e$-th power gives
\[
      (t-1)^e\equiv\rho\bmod p^r,\qquad
      \lambda^e\equiv p\theta(b)\bmod p^r .
\]
Both terms of the second congruence are $p$ times units.
Consequently $\alpha_p/\lambda^e$ equals
$\alpha_p/(p\theta(b))$ modulo $M_{p,1}$. The latter is exactly
the fractional coordinate of $x/p$ in $(D/D^2)[1/p]$.
Its coboundary is the linearization of
$g(w)/w$ since $w=p+x$. This proves the claimed identification.
\end{proof}

\begin{corollary}\label{c:cor:primetame}
For odd $p$ the linearization of $[\kappa_p]$ has bottom
component $-[z_{p,1}]$ in Theorem~\ref{c:th:derived} and a
nonzero component at level $2$. All higher components vanish.
At $2$ the linearization is $-2[z_{2,1}]$.
\end{corollary}
\begin{proof}
Take $r=2$ in the comparison above and put $\pi=\zeta_p-1$.
For odd $p$ write $\Phi_p(1+X)=X^{p-1}+p h(X)$.
Then $\pi=\lambda^p+p\lambda h(\lambda)$. Expanding
$\pi^{p-1}=-p h(\pi)$ modulo $p^2$ and inverting gives
\[
 \frac{p}{\lambda^e}\equiv
       -\frac{1}{h(\pi)}
       +\frac{(p-1)\pi^{p-2}}{h(\pi)^2}\,\lambda h(\lambda)
       \pmod p ,
\]
since $\pi^{2(p-2)}$ is divisible by $p$. In the basis
$1,\zeta,\ldots,\zeta^{p-1}$ over $\Z_p[\zeta_p]$,
$\lambda h(\lambda)=(\zeta^p-1-(\zeta-1)^p)/p$ has constant
coefficient zero and coefficient $-1$ at $\zeta$.
Thus after multiplying by $\alpha_p/p$ the second term defines
a nonzero level-two class modulo $M_{p,1}$. The first term
gives an invariant bottom class, hence a multiple of
$\beta_p/p$ modulo $M_{p,1}$ by \eqref{c:eq:tamecocycle}.
Multiplication by $p\pi$ and reduction modulo $\pi$ gives the
scalar $-1$, since $h(0)=1$ and $\pi\beta_p\equiv1\bmod\pi$.
At $2$ one has $\alpha_2/\lambda^2=-\zeta_4/4=-\beta_2/2$,
giving the asserted multiple as $\gamma-1=4$.
\end{proof}

\subsection{Comparison with the Kummer class}

Choose a $p$-adic embedding and map the chart to
$A'=\Ai(\OO_{\C_p})$, with $D'=\ker\theta'$. Restrict the
action along $\Gal(\overline{\Q}_p/\Q_p)\to G$ given by all
roots of unity. Let $p^\flat$ denote compatible $p$-power roots
of $p$. In $A'$ both $\xi$ and $[p^\flat]-p$ generate $D'$
\cite[Lemma 3.10 and Example 3.16]{BMS}. For the second generator
\eqref{c:eq:primegenerator} gives $b'=1$ and $w'=[p^\flat]$.
The change of generator formula therefore identifies the image
of $[\kappa_p]$ with the class of
\[
                 g\longmapsto[\,g(p^\flat)/p^\flat\,].
\]
This is the Kummer class of $p$ pushed forward along
$\Z_p(1)\to1+D'$, $\varepsilon\mapsto[\varepsilon]$. For a
unit $u\in\Z_p^\times$ the corresponding cocycle is the
coboundary of $[u^\flat]/u\in1+D'$. Hence for a rational
number $a\ne0$ the pushed-forward Kummer class is the image of
$[\kappa_p^{v_p(a)}]$.

\secmark{Descent of families and the Kodaira--Spencer map}{Descent of families}\label{c:sec:families}

We apply the derivations of Proposition~\ref{c:prop:orderob} to
classifying maps of families. Two questions arise. Which families
admit equivariant lifts to the cyclotomic jets? When the moduli
stack is smooth, which cohomology class measures the failure of
lifting at the next order?

\subsection{Effective descent at finite order}

Fix an open subgroup $H\subset G$, put $F=K^H$, and allow
localization at a positive integer $N$. In this section write
\[
  D=\Z[1/N],\quad B_D=B[1/N],\quad R=\OO_F[1/N],\quad
  R_n=R_n(F)[1/N],\quad A_n=(\mathcal C/J^n)[1/N].
\]
In particular $A_1=B_D$ and $R_1=R$. We have
$A_n^H=R_n$ via the fixed lifts, since integer localization
commutes with invariants here by $\Z$-torsion-freeness.
Write $W_n=(K/\mathfrak D^n)[1/N]$. The localized derivation
$d_n:R_n\to W_n$ has kernel $R_{n+1}$.

Let $\cM$ be a Deligne--Mumford stack over $D$ with affine
diagonal. For a ring $A$ with $H$-action, $\cM(A)^{hH}$
denotes the groupoid of objects with semilinear isomorphisms
satisfying the cocycle condition. The equivalence below even
holds for the abstract action. The cohomology classes constructed
later use continuous cochains.

\begin{theorem}\label{c:th:families}
Base change gives an equivalence of groupoids
\begin{equation}\label{c:eq:famdescent}
 \cM(R_n)\ \xrightarrow{\ \sim\ }\
  \cM(R)\times_{\cM(B_D)^{hH}}\cM(A_n)^{hH}.
\end{equation}
The fibre product includes the choice of an equivariant comparison
over $B_D$. Thus a prescribed family over $R$ admits an
$H$-equivariant lift of its pullback to $B_D$ over $A_n$ precisely
when it descends to $R_n$. Such a lift is unique up to unique
isomorphism respecting the comparison.

For $x_n\in\cM(R_n)$ define
\begin{equation}\label{c:eq:famks}
  \operatorname{KS}_n(x_n)=
  \left(x_n^*\Omega^1_{\cM/D}\longrightarrow
        \Omega^1_{R_n/D}\xrightarrow{d_n}W_n\right).
\end{equation}
Then $x_n$ descends to $R_{n+1}$ if and only if
$\operatorname{KS}_n(x_n)=0$.
\end{theorem}

We first prove two properties of these rings.

\begin{lemma}\label{c:lem:famflat}
For every flat $R_n$-algebra $T$,
\[
                     (A_n\otimes_{R_n}T)^H=T .
\]
\end{lemma}
\begin{proof}
The $R_n$-module $A_n$ is torsion-free. A nonzero $b\in R_n$
acts injectively on $B_D$ and on each graded kernel, since on
each $p$-component after inverting $p$ its inverse in $F$ acts
as well. Write $A_{n,F}=A_n\otimes_{R_n}F$. Clearing a common
denominator gives $A_{n,F}^H=F$. These invariants commute with
tensor by any $F$-vector space, by choosing a basis. Apply this
to $T\otimes_{R_n}F$, then intersect with $A_n\otimes_{R_n}T$.
The intersection is $T$ by tensoring the sequence
$0\to R_n\to A_n\to A_{n,F}/F$, exact at the first two
nonzero terms, with the flat module $T$.
\end{proof}

\begin{lemma}\label{c:lem:famuh}
For $1\le i\le n$, $\Sp R_i\to\Sp R_n$ is a finite universal
homeomorphism. If $T$ is an \'etale $R_n$-algebra of finite
type and $T_i=T\otimes_{R_n}R_i$, then
$\cM(T)\to\cM(T_i)$ is fully faithful.
\end{lemma}
\begin{proof}
The orders are finite over $D$ and have common fraction field
$F$. Each inclusion $R_{j+1}\subset R_j$ is thus integral,
finite and birational. At a prime $p\nmid N$, every $b\in R_j$
has some $p^s$th power in $R_{j+1}\otimes\Z_{(p)}$. Indeed
$d_j(b^{p^s})=p^s b^{p^s-1}d_j b$, and $W_j$ is a torsion
abelian group. Thus two lifts of a geometric point in
characteristic $p$ agree on every element. Surjectivity follows
from integrality, proving the first assertion by composition.

For the second, $T\to T_i$ remains injective by flatness.
An isomorphism over $T_i$ between two objects defined over $T$
is a point of their affine unramified isomorphism scheme.
Let $T'$ be the image of its coordinate algebra in $T_i$.
Then $T\subset T'\subset T_i$, and $T'$ is finite over $T$
by Noetherianity. It is unramified over $T$ since $\Sp T'$ is
a closed subscheme of the isomorphism scheme. Each geometric
point of $\Sp T'$ lifts along the integral inclusion into $T_i$,
so $\Sp T'\to\Sp T$ is again a universal homeomorphism. Its
fibres are therefore just the residue fields, by unramifiedness.
Nakayama's lemma gives $T'=T$, proving unique descent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:th:families}]
For \eqref{c:eq:famdescent}, full faithfulness follows by
taking invariants on affine isomorphism schemes and using the
injection $R\to B_D$. For essential surjectivity take $x$ over
$R$ and $y$ over $A_n$ with the given comparison. \'Etale
locally over $R$ choose a lift of $x$ to an affine chart $U$ of
an \'etale atlas of $\cM$, including an identification with $x$.
By Lemma~\ref{c:lem:famuh} and topological invariance of the
\'etale site \cite[Tag 04DZ]{Stacks}, lift this cover to $\Sp R_n$
and refine by affine \'etale schemes $\Sp T$ of finite type.
Subscripts $T$ below denote base change over $R_n$.

Over $(A_n)_T$, pull the chart back along $y$. Its section over
$(B_D)_T$ supplied by the comparison is $H$-invariant.
The kernel of $(A_n)_T\to (B_D)_T$ is nilpotent. Formal
\'etaleness extends the section uniquely, so it remains invariant.
The corresponding map to $U$ factors through $\Sp T$ by
Lemma~\ref{c:lem:famflat}. Over $R_T$ the resulting point of $U$
agrees with the original lift, as $R_T\to(B_D)_T$ is injective
by flatness of $T$ over $R_n$. These local objects glue by full
faithfulness on the overlaps, again using Lemma~\ref{c:lem:famflat}.
This proves \eqref{c:eq:famdescent}. Uniqueness with the reduction
fixed follows from Lemma~\ref{c:lem:famuh}.

A family descending to $R_{n+1}$ has zero differential
\eqref{c:eq:famks}. Conversely, suppose the differential vanishes.
Choose local chart lifts of $x_n$ as above, now over
$T_n=T\otimes_{R_{n+1}}R_n$ for \'etale $R_{n+1}$-algebras $T$.
The derivation on $T_n$ given by
$t\otimes b\mapsto t\otimes d_n b$ has kernel exactly $T$
by flatness over $R_{n+1}$. It is the unique extension of $d_n$
by \'etaleness over $R_n$. Thus the differential condition says
that every coordinate of the map to the chart lies in $T$.
The resulting local descents glue by the second assertion
of Lemma~\ref{c:lem:famuh}.
\end{proof}

\subsection{The obstruction class for smooth moduli}

Assume now that $\cM$ is smooth over $D$, and put
$P_n=x_n^*T_{\cM/D}$, a finite projective $R_n$-module.
As in Proposition~\ref{c:prop:orderob} write
\[
  E_n=\prod_p M_{p,n}[1/p],\qquad L_n=M_n[1/N]\subset E_n .
\]
Thus $L_n$ is the kernel of $A_{n+1}\to A_n$. It has the
product topology, with the full rational components at $p\mid N$.
In fractional coordinates the action on both modules is
$(u*v)_p=u_p^n\sigma_u(v_p)$. We give tensors with $P_n$ the
direct summand topology from a finite free presentation. Tensor
products in this subsection are over $R_n$. Diagonal localization
embeds $W_n$ in $E_n/L_n$, since membership in
$\mathfrak D^n[1/N]$ is tested at all primes away from $N$.

\begin{proposition}\label{c:prop:fambock}
The obstruction to lifting the induced equivariant family on
$A_n$ to $A_{n+1}$ is the Bockstein of
$\operatorname{KS}_n(x_n)\in P_n\otimes W_n$. Explicitly,
for any representative $v\in P_n\otimes E_n$ of its image in
$P_n\otimes(E_n/L_n)$, the obstruction is
\begin{equation}\label{c:eq:fambock}
       [u\longmapsto u*v-v]\in
       H^1_{\mathrm{cts}}(H,P_n\otimes L_n).
\end{equation}
It vanishes exactly when $\operatorname{KS}_n(x_n)=0$.
\end{proposition}
\begin{proof}
Consider the square-zero extension $Q_n=R_n\times_{A_n} A_{n+1}$
of $R_n$ by $L_n$. There is an equivariant identification
\begin{equation}\label{c:eq:famgraph}
  Q_n=\{(b,w)\in R_n\oplus E_n\mid w\bmod L_n=d_n b\},
\end{equation}
where the ambient algebra has split square-zero multiplication.
Indeed, subtract in each rational chart the separable constant
lift of $b$. The difference belongs to the $n$th graded kernel.
By the calculation in Proposition~\ref{c:prop:orderob}, its fractional
coordinate modulo the lattice is $d_n b$. Every other such
representative differs by an element of $L_n$. The constant
lifts are ring maps, giving the asserted multiplication.

Forget the action for a moment and fix the identifications on
reduction. Lifts of $x_n$ to $Q_n$, and lifts of its pullback
to $A_{n+1}$ from $A_n$, are both torsors under $P_n\otimes L_n$.
Indeed a smooth \'etale chart gives the usual difference of
lifts locally. The unramified diagonal rules out automorphisms
reducing to the identity, and the torsors have global sections
by vanishing of quasi-coherent $H^1$ on affines. The map between
these torsors induced by $Q_n\to A_{n+1}$ is equivariant and
acts as the identity on the translation modules, hence is a
bijection.

Extend a $Q_n$-lift to $R_n\oplus E_n$. Its difference from
the trivial lift is a vector in $P_n\otimes E_n$. Modulo $L_n$,
formula \eqref{c:eq:famgraph} identifies the base map with
$b\mapsto(b,d_n b)$, so the difference reduces precisely to
\eqref{c:eq:famks}. We have identified the lift torsor
equivariantly with all representatives of this vector.
Consequently \eqref{c:eq:fambock} is a continuous cocycle, and a
change of representative adds a coboundary. A fixed lift carries
unique coherent descent isomorphisms since identity-reducing
automorphisms are trivial. Finally
$(P_n\otimes E_n)^H=0$ by projectivity and the vanishing of
the positive weight rational invariants in the proof of
\eqref{c:eq:orderfixedcharts}. This proves the last assertion.
\end{proof}

\smallhead{Relation to ordinary deformation theory}
For a smooth proper $f:X\to\Sp B$ the transitivity triangle
gives the Kodaira--Spencer map
$\Omega^1_{X/B}\to f^*L_{B/\Z}[1]$. A square-zero thickening
of $B$ by a module $I'$ gives a class
$\kappa:L_{B/\Z}\to I'[1]$. The composite
\[
   \Omega^1_{X/B}\longrightarrow f^*L_{B/\Z}[1]
            \xrightarrow{f^*\kappa[1]} f^*I'[2]
\]
is the ordinary obstruction in $\Ext^2$, by
\cite[\S1.4 and Theorem 1.7]{IllFam}. For a smooth proper
curve over an affine base this group vanishes \cite[Tag 0E7D]{Stacks}. Over $B$ one
can also see this by descending the curve to a finite level,
using the cohomological dimension bound for proper curves there
and passing to filtered colimits of coefficient modules.
The equivariant
obstruction \eqref{c:eq:fambock} can still be nonzero.

For curves of genus $g\ge2$ the smooth moduli stack $\cM_g$
and its stable compactification have finite diagonal
\cite[Tag 0E9C]{Stacks}. For elliptic curves the smooth
Weierstrass presentation gives affine diagonal, and
$H^0(E,T_E(-0))=0$ on geometric fibres gives unramifiedness,
so $\cM_{1,1}$ is Deligne--Mumford even at $2$ and $3$
\cite[Tags 072U and 06N3]{Stacks}. For smooth curves of genus
$g\ge2$, the tangent module $P_n$ is
$H^1(X,T_{X/R_n})$. For elliptic curves with origin use
$T_{X/R_n}(-0)$, which gives the same $H^1$ since evaluation
at the origin identifies translation-invariant vector fields
with the tangent space there. These identifications commute
with base change by cohomology and base change for curves.
Thus \eqref{c:eq:famks} evaluates the Kodaira--Spencer class on
$d_n$, while \eqref{c:eq:fambock} lies in group degree one
with coefficients in the first deformation module.

At $n=1$ the evaluation uses $\Omega^1_{R/D}\to\Omega^1_{B_D/D}$.
The map remains injective in the form
$\Omega^1_{R/D}\otimes_R B_D\to\Omega^1_{B_D/D}$.
Indeed at finite levels the relative cotangent complexes of
rings of integers have homology only in degree zero. This can
be checked after completion by an unramified extension followed
by an Eisenstein generator, whose derivative is nonzero.
Apply transitivity and pass to filtered colimits. Since $B_D$
is faithfully flat over $R$ by torsion-freeness and integrality,
the first test detects vanishing of the ordinary differential of
the classifying map over $D$. Every family already defined over
$D$ has zero class at every step.

\subsection{The lifting test for arbitrary smooth proper schemes}

The preceding differential has a formulation which requires
neither a moduli space nor a hypothesis on infinitesimal
automorphisms. We test one extension at a time, starting with a
scheme over the given order $R_n$.

Put $\overline E_n=E_n/L_n$. The image of $W_n$ in
$\overline E_n$ is precisely
\[
  W_n=\bigoplus_{p\nmid N} M_{p,n}[1/p]/M_{p,n}
    \ \subset\ \prod_{p\nmid N}M_{p,n}[1/p]/M_{p,n}
     =\overline E_n .
\]
Indeed a global fraction has finite support modulo the lattices.
At a single prime $p$, density of $B$ in $\widehat B_p$ gives a
representative $p^{-s}b$ with $b\in B$, integral away from $p$.
Equip $W_n$ with the induced twisted action and put $U_n=W_n^H$.
By \eqref{c:eq:famgraph} the derivation $d_n$ takes values in $U_n$.

\begin{theorem}\label{c:th:properfamilies}
Let $f:X\to\Sp R_n$ be any smooth proper scheme. Its base
change $X_{A_n}$ with its natural semilinear action admits an
$H$-equivariant smooth proper lift to $A_{n+1}$ if and only if
the composite
\begin{equation}\label{c:eq:famproper}
 \Omega^1_{X/R_n}\xrightarrow{\operatorname{KS}}
    f^*L_{R_n/D}[1]\xrightarrow{f^*d_n[1]} f^*U_n[1]
\end{equation}
vanishes. Here $H$ acts as an abstract group, and the lift
includes an equivariant identification of its reduction.
\end{theorem}
\begin{proof}
By the transitivity triangle the vanishing in
\eqref{c:eq:famproper} is equivalent to the existence of a
$D$-derivation $\nabla:\OO_X\to\OO_X\otimes U_n$ extending
$d_n$. Here $f$ is flat, and maps from a connective cotangent
complex to a module in degree zero are ordinary derivations.
We compare this condition with actual deformations.

\smallhead{Passage to the square-zero extension \eqref{c:eq:famgraph}}
An equivariant lift $Y$ over $A_{n+1}$ gives a lift over
$Q_n=R_n\times_{A_n}A_{n+1}$. On an affine open $\Sp T$ of
$X$, the corresponding open of $Y$ is affine, say $\Sp T'$,
since it is a thickening of $\Sp(T\otimes A_n)$. Use the algebra
\[
                  \widetilde T=T\times_{T\otimes A_n}T'.
\]
It surjects onto $T$, and multiplication identifies its kernel
with $T\otimes L_n$ by flatness of $T'$ over $A_{n+1}$.
These algebras glue, since the fibre products commute with
localizing at a lift of a function on $X$. The construction
preserves the action.

Here and below such square-zero extensions are flat over $Q_n$
by the nilpotent flatness criterion \cite[Tag 051C]{Stacks},
since the reduction is flat
and the multiplication map from $T\otimes L_n$ to the kernel
is an isomorphism. They are of finite presentation. Indeed
lift finitely many generators of $T$ and use nilpotence for
surjectivity. By flatness the ideal of relations reduces to the
ideal of relations of $T$, so lifts of finitely many relations
again generate by nilpotence. Smoothness follows by the fibre
criterion and properness is preserved under these thickenings
\cite[Tags 04EW and 0CF2]{Stacks}.

\smallhead{Equivariant trivialization after enlarging the coefficients}
Base change this lift to $R_n\oplus E_n$ and compare with the
trivial deformation. The difference class and the automorphisms
inducing the identity on reduction belong respectively to
\[
       H^i(X,T_{X/R_n})\otimes E_n,\qquad i=1,\ 0,
\]
by \cite[Theorem 1.7]{IllFam} and flatness of $E_n$ over $R_n$.
Indeed a finite affine \v Cech cover computes cohomology after
flat tensor, and automorphisms reducing to the identity compose
by addition of square-zero derivations. The groups displayed
are finite sums of copies of $E_n$ since $E_n$ is an
$F$-vector space and $X$ is proper over the Noetherian ring $R_n$.

Both invariants and abstract group $H^1$ vanish on $E_n$.
Indeed for each $p$ choose $\gamma_p\in H$ supported at $p$
with component $1+p^s$ for $s$ sufficiently large. The operator
$\gamma_p-1$ is invertible on $M_{p,n}[1/p]$. Apply the orbit
calculation of Theorem~\ref{c:th:derived} with $s$ in place of
$r$, retaining the prime-to-$p$ roots as coefficients, which
$\gamma_p$ fixes. The bottom scalar is $(1+p^s)^n-1\ne0$
and on all higher orbits the inverse loses at most one power
of $p$, so it extends through completion. Since $H$ is abelian,
any cocycle $c$ has primitive with $p$th component
$(\gamma_p-1)^{-1}c(\gamma_p)_p$. The full product allows
these primitives simultaneously. Thus the invariant difference
class is zero, and the torsor of trivializations has a unique
$H$-fixed point.

Reduce the equivariant trivialization modulo $L_n$. It identifies
the pullbacks of $X$ along $b\mapsto(b,d_n b)$ and
$b\mapsto(b,0)$ in $R_n\oplus\overline E_n$, inducing the identity
on $X$. On functions this is exactly an equivariant derivation
$\OO_X\to\OO_X\otimes\overline E_n$ extending $d_n$.
Since $R_n$ is finite over $D$, the image of $d_n$ is supported
on finitely many primes. Project to these factors, obtaining
a derivation with coefficients in $W_n$. For every flat
$R_n$-algebra $T$,
\[
               (T\otimes W_n)^H=T\otimes U_n.
\]
Indeed every finite collection of elements of $W_n$ belongs
to a submodule on which $H$ acts through a finite quotient,
by continuity of the action on the discrete local quotients.
Flat tensor commutes with the resulting finite equalizers.
On affine opens of $X$ this places the derivation in
$\OO_X\otimes U_n$, proving necessity.

\smallhead{Construction of the lift}
Conversely, given $\nabla$ as above use the sheaf of rings
\[
  \{(a,w)\in\OO_X\oplus(\OO_X\otimes E_n)
       \mid w\bmod(\OO_X\otimes L_n)=\nabla a\}
\]
with split square-zero multiplication in the ambient ring.
This is a $Q_n$-algebra by \eqref{c:eq:famgraph}, stable under
$H$ since $U_n$ is fixed. Its formation commutes with localization
by the inverse rule $\nabla(t^{-1})=-t^{-2}\nabla(t)$.
Flatness of $X$ identifies the kernel
over $\OO_X$ with $\OO_X\otimes L_n$. The first step of the
proof therefore gives a smooth proper lift over $Q_n$. Base
change to $A_{n+1}$ gives the required equivariant lift.
\end{proof}

Taking products of the elliptic curves below with projective
spaces gives examples in every positive dimension. Indeed
projection to the curve and a constant section split off the
curve's class from \eqref{c:eq:famproper} by functoriality.
An equivariant curve lift gives a lift of the product.
For the elliptic factor one may forget the origin in the
differential test because the pointed and unpointed tangent
cohomology groups agree as above.

\subsection{Elliptic families with prescribed first obstruction}

Over $D[j,1/(j(j-1728))]$ consider the elliptic curve
\begin{equation}\label{c:eq:ellfamily}
   E(j)\colon\quad y^2+xy=x^3-\frac{36}{j-1728}x-\frac1{j-1728}.
\end{equation}
The integral formulas \cite[Chapter III, \S1]{SilvermanFam} give
\[
   c_4=\frac{j}{j-1728},\qquad
   \Delta=\frac{j^2}{(j-1728)^3},\qquad c_4^3/\Delta=j .
\]
The classifying map is therefore a section of the $j$-map on
this open set. Its differential is an isomorphism of lines.
For $j\in R$ with $j$ and $j-1728$ units, $E(j)$ admits an
equivariant lift to $A_n$ exactly when $j\in R_n$. Necessity
follows from the invariant $j$-value. For sufficiency use the
same equation over $R_n$, since integral extensions reflect
units. The obstruction at the next step has coordinate $d_n j$.

\begin{example}\label{c:ex:famroot}
Let $F=\Q(\zeta_{p^s})$, with $s\ge1$ for odd $p$ and $s\ge2$
for $p=2$. Take $j=\epsilon\zeta_{p^s}$ with
$\epsilon\in\{1,-1\}$ chosen so that $\epsilon\not\equiv1728\bmod p$.
Invert $N=|\operatorname{N}_{F/\Q}(j(j-1728))|$, prime to $p$.
Then $d_1 j=j/p^s\bmod\mathfrak D[1/N]$ has additive order
$p^s$ for odd $p$ and $2^{s-1}$ for $p=2$, since the local
lattice has valuation bound $-1/(p-1)$. In the $j$-coordinate
the $p$-component of \eqref{c:eq:fambock} is
$u\mapsto j(u_p-1)/p^s$. The ordinary lift exists and the
equivariant lift fails.
\end{example}

\begin{example}\label{c:ex:famhigher}
For any $n\ge2$ choose $p>n+1$, $F=\Q(\zeta_p)$ and
$j=a+p^{n-1}\zeta_p$ with $a\in\Z$ avoiding $0,1728$ modulo $p$.
Invert the same norm as above. Then $j\in R_n\setminus R_{n+1}$.
Indeed the rational constant lift at order $l$ is
\[
  a+p^{n-1}T^{1/p}\sum_{k<l}\binom{-1/p}{k}(T-1)^k .
\]
The coefficients are integral away from $p$ by continuity of
the binomial polynomials on local integers. At $p$ the terms
through $k=n-1$ are integral, since $k!$ is a unit. The term
$k=n$ has coefficient of valuation $-1+n/(p-1)<0$ in the
$\xi_p^n$-graded line, using $T-1=(T^{1/p}-1)\xi_p$.
Thus every first failure occurs. For instance $j=1+5\zeta_5$
has vanishing first differential and nonzero second obstruction.
\end{example}

In Example~\ref{c:ex:famhigher} the prime grows with $n$.
The wild block in Example~\ref{c:ex:twoorders} gives all first
failures in a single quadratic field, detected at the same prime.

\begin{addedprop}[A dyadic family]\label{c:prop:dyadicfamily}
Let $F=\Q(i)$ and $H=\Gal(K/F)$. For $n\ge1$ put
\[
 a_n=2(n-1)-s_2(n-1),\qquad
 j_1=i,\qquad j_n=1+2^{a_n}i\quad(n\ge2).
\]
Invert $N_n=|\operatorname{N}_{F/\Q}(j_n(j_n-1728))|$ in the
base. The curve $E(j_n)$ of \eqref{c:eq:ellfamily} lifts
equivariantly through level $n$ and fails to lift equivariantly
at level $n+1$. Its obstruction in the $j$-coordinate has
additive order exactly $2^{1+v_2(n)}$.
\end{addedprop}
\begin{proof}
The integer $N_n$ is odd. Indeed $j_1=i$ and $j_n\equiv1\bmod 2$
for $n\ge2$, and $1728$ is even. By Example~\ref{c:ex:twoorders},
\[
 R_n(F)=\Z+2^{a_n}\Z i,\qquad
 a_{n+1}-a_n=1+v_2(n).
\]
The class of $j_n$ generates the cyclic quotient
$R_n(F)/R_{n+1}(F)$, which is unchanged on inverting $N_n$.
The lifting criterion for \eqref{c:eq:ellfamily} gives the
assertions, since $\ker d_n=R_{n+1}$ and the connecting map
in \eqref{c:eq:fambock} is injective on the differential
classes by the vanishing of the rational invariants.
\end{proof}

The open base can vary with $n$. All these examples also work
over the common local base $\Z_{(2)}$. Indeed $N_n$ is a unit
there and the same cyclic quotient survives localization. The
test on $j$ still applies, since for a torsion-free module with
$H$-action a fraction with odd denominator is fixed precisely
when its numerator is fixed.

\subsection{An elliptic twist invisible to every differential}\label{c:sec:twist}

The finite-order equivalence in Theorem~\ref{c:th:families} has a
limit to its scope. Taking the fixed ring of the whole tower can
lose finite \'etale descent data.

\begin{proposition}\label{c:prop:twist}
Take $F=\Q(\sqrt{-5})$, $H=\Gal(K/F)$ and $D=\Z[1/11]$.
There exists an elliptic curve over $R=\OO_F[1/11]$ whose
pullback to $B_D$ lifts equivariantly to $\mathcal C[1/11]$,
but which does not descend to $\mathcal C[1/11]^H=D$.
\end{proposition}
\begin{proof}
Put $L=\Q(i,\sqrt5)$. The quadratic cover
$\Sp\OO_L[1/11]\to\Sp R$ is finite \'etale. Away from $2$
use the generator $i$ with discriminant $-4$, and away from $5$
use $(1+\sqrt5)/2$ with discriminant $5$. In each region the
resulting finite \'etale algebra is normal with fraction field
$L$, hence is the normalization.

Over $D$ consider
\[
             E\colon\qquad y^2+y=x^3-x^2-10x-20 .
\]
It has discriminant $-11^5$ and $c_4=496$. Twist $E_R$ by the
quadratic cover using the involution $[-1]$, obtaining $E'$.
Since the cover splits over $B_D$, the pullback of $E'$ is
$E_{B_D}$ with the semilinear action twisted by the character
$H\to\Gal(L/F)=\{\pm1\}$. This same action on
$E_{\mathcal C[1/11]}$ provides the claimed lift. Equivalently,
at each finite stage the cover descends by topological invariance
of the \'etale site. All the classes \eqref{c:eq:famks} vanish.

By \eqref{c:eq:orderfixedcharts}, a fixed element of
$\mathcal C[1/11]$ reduces to an element of $R$ fixed by the
inertia at $5$, which acts nontrivially on $F$. Thus it is in
$D$. Reduction on invariants is injective by the same formula
at every prime, after clearing powers of $11$. This gives the
fixed ring in the statement.

If $E'$ descended to an elliptic curve $E''$ over $D$, its
generic fibre would be a quadratic twist of $E_\Q$ since
$j(E)\ne0,1728$ \cite[Chapter X, \S5]{SilvermanFam}. The
corresponding quadratic field $M$ would satisfy $MF=L$, so
$M=\Q(i)$ or $\Q(\sqrt5)$. At $q=2$ or $5$, respectively, its
character is ramified. Both $E$ and $E''$ have good reduction
at $q$, so their $3$-torsion representations are unramified
there, since the kernels of multiplication by $3$ are finite
\'etale. Yet twisting $E[3]$ by this character makes some
inertia element act by $-1\ne1$, a contradiction.
\end{proof}

\partlead{II}{The Witt stack and full descent}{We now allow all arrows in a Witt presentation of the completed
charts. We compute the cohomology and Picard groups of the
neighbourhoods and locate the first obstruction to a retraction.
Comparing families for the two relations exhibits the role of
the descent isomorphisms even when the geometric fibres are constant.}

\secmark{A global neighbourhood from the big Witt ring}{A global Witt neighbourhood}\label{c:sec:big}

The completed conormal is free of rank one on the product of
the completed cyclotomic charts. Its Galois action provides only
part of the data needed for descent. We construct a base on which
the conormal is a line and specify the arrows along which it descends.
The construction has a separate Frobenius for each prime on an
ambient stack. We work with ordinary fpqc stacks on affine schemes.
An atlas below means a representable faithfully flat quasi-compact
cover. We impose no smoothness or finite presentation condition.

\subsection{The equations}

Write $\W$ for the big Witt ring scheme, with coordinates $a_k$
and ghost polynomials
\[
  w_k(a)=\sum_{d\mid k} d\,a_d^{k/d}\qquad(k\geq 1).
\]
We write $*$ for Witt multiplication and $1_{\W}$ for its unit.
The Frobenius $F_k$ is the integral Witt operation with
$w_i F_k=w_{ik}$. In identities of operations a ghost calculation
is made first on a torsion-free universal ring. We use no
injectivity of the ghosts on rings with torsion.

\smallhead{From the eñe product to the equations of the stack}
Recall the convention of \cite[\S2]{AG}, following
\cite{PM,BPR}. To a Witt vector $a$ over $R$ associate
$f_a(Z)=\prod_{d\ge1}(1-a_d Z^d)$ in $1+ZR[[Z]]$. Successive
division by the factors already found recovers every coordinate.
The dictionary is
\[
 w_j(a)=\chi_j(f_a)=[Z^j]\frac{-Zf_a'}{f_a},\qquad
 f_{a+b}=f_a f_b,\qquad f_{a*b}=f_a\star f_b .
\]
Here $\star$ is the eñe product, with
$(1-xZ)\star(1-yZ)=1-xyZ$. For example, on characteristic
polynomials $\det(1-ZM)$ this is tensor product of matrices,
as one sees by pairing their eigenvalues and then specializing
the universal identity. In the reciprocal convention the series
is $1/f_a$ and one takes its positive logarithmic derivative.
In particular $[x]$, the Teichm\"uller vector, has series $1-xZ$,
and $1_{\W}=[1]$. The operation $F_k$ corresponds to raising
each entry of a finite list to its $k$th power. It differs from
the $k$th power for $\star$ on a general list. The locus of
agreement for every $k$ will occur in
Section~\ref{w:sec:inertia}.

Let $U=\W^\times$. It is the localization of $\W$ obtained by
inverting all the $w_k$. Indeed the $k$th coordinate of $a*g$
is $w_k(g)a_k$ plus a polynomial in $a_d$ for $d<k$ and the
coordinates of $g$. If all $w_k(g)$ are units, one can solve for
the inverse of $g$ successively. Necessity follows by applying
the ghosts. Thus $U$ is flat and affine over $\Z$. Set
\[
  \mathcal X=[\W/U].
\]
An arrow $d\to d'$ is labelled by $g$ when $d'=d*g$. Each
$F_k$ induces an endomorphism of $\mathcal X$ by applying it
both to objects and to arrows.

For $k>1$ put
\[
 b_k=\Phi_k(1)=
 \begin{cases}
 p & k=p^a,\ a\geq 1,\\
 1 & k\text{ has at least two distinct prime divisors},
 \end{cases}
 \qquad
 c_k=\frac{w_k-a_1^k}{b_k}.
\]
The formula for $b_k$ follows by factoring $(X^k-1)/(X-1)$
and evaluating at $1$. The polynomial $c_k$ is integral since
$b_k$ divides every divisor $d>1$ of $k$. With $t=a_1$, define
\begin{equation}\label{c:eq:bigD}
 D_n=\Sp\!\left(\Z[a_1,a_2,\ldots][c_k^{-1}:k>1]/(t^n)\right),
 \qquad \mathcal T_n=[D_n/U],\qquad \mathcal T=\mathcal T_1.
\end{equation}
In fact $t(d*g)=t(d)w_1(g)$ and
\[
 c_k(d*g)=c_k(d)w_k(g)+t(d)^k c_k(g).
\]
As $t(d)$ is nilpotent, these identities prove stability.
The use of an infinite localization in \eqref{c:eq:bigD} makes
no assertion of Zariski openness. Each $D_n$ is flat over $\Z$.
Localization of the $t$-adic filtration gives
$\gr\OO(D_n)=\OO(D_1)[t]/(t^n)$.

Write $\mathcal I$ for the ideal of $\mathcal T$ at each level
of the tower and $\mathcal L$ for the conormal in $\mathcal T_2$.
We use pullback along arrows to specify weights.
The generator $t$ at $d'$ pulls back to $w_1(g)t$ at $d$,
so $\mathcal L$ has weight one. Equivalently, if arrows act
covariantly on fibres, label the arrow by $g^{-1}$ instead.
Multiplication identifies the $j$th successive ideal quotient
on $\mathcal T_n$ with $\mathcal L^{\otimes j}$ for $0\leq j<n$.

\smallhead{Faithful flatness of Frobenius}
We record the argument needed to identify the stabilizers. Each
$F_m$ is faithfully flat both on $\W$ and on $U$. First fix
$p$ and use $W_p^{(r)}$ for the typical ring scheme with $r$
coordinates, indexed by $1,p,\ldots,p^{r-1}$. Over $\Z_{(p)}$
consider
\[
 F:W_p^{(r+1)}\longrightarrow W_p^{(r)},\qquad
 F:(W_p^{(r+1)})^\times\longrightarrow(W_p^{(r)})^\times .
\]
On both sides these schemes are flat and of finite presentation
over the base, being affine spaces or principal opens in them.
Over $\Q$ each arrow drops the first ghost. Modulo $p$ it
keeps the first $r$ Witt coordinates and raises each to the
$p$th power, by the coordinate congruence of \cite[\S2]{AG}.
In the unit case the condition on this fibre is just that the
first coordinate be invertible. Thus both fibre maps are
faithfully flat, by the monomial basis for the power map on
affine space. This implies flatness by the fibrewise criterion
(at a point over $p$ use the local criterion with the
non-zero-divisor $p$), and surjectivity follows on the fibres.

Now base change the finite arrows to the infinite target
by truncation. Their inverse limit is the infinite Frobenius
arrow, since its source and the compatible images of all its
truncations determine one another. On coordinate rings this is
a filtered colimit of flat algebras. Every fibre remains nonzero,
as the unit is nonzero at every stage. This proves the typical
assertion, cf.~\cite[Corollary~3.4.8]{BL}. For the big Witt
arrows localize at $p$ and write $m=p^a h$, $p\nmid h$.
Under the block decomposition \eqref{c:eq:bigdec} below, output
block $u$ is $F^a$ of input block $hu$. The selected input
blocks are distinct. Projection to them has a section and is
flat since the omitted factors are flat over the base. The
product of the remaining faithfully flat arrows is faithfully
flat by the same limit argument over finite subsets of blocks.
These checks at all primes prove the assertion over $\Z$.

\begin{theorem}\label{c:th:big}
The stack $\mathcal T$ admits an equivalence over $\Z$
\[
  \mathcal T\simeq B\mathcal H,\qquad
  \mathcal H=\mathbb G_m^\sharp
   =\Sp\Z\big[z^{\pm1},(z-1)^j/j!\ :\ j\geq 1\big],
\]
where the displayed algebra is a subalgebra of $\Q[z^{\pm1}]$.
The character of $\mathcal L$ is $z$ in the pullback convention.
Over $\Q$ the tower is
$[\Sp(\Q[t]/(t^n))/\mathbb G_m]$ with scalar action.
On rings in which $p$ is nilpotent, $\mathcal T_n$ is the
neighbourhood cut out by the $n$th power of the Hodge--Tate ideal
in the Cartier--Witt stack of Bhatt and Lurie.
\end{theorem}

In particular the equivalence on each $p$-formal fibre recovers
\cite[Theorem 3.4.13 and Remark 3.4.14]{BL}. To obtain an equivalence
over $\Z$ we will need to construct a global object of the gerbe.

\subsection{The local presentations}

Over $\Q$ the ghost map is an isomorphism. All ghosts with
index greater than one are units on $D_n$, and their unit
groups act simply transitively on them. This proves the rational
assertion of Theorem~\ref{c:th:big}.

For a prime $p$, the canonical decomposition over $\Z_{(p)}$ is
\begin{equation}\label{c:eq:bigdec}
 \W \xrightarrow{\ \sim\ }\prod_{p\nmid m} W_p,\qquad
 a\longmapsto
 \left(\operatorname{res}_{1,p,p^2,\ldots} F_m(a)\right)_m .
\end{equation}
Here $W_p$ denotes the infinite $p$-typical Witt ring. We recall
how the projection works \cite[Proposition~1.10]{HessBig},
\cite[\S2]{AG}. Component $m$ has ghosts $w_{mp^i}$ for $i\ge0$.
Its $i$th coordinate is $m a_{mp^i}$ plus a polynomial in the
earlier coordinates, ordered by $mp^i$, by comparison over the
universal ring. This proves invertibility by triangular recursion.
In the eñe product, the projector retaining only this component
is multiplication by
\[
 E_{m,0}(Z)=\prod_{p\nmid d}(1-Z^{md})^{\mu(d)/(md)} .
\]
The binomial exponents are $p$-integral. Its ghost at $k$
is zero for $m\nmid k$ and otherwise equals
$\sum_{d\mid k/m,\ p\nmid d}\mu(d)$. These are exactly the
indicators of $k=mp^i$. Checking the projection on universal
coordinates makes the formula valid also over rings with torsion.

For $m>1$ prime to $p$, $b_{mp^i}$ is a unit in $\Z_{(p)}$.
Since $t$ is nilpotent, $c_{mp^i}$ is then invertible exactly
when $w_{mp^i}$ is.
Consequently all the requirements on this component say exactly
that it is a Witt unit. Write the component $m=1$ as
$x=[t]+V(v)$ with $[\,\cdot\,]$ the Teichm\"uller map and $V$
Verschiebung. The polynomials $c_{p^{i+1}}$ are exactly the
$i$th $p$-typical ghosts of $v$ for $i\geq0$. Cancelling the
other unit factors gives
\begin{equation}\label{c:eq:bigtyp}
 (\mathcal T_n)_{\Z_{(p)}}=
 \left[\big\{[t]+V(v):\ t^n=0,\ v\in W_p^\times\big\}
       \big/W_p^\times\right].
\end{equation}
If $p$ is nilpotent, $v$ is a unit precisely when its first
coordinate is a unit. Thus \eqref{c:eq:bigtyp} is the indicated
Cartier--Witt quotient, with the Hodge--Tate equation $t=0$
\cite[Construction 3.2.1, Proposition 3.2.3 and \S3.4]{BL}.

For precision about topologies, on a $p$-nilpotent affine every
fpqc $W_p^\times$-torsor is Zariski locally trivial. Its first
coordinate gives a $\mathbb G_m$-torsor. Once this is trivialized,
a section can be lifted one coordinate at a time. Indeed take
a faithfully flat trivializing ring $R$ over the affine base
ring $A$, and suppose the transition cocycle has been made
trivial through length $i\geq1$. At length $i+1$ it takes values
in $1+V^i[a]$ with group law $a+b+p^iab$ on the last coordinate.
Modulo $p$ this is additive. If $a$ is divisible by $p^j$, its
law modulo $p^{j+1}$ is again additive. At each step the cocycle
is a coboundary by faithfully flat descent of the $A$-module
$p^jA/p^{j+1}A$ along $A\to R$. Lift the correcting cochain to
$p^j R$ in the last coordinate. Nilpotence makes this procedure
finite at each length, and the compatible corrections define a
Witt unit at infinite length. This proves that the fpqc quotient
agrees here with the Zariski stack quotient in \cite{BL}.

\subsection{The band and a global object}

We prove the remaining assertions of Theorem~\ref{c:th:big}.
For any ring $A$ and $d\in D_1(A)$ the orbit map
\[
             U_A\longrightarrow D_{1,A},\qquad g\longmapsto d*g
\]
is faithfully flat. It suffices to check this after localization
at each rational prime. In \eqref{c:eq:bigdec} the first component
of $d$ is $V(v)$ with $v$ a unit. The identity
$V(v)*g=V(v*F(g))$ reduces the assertion on this component to
faithful flatness of $p$-typical Frobenius on $W_p^\times$
proved above. On each other component the orbit
map is translation by a unit. Also $D_1\to\Sp\Z$ is faithfully
flat, since it is flat and has points over each $\Z_{(p)}$
by taking $V(1)$ and the remaining components $1$. Thus
$\mathcal T$ is an fpqc gerbe.

Its stabilizer is the same flat subgroup of $U$ at every point,
namely
\[
       \mathcal H=\bigcap_{k>1}\ker(F_k:U\to U).
\]
To see this, work again over $\Z_{(p)}$. Stabilizing $d$
requires $F(g_1)=1$ in the first component and $g_m=1$ for
$m>1$. Here $g_m$ denotes the whole $m$th component in
\eqref{c:eq:bigdec}. These conditions are precisely the displayed
kernels, since the $m$th component of $F_{p^a h}(g)$ is
$F^a(g_{mh})$ for $p\nmid h$. Flatness follows from the orbit
calculation using the local sections. Commutativity of $U$
identifies the stabilizers independently of all choices of
arrows.

Over $\Q$ the subgroup is $\mathbb G_m$ with coordinate
$z=w_1(g)$. Its integral coordinate ring injects into
$\Q[z^{\pm1}]$ by flatness. Let $v=g-1_{\W}$ denote the Witt
difference on $\mathcal H$. Its ghosts are $z-1,0,0,\ldots$.
Taking the logarithmic derivative in the rational ring gives
\[
         \prod_{j\geq1}(1-v_j X^j)^{-1}
                  =\exp((z-1)X).
\]
The coefficients on the left generate exactly the ring generated
by all $v_j$, by triangularity. Witt translation identifies
this ring with that generated by the coordinates of $g$.
Inverting all unit ghosts only adjoins $z^{-1}$. This proves
the asserted divided power formula for $\OO(\mathcal H)$,
including the group law since $z$ is multiplicative and the
tensor square of the coordinate ring is torsion-free.

It remains to neutralize the gerbe over $\Z$. In fact $D_1(\Z)$
is empty. An integral point would have $w_3=\pm3$ and
$w_{15}=\pm1$, whereas the ghost formulas and Fermat's congruence
give $w_{15}\equiv w_3\pmod{5}$. Let
$A=\prod_p\Z_p$, faithfully flat over $\Z$ by torsion-freeness
and its nonzero fibres. Choose $d\in D_1(A)$ with components
$(V(1),1,\ldots)$ in the decomposition for each $\Z_p$.
Over $E=A\otimes_\Z A$, let $d,d'$ denote its two pullbacks.
We seek an arrow with prescribed ghosts
\begin{equation}\label{c:eq:bigglue}
   w_1(g)=1,\qquad
   w_k(g)=c_k(d')/c_k(d)\quad(k>1).
\end{equation}
For every integer $N>0$, both $A/NA$ and $E/NE$ are canonically
$\Z/N$, so these ratios are congruent to $1$ modulo every $N$.
The ring $E$ is torsion-free. Recursively, the equation for
$k g_k$ subtracts from the desired $k$th ghost the number $1$
and terms involving only $g_j$ for $1<j<k$. If these $g_j$
belong to $\bigcap_{N>0}NE$, so does the difference. Divide
by $k$ in $E$, using divisibility by $kN$ to retain divisibility
by $N$. This constructs a unique $g\in U(E)$ satisfying
\eqref{c:eq:bigglue}. Ghost injectivity gives $d'=d*g$.
On the torsion-free triple tensor product the ghost ratios
multiply, giving the cocycle condition by uniqueness. Effective
fpqc descent now supplies the required object over $\Z$.
Its automorphisms are $\mathcal H$ and the conormal has
character $w_1|_{\mathcal H}=z$. Its pullback to the object
has the trivialization given by $t$, since $w_1(g)=1$ on the
descent arrows. This completes the proof of Theorem~\ref{c:th:big}.
\hfill$\square$

\subsection{Intersections with the power translates}

\begin{proposition}\label{c:prop:biginter}
Write $\iota:\mathcal T\to\mathcal X$ for the inclusion.
For $k>1$ the fibre product of $F_k\iota$ and $\iota$ is
Tor-independent and equals
\[
  \mathcal T \mathop{\times}_{F_k\iota,\,\mathcal X,\,\iota}
                     \mathcal T
    \simeq
    \begin{cases}
       \mathcal T\times_{\Sp\Z}\Sp\F_p & k=p^a,\ a\geq1,\\
       \varnothing & \text{otherwise}.
    \end{cases}
\]
For $k=1$ the self-intersection has
$\operatorname{Tor}_1=\mathcal L$ and no higher positive Tor.
\end{proposition}
\begin{proof}
Test on $D_1$ in the source and use the lift $F_k:D_1\to\W$.
The equation $w_1=0$ of the target becomes $b_k c_k=0$.
This is regular or a unit because $D_1$ is flat over $\Z$ and
$c_k$ is invertible. For $k=p^a$ the additional localizations
on the target impose no further condition modulo $p$. In
\eqref{c:eq:bigdec} the first component $V(v)$ becomes
$V(F^a(v))$ in characteristic $p$, since $F V(v)=p v=V F(v)$
there, and all other components remain units. The asserted
fibre product follows by descent. For $k=1$ use the same
one-equation resolution, now with zero differential after
restriction.
\end{proof}

\secmark{The cyclotomic atlas and its arrows}{The cyclotomic atlas}\label{c:sec:atlas}

The product of the completed charts has a direct interpretation
on the preceding tower. Put
\[
  S_n=\prod_p\cA_p/(\xi_p^n),\qquad S_1=\prod_p\widehat B_p,
  \qquad \xi=(\xi_p)_p .
\]
Thus $S_n$ allows unrelated residues at the different primes.
The ring $\mathcal C/J^n$ imposes the additional condition that
these residues come from one element of $B$.

\subsection{The Witt section of a Frobenius lift}\label{c:sub:wittsection}
We recall the elementary construction used here and in
Appendix~\ref{l:sec:graph}. Let $R$ be $p$-torsion-free and let
$\sigma:R\to R$ be a ring endomorphism lifting Frobenius
modulo $p$. There is a unique map $\lambda_\sigma:R\to W_p(R)$
with ghosts $(\sigma^j(f))_{j\ge0}$ on $f$. Indeed set $x_0=f$
and solve successively
\[
 p^j x_j=\sigma^j(f)-
           \sum_{i=0}^{j-1}p^i x_i^{p^{j-i}} .
\]
Applying $\sigma$ to the previous ghost identity expresses the
right side as the sum of
$p^i(\sigma(x_i)^{p^{j-1-i}}-x_i^{p^{j-i}})$ over $i<j$.
Each term belongs to $p^jR$, since a congruence modulo $p^a$,
$a\ge1$, gains a power of $p$ on raising to the $p$th power.
The typical ghosts are injective here. They show that
$\lambda_\sigma$ is a ring homomorphism, splits restriction to
the first coordinate and satisfies
$F\lambda_\sigma=\lambda_\sigma\sigma$. The construction is
functorial in maps commuting with the lifts.

\subsection{The atlas at every order}
\begin{theorem}\label{c:th:atlas}
There are compatible affine fpqc atlases
\[
                q_n:\Sp S_n\longrightarrow\mathcal T_n
\]
for which $\Sp S_j$ is the pullback of $\mathcal T_j$ when
$j\leq n$. On $\Sp S_1$ one has
\[
 q_1^*\mathcal L^{\otimes j}
      \simeq \xi^j S_{j+1}
      \simeq \prod_p M_{p,j}=M_j\qquad(j\geq1).
\]
The cyclotomic Galois action gives arrows of these atlases.
On the untruncated chart $\Sp\cA_p$ the map to $\mathcal X$
intertwines $\ph$ with $F_p$.
\end{theorem}

\begin{proof}
\emph{The Witt point.}
Apply the preceding construction to the $p$-torsion-free ring
$\cA_p$ and $\sigma=\ph$. Write $\lambda_p$ for the resulting
section with ghosts $(\ph^i(a))_{i\geq0}$ on $a$. We obtain the
Cartier--Witt point of a prism as in \cite[Construction 3.2.4]{BL}.
In the factor $\cA_p/(\xi_p^n)$ of $S_n$ use \eqref{c:eq:bigdec}
to take the point
\[
 d_{p,n}=
 \big(\lambda_p(\xi_p)\bmod \xi_p^n,\ 1,\ 1,\ldots\big)
              \in\W\big(\cA_p/(\xi_p^n)\big).
\]
Reduction here is coordinate by coordinate. Write
$\lambda_p(\xi_p)=[\xi_p]+V(v_p)$. The first coordinate of
$v_p$ is $\delta(\xi_p)$, a unit since $\xi_p$ is distinguished.
In the cyclotomic formula this can also be seen by putting
$Y=T^{1/p}$ and evaluating the integral polynomial
\[
      \frac{\Phi_p(Y^p)-\Phi_p(Y)^p}{p}
\]
at $Y=1$. The value is $1-p^{p-1}$, and $Y-1$ belongs to the
radical of $(p,\xi_p)$ since $\Phi_p(Y)\equiv(Y-1)^{p-1}$
modulo $p$. This radical lies in the Jacobson radical by
completeness. Every ghost of $v_p$ is a power of its first
coordinate modulo $p$, hence a unit. Thus $d_{p,n}$ is in $D_n$
even on the ordinary quotient ring, before restricting to
$p$-nilpotent points. Since Witt coordinates commute with products,
these points define $d^{(n)}\in D_n(S_n)$ with $t(d^{(n)})=\xi$.
The construction is compatible with reduction in $n$ and yields
$q_n$. The equation $t^j=0$ pulls back to $\xi^j=0$, giving
the asserted Cartesian squares.

\emph{Faithful flatness.}
After base change by $D_n\to\mathcal T_n$ the morphism $q_n$
is the affine map
\[
       \Sp S_n\times U\longrightarrow D_n,\qquad
                  (x,g)\longmapsto d^{(n)}(x)*g.
\]
At $n=1$ this is the orbit map over $S_1$ followed by projection.
The former is faithfully flat by the proof of
Theorem~\ref{c:th:big}. For the latter, $S_1$ is torsion-free
and $S_1/pS_1=\widehat B_p/p=B/pB\ne0$ for every $p$, so
$S_1$ is faithfully flat over $\Z$.

For $n>1$ let $A=\OO(D_n)$ and $E=S_n\otimes_\Z\OO(U)$.
The parameter $t$ maps to $w_1(g)\xi$. For $1\leq j<n$ the
annihilator of $t^j$ in $A$ is $t^{n-j}A$. The same identity
holds in $E$ because each $\xi_p$ is regular in $\cA_p$,
a product of these principal quotients is the quotient by the
product generator, and $\OO(U)$ is flat over $\Z$. Hence the
periodic free resolution of $A/tA$ with maps alternating
$t$ and $t^{n-1}$ stays exact in positive degrees after tensoring
with $E$. Thus $E\otimes_A^{\mathbf L} A/tA=E/tE$ is flat
over $A/tA$ by the case $n=1$. Derived base change gives
vanishing of positive Tor against every $A$-module killed
by $t$. Filtering any module by powers of $t$ proves flatness.
Surjectivity follows on the underlying spaces from $n=1$.
Affineness and faithful flatness descend from the displayed
base change. Pulling back the successive ideal quotients now
gives the claimed powers of the conormal, using
$(\xi_p)/(\xi_p^2)\simeq\widehat{\mathfrak D}_p$.

\emph{Galois arrows and Frobenius.}
For $u\in G$ write $\sigma_u(\xi_p)=b_{p,u}\xi_p$ with
$b_{p,u}\in\cA_p^\times$. The unit exists because the lift
preserves the principal kernel of specialization. Since the lift
commutes with $\ph$, the Witt section gives
\[
    \sigma_u(d_{p,n})=d_{p,n}*g_{p,u,n},\qquad
    g_{p,u,n}=
       \big(\lambda_p(b_{p,u})\bmod\xi_p^n,1,1,\ldots\big).
\]
The identity $b_{p,uv}=b_{p,u}\sigma_u(b_{p,v})$ gives the
cocycle for the assembled arrows. The pullback multiplier on
the local conormal generator is the residue of $b_{p,u}$.
In fractional coordinates the action on $M_{p,j}$ is
$x\mapsto u_p^j\sigma_u(x)$. Indeed $T-1=(T^{1/p}-1)\xi_p$
has fractional coordinate $1$, and its conormal class is
multiplied by $u_p$ under $T\mapsto T^{u_p}$. Cancelling
$\sigma_u(\zeta_p-1)$ determines the multiplier on the
generator of fractional coordinate $(\zeta_p-1)^{-1}$.

Finally take $(\lambda_p(\xi_p),1,1,\ldots)$ over $\cA_p$
itself as a point of $\W$. Frobenius $F_p$ acts by $p$-typical
Frobenius in each component, hence takes this point to its
$\ph$-pullback by the ghost formula for $\lambda_p$. This gives
the stated compatibility in $\mathcal X$. In general $\ph$ moves
the ideal $(\xi_p)$, so this argument does not give a Frobenius
endomorphism on a fixed truncation.
\end{proof}

\smallhead{The descent relation}
On an affine test ring $R$ an arrow of
$\Sp S_n\times_{\mathcal T_n}\Sp S_n$ consists of two maps
$x,y:S_n\to R$ and a unit $g\in U(R)$ satisfying
$y(d^{(n)})=x(d^{(n)})*g$. The preceding Galois formulas give such
arrows element by element. They exhaust neither the tests nor
the stabilizers. For example, at a geometric point of
$\Sp S_1$ in characteristic zero the stabilizer in this relation
is $\mathbb G_m$, whereas a Galois element fixing that point
fixes all the roots of unity and is the identity. Thus the
descent of $M_j$ to the line $\mathcal L^{\otimes j}$ uses a
specific larger relation.

\smallhead{Intersection degrees}
Pullback of Proposition~\ref{c:prop:biginter} by $q_1$ gives
$\Sp(B/pB)$ for $k=p^a$ and the empty scheme for all other
$k>1$. At finite cyclotomic level $B_m=\Z[\zeta_m]$, the
additive group $B_m/pB_m$ has order $p^{[\Q(\zeta_m):\Q]}$.
Dividing its logarithmic order by that degree gives $\log p$.
This recovers $\log b_k=\Lambda(k)$ with the normalized degree
on the chart, without assigning a cardinality to the stack.

\secmark{The first failure of splitting}{The first failure of splitting}\label{c:sec:split}

Write $\mathcal N_n=\Sp_{\cT}(\bigoplus_{j=0}^{n-1}\LL^{\otimes j})$
with products of degree $\ge n$ set to zero.
Locally at $p$ we use the presentation \eqref{c:eq:bigtyp}.
It will be useful to have the smaller atlas
\begin{equation}\label{c:eq:polyatlas}
  \Sp\Z_{(p)}[t]/(t^n)\longrightarrow\cT_{n,\Z_{(p)}},
              \qquad d(t)=[t]+V(1).
\end{equation}
It is fpqc. Modulo $t$ the orbit map is Witt Frobenius on
$W_p^\times$. The same periodic resolution as in the proof of
Theorem~\ref{c:th:atlas} applies, since the base change to the
primitive vector atlas takes the parameter to a unit times $t$.

\begin{theorem}\label{c:th:nosplit}
Over $\Z[1/(n-1)!]$ there is an isomorphism
$\cT_n\simeq\mathcal N_n$ inducing the identity on the zero
section and its conormal. For every prime $p<n$, even over
$\F_p$ there is no retraction of $\cT_n$ onto $\cT$.
\end{theorem}
The positive assertion on the $p$-formal fibre for $n\le p$
is the splitting in \cite[Proposition 3.17]{Liu}, attributed
there to A.~Petrov. We include the global formula and prove
sharpness without an assumption about compatibility with any
chosen line.

\begin{proof}
Over the stated localization define the big Witt vector $s(t)$
by
\[
   \prod_{i\ge1}(1-s_i(t)X^i)^{-1}
                  =\sum_{j=0}^{n-1} t^jX^j/j! .
\]
Its ghosts are $t,0,0,\ldots$, by logarithmic differentiation.
Hence $s(t)*g=s(tw_1(g))$. This identity holds on the universal
torsion-free truncated polynomial algebra tensored with $\OO(U)$,
thus also after arbitrary base change. The map
$d\mapsto(d-s(t),t)$ uses Witt subtraction and identifies $D_n$
equivariantly with $D_1$ times the truncated affine line.
Indeed for $1<k<n$ the new $c_k$ is $c_k(d)+t^k/b_k$,
and for $k\ge n$ it is unchanged. The equations follow on
the universal ring by cancellation, and the inverse adds $s(t)$.
Taking the quotient proves the first assertion.

For the converse it suffices to take $n=p+1$. Work over
\[
  R=\F_p[t,s,u]/(t^{p+1},s^p,tu,u^p-t^ps).
\]
At $d(t)$ consider the unit $g=1+x$ with $x=[u]+V([-s])$.
It is a unit since $u^{p+1}=0$. In characteristic $p$, Witt
Frobenius acts coordinatewise, whence
\[
 [t]*x=V([-t^ps]),\qquad V(1)*x=V(F(x))=V([u^p]).
\]
The two vectors sum to zero. Indeed $u^p=t^ps$ is square-zero,
so all nonlinear correction terms in Teichm\"uller addition
vanish, including at $2$. This gives an automorphism of $d(t)$.

The inertia of every object of $\cT$ over $R$ is canonically
$\ker(F:W_p^\times\to W_p^\times)$ by commutativity and
descent. A retraction would send $g$ to an element $g'$ of this
kernel reducing to $g$ modulo $t$. A change of identification
on the reduction does not matter because inertia is abelian.
The first Witt coordinate of $g'$ would be $1+u+ta$ for some
$a\in R$, and its $p$th power must be $1$. Thus
\[
                    t^p(s+a^p)=0 .
\]
The monomials $t^i s^j$ for $0\le i\le p,\ 0\le j<p$, together
with $u^k s^j$ for $1\le k<p,\ 0\le j<p$, form a basis.
Indeed the relations give a Gr\"obner basis for the lexicographic
order $u>t>s$, the overlap of $tu$ and $u^p$ reducing to
$t^{p+1}s=0$. Multiplication by $t^p$ therefore detects the
image in $R/(t,u)=\F_p[s]/s^p$, where $a^p$ is scalar.
This is the desired contradiction.
\end{proof}

\smallhead{Where the first-order class lives}
The retraction $\cT_2\to\cT$ exists integrally. Yet the induced
square-zero extension $S_2\to S_1$ of the cyclotomic atlas does
not split, since a splitting would preserve the prime idempotents
and split each $A_{p,2}\to\widehat B_p$. The apparent discrepancy
can already be seen in a Cartesian square of affines. Pull back
the primitive atlas $D_2\to\cT_2$ along $q_2$ and restrict to
$t=0$. One obtains the two horizontal immersions
\[
\begin{array}{ccc}
 \Sp S_1\times U &\longrightarrow&\Sp S_2\times U\\
 \downarrow &&\downarrow\\
 D_1&\longrightarrow&D_2 .
\end{array}
\]
The bottom immersion is split. A splitting on top, evaluated at
$1\in U$, would split $S_2\to S_1$. With the chosen retraction
the upper extension is an extension over $D_1$. Thus its
cotangent class measures the deformation of the chart over
$D_1$. It cannot establish a nonsplit first-order deformation
of the base itself.

\secmark{Which Galois classes descend?}{Which classes descend?}\label{c:sec:fullcoh}

Use the full relation of Theorem~\ref{c:th:atlas}. Cohomology
of a quasi-coherent module here is computed on the affine
fpqc nerve. For $\cT=\bH$ it is equally the cobar complex
of the flat affine group $\HH$. Write $\LL^j=\LL^{\otimes j}$,
with the dual convention for negative powers.

\begin{theorem}\label{c:th:fullcoh}
For $j\ne0$ the only possibly nonzero group is
\[
             H^1(\cT,\LL^j)=\Z/|j|\Z .
\]
In weight zero the groups in degrees $0,1,2$ are
$\Z,0,\Q/\Z$, respectively, and the higher groups vanish.
For $j>0$, restriction to the Galois arrows is an injection
\begin{equation}\label{c:eq:fullimage}
 H^1(\cT,\LL^j)\lhook\joinrel\longrightarrow
 H^1_{\cts}(G,M_j),\qquad
 \im=\prod_p p^{r_p}H^1_{\cts}(G,M_{p,j}),
\quad
 r_p=\begin{cases}1&p>2,\\2&p=2.\end{cases}
\end{equation}
In particular no nonzero class of weight one descends along
the full relation.
\end{theorem}

\begin{proof}
Put $x=z-1$ and $D=\OO(\HH)$.
For a torsion abelian group $A$, $D\otimes A$ is a direct
sum of copies of $A$ with basis symbols $x^{[i]}=x^i/i!$.
Indeed before inverting $1+x$ this follows from divided power
multiplication. On tensoring with $A$, multiplication by $x$ is
locally nilpotent by factorial divisibility, so the localization
does nothing. The invariant derivation $\delta=z\partial_z$ gives
an exact sequence of translation representations
\[
       0\longrightarrow A\longrightarrow D\otimes A
          \xrightarrow{\delta}D\otimes A\longrightarrow0 .
\]
Here $\partial_z$ shifts the divided powers down by one and $z$
is invertible. Translation invariance follows from the
multiplicative group law, verified on the integral coordinate
ring in its rationalization.

Twist the sequence by $z^j$. The regular terms are coinduced
even after twisting, by multiplication by a character. They
are acyclic for invariants, as the cobar complex on a coinduced
module contracts in positive degrees by the counit.
On their invariant copies of $A$ the differential is
multiplication by $j$ up to sign. Thus
\begin{equation}\label{c:eq:torsioncoh}
 \RG(\cT,\LL^j\otimes A)\simeq[A\xrightarrow{j} A]
                      \quad\text{in degrees }0,1 .
\end{equation}
For $A=\Z/p^s$, taking derived limits gives the familiar
$p$-complete Sen calculation \cite[Proposition 3.5.11]{BL}.
Over $\Q$ the group is $\Gm$ and invariants are exact by the
weight decomposition. Apply the coefficient sequence for
$\Z\subset\Q$ using \eqref{c:eq:torsioncoh} for $\Q/\Z$.
For $j\ne0$ multiplication by $j$ on $\Q/\Z$ is onto with
kernel generated by $1/j$. For $j=0$ the map on degree zero
is $\Q\to\Q/\Z$. This proves all of the integral assertions.

In the frame supplied by the neutral object the cocycle
\begin{equation}\label{c:eq:generator}
                       (z^j-1)/j
\end{equation}
represents a generator, by taking the boundary of $1/j$.
It is integral since in the divided power basis the nonconstant
coefficients of $z^j$ are divisible by $j$ for $j>0$, and one
can multiply by $z^j$ for $j<0$ to reduce to positive powers.

Take $j>0$, $e=v_p(j)>0$. On $D_1$ the section
\begin{equation}\label{c:eq:spj}
             s_{p,j}=c_p(d)^{-j/p}\,t^j\bmod p^e
\end{equation}
of $\LL^j/p^e$ descends. Here $t^j$ is a conormal frame.
Its transition multiplier is
$(w_1(g)^p/w_p(g))^{j/p}\equiv1\bmod p^e$, since
$w_p(g)\equiv w_1(g)^p\bmod p$, by binomial expansion.
It is a basis, so its additive order is $p^e$ by flatness of
the atlas. The Bockstein for multiplication by $p^e$ is injective
since $H^0(\cT,\LL^j)=0$. This gives the whole $p$-primary
subgroup.

On the cyclotomic $p$-chart $c_p(d)=1$ on the reduction,
since $\ph(\xi_p)=\Phi_p(T)\equiv p\bmod\xi_p$ and
$\widehat B_p$ is $p$-torsion free. Thus \eqref{c:eq:spj}
pulls back to $[\xi_p]^j$ modulo $p^e$. All other components
vanish modulo $p^e$. The restricted boundary cocycle is
\begin{equation}\label{c:eq:restricted}
   u\longmapsto
     \frac{(u_p\pi_p/\sigma_u(\pi_p))^j-1}{p^e}\,[\xi_p]^j,
                     \qquad\pi_p=\zeta_p-1 .
\end{equation}
This is continuous and its order in cohomology is exactly
$p^e$, by \eqref{c:eq:noinv} and the Galois Bockstein.
These generators also justify the comparison with continuous
cohomology. Restricting a descent cocycle gives an abstract
group class. The displayed representatives are continuous,
and continuous degree-one cohomology injects into abstract
degree-one cohomology since the coboundaries are the same.

The class has only a bottom component in the calculation of
Theorem~\ref{c:th:derived}, as $\pi_p^{-j}$ already belongs
to that lattice. For $p=2$ the integer $j$ is even, so
$\pi_2^{-j}=\pm\beta_2^j$ in the trivial summand.
The cyclic group of order $p^{r_p+e}$ has a unique subgroup
of order $p^e$, and all the remaining summands are killed
by $p$. For $e=0$ multiplication by $p^{r_p}$ kills the
entire group. This proves \eqref{c:eq:fullimage}.
\end{proof}

\smallhead{A geometric representative}
Write $\iota:\cT\to\mathcal X$ as before.
Over $\Z/p^2$ the map $F_p\iota$ factors through $\cT_2$,
since the parameter becomes $p c_p(d)$ and the required
invertibilities hold modulo $p$ by Proposition~\ref{c:prop:biginter}.
On reduction modulo $p$ the map pulls the conormal back to
$\LL^p$, by $w_p(g)\equiv w_1(g)^p$. The induced map
\[
             \LL^p\big|_{\cT_{\F_p}}
                \longrightarrow (p)/(p^2),\qquad
                  t^p\longmapsto p c_p(d)
\]
is an isomorphism. The preimage of $p$ is $s_{p,p}$.
Its Bockstein is thus an integral obstruction attached to a
translated divisor. At every $j>1$ we also have the numerical
identity
\[
  \sum_{d\mid j}\mu(j/d)\log |H^1(\cT,\LL^d)|
        =\sum_{d\mid j}\mu(j/d)\log d
        =\Lambda(j)=\log b_j ,
\]
where $\mu$ is the M\"obius function. The two computations use,
respectively, cohomology of the band and intersection of the
power translates.

\secmark{The obstruction at order \texorpdfstring{$p+1$}{p+1}}{The obstruction at order \texorpdfstring{$p+1$}{p+1}}\label{c:sec:obstruction}

We compute the obstruction suggested in \cite[Remark 3.18]{Liu}.
To specify the extension class precisely, we ask to extend
the projection of the split $p$th neighbourhood to $\cT$,
keeping its map to $B\Gm$ fixed. The line defining this last
map extends canonically by the character $w_1$.
This formulation removes the part of the thickening that
comes just from increasing the truncation of the parameter.

Work over $\Z_{(p)}$ throughout the section.
Write $P^\times_W=W_p^\times$, $a:P^\times_W\to\Gm$
for the first Witt coordinate and
$\HH=\ker(F:P^\times_W\to P^\times_W)$.
Using $V(1)$ as object of $\cT=\bH$, the projection is
\[
  r_p:\cT_p\longrightarrow\cT,\qquad
                  [t]+V(v)\longmapsto V(v).
\]
In fact $t^p=0$, so $v$ transforms by $F(g)$.
The subscripts on $\cT_p$ and $\cT_{p+1}$ denote the
truncation, with the ground ring understood.

\begin{theorem}\label{c:th:obstruction}
With the above convention the obstruction to extending $r_p$
over $B\Gm$ across $\cT_p\hookrightarrow\cT_{p+1}$ is represented
in the Witt coordinates by
\begin{equation}\label{c:eq:obstruction}
 \bigg[\bigg(\frac{1-z^p}{p},0,0,\ldots\bigg)\bigg]\ \in\
     \prod_{i\ge0} H^1(\cT,\LL^p)\simeq\prod_{i\ge0}\F_p .
\end{equation}
This representative is nonzero and remains nonzero on the
$p$-formal fibre. The first coordinate is, up to sign, the
boundary of the Frobenius trivialization in \eqref{c:eq:spj}.
\end{theorem}

\begin{proof}
A map to $\bH$ amounts to a $P^\times_W$-torsor $Q$ and
a trivialization of $F_*Q$. This follows from faithful flatness
of $F$, by reduction of structure group to its kernel.
On $\cT_p$ take the orientation torsor of \eqref{c:eq:bigtyp},
with trivialization given in the orientation by $v$.
The torsor itself already extends to $\cT_{p+1}$.
We first use this extension.

Write $g=[a]+V(b)$ with $a=a(g)$. If $d'=d*g$ in the
primitive atlas, then Witt multiplication gives
\[
         t'=ta,\qquad v'=F(g)*v+[t^p]*b .
\]
Thus the trial value $v$ of the trivialization on the larger
atlas has discrepancy $v'/(F(g)*v)$, with Witt division.
This is a multiplicative cocycle congruent to $1$ modulo
the square-zero ideal $N=(t^p)$. In any such ideal, the kernel
on Witt units identifies via subtraction of $1$ with
$\prod_{i\ge0}N$ additively. All nonlinear terms vanish.
Multiplication on the latter by a Witt scalar is diagonal
by its ghosts, as follows by linearizing the Witt polynomials.
In particular $[t^p]*b$ has just one nonzero possible coordinate,
$t^p b_0$, because its $i$th entry is $t^{p^{i+1}}b_i$.

After taking the coefficient of $t^p$ we can restrict to the
nerve of $V(1)$ in $\cT$. Here $v=1$, $g=h\in\HH$, and
$F(h)=1$. Consequently the first coefficient is $h_1$, the
second Witt coordinate of $h$. In $\OO(\HH)$ one has
$z^p+p h_1=1$. This gives exactly \eqref{c:eq:obstruction}.
By \eqref{c:eq:generator} the first coordinate generates the
cyclic group, and by \eqref{c:eq:torsioncoh} reduction modulo $p$
does not annihilate it. Indeed $H^2(\cT,\LL^p)=0$ and reduction
on $H^1$ is the quotient by $p$. At $V(1)$ the section
$s_{p,p}$ is $1$ in the conormal frame modulo $p$, proving
the last assertion.

For completeness consider all choices of extension. Changing
the trial trivialization adds a coboundary. Changing the
lift of $Q$ with fixed first line gives a class in
$\prod_{i\ge1}H^1(\cT,\LL^p)$. To see this on the nerve,
trivialize the lifted torsor compatibly with its reduction and
the prescribed line on the affine charts. Existence of these
lifts on affines follows from infinitesimal lifting for
$P^\times_W\to\Gm$, a localized polynomial scheme over $\Gm$
with independent coordinates, and fpqc descent of the
additive kernels. Explicitly one may lift coordinates over an
affine faithfully flat trivializing cover, then kill the
differences of the lifts by exactness of the additive Amitsur
complex in each coordinate. On overlaps the remaining cocycle
is Witt addition in the square-zero kernel with coordinate
zero fixed. Each factor is the module $\LL^p$ on the reduced
level $t=0$. All the products here are taken on affine terms
of the nerve, where products of the resulting complexes of
abelian groups are exact. The effect on $F_*Q$ is the
linearization of $F$, given by $(b_i)\mapsto(p b_{i+1})_{i\ge0}$
in additive coordinates around $1$. Indeed the first-order
part of the $i$th ghost around additive zero is $p^i b_i$.
This change vanishes on the indicated $H^1$ groups. Thus the
displayed class is independent of every lift. A zero class
would allow correction of the trial trivialization on the
atlas and hence descent.
\end{proof}

\smallhead{Relative cotangent interpretation}
In the cotangent calculation on the affine nerve the preceding
group is
$\Ext^1_{\bH}(L_{\bH/B\Gm},\LL^p)$.
Indeed for $i:\cT\to\cT_p$ the square-zero ideal is
$i_*\LL^p$. By $r_p i=\mathrm{id}$, derived adjunction
identifies the extension group on $\cT_p$ with this group
on $\cT$. Here are the details of the model.
The relative co-Lie complex at the unit of $\HH\to\Gm$ is
\[
  \left[\bigoplus_{i\ge0}\Z_{(p)}\,d y_i
       \xrightarrow{\ d y_i\mapsto p\,d b_{i+1}\ }
        \bigoplus_{i\ge1}\Z_{(p)}\,d b_i\right]
\]
in degrees $-1,0$. It is the conormal calculation for
$F(g)=1$ in $P^\times_W$ relative to its first coordinate.
The equations are the flat pullback of the unit section,
so their complex is computed by the free conormal and the
relative differentials, also for infinitely many coordinates
by filtered colimits. The variables $b_i$ here are coordinates
of $g-1$ in Witt addition. For the classifying stacks this
complex shifts by $[-1]$ with trivial adjoint action. Indeed
apply transitivity to the two unit atlases, using that for a
flat group $D$ the pullback of $L_{\Sp\Z_{(p)}/BD}$ to the
unit is the co-Lie complex by flat base change on the
self-relation. Conjugation is trivial throughout.
Dualizing against $\LL^p$ gives, in each coordinate, the
cofiber of multiplication by $p$, hence the
complex $\RG(\cT,\LL^p/p)$ in degrees starting at zero.
Its degree one is $H^1(\cT,\LL^p)/p$. In this model the
obstruction is obtained by taking the differences of local
trivializations modulo the differential $dF$, just as in
the proof. The argument with torsors proves nonvanishing
independently of any cotangent formalism for general stacks.

\secmark{The Picard groups of the neighbourhoods}{Picard groups}\label{c:sec:pic}

Line bundles see more of the tower than individual powers of
the conormal. Denote by $\mathcal E_k$ the line on $\mathcal X$
with pullback multiplier $w_k(g)$, also writing $\mathcal E_k$
for its restrictions. It is $F_k^*\mathcal E_1$. Its natural
map to $\OO$ sends the local basis to $w_k(d)$. In particular
$\mathcal E_1|_{\cT}=\LL$. For $k>1$ there is a specified
trivialization on $\cT$ given by sending the basis to $c_k(d)$.
Put
\[
 P_n^{\rm rel}=\ker\big(\Pic(\cT_n)\to\Pic(\cT)\big).
\]
We use the formal tower just as an inverse system. Its Picard
group means isomorphism classes of compatible systems of lines.

\begin{theorem}\label{c:th:pic}
For $n\ge1$ the following statements hold.
\begin{enumerate}
\item $\Pic(\cT_n)=\Z[\mathcal E_1]\oplus P_n^{\rm rel}$,
where $P_n^{\rm rel}$ has order $(n-1)!$.
Its $p$-primary subgroup is generated by the classes of
$\mathcal E_{p^a}$ for $1\le a$ and $p^a<n$.
The lines of index having at least two prime divisors are trivial.
\item Fix $p$ and write $m=\lfloor(n-1)/p\rfloor$.
For integers $e_0,e_1,\ldots$ the relation
$\sum_i e_i[\mathcal E_{p^{i+1}}]=0$ at level $n$ holds if and
only if
\begin{equation}\label{c:eq:picpoly}
    A(X)=\prod_{i\ge0}(1+X^{p^i}/p)^{e_i}
            \pmod {X^{m+1}}
       \quad\text{belongs to }\Z_p[X]/X^{m+1}.
\end{equation}
Only finitely many factors matter. The test holds also with
$e_i\in\Z_p$ and binomial expansion.
\item On the entire tower the weight and these exponents induce
an isomorphism
\begin{equation}\label{c:eq:pictower}
  \Z\ \oplus\ \prod_p\prod_{a\ge1}\Z_p
                \xrightarrow{\ \sim\ }\lim_n\Pic(\cT_n).
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{The upper bound and the polynomial test}

The characters of $\HH$ are exactly $z^j$ for $j\in\Z$,
by restriction to the rational fibre and flatness.
Since $\Pic(\Z)=0$ this gives $\Pic(\cT)=\Z$, split at
every level by $\mathcal E_1$. The global functions on $\cT_n$
are $\Z$ by induction from $H^0(\cT,\LL^j)=0$ for $j>0$.
In particular its units are $\{\pm1\}$, all of which lift.
At consecutive levels the exact sequence of units gives
\begin{equation}\label{c:eq:picseq}
 0\longrightarrow H^1(\cT,\LL^j)
 \longrightarrow\Pic(\cT_{j+1})
 \longrightarrow\Pic(\cT_j)\longrightarrow0
                      \qquad(j\ge1),
\end{equation}
since $H^2(\cT,\LL^j)=0$.
Concretely, on the nerve $D_n\times U^\bullet$ reduction is
surjective on units and the successive kernel is the additive
complex for $\LL^j$. The atlas has trivial Picard group by
nilpotent invariance on affines and passage at level one to a
filtered colimit of polynomial localizations over $\Z$, each
factorial. Thus degree one of the units complex classifies all
lines. It follows that $|P_n^{\rm rel}|=(n-1)!$.

These calculations commute with localization at a prime in the
following sense. The relative Picard group after localization
at $p$ is the $p$-primary part of $P_n^{\rm rel}$ by induction
in \eqref{c:eq:picseq} and flat base change on the additive
complexes. For $k>1$ the function $w_k(d)/b_k$ gives a
trivialization when $b_k$ is invertible, since it is
$c_k(d)+t^k/b_k$. Also $c_k$ itself trivializes $\mathcal E_k$
at every level $n\le k$. This proves all asserted vanishings
and the primary support.

Any trivialization of a product of the $\mathcal E_{p^{i+1}}$
can be normalized on $\cT$ using a constant unit. Rationally
this determines it uniquely because over $\Q$ the only invariant
functions are constants. Thus it must be the product of the
trivializations $w_{p^{i+1}}(d)/p$ with the given exponents.
On the polynomial atlas \eqref{c:eq:polyatlas} these are
$1+t^{p^{i+1}}/p$. Hence a relation implies
\eqref{c:eq:picpoly}, by putting $X=t^p$.
This necessity holds for $p$-adic exponents by continuity,
since the group at each level is a finite $p$-group and
the polynomial coefficients are continuous functions of the
finitely many relevant exponents.

\subsection{A determinant with factorial index}

For $m>0$ define
\[
  D_A(X)=\log A(X)-p^{-1}\log A(X^p)\pmod {X^{m+1}} .
\]
If $A$ is integral then so is $D_A$. In fact reduction modulo
$p$ gives $A(X)^p/A(X^p)\in1+pX\Z_p[X]/X^{m+1}$, and the
coefficients $p^{h-1}/h$ are integral also for $p=2$.
This test is linear in the exponents. In row $j$,
$1\le j\le m$, and column $i\ge0$, its coefficient is zero
unless $p^i\mid j$. Writing $h=j/p^i$ when defined, the
coefficient is
\begin{equation}\label{c:eq:picmatrix}
  C_{ji}=\frac{(-1)^{h+1}p^{-h}
              -\ind_{p\mid h}(-1)^{h/p+1}p^{-h/p}}{h},
 \qquad v_p(C_{ji})=-h-v_p(h).
\end{equation}
The second summand is omitted if $p\nmid h$ and otherwise
has strictly larger valuation than the first.

Set $c_0=m$, $c_{i+1}=\lfloor(c_i-1)/p\rfloor$ while $c_i>0$.
Let $d$ be the first index with $c_d=0$. Choose rows
$j_i=p^i c_i$, $0\le i<d$, and columns $0,\ldots,d-1$.
Then $m=j_0>j_1>\cdots>j_{d-1}>0$.
In the determinant the diagonal is the unique term of least
valuation. Indeed for any nonzero permutation term the varying
part of its valuation is
$-\sum_i j_i p^{-\sigma(i)}$, with the rest equal to
$\sum_i(i-v_p(j_i))$. Strict rearrangement gives the claim.

Write $D(c)=\sum_{h\ge0}\lfloor c/p^h\rfloor$. For $c>0$,
\[
  D(c)-D\big(\lfloor(c-1)/p\rfloor\big)
   =c+\sum_{h\ge1}
       \big(\lfloor c/p^h\rfloor-\lfloor(c-1)/p^h\rfloor\big)
   =c+v_p(c).
\]
Thus the determinant has valuation
\[
      -\sum_{i<d}(c_i+v_p(c_i))=-D(m)=-v_p((n-1)!).
\]
If $C'$ is the selected square matrix,
$\Z_p^d\cap(C')^{-1}\Z_p^d$ has index at least $p^{D(m)}$
in $\Z_p^d$, by comparing volumes. Relations among the first
$d$ classes belong to that lattice. Consequently these classes
alone generate a subgroup of order at least $p^{D(m)}$.
This meets the upper bound from \eqref{c:eq:picseq}, so they
generate the entire primary part. On all columns the relation
lattice is contained in the set passing the polynomial test,
which is contained in the lattice defined by the logarithmic
test. The latter already has index at least $p^{D(m)}$
by restriction to the first $d$ columns. Equality of the
indices proves both converses. For $m=0$ the assertions
are immediate.

\subsection{The limit and the ambient stack}

At each finite level only finitely many prime powers contribute.
The product of the $\Z_p$ in \eqref{c:eq:pictower} maps
continuously onto every $P_n^{\rm rel}$ and hence onto their
limit by compactness. In a relation, at a fixed $p$ let $i$
be least with $e_i\ne0$. Taking $j=p^i h$ with $p\nmid h$
arbitrarily large, the logarithmic test in row $j$ has a single
contribution of valuation $v_p(e_i)-h$. This contradicts
integrality. Finally the transition maps on automorphisms of
lines are surjective since all automorphisms are constant signs.
Thus compatible systems up to isomorphism give exactly the
displayed limit. This proves Theorem~\ref{c:th:pic}.

\begin{corollary}\label{c:cor:pico}
The order of $\mathcal E_{p^a}$ for $a\ge1$ at level $n$ is
\[
 p^{\max\{h+v_p(h):1\le h\le\lfloor(n-1)/p^a\rfloor\}},
\]
with empty maximum zero. For $k=p^a$ the first nonzero class
of $\mathcal E_k$ at level $k+1$ has order $p$ and is represented
in $H^1(\cT,\LL^k)$ by $(z^k-1)/p$.
\end{corollary}
\begin{proof}
Use a single column of \eqref{c:eq:picmatrix} for the order.
For the cocycle take the local frame divided by $c_k(d)$.
Its pullback multiplier is
\[
  \frac{w_k(g)c_k(d)}{c_k(d*g)}
          =1-t^k\,\frac{c_k(g)}{c_k(d*g)} .
\]
On the $p$-local neutral object take $d=V(1)$ in the first
component and $g\in\HH$. Then $c_k(d*g)=1$ and
$c_k(g)=(1-z^k)/p$. This gives the asserted representative.
For $k=p$ it is the negative of the first component of
\eqref{c:eq:obstruction}, the inverse convention for a line
trivialization.
\end{proof}

\begin{proposition}\label{c:prop:algebraize}
The Picard group of $\mathcal X$ is
$\bigoplus_{k\ge1}\Z[\mathcal E_k]$. Its restriction to
\eqref{c:eq:pictower} has kernel the sum over indices having
at least two prime divisors and image
$\Z\oplus\bigoplus_{p,a\ge1}\Z$. Thus every finite-level line
extends to $\mathcal X$, while some compatible systems do not.
\end{proposition}
\begin{proof}
The affine atlas $\W$ has trivial Picard group. Units on
$\W\times U$ are independent of the variables of $\W$, by
polynomiality over a domain. A cocycle is therefore a character
of $U$. Over $\Q$ these are precisely finite Laurent monomials
in the ghost characters, all of which extend over $\Z$.
Flatness detects equality and a change of basis by a sign does
not affect the character. Apply Theorem~\ref{c:th:pic}.
\end{proof}

\secmark{The formal Picard group at a prime}{The formal Picard group}\label{c:sec:formal}

Let $\Sigma$ be Drinfeld's stack of prisms for $\Z_p$,
equivalently the Cartier--Witt stack on rings in which $p$
is nilpotent. Put $\Sigma_{n,s}=\cT_n\times\Sp(\Z/p^s)$
and let $\Sigma_n$ denote the corresponding $p$-formal
neighbourhood of order $n$. Thus $\Sigma_1$ is the Hodge--Tate
divisor $\Delta_0$. Write $\mathcal I_\Sigma=\OO_\Sigma(-\Delta_0)$,
and $F$ for the Witt Frobenius of $\Sigma$.

Drinfeld observes that $\Pic(\Sigma)$ is complete and separated
for the $(p,F^*)$-adic topology and asks whether the divisor
class $[\Delta_0]$ freely generates it over $\Z_p[[F^*]]$
\cite[Remark~4.8.3 and Question~4.8.4]{Dr}.
We use its negative $[\mathcal I_\Sigma]$ as generator and
compute the topology by restriction to the $\Sigma_{n,s}$.

\begin{theorem}\label{c:th:drinfeld}
There is a topological isomorphism
\begin{equation}\label{c:eq:drinfeld}
 \Phi\colon\Z_p[[X]]\xrightarrow{\ \sim\ }\Pic(\Sigma),\qquad
 \sum_{a\ge0} u_a X^a\longmapsto
           \sum_{a\ge0} u_a(F^*)^a[\mathcal I_\Sigma].
\end{equation}
Multiplication by $X$ corresponds to $F^*$.
Thus the Picard group is free of rank one over
$\Z_p[[F^*]]$ on the class of $\Delta_0$, equivalently on
its negative.
\end{theorem}

Put $A_s=\Z/p^s$, $U_{j,s}=H^0(\Sigma_{j,s},\OO^\times)$
and $P_{j,s}=\Pic(\Sigma_{j,s})$.

\smallhead{Lemma (passage to the formal Picard group)}
\emph{The groups $U_{j,s}$ are finite and the $P_{j,s}$ are
finite $p$-groups. Restriction gives}
\[
  \Pic(\Sigma_n)=\varprojlim_s P_{n,s},\qquad
  \Pic(\Sigma)=\varprojlim_{n,s}P_{n,s}.
\]
\emph{The weight identifies $\Pic(\Sigma_1)$ with $\Z_p$.
For $j\ge1$ there is an exact sequence}
\[
  0\longrightarrow\Z_p/j\Z_p
    \longrightarrow\Pic(\Sigma_{j+1})
    \longrightarrow\Pic(\Sigma_j)\longrightarrow0 .
\]

\begin{proof}
The neutralization at level one gives $U_{1,s}=A_s^\times$ and
$P_{1,s}=\Hom(\HH_{A_s},\Gm)$ since $A_s$ is local.
If $f=\sum b_i x^{[i]}$ is group-like with $b_0=1$, apply the
derivative at the identity on the second tensor factor of the
coproduct as in Section~\ref{c:sec:fullcoh}. This gives
$z\partial_z f=b_1 f$, whence
\[
                       b_{i+1}=(b_1-i)b_i .
\]
Thus $b_1$ determines $f$. Every $b_1\in A_s$ occurs as the
derivative of $z^b$ for an integer representative $b$.
The derivative takes products to sums, giving $P_{1,s}=A_s$
compatibly with reduction.

At fixed $s$ use the primitive vector atlas of
\eqref{c:eq:bigtyp}. The affine terms of its nerve have
trivial Picard group by reduction modulo the nilpotent ideal
$(p,t)$ to polynomial localizations, as in
Section~\ref{c:sec:pic}. Reduction from order $j+1$ to $j$
is surjective on each term of the \v Cech units complex.
Its kernel is the additive complex for $\LL^j\otimes A_s$
via $1+u\mapsto u$ on the square-zero ideal. Thus
\eqref{c:eq:torsioncoh} gives an exact sequence
\[
\begin{aligned}
 0\longrightarrow A_s[j]\longrightarrow U_{j+1,s}
    \longrightarrow U_{j,s}&\longrightarrow A_s/jA_s\\
   &\longrightarrow P_{j+1,s}\longrightarrow P_{j,s}
       \longrightarrow0 ,
\end{aligned}
\]
where $A_s[j]=\ker(j:A_s\to A_s)$. This proves both
finiteness assertions by induction.

Every object of $\Sigma$ on a $p$-nilpotent affine factors
through a finite level. Indeed its local equation $t$ is
nilpotent and changes by a unit on overlaps, so quasi-compactness
gives a common bound for its nilpotence order. Thus compatible
lines on the finite levels give a line on the union by descent.
On the cofinal diagonal $n=s$ one can choose representatives
and transition isomorphisms successively for any compatible
system of classes. The ambiguity in gluing these representatives
is measured by
\[
                \varprojlim\nolimits^1_n U_{n,n}=0 .
\]
Indeed, changing the transition isomorphisms multiplies them by
a sequence of units, modulo the changes of frame at each level.
This is the cokernel of $(u_n)\mapsto
(u_n\,\mathrm{res}(u_{n+1})^{-1})$ on $\prod_n U_{n,n}$.
It vanishes since the tower of finite groups satisfies the
Mittag--Leffler condition. The same argument applies for fixed
$n$ as $s$ varies. This proves both limit identifications,
and in particular gives $\Pic(\Sigma_1)=\Z_p$.

Finally take the limit over $s$ in the exact sequence at
fixed $j$. All terms and images are finite at each stage,
so this limit is exact. Put $e=v_p(j)$. For $s'\ge s+e$,
each element of $A_{s'}[j]$ is divisible by $p^{s'-e}$ and
therefore maps to zero in $A_s$. Hence
\[
 \varprojlim_s A_s[j]=0,\qquad
 \varprojlim_s A_s/jA_s=\Z_p/j\Z_p .
\]
By induction the limiting global units are the constants
$\Z_p^\times$, since they lift to every order and the kernel
on units has vanished. This yields the asserted exact sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:th:drinfeld}]
Equip the Picard groups of the lemma with their inverse limit
topologies. These compact abelian pro-$p$ groups have canonical
continuous $\Z_p$-actions. The formal weights thus range over
$\Z_p$, whereas characters of the ordinary flat group over
$\Z_p$ have integral weight, detected over $\Q_p$.

Under restriction from \eqref{c:eq:picseq} the map on kernels
is the natural $\Z/j\to\Z_p/j$. Indeed reduction in additive
cohomology is surjective by $H^2(\cT,\LL^j)=0$ and the
coefficient sequence. Induction therefore gives the canonical
identification
\begin{equation}\label{c:eq:pfkern}
   \Pic(\Sigma_n)=\Z_p[\mathcal I_\Sigma|_{\Sigma_n}]
                         \oplus P_n^{\rm rel}[p^\infty].
\end{equation}
The weight map is split by $p$-adic powers of the indicated
line, since its weight is one. Equivalently on the self-relation
of \eqref{c:eq:polyatlas} write $g=[a]+V(b)$. The equations are
\[
              t'=ta,\qquad 1=F(g)+[t^p]*b .
\]
They imply $1=a^p+(p+t^p)b_0$, so $a-1$ is nilpotent modulo
$(p^s,t^n)$. Consequently $a^{p^r}=1$ for large $r$ at fixed
$n,s$, and $a^u$ for $u\in\Z_p$ gives the weight lift directly.

\smallhead{Frobenius}
The parameter of $F(d)$ is $t^p+p v_0$ when $d=[t]+V(v)$.
Thus $F$ maps $\Sigma_{n,s}$ into
$\Sigma_{\lceil n/p\rceil+s,s}$, proving continuity of pullback
without requiring a map at the same fixed $n$.
Under \eqref{c:eq:bigtyp}, $\mathcal E_{p^a}$ restricts to
$(F^*)^a\mathcal I_\Sigma$, including $a=0$. Each such line
for $a>0$ is trivial on $\Sigma_n$ when $p^a\ge n$.
Thus the series defining $\Phi$ in \eqref{c:eq:drinfeld}
has only finitely many relevant coefficients at each order
and gives a continuous homomorphism for the product topology.
This topology is the $(p,X)$-adic topology, since membership
in $(p,X)^d$ means $u_a\in p^{d-a}\Z_p$ for $0\le a<d$.
On integral polynomials multiplication by $X$ intertwines
with $F^*$, and continuity extends this identity to all series.

By the finite generation assertion of Theorem~\ref{c:th:pic}
and \eqref{c:eq:pfkern}, $\Phi$ surjects after projection to
each $\Pic(\Sigma_n)$. Its image is therefore dense, and
compactness of the source makes it closed. For injectivity,
the weight first detects $u_0$. The remaining coefficients
are detected by the $p$-part of \eqref{c:eq:pictower}, since
\eqref{c:eq:pfkern} identifies the relative groups at every
order. A continuous bijection between these compact Hausdorff
groups is a homeomorphism. In particular the finite-level
topology agrees with the $(p,F^*)$-adic topology.
\end{proof}

Appendix~\ref{c:sec:dwork} gives a second proof of injectivity
by recovering the coefficients of $\Phi$ on the cyclotomic
chart. The argument for surjectivity above uses the orders of
the finite relative Picard groups.

\begin{corollary}\label{c:cor:twist}
There is a unique class on the global tower restricting at every
prime to the Breuil--Kisin twist $\OO_\Sigma\{1\}$.
In the coordinates of \eqref{c:eq:pictower} it is
\begin{equation}\label{c:eq:globaltwist}
          \mathcal E_1\otimes\bigotimes_p\bigotimes_{a\ge1}
                     \mathcal E_{p^a} .
\end{equation}
This class does not extend to $\mathcal X$.
\end{corollary}
\begin{proof}
By \cite[Remark 3.6.5]{BL} the local class $b$ satisfies
$(1-F^*)b=[\mathcal I_\Sigma]$, also the description of
\cite[Definition 4.9.4]{Dr}. In \eqref{c:eq:drinfeld} this is
$(1-X)^{-1}$. The coefficients are all one. At level $n$,
use the specified trivializations by $c_k$ for $k\ge n$
and $k>1$ in \eqref{c:eq:globaltwist}. The integral weight is
determined by its images in all $\Z_p$ and every remaining
coordinate is tested at its own prime. The last statement
follows from Proposition~\ref{c:prop:algebraize}.
\end{proof}

This is an assertion about isomorphism classes. Additional
choices of Frobenius isomorphisms or a metric are separate data.

\secmark{Full descent versus the logarithmic symbols}{Logarithmic symbols and descent}\label{c:sec:comparison}

The relative Picard groups have a faithful realization on the
completed cyclotomic chart. This also distinguishes the two
roles of a prime as a translated divisor and as a logarithmic
parameter.

\begin{theorem}\label{c:th:separate}
The Galois arrows induce injections
\begin{align*}
 P_n^{\rm rel}&\longrightarrow H^1_{\cts}(G,1+J/J^n),\\
 \lim_n P_n^{\rm rel}&\longrightarrow H^1_{\cts}(G,1+J).
\end{align*}
In the second group the image has zero intersection with the
subgroup \eqref{c:eq:primeproduct} generated by the continuous
powers of the $\kappa_p$. More precisely the two maps together
give an injection
\[
  \prod_p\left(\Z_p\oplus\prod_{a\ge1}\Z_p\right)
                      \lhook\joinrel\longrightarrow
                   H^1_{\cts}(G,1+J).
\]
Here the first coordinate at each $p$ denotes $\kappa_p$.
\end{theorem}

The separation in the limit has an instructive finite-level
counterpart. Write $P_n$ for the image of $P_n^{\rm rel}$ and
$\kappa_{p,n}$ for the class of $\kappa_p$ in
$H^1_{\cts}(G,1+J/J^n)$, supported at $p$.

\begin{addedprop}[The last Picard layer]\label{c:prop:finiteoverlap}
For $j=p^a$ with $a\ge1$ one has
\[
 \langle\kappa_{p,j+1}\rangle\cap P_{j+1}
   =\ker(P_{j+1}\to P_j)
   =\big\langle \kappa_{p,j+1}^{\,p^j}\big\rangle
   \simeq\Z/p^a\Z .
\]
Thus the entire new Picard layer is supplied by a power of
the logarithmic symbol. For instance, at $p=2$ and $j=4$ the
sixteenth power of the symbol generates a group of order four.
\end{addedprop}

\begin{proof}[Proof of Theorem~\ref{c:th:separate} and Proposition~\ref{c:prop:finiteoverlap}]
\smallhead{Faithfulness on the cyclotomic chart}
Choose the trivialization of a relative line on $\cT$ and
extend the resulting basis on $\Sp S_1$ to $\Sp S_n$, possible
over the nilpotent thickening of an affine. The cocycle on
Galois arrows has values in $1+\xi S_n=1+J/J^n$.
Changing the lift changes it by a coboundary and a change of
trivialization on $\cT$ is a constant sign. Continuity follows
by using the representatives below, which generate all classes
by Theorem~\ref{c:th:pic}. The same construction uses compatible
bases for a compatible system.

For $k=p^a>1$ use the normalized rational trivialization on
every component other than $p$, where it is integral. On the
$p$-component the frame divided by $c_k(d)$ has cocycle
$u(f_k)/f_k$, with
\begin{equation}\label{c:eq:localpotential}
 f_k=\frac{\ph^a(\xi_p)}{p\,c_k(d)}
       =1+\frac{\xi_p^k}{p\,c_k(d)},\qquad
 c_k(d)=\frac{\ph^a(\xi_p)-\xi_p^k}{p}\in\cA_p^\times .
\end{equation}
Use the untruncated Witt point of Theorem~\ref{c:th:atlas}.
The formula is taken in each rational jet. The cocycle itself
is integral by the transition formula of Corollary~\ref{c:cor:pico}
and belongs to $1+(\xi_p^k)$. The Galois action on each
coefficient is continuous by Section~\ref{c:sec:chart}.
These formulas work also for $p$-adic powers and infinite
products taken by increasing jet order.

The maps on successive kernels of \eqref{c:eq:picseq} are those
of \eqref{c:eq:fullimage}. Their images remain injective in
$H^1_{\cts}(G,1+J/J^{j+1})$, since $1+J/J^j$ has only the
identity fixed by $G$, by \eqref{c:eq:noinv} and filtration.
Induction gives finite-level injectivity and projection gives
injectivity on the limit.

\smallhead{The two orders at a prime power}
Fix $j=p^a$ as above. The kernel of $P_{j+1}\to P_j$ has
order $p^a$ by \eqref{c:eq:picseq} and
Theorem~\ref{c:th:fullcoh}. For $1\le i<j$, writing $i=j-d$
gives $v_p(i)=v_p(d)\le d-1$. Thus
$a_p(j-1)=j-1$ and $a_p(j)=j+a$ in \eqref{c:eq:primeorder}.
The logarithmic class has order $p^{j-1}$ at level $j$ and
$p^{j+a}$ at level $j+1$. Its $p^j$th power at the latter
level has precisely the order of the Picard kernel.

\smallhead{Identifying the generator}
Use $x=\xi_p/b$ and $w=p+x$ as in \eqref{c:eq:primegenerator}.
A rational primitive of $\kappa_{p,j+1}^{\,p^j}$ on the
$p$-chart is $(1+x/p)^{p^j}$ modulo $x^{j+1}$. For
$1\le i\le j$ one has
\[
   v_p\binom{p^j}{i}=j-v_p(i),
\]
since $\binom{p^j-1}{i-1}$ is a unit by its product formula.
All terms of degree less than $j$ are therefore integral.
Dividing out their sum, including the constant $1$, changes
the cocycle only by an integral coboundary. The resulting
primitive is $1+u x^j/p^a$ with $u\in\Z_p^\times$.
In the graded line $M_{p,j}$ its numerator is
$u\theta(b)^{-j}[\xi_p]^j$.

By Proposition~\ref{c:prop:cartierprime} and its proof,
$\theta\ph(b)=p^{p-1}\theta(b)^p-1$. As
$\ph(b)\equiv b^p\bmod p$, we have $\theta(b)^p\equiv-1\bmod p$.
Raising to $p^{a-1}$ gives
\[
         \theta(b)^j\equiv(-1)^{p^{a-1}}\pmod {p^a}
\]
by successive binomial expansion, also at $2$. Thus the
numerator modulo $p^a$ differs from $[\xi_p]^j$ by a scalar
unit. The coboundary of the primitive, in the square-zero
layer, is precisely the Bockstein of this numerator. By
\eqref{c:eq:spj} and \eqref{c:eq:restricted} it generates the
image of $H^1(\cT,\LL^j)$, as required.

If the intersection were larger, cyclicity would place
$\kappa_{p,j+1}^{\,p^{j-1}}$ in $P_{j+1}$. It restricts
trivially at level $j$ but has order $p^{a+1}$, exceeding
the order of the Picard kernel. This proves the proposition.

\smallhead{The completed tower}
Suppose the image of $(z_p)_p$ under \eqref{c:eq:primeproduct}
belongs to the completed Picard image. At a finite level $n$, project
$1+J/J^n$ onto the factor $1+\xi_p A_{p,n}$ and include
it back by setting every other component equal to $1$.
This $G$-equivariant projection preserves $P_n$ by the
representatives \eqref{c:eq:localpotential}. Applying it to
our equality gives $\kappa_{p,n}^{z_p}\in P_n$ for each $p$.
The projection is important here. For instance at level two
the Picard image is trivial, whereas $\kappa_{p,2}$ has order
$p$ for every prime $p$. At $n=p^a+1$ the proposition forces $z_p\in p^{p^a}\Z_p$.
Letting $a$ increase gives $z_p=0$ at every prime.
Injectivity on the limit and \eqref{c:eq:pictower} now prove
the theorem.
\end{proof}

\secmark{Comparing the two descent relations}{Comparing descent relations}\label{c:sec:two}

Fix a prime $p$. We compare the normalized quotient with the
Witt relation at the same finite precision. Write
\[
  \mathfrak U_{n,s}=[\Sp(A_{p,n}/p^s)/\underline G].
\]
This is the reduction modulo $p^s$ of $\mathfrak S_{n,p^s}$
in \eqref{c:eq:finchart}. The arrows of Theorem~\ref{c:th:atlas}
give compatible maps
\[
             q_{n,s}:\mathfrak U_{n,s}\longrightarrow\Sigma_{n,s}.
\]
Indeed each Witt coordinate of the arrow is locally constant
as a function of $G$ at this precision, and the cocycle
identity holds on each coordinate. On the initial level
$\mathfrak U_{1,s}=\cS_{p^s}$,
$q_{1,s}^*\LL=\Lambda_{p^s}$.
Corollary~\ref{c:cor:noalgebraicline} precludes a map
$\cS\to\cT$ inducing all these comparisons.

\subsection{The map on first-order differentials}

Over $A=\Z/p^s$, the relative cotangent complex of
$\mathfrak U_{1,s}$ on its affine nerve is
$\Lambda_{p^s}[1]$, by Tor-independent base change in \eqref{c:eq:cot}, since $B$
is flat over $\Z$.
The square-zero immersion into $\mathfrak U_{2,s}$ has
class the identity of this line. Indeed reduce the conormal
presentation or the explicit universal map of
Theorem~\ref{c:th:univ} modulo $p^s$. The exact sequence is
obtained by reducing $P/I^2\to B$, whose quotient is
$\Z$-flat. On the filtered presentation of the cotangent
complex the map on the kernel is reduction of the identity.
This verification on the affine chart suffices for a map
between the shifted lines.

In these terms the natural map
\begin{equation}\label{c:eq:zerodiff}
      q_{1,s}^* L_{\Sigma_{1,s}/A}
          \longrightarrow L_{\mathfrak U_{1,s}/A}
                   \simeq\Lambda_{p^s}[1]
\end{equation}
is zero in the derived category. In fact $q_{1,s}$ extends
to $\mathfrak U_{2,s}$ by $q_{2,s}$ followed by the splitting
of Theorem~\ref{c:th:nosplit}. Thus the map factors through
the restriction of $L_{\mathfrak U_{2,s}/A}$. The composite
with the class of the immersion vanishes by transitivity,
and that class is an isomorphism as just proved. Equivalently
one can calculate on the nerves after choosing orientations,
with the factorization coherent on the whole nerve by
the given map of stacks.
This distinguishes a comparison of conormal lines from a
comparison of the intrinsic cotangent complexes.

\subsection{Dependence on the prescribed line}

The next result illustrates two different lifting questions.
In the first we extend a map from the initial level. In the
second we also prescribe the entire line from the Witt chart.

\begin{theorem}\label{c:th:glift}
The map $q_{1,s}$ extends to maps
$\mathfrak U_{n,s}\to\Sigma_{1,s}$ compatible for all $n,s$
if no condition on the extended line is imposed.
If the line is required to be $q_{n,s}^*\mathcal E_1$, define
\[
             b(p)=\begin{cases}p+1&p>2,\\4&p=2.\end{cases}
\]
For $p\le n\le b(p)$ the map $r_p q_{p,s}$ extends to
$\mathfrak U_{n,s}$ compatibly in $n$ and $s$ with this
line. For $n>b(p)$ even a map
$\mathfrak U_{n,1}\to\Sigma_{1,1}$ with the prescribed
line is impossible.
\end{theorem}

\begin{proof}
\smallhead{Unconstrained extension}
In the chart at $n=1$, the point is exactly $V(1)$ in the
$p$-typical component. Indeed all ghosts of $v_p$ in the proof
of Theorem~\ref{c:th:atlas} specialize to $1$, and $\widehat B_p$
is torsion-free. Its $G$-arrows belong to $\HH(\widehat B_p)$
with first coordinate
$u_p\pi_p/\sigma_u(\pi_p)$.
Over a torsion-free ring such an arrow is determined by this
coordinate $z$, and a unit is allowed precisely when all
$(z-1)^i/i!$ belong to the ring.

At an odd prime the unit $b=\pi_p\beta_p$ of
\eqref{c:eq:tamebeta} is $1$ modulo $\pi_p$, so it defines
such an arrow by $v_p(i!)\le i/(p-1)$. The change of frame
by $b$ multiplies the first coordinate by $\sigma_u(b)/b$
and makes it $\langle u_p\rangle$. At $2$ the original
coordinate is $u_2$ since $\pi_2=-2$.
Both resulting characters have values in $1+p\Z_p$ and
therefore define $\HH(\Z_p)$-valued characters. They are
continuous in every divided power coordinate. Using the
same characters on the constant object $V(1)$ gives the
required extensions on every $\mathfrak U_{n,s}$, with the
stated identification at the initial level.

\smallhead{One extra step with the line fixed}
Pull the explicit orientation torsor and trial trivialization
of Theorem~\ref{c:th:obstruction} to the cyclotomic chart.
Its defect is a continuous cocycle with coefficients
$\prod_{i\ge0}M_{p,p}$, where the second index denotes
the weight. This follows directly by substituting the
Galois arrows in the Witt formula of that proof. A regular
coboundary restricts to a continuous coboundary on this chart.

We can see divisibility directly. Write $\partial$ for the
coboundary in fractional coordinates. In the chosen chart the
first component of the defect is the coboundary of $-\pi_p^{-p}/p$ in rational fractional
coordinates, by \eqref{c:eq:obstruction}, and all others vanish.
Set
\[
 c(u)=\frac{\langle u_p\rangle^p-1}{p^2}\,\beta_p^p .
\]
This is an integral continuous cocycle with $p c$ the
coboundary of $\beta_p^p/p$. Also
$(\pi_p\beta_p)^p\equiv1\bmod p$, by
$\pi_p\beta_p\equiv1\bmod\pi_p$ for odd $p$ and direct
calculation for $p=2$. Thus
\[
 \partial(-\pi_p^{-p}/p)
  =-p c+\partial\big((\beta_p^p-\pi_p^{-p})/p\big),
     \qquad (\beta_p^p-\pi_p^{-p})/p\in M_{p,p}.
\]
In particular the pulled-back class is $-p[c]$.
Modify the orientation arrows by
$-c$ in coordinate one of the additive square-zero kernel,
leaving coordinate zero fixed. Frobenius on the kernel is the
shift times $p$. As the orientation factor occurs in the
denominator of the discrepancy, the new first defect is the
coboundary of the integral vector
$(\beta_p^p-\pi_p^{-p})/p$. Correct the trial trivialization by the corresponding zero-cochain.
This constructs the extension. All these operations reduce
modulo $p^s$, where continuous cochains in each coordinate
are locally constant and hence define actual descent data
for $\underline G$. They are compatible in $s$.

\smallhead{A finite bound with fixed line}
Every line induced via $\HH_{\F_p}\to\Gm$ has trivial
$p$th power, since $z^p=1$ over $\F_p$. Suppose that the
prescribed line has this property. Trivializing its $p$th power
on the chart yields a unit $v$ modulo $(p,\xi_p^n)$ such
that
\[
             \sigma_u(v)/v=(\sigma_u(\xi_p)/\xi_p)^p
                                   \pmod{p,\xi_p^n} .
\]
Here one can take the inverse of the coefficient of an
invariant frame. Hence $\xi_p^p/v$ is an invariant function
modulo $(p,\xi_p^{n+p})$, independent of the lift of $v$.
It suffices to rule out
the first excluded levels. Write
\[
 m=n+p=\begin{cases}2p+2&p>2,\\7&p=2,\end{cases}
           \qquad e=p-1 .
\]
Choose $b$ with $p^b\ge m$. Inverse Frobenius to the power $b$
in the perfect ring $E=\cA_p/p$ identifies
\[
   E/(\bar\xi_p^m)\simeq
   (B/pB)/\big((\zeta_{p^{b+1}}-1)^{em}\big),
\]
since $F^{-b}\bar\xi_p$ maps modulo $\bar\xi_p$ to
$(\zeta_{p^{b+1}}-1)^e$ and the new ideal contains
$(\bar\xi_p)$. Remove the prime-to-$p$ roots by the finite
\'etale torsor argument of Section~\ref{c:sec:derived}, valid
also after imposing the displayed equation. At some finite
level $b+1+l$ the proposed invariant is therefore a polynomial
$y$ with
\[
    x=\zeta_{p^{b+1+l}}-1,\qquad
    y\in\F_p[x]/x^{em p^l},\qquad \ord_x(y)=e p^{l+1}.
\]
Indeed the maps to higher levels are injective, given by
$x\mapsto x^p$, and the unit factor in $\xi_p^p/v$ does not
change its order.

Set $\gamma=1+cp$ with $c=1$ for odd $p$ and $c=2$ for $p=2$.
Lift $y$ to a series and write
\[
              y=\sum_{i=0}^{p-1}(1+x)^i f_i(t),
                            \qquad t=x^p .
\]
This is a basis over $\F_p[[t]]$ by triangularity. In the
$i$th component the defect under $\gamma$ is
$(1+t)^{ci}\gamma(f_i)-f_i$.
For $i>0$ and $f_i\ne0$ it has order exactly
$\ord_t(f_i)+c$. Indeed $\gamma(t)-t$ begins in degree
$p$ for odd $p$ and in degree $4$ at $2$. Thus
$\gamma(f_i)-f_i$ raises order by at least $p-1>1$ and
$3>2$, respectively, while $(1+t)^{ci}-1$ has order $c$.

For $l\ge1$ invariance implies
$\ord_t(f_i)\ge em p^{l-1}-c$ for $i>0$.
Thus those components have $x$-order strictly above
$e p^{l+1}$, since $e(m-p)p^l>pc$ in both cases.
Projection to $f_0(t)$ commutes with the full unit group,
which permutes the nonzero basis indices modulo $p$ with
unit multipliers in the coefficient ring. Since the modulus
is a power of $t$, this gives an invariant at level $l-1$
with the required leading order. Repeat until $l=0$.

For odd $p$, $em=2p^2-2$. Each component of the defect must
be divisible by $t^{\lfloor em/p\rfloor}=t^{2p-1}$.
Hence $\ord_t(f_i)\ge2p-2$ for $i>0$, forcing
$\ord_t(f_0)=p-1$. But $\gamma(t)=t+t^p+t^{p+1}$ gives
$\ord_t(\gamma(f_0)-f_0)=2p-2$, a contradiction.
For $p=2$ write $y=x^2+d x^3+\cdots\bmod x^7$.
Inversion $x\mapsto x/(1+x)$ forces $1+d=0$ in degree
four. Under $5$ the substitution is $x\mapsto x+x^4+x^5$,
and the degree-six coefficient of the defect is $d$,
again impossible.

\smallhead{The extra level at two}
We construct the extension over the $2$-torsion-free ring
$A_{2,4}$ and then reduce. Put $\xi=\xi_2$, $Z=-T^{1/2}=1-\xi$,
so $\sigma_u Z=Z^{u_2}$ by continuity from odd integers.
All powers of $Z$ below are binomial powers.
For $a=u_2$ set
\[
 b_u=\frac{1-Z^a}{1-Z},\qquad
 d_u=Z^{(a-1)/2},\qquad h_u=b_u/d_u .
\]
The quotient for $b_u$ is expanded before truncation and
equals $\sigma_u(\xi)/\xi$. Both $b_u$ and $d_u$ are
multiplicative semilinear cocycles. Their expansions start with
\[
 b_u=a-\frac{a(a-1)}2\xi+O(\xi^2),\qquad
 d_u=1-\frac{a-1}{2}\xi+O(\xi^2).
\]
Consequently $h_u-1\in(2,\xi^2)$. In $A_{2,4}$ this implies
$(h_u-1)^j\in2^{j-1} A_{2,4}$ for $j\ge1$ because
$\xi^4=0$. Since $v_2(j!)\le j-1$, each $h_u$ lifts
uniquely to $H_u\in\HH(A_{2,4})$ with first coordinate $h_u$.
It is a continuous cocycle, as each divided power coordinate
is continuous and the first coordinate detects equality over
this torsion-free ring.

Take orientation arrows $[d_u]*H_u$ and trivialization $[Z]$.
Their first coordinate is $b_u$ and
\[
        F([d_u]*H_u)=[d_u^2]=[\sigma_u(Z)/Z],
\]
so the trivialization has the required transition.
To check the restriction modulo $\xi^2$ write
$\lambda_2(\xi)=[\xi]+V(v)$ as in Theorem~\ref{c:th:atlas}.
The $i$th ghost of $v$ is
\[
  \frac{1+Z^{2^{i+1}}-\xi^{2^{i+1}}}{2}
               \equiv 1-2^i\xi\equiv Z^{2^i}\pmod{\xi^2}.
\]
Thus $v=[Z]$ modulo $\xi^2$ by ghost injectivity.
The new orientation arrows there have the old first coordinate
and the old Frobenius by this equality of trivializations,
so they coincide with the old arrows, again by ghost
injectivity. This proves the claimed compatibility with
$r_2 q_{2,s}$ upon reduction modulo every $2^s$.
For the compatible system at $2$ we take the order-three
lift to be the restriction of this order-four construction.
\end{proof}

In the original orientation the class remains nonzero by
\eqref{c:eq:fullimage}. On the Witt stack it generates
$H^1(\cT,\LL^p)=\Z/p$, so multiplication by $p$ on that group
has zero image. On the Galois relation the same class lies in
$pH^1_{\cts}(G,M_{p,p})$. Thus it vanishes in the quotient by
the changes of orientation. This explains why injectivity of
restriction in cohomology is compatible with the different
lifting ranges.

\subsection{The relative differential of the comparison}

There is a positive consequence of \eqref{c:eq:zerodiff}. The
relative complex of the comparison retains the cyclotomic
direction, with an explicit projection onto it. Write
$A=\Z/p^s$, $U_0=\mathfrak U_{1,s}$, $U_+=\mathfrak U_{2,s}$,
$S=\Sigma_{1,s}$ and $q=q_{1,s}$. We use the extension
$q_+:U_+\to S$ obtained by composing $q_{2,s}$ with the
first-order retraction. All complexes below are taken on
the affine nerves with their descent data.

\begin{proposition}\label{c:prop:relcomparison}
With this choice there is a splitting, compatible in $s$,
\begin{equation}\label{c:eq:relcomparison}
 L_{U_0/S}\simeq
  \Lambda_{p^s}[1]\oplus\OO_{U_0}
  \oplus\bigoplus_{i\ge0}
       [\OO_{U_0}\xrightarrow{p}\OO_{U_0}],
\end{equation}
where the brackets on the right are in degrees $-1,0$.
The projection to the first summand is the relative class
of $U_0\hookrightarrow U_+$. For a smooth family $f:Y\to U_0$,
evaluation of the Kodaira--Spencer map over $S$ on this
projection gives the same map
$\Omega^1_{Y/U_0}\to f^*\Lambda_{p^s}[2]$
as evaluation over $A$ on the cyclotomic extension.
\end{proposition}
\begin{proof}
The class $\rho:L_{U_0/S}\to\Lambda_{p^s}[1]$ is obtained
by mapping to $L_{U_0/U_+}$ and truncating to the shifted
conormal. Its composite with $L_{U_0/A}\to L_{U_0/S}$ is
the absolute class over $A$, which is the identity by the
calculation preceding \eqref{c:eq:zerodiff}. Thus the
transitivity triangle splits, with complementary term
$q^*L_{S/A}[1]$. To compute this term use the co-Lie
presentation in Section~\ref{c:sec:obstruction}, now allowing
the first coordinate to vary. The free differential $d b_0$
is added in degree zero and receives no linear term from
Frobenius. The other differentials are $d y_i\mapsto p\,d b_{i+1}$.
The adjoint action is trivial. The presentation commutes
with derived reduction since the group is flat and the
terms are free. This gives \eqref{c:eq:relcomparison}.
The class and the projection use compatible extensions and
conormal identifications. Finally transitivity for
$Y\to U_0\to S\to\Sp A$ identifies the relative
Kodaira--Spencer map with the one over $A$ followed by
$f^*L_{U_0/A}[1]\to f^*L_{U_0/S}[1]$. Apply $f^*\rho[1]$.
\end{proof}

This projection uses a lift of the comparison. It is not
a map from the cotangent complex of the Witt base to the
cyclotomic conormal. At the last level of
Theorem~\ref{c:th:glift} there is a concrete obstruction even
to preserving a trivialization forced by the prescribed line.

\subsection{Characters detecting the final obstruction}

Put $n=b(p)$ and write $E_j=q_{j,1}^*\mathcal E_1$.
The kernel of
$\OO_{\mathfrak U_{n+1,1}}\to\OO_{\mathfrak U_{n,1}}$
is $\Lambda_p^{\otimes n}$ on $\cS_p$. By
Theorem~\ref{c:th:glift}, $E_n^p$ is trivial, whereas the proof
of that theorem shows that $E_{n+1}^p$ is nontrivial.
Thus for every trivialization at order $n$ there is a nonzero
class in $H^1(\cS_p,\Lambda_p^{\otimes n})$ obstructing its
extension. Indeed the kernel on units identifies by subtraction
of one with the additive kernel. On the chart choose a unit
$v$ such that $\sigma_u(v)/v=b_u^p$ at level $n$, with
$b_u=\sigma_u(\xi_p)/\xi_p$, and lift it one level.
The cocycle in the conormal frame is
\[
 u\longmapsto
  \left(\frac{b_u^p v}{\sigma_u(v)}-1\right)/\xi_p^n
                                      \pmod{p,\xi_p}.
\]
Division here means taking the coefficient in the last
graded piece. A different lift of $v$ changes only the
coboundary.

\begin{corollary}\label{c:cor:lasttwo}
At $p=2$, for the trivialization given by $v=Z$ the class
in $H^1(\cS_2,\Lambda_2^{\otimes4})$ is represented by
\[
       u\longmapsto
        \left(\frac{u_2^2-1}{8}\bmod 2\right)[\xi_2]^4.
\]
It is the even quadratic character of conductor eight, in additive
notation, times the fourth conormal frame.
\end{corollary}
\begin{proof}
Here $b_u^2 Z/\sigma_u(Z)=h_u^2$. For a positive odd integer
$a=2k+1$, expand $h_u=\sum_{\ell=-k}^k Z^\ell$. Its linear
coefficient in $\xi$ is zero and its quadratic coefficient is
\[
        \sum_{\ell=-k}^k\binom{\ell}{2}
                        =a(a^2-1)/24 .
\]
By continuity this holds for $a=u_2\in\Z_2^\times$.
Squaring modulo two gives the stated coefficient of $\xi^4$.
It is zero on $a\equiv\pm1\bmod8$ and one on
$a\equiv\pm3\bmod8$. Nonvanishing in cohomology follows
from the failure of triviality one level higher, since a
coboundary would give a correcting unit.
\end{proof}

\begin{corollary}\label{c:cor:lastodd}
For odd $p$ there is an invariant frame $[t]$ of $\Lambda_p$
and a trivialization at $n=p+1$ for which
the class in $H^1(\cS_p,\Lambda_p^{\otimes(p+1)})$ is represented by
\[
  u\longmapsto
      -\left(\frac{\langle u_p\rangle-1}{p}\bmod p\right)
                                [t]^{p+1}.
\]
\end{corollary}
\begin{proof}
Compute in characteristic $p$. Set $x=T^{1/p}-1$, $e=p-1$,
so $\bar\xi_p=x^e$. The substitutions are
$\sigma_a x=(1+x)^a-1$ for $a=u_p\in\Z_p^\times$, by the
continuous action of Section~\ref{c:sec:chart}. Work with formal
series in $x$ and then substitute in the truncated chart.
Use the tame eigenparameter
\[
 X=\frac{1}{e}\sum_{\omega\in\mu_e(\Z_p)}
                    \bar\omega^{-1}\sigma_\omega x,\qquad t=X^e.
\]
It satisfies $X=x+O(x^2)$ and $\sigma_\omega X=\bar\omega X$.
Modulo $x^p$ the series $X$ is the truncated logarithm.
Indeed the coefficient of $x^j$ for $1\le j<p$ is the linear
coefficient of $\binom{a}{j}$ as a polynomial in $a$, by
the character sum. This is $(-1)^{j-1}/j$.

Take $\gamma=1+p$. Since $\sigma_\gamma x=x+(1+x)x^p$,
\[
 \sigma_\gamma X=X+X'(x)(1+x)x^p+O(x^{2p})
                 =X+X^p-X^{2p-1}+O(X^{2p}).
\]
Here $(1+x)X'(x)=1-x^{p-1}+O(x^p)$, including the zero
derivative of the term of degree $p$. Tame equivariance permits
only exponents congruent to $1$ modulo $e$. Consequently
\[
    \sigma_\gamma t=t(1-t+2t^2+O(t^3)).
\]
For $y=t^p+t^{2p-1}$ the terms of degree $2p$ cancel and
\[
 \sigma_\gamma y-y=-t^{2p+1}+O(t^{2p+2}).
\]
Indeed the first summand contributes $-t^{2p}$ up to the
indicated precision, and the second contributes
$t^{2p}-t^{2p+1}$.

Use the unit $v=\bar\xi_p^p/y$, cancelling the common leading
power before reduction. Then $b_u^p v/\sigma_u(v)=\sigma_u(y)/y$.
The ratio is one on tame units, and for $\gamma$ it equals
$1-t^{p+1}\bmod t^{p+2}$. The frame $[t]$ is invariant
because $\sigma_\gamma t\equiv t\bmod t^2$ and tame units
fix $t$. As $\gamma$ topologically generates $1+p\Z_p$,
continuity proves both the trivialization at level $p+1$
and the stated formula for its obstruction. In this formula
the frame matters, since $t/\bar\xi_p$ can be nonconstant
modulo $\bar\xi_p$.
\end{proof}

\secmark{Families on the Witt neighbourhoods}{Families on the Witt neighbourhoods}\label{c:sec:fullfamilies}

We now impose all the arrows of Theorem~\ref{c:th:atlas}.
For moduli with unramified diagonal the effect is particularly
strong over a flat base. The special fibres exhibit new
deformations with a computable last order of extension.

\subsection{Reduction to global functions}

For a ring $R$ write $\cT_{n,R}=\cT_n\times\Sp R$ and put
\[
  \operatorname{Fun}_n(R)=\Gamma(\cT_{n,R},\OO)
  =\operatorname{Eq}\bigl(\OO(D_{n,R})\rightrightarrows
                       \OO(D_{n,R}\times_R U_R)\bigr).
\]
In particular $\operatorname{Fun}_n$ commutes with flat base change in $R$,
by exactness of flat tensor product on this equalizer.
The augmentation $\operatorname{Fun}_n(R)\to\operatorname{Fun}_1(R)=R$ is split.
Write $J_n(R)$ for its kernel. The inclusion into the functions
on $D_{n,R}$ gives $J_n(R)^n=0$. We will show that
$J_n(R)^3=0$ independently of $n$ and $R$. In geometric terms,
the families considered next see at most second jets, even
on an arbitrarily high Witt neighbourhood.

\begin{theorem}\label{c:th:fullfamilies}
For every Deligne--Mumford stack $\cM$ over $R$ with affine
diagonal, pullback gives an equivalence
\[
       \cM(\operatorname{Fun}_n(R))\xrightarrow{\ \sim\ }\cM(\cT_{n,R}).
\]
On the right we take maps over $\Sp R$. If $R$ is flat over
$\Z$, then $\operatorname{Fun}_n(R)=R$ for all $n$.
\end{theorem}
\begin{proof}
We may use fpqc descent for $\cM$ by \cite[Tag 0GRH]{Stacks}.
By Theorem~\ref{c:th:big}, a map from $\cT_{1,R}$ is an object
$x\in\cM(R)$ with an action of $\mathcal H_R$.
Every geometric fibre of $\mathcal H$ is connected. In
characteristic zero this follows from $\mathcal H_{\Q}=\Gm$.
In characteristic $p$, its presentation as the kernel of Witt
Frobenius on $W_p^\times$ gives the equations $a^p=1$ and
$v_i^p=0$ for the remaining coordinates $v_i$. Since $\Aut_R(x)$
is unramified, the locus where the action map agrees with the
identity section is open. It contains every geometric point by
connectedness of the fibres, hence is the whole group. This proves
the assertion for $n=1$.

For every $n$ full faithfulness follows from affineness of the
isomorphism schemes and the universal property of global functions.
Let $y$ be an object on $\cT_{n,R}$ with reduction given by
$x\in\cM(R)$. After an affine \'etale covering of $\Sp R$, choose
a lift of $x$ to an affine chart of an \'etale atlas of $\cM$,
including a comparison isomorphism. The resulting section over
$\cT_{1,R}$ of the chart pulled back along $y$ extends uniquely
to $\cT_{n,R}$ by formal \'etaleness. This can be checked on
$D_{n,R}$ and on its relations. The map into the affine chart
then factors through $\Sp\operatorname{Fun}_n(R)$. Since $\operatorname{Fun}_n$ commutes
with the flat base changes used here, these local objects glue by
full faithfulness and \'etale descent.

Finally, over $\Q$ the scalar action in Theorem~\ref{c:th:big}
gives only constant invariants. Since $D_n$ is flat over $\Z$,
integral invariants inject into these, and restriction to $\cT$
shows that the constants are integral. Flat base change gives
the last assertion.
\end{proof}

This rigidity holds even at the levels where
Theorem~\ref{c:th:nosplit} excludes a retraction to $\cT$.
The target $\cT$ itself has ramified inertia. The vanishing
of positive weight sections in Theorem~\ref{c:th:fullcoh}
also predicts why a calculation over a residue field must
take account of torsion.

\subsection{The additive group and the relative Picard group}

The logarithmic polynomial of Section~\ref{c:sec:pic} also computes
the additive cohomology. This gives a description over rings
with torsion.

\begin{theorem}\label{c:th:addpic}
There are isomorphisms compatible with the restriction maps in
$n$,
\begin{equation}\label{c:eq:addpic}
       P_n^{\rm rel}\simeq H^1(\cT_n,\OO),\qquad
       \operatorname{Fun}_n(R)\simeq R\oplus
          \operatorname{Tor}^{\Z}_1(P_n^{\rm rel},R).
\end{equation}
The second is an isomorphism of $R$-modules, natural in $R$.
The second summand corresponds to the augmentation ideal.
\end{theorem}
\begin{proof}
The filtration of the additive complex on the affine nerve
$D_n\times U^\bullet$ has successive quotients the complexes of
$\LL^j$ on $\cT$. Since the constants lift and
$H^2(\cT,\LL^j)=0$ for $j>0$, Theorem~\ref{c:th:fullcoh} gives
\[
  0\longrightarrow\Z/j\Z\longrightarrow H^1(\cT_{j+1},\OO)
      \longrightarrow H^1(\cT_j,\OO)\longrightarrow0 .
\]
Thus $H^1(\cT_n,\OO)$ has order $(n-1)!$.

Localize at $p$ and use the atlas \eqref{c:eq:polyatlas}. Write
$q_l$ for the $p$-typical ghost of index $l$, with $q_0(u)=u_0$.
On an arrow $d(t')=d(t)*u$ set $X=t^p$ and $X'=(t')^p$.
Put $A_i(X)=1+X^{p^i}/p$ for $i\ge0$. Since
$q_{i+1}(d(t))=p+t^{p^{i+1}}$, the following are identities
over $\Q$,
\[
   \frac{A_i(X')}{A_i(X)}=q_{i+1}(u),\qquad
   \frac{A_i((X')^p)}{A_i(X^p)}=q_{i+2}(u).
\]
In particular the difference, in the order target minus source,
of the rational function $D_{A_i}(X)$ along the arrow is
\begin{equation}\label{c:eq:picaddlog}
    \frac1p\log\!\left(\frac{q_{i+1}(u)^p}{q_{i+2}(u)}\right).
\end{equation}
This is an integral additive cocycle. Indeed the quotient is
$1$ modulo $p$ by the ghost formulas and is $1$ modulo $t$
since $F(u)=1$ there. The arrow algebra and its reduction modulo
$t$ are flat over $\Z_{(p)}$ by \eqref{c:eq:polyatlas}. Hence
the quotient is $1+pb$ with $b\in(t)$. The logarithm divided
by $p$ is a finite sum with coefficients
$(-1)^{l+1}p^{l-1}/l$ for $l\ge1$, integral also at $p=2$.
The cocycle identity follows rationally and then integrally
by flatness of the nerve.

Assign to $\mathcal E_{p^{i+1}}$ the class of
\eqref{c:eq:picaddlog}. A linear combination with integer
coefficients $e_i$ is zero precisely when
$D_A(X)$ for $A=\prod_i A_i^{e_i}$ is integral on the chart.
Indeed an integral primitive differs from $D_A(X)$ by a rational
invariant, hence by a constant. Evaluation at $t=0$ shows this
constant is integral. Conversely, an integral $D_A$ is itself a
primitive. By the equality of the logarithmic and polynomial
tests in the proof of Theorem~\ref{c:th:pic}, these are exactly
the relations in the $p$-primary relative Picard group. This
gives an injection. The orders agree by the first paragraph
and Theorem~\ref{c:th:pic}, proving the first isomorphism after
combining the primary parts. The construction commutes with
truncation.

Finally the affine nerve complex over $\Z$ is termwise flat,
and tensor with $R$ computes the same complex after base change.
The universal coefficient sequence in degree zero gives the
second assertion of \eqref{c:eq:addpic}, split by restriction
to $\cT_{1,R}$.
\end{proof}

\subsection{The ring in characteristic \texorpdfstring{$p$}{p}}

Fix a prime $p$. Set $h_0=0$ and $h_e=p+p^2+\cdots+p^e$
for $e>0$. Over an $\F_p$-algebra $k$, use the chart
$x(t)=[t]+V(1)$ in the presentation \eqref{c:eq:bigtyp}.

\begin{theorem}\label{c:th:specialfunctions}
Restriction to $x(t)$ identifies $\operatorname{Fun}_n(k)$ with the
following subalgebra of $k[t]/(t^n)$,
\begin{equation}\label{c:eq:specialfunctions}
  \operatorname{Fun}_n(k)=
      k\ \oplus\!
      \bigoplus_{\substack{1\le d<n\\d+h_{v_p(d)}\ge n}} k\,t^d .
\end{equation}
The augmentation ideal has cube zero. In the inverse limit
over $n$ only the constants survive.
\end{theorem}
\begin{proof}
The chart $\Sp k[t]/(t^n)\to\cT_{n,k}$ is fpqc by base change
in \eqref{c:eq:polyatlas}. For $u=[a]+V(v)$ the vector
$x(t)*u=[t']+V(y')$ has coordinates
\[
                  t'=at,\qquad y'=F(u)+[t^p]*v .
\]
The self-relation of this chart therefore has a coordinate
ring $Q$ flat over $k[t]/(t^n)$, with equations
\begin{equation}\label{c:eq:specialrelation}
                t'=at,\qquad F(u)=1-[t^p]*v .
\end{equation}
In particular
\[
  Q/tQ=
  k[a^{\pm1},v_0,v_1,\ldots]/(a^p-1,v_0^p,v_1^p,\ldots).
\]
Multiplication by $t^j$ identifies $Q/tQ$ with
$t^jQ/t^{j+1}Q$ for $j<n$. A polynomial $f(t)$ descends
exactly when $f(at)=f(t)$ in $Q$.

The first two Witt coordinates in \eqref{c:eq:specialrelation}
give
\[
       a^p=1-t^pv_0,\qquad v_0^p=t^pv_0+O(t^{2p}).
\]
For the second identity the integral polynomial before reduction
modulo $p$ is
\[
   -t^{p^2}v_1+
      \frac{1-(t^pv_0)^p-(1-t^pv_0)^p}{p}.
\]
This includes $p=2$. Inductively, for $m\ge0$,
\[
               v_0^{p^m}=t^{h_m}v_0+O(t^{h_m+2}).
\]
In fact $ph_m+p=h_{m+1}$ and raising the error to the $p$th
power gives order at least $ph_m+2p\ge h_{m+1}+2$.
For $d=p^e b$ with $p\nmid b$ and $e>0$ it follows that
\[
          (at)^d-t^d=-b\,t^{d+h_e}v_0+O(t^{d+h_e+1}).
\]
The coefficient $-b v_0$ in $Q/tQ$ has zero annihilator in $k$.
For $e=0$ the leading coefficient is $a^d-1$ in degree $d$,
again with zero annihilator in $k$.

Finally the integers $d+h_{v_p(d)}$ are pairwise distinct.
If $e=v_p(d)>e'=v_p(d')$ and $d+h_e=d'+h_{e'}$, then
$d'=d+p^{e'+1}+\cdots+p^e$ is divisible by $p^{e'+1}$,
a contradiction. Thus the first nonzero terms cannot cancel,
proving \eqref{c:eq:specialfunctions}. Every occurring $d$ satisfies
$n\le d+h_{v_p(d)}<3d$, so all triple products in the
augmentation ideal vanish. Each positive degree disappears
after finitely many levels, proving the inverse limit assertion.
\end{proof}

\begin{example}\label{c:ex:fullfamily}
Let $k$ be a field of characteristic $p$ and take $a\in k$
with $a(a-1728)\ne0$. At level $n=p+1$ the first nonconstant
function $\epsilon=t^p$ gives the elliptic family
$E(a+\epsilon)$ of \eqref{c:eq:ellfamily} on $\cT_{p+1,k}$.
Its Kodaira--Spencer vector on $k[\epsilon]/(\epsilon^2)$
has $j$-coordinate $1$. In the primitive vector coordinates
$[t]+V(y)$ the function is $t^p/y_0$ for $p<n\le2p$.
Indeed multiplication by $[a']+V(v)$ changes the denominator
to $(a')^p y_0+t^p v_0$, so the ratio is unchanged modulo
$t^{2p}$. This gives an extension through $\cT_{2p,k}$.
No extension to $\cT_{2p+1,k}$ exists, even allowing higher
corrections, since its $j$-invariant would contradict
\eqref{c:eq:specialfunctions}. Thus a deformation visible in
characteristic $p$ has a precise last level on the full
neighbourhood. By Theorem~\ref{c:th:fullfamilies} it cannot come
from a family over the same neighbourhood over a flat lift of $k$
to characteristic zero.
\end{example}

\subsection{The elementary divisors}

The comparison also determines the finite groups without
computing a relation lattice. Fix $p$ and put
\[
 m=\lfloor(n-1)/p\rfloor,\qquad
 b=\#\{e\ge1:h_e<n\}.
\]

\begin{corollary}\label{c:cor:smithpic}
The common $p$-primary group in the first isomorphism of
\eqref{c:eq:addpic} is a sum of $b$ nontrivial cyclic groups
of orders $p^{\lambda_1},\ldots,p^{\lambda_b}$, in decreasing
order. For $1\le r\le b$ the exponents are determined by
\begin{equation}\label{c:eq:smithpic}
  \sum_{j=1}^r\lambda_j
    =\max\left\{ \sum_{i=0}^{r-1}(a_i+v_p(a_i))\
        \middle|\ 
        \begin{array}{c}
         a_i\in\Z_{>0},\quad p^i a_i\le m,\\
         p^i a_i\text{ pairwise distinct}
        \end{array}\right\}.
\end{equation}
\end{corollary}
\begin{proof}
To count the terms of positive degree in \eqref{c:eq:specialfunctions},
observe that the injection $d\mapsto d+h_{v_p(d)}$ on positive
integers misses
exactly $h_1,h_2,\ldots$. Indeed from a given positive integer
subtract successively $p,p^2,\ldots$ as long as the remainder
is positive and divisible by the next power to subtract.
After $e$ subtractions the remainder is either zero or has
valuation $e$. In the second case it is the preimage. On any
integer of the form $d+h_{v_p(d)}$ the procedure performs
exactly $v_p(d)$ subtractions and leaves $d$. Thus the number
of terms of positive degree in \eqref{c:eq:specialfunctions}
is $b$. By \eqref{c:eq:addpic} this is the dimension of
$P_n^{\rm rel}[p]$.

By the logarithmic test the group is the image modulo $\Z_p^m$
of the matrix $C$ in \eqref{c:eq:picmatrix} on integral columns,
retaining $p^i\le m$. Smith normal form over $\Z_p$ after
clearing denominators shows that for $r\le b$ the sum of the
first $r$ exponents is the negative of the least valuation
of a nonzero $r$-rowed minor of $C$.

Each minor admitting a nonzero permutation term has a unique
term of least valuation. Indeed row $j$ is eligible for column
$i$ precisely when $p^i\mid j$, and the negative of the entry
valuation is $jp^{-i}+v_p(j)-i$. Assign the largest selected
column to the smallest eligible selected row, remove them and
repeat. If a proposed optimum instead assigns row $k>j$ to
the largest column $i$ and $j$ to $i'<i$, swapping them is
allowed and improves the sum by
$(k-j)(p^{-i'}-p^{-i})>0$. This proves the assertion by induction,
so no cancellation changes the minimum. Finally lowering the
selected columns in order to $0,\ldots,r-1$ preserves eligibility
and can only increase the sum. Writing their respective rows as
$p^i a_i$ proves \eqref{c:eq:smithpic}.
\end{proof}

For example, at $p=2$ and $n=9$ we have $m=4$, $b=2$ and
the two maxima are $6$ and $7$. The primary group is
$\Z/64\Z\oplus\Z/2\Z$. The corresponding special fibre ring
is $\F_2\oplus\F_2t^4\oplus\F_2t^8$. In particular the
augmentation ideal in \eqref{c:eq:addpic} need not have square
zero.

\subsection*{Multiplication and the second jet}

The module calculation \eqref{c:eq:addpic} leaves the product
of torsion classes undetermined. To compute it we lift cyclic
generators through the logarithmic matrix. Throughout the local
calculation $C$ denotes the matrix in \eqref{c:eq:picmatrix}
with $1\le j\le m$ and $p^i\le m$.

\begin{addedthm}[Uniform bound on the augmentation ideal]\label{c:th:cube}
For any commutative ring $R$ and any $n\ge1$ one has
$J_n(R)^3=0$. This bound is sharp.

More precisely, over $\Z_{(p)}$ choose integer column vectors
$e_\alpha$ representing generators of the cyclic summands of
Corollary~\ref{c:cor:smithpic} in the generators
$[\mathcal E_{p^{i+1}}]$. Put
\[
   B_\alpha(X)=\sum_{j=1}^m
          \big(C(p^{\lambda_\alpha}e_\alpha)\big)_j X^j
             \in\Z_{(p)}[X].
\]
For any $\Z_{(p)}$-algebra $R$, restriction to $[t]+V(1)$ gives
\[
    \operatorname{Fun}_n(R)=
    R\oplus\bigoplus_{\alpha=1}^b
       R[p^{\lambda_\alpha}]\,B_\alpha(t^p)
       \ \subseteq\ R[t]/(t^n),
\]
with multiplication of truncated polynomials. Here $R[p^l]$
denotes the annihilator of $p^l$ in $R$.
\end{addedthm}

\begin{proof}
\smallhead{Representing the classes}
If $m=0$ the local assertion follows from \eqref{c:eq:addpic}.
Otherwise $p^{\lambda_\alpha}e_\alpha$ is a relation, so
the logarithmic test makes the coefficients of $B_\alpha$
$p$-integral. On the polynomial chart \eqref{c:eq:polyatlas}
the difference of $B_\alpha(t^p)$ along an arrow equals
$p^{\lambda_\alpha}$ times the integral additive cocycle
associated to $e_\alpha$ by \eqref{c:eq:picaddlog}.
Consequently, modulo $p^{\lambda_\alpha}$ the polynomial is a
global function of augmentation zero. Its Bockstein for
multiplication by $p^{\lambda_\alpha}$ is the chosen cyclic
generator of $H^1(\cT_n,\OO)_{(p)}$.

For clarity, over $\Z/p^l\Z$ the universal coefficient map
in \eqref{c:eq:addpic} is this Bockstein with target the
$p^l$-torsion in $H^1$. For any $y\in R[p^{\lambda_\alpha}]$,
apply naturality on the complex of the nerve to the
\emph{module} map $\Z/p^{\lambda_\alpha}\Z\to R$ taking
$1$ to $y$. In the cyclic resolution with differential
$p^{\lambda_\alpha}$ this sends the generator of the
corresponding $\Tor_1$ summand to $y$. Thus
$y B_\alpha(t^p)$ gives exactly that coordinate in
\eqref{c:eq:addpic}. This proves the claimed direct sum.
Restriction is a ring injection by faithful flatness of the
chart, so ordinary multiplication determines all products.

\smallhead{Divisibility of the relation vectors}
Recall the sequence $c_0=m$, $c_{i+1}=\lfloor(c_i-1)/p\rfloor$
for $c_i>0$ from Section~\ref{c:sec:pic}. Continue by zeros
from the first $c_d=0$. We claim that
\[
     z\in\Z_p^{\,\#\{i:p^i\le m\}},\quad Cz\in\Z_p^m
          \quad\Longrightarrow\quad v_p(z_i)\ge c_i
          \quad\text{for every }i .
\]
For $0\le k<d$ set $j_k=p^k c_k$, $u_k=v_p(c_k)$ and
form the matrix
\[
             D_{ki}=p^{u_k+c_i}C_{j_k,i}.
\]
Each entry is integral. Indeed, for a nonzero entry,
\[
       -v_p(C_{j_k,i})=p^{k-i}c_k+u_k+k-i
                      \le c_i+u_k .
\]
For $i<k$ this follows by iterating $c_l\ge p c_{l+1}+1$
up to $k$. For $i>k$ iterate $c_{l+1}\ge c_l/p-1$,
which remains true after the sequence reaches zero.
By the determinant calculation of Section~\ref{c:sec:pic}
the first $d$ columns of $D$ form an invertible matrix over
$\Z_p$, since the total exponent of the scaling is
$\sum_{k<d}(c_k+u_k)$. Now
\[
       D(p^{-c_i}z_i)_i=(p^{u_k}(Cz)_{j_k})_{k<d}
                       \in\Z_p^d .
\]
The columns $i\ge d$ already contribute integrally.
Inverting the initial square block proves the claim.

\smallhead{Three factors}
Consider $B_{\alpha_1}B_{\alpha_2}B_{\alpha_3}$ and put
$s=\min_r\lambda_{\alpha_r}$. We show that its coefficients
through degree $m$ are divisible by $p^s$. In the $r$th
factor choose a term of degree $P_r l_r$ from column $i_r$,
where $P_r=p^{i_r}$ and $l_r\ge1$. By the claim applied to
$z=p^{\lambda_{\alpha_r}}e_{\alpha_r}$ and
\eqref{c:eq:picmatrix}, this term has coefficient of valuation
at least
\[
                \max(s,c_{i_r})-l_r-v_p(l_r).
\]
We may order the factors so that $P_1\le P_2\le P_3$. For
a term surviving truncation we have $\sum_r P_r l_r\le m$.
Set $x=P_2/P_1=p^a$. The recurrence gives
$c_i\ge\lfloor m/p^i\rfloor-1$ by induction, since subtracting
two before division by $p$ lowers the integer quotient by at
most one. Hence
\begin{align*}
 c_{i_1}+c_{i_2}
 &\ge l_1+x l_2+x l_3+\lfloor l_1/x\rfloor+l_2+l_3-2\\
 &\ge \sum_{r=1}^3(l_r+v_p(l_r)).
\end{align*}
For the second inequality,
$v_p(l_1)\le\lfloor l_1/x\rfloor+a-1$ by separating
$v_p(l_1)<a$ from $x\mid l_1$ and using $v_p(h)\le h-1$
for $h\ge1$. Also $xh-v_p(h)\ge x$. The difference between
the two right sides is therefore at least $2x-a-1\ge0$.
Using $c_{i_1},c_{i_2}$ for the first two factors and $s$
for the third proves the divisibility. This argument takes
place in $\Q_p$ before the contributions to a coefficient
are added.

After substituting $X=t^p$ all higher terms vanish. The
product of the three scalars from $R[p^{\lambda_{\alpha_r}}]$
is killed by $p^s$, proving the local assertion. Flat base
change of the equalizer permits localization at every prime
of $\Z$, proving the bound for arbitrary $R$. The example
$p=2$, $n=9$ above proves sharpness.
\end{proof}

\begin{addedcorb}[Levels with a second jet]\label{c:cor:jetlevels}
Let $k$ be a nonzero $\F_p$-algebra. Then $J_n(k)^2\ne0$
exactly in the ranges
\[
                 2p^e<n\le 2p^e+h_{e-1},\qquad e\ge2.
\]
At such a level there is an isomorphism of augmented algebras
\[
       \operatorname{Fun}_n(k)
         \simeq k[\epsilon]/(\epsilon^3)
                 \times_k (k\ltimes k^{b-2}).
\]
At all other levels $\operatorname{Fun}_n(k)\simeq k\ltimes k^b$.
Here $k\ltimes M$ denotes the split algebra with square-zero
ideal $M$, and $b=\#\{i\ge1:h_i<n\}$.
\end{addedcorb}
\begin{proof}
Suppose two positive basis degrees $d\le d'$ of
\eqref{c:eq:specialfunctions} have $d+d'<n$. With
$e=v_p(d)$ we obtain
\[
               d\le d'<h_e<2p^e,
\]
forcing $d=p^e$. If $d'>d$ then $v_p(d')<e$, so
$n\le d'+h_{e-1}<d'+d$, a contradiction.
Thus the only possible product is the square of $t^{p^e}$,
and it occurs exactly when
$2p^e<n\le p^e+h_e=2p^e+h_{e-1}$. These ranges are
disjoint and empty for $e=1$. The monomials $t^{p^e}$ and
$t^{2p^e}$ then give $\epsilon$ and $\epsilon^2$.
The remaining basis monomials annihilate the entire
augmentation ideal. Their number follows from the count
in Corollary~\ref{c:cor:smithpic}.
\end{proof}

For example, at $p=3$ a second jet appears for the first time
at level $19$ and persists through level $21$. The next result
explains why the augmentation ideal becomes square-zero in
the compatible limit.

\subsection{Which families survive to every order?}

For an abelian group $A$ put $T_p(A)=\varprojlim_s A[p^s]$,
with transition maps multiplication by $p$. Set
\[
  \operatorname{Fun}_\infty(R)=\lim_n\operatorname{Fun}_n(R),\qquad
  J_\infty(R)=\prod_p\prod_{a\ge1} T_p(R).
\]
Here $T_p(R)$ uses the additive group of $R$.

\begin{corollary}\label{c:cor:formalfamilies}
There is a natural ring isomorphism
\begin{equation}\label{c:eq:infinitesimalfunctions}
             \operatorname{Fun}_\infty(R)\simeq R\ltimes J_\infty(R),
\end{equation}
where the ideal on the right has square zero. For a
Deligne--Mumford stack $\cM$ over $R$ with affine diagonal
and $x\in\cM(R)$, compatible families on all $\cT_{n,R}$
with a given identification at level one with the pullback of
$x$ are classified up to unique isomorphism by
\[
       \Hom_R(x^*\Omega^1_{\cM/R},J_\infty(R)).
\]
In particular only the constant family occurs if $R$ is
Noetherian or is separated for the $p$-adic topology for
each prime $p$.
\end{corollary}
\begin{proof}
The finite groups $P_n^{\rm rel}$ are cofinal among the
continuous finite quotients of $\prod_p\prod_{a\ge1}\Z_p$
by Theorem~\ref{c:th:pic}. Indeed the continuous isomorphism
to the inverse limit is a homeomorphism by compactness, and
the transition maps are surjective. Thus in taking the
limit of the second summands of \eqref{c:eq:addpic} we can
instead retain finitely many coordinates and reduce each
modulo a power of its prime. The map on $\operatorname{Tor}_1$
for $\Z/p^{s+1}\to\Z/p^s$ is $p:R[p^{s+1}]\to R[p^s]$,
giving the indicated product.

Let $D_R$ be the sum of the images of all additive maps from
$\Q_p/\Z_p$ to $R$ for all $p$. It is a divisible torsion
ideal, hence has square zero. Indeed if $ux=0$ for an integer
$u>0$ and $y\in D_R$, write $y=uy'$ with $y'\in D_R$.
Every compatible sequence defining $T_p(R)$ takes values
in $D_R$, since it specifies the images of $p^{-s}$ modulo
$\Z_p$ under such a map. Thus the product just computed maps
to zero under $R\to R/D_R$. At each finite stage the corresponding
functions on $D_{n,R}$ have coefficients in $D_R$, so all their
pairwise products vanish. This proves \eqref{c:eq:infinitesimalfunctions}.

By Theorem~\ref{c:th:fullfamilies} it remains to compare lifts
of $x$ to $\operatorname{Fun}_\infty(R)$ with compatible lifts to
$\operatorname{Fun}_n(R)$. On augmented $R$-algebras whose augmentation
ideal $I$ satisfies $I^l=0$, lifts with fixed reduction form
a set up to unique isomorphism by the unramified diagonal.
This functor is represented by an augmented algebra $\cB_{x,l}$
with augmentation ideal $I_l$ satisfying $I_l^l=0$.
Indeed, \'etale locally on $R$ choose a lift of $x$ to an
affine \'etale chart. The lift with its comparison extends
uniquely over each deformation by formal \'etaleness of the
chart. The representing algebra there is the chart algebra
modulo the $l$th power of the ideal of the chosen section.
This construction commutes with base change. On overlaps
the representing algebras are canonically identified by their
common functor, so they descend by \cite[Tag 0245]{Stacks}.
In particular $\cB_{x,l}/I_l^j=\cB_{x,j}$ for $j\le l$, and
$\cB_{x,2}=R\ltimes x^*\Omega^1_{\cM/R}$.

By Theorem~\ref{c:th:cube} we can use the same representing
algebra $\cB_{x,3}$ at every level. Compatible maps
$\cB_{x,3}\to\operatorname{Fun}_n(R)$ amount to a single
augmented map $\cB_{x,3}\to\operatorname{Fun}_\infty(R)$.
By \eqref{c:eq:infinitesimalfunctions} it kills $I_3^2$ and
therefore factors through $\cB_{x,2}$. This gives the asserted
classification without any surjectivity assumption on
$\operatorname{Fun}_{n+1}(R)\to\operatorname{Fun}_n(R)$.

If $R$ is Noetherian the ideals $R[p^s]$ stabilize for each
$p$, so $T_p(R)=0$. Under the stated separation hypothesis
each component of a compatible sequence lies in
$\bigcap_s p^s R=0$.
\end{proof}

The same representing algebra makes the finite-level
interpretation of Corollary~\ref{c:cor:jetlevels} precise.
For a fixed reduction $x\in\cM(k)$ with its identification,
an augmented map from $\cB_{x,3}$ to the displayed fibre
product amounts to a lift of $x$ over $k[\epsilon]/(\epsilon^3)$
and $b-2$ independent tangent vectors at $x$. At the
square-zero levels it amounts to $b$ tangent vectors. No
smoothness of the target is needed for either description.

The classification has a representing scheme. Put
$\Theta=\bigoplus_{a\ge1}\Q/\Z$, the continuous character
group of $\lim_n P_n^{\rm rel}$ with values in the discrete
group $\Q/\Z$. For fixed $x$, the functor on $R$-algebras $S$
of compatible families with identified reduction $x_S$ is
represented by
\[
   \Sp\!\left(R\ltimes
          (x^*\Omega^1_{\cM/R}\otimes_{\Z}\Theta)\right).
\]
Indeed $J_\infty(S)=\Hom_{\Z}(\Theta,S)$, so the assertion
follows by tensor--Hom adjunction and
$\Theta\otimes_{\Z}\Theta=0$. The latter equality follows
from torsion in the first factor and divisibility in the second.
Thus this module represents variation for the specified tower
and classifying map.

For instance $R=\Z_{(2)}\ltimes(\Q_2/\Z_2)$ has
$J_\infty(R)=\prod_{a\ge1}\Z_2$. For $0\ne u\in J_\infty(R)$
the family $E(1+u)$ of \eqref{c:eq:ellfamily} gives a compatible
nonconstant system distinguished by its $j$-invariant.
Its variation is supported on the divisible torsion of the
base ring. This example does not produce an absolute differential
for a family over $\Z$.

\subsection{Families with smooth automorphism groups}

The unramified diagonal in Theorem~\ref{c:th:fullfamilies}
is essential even over $\Z$. Let $G_0$ be a smooth affine
group scheme over $\Z$ with Lie algebra $\mathfrak g$ of
rank $e$. A framing of a $G_0$-torsor on $\cT_n$ is a
trivialization of its restriction to $\cT$.

\begin{proposition}\label{c:prop:framedtorsors}
Framed $G_0$-torsors have no nonidentity framed automorphisms.
Each framed torsor on $\cT_j$ has a set of framed lifts to
$\cT_{j+1}$ which is a torsor under $\mathfrak g/j\mathfrak g$.
There are exactly $((n-1)!)^e$ framed isomorphism classes
on $\cT_n$.
\end{proposition}
\begin{proof}
Over the affine chart $D_j$ a section lifting the framing
exists by smoothness across the nilpotent thickening. Thus
the torsor is given by a group cocycle on the nerve reducing
to the identity at level one. Lift this cochain to level $j+1$
using smoothness once more. Its failure to satisfy the cocycle
identity on triples takes values in
$\mathfrak g\otimes\LL^j$, the kernel for the square-zero step.
Conjugation on this kernel by the lifted cochain is trivial,
since the cochain reduces to the identity modulo $t$.
Associativity on quadruples therefore gives an additive
$2$-cocycle. Its class vanishes by Theorem~\ref{c:th:fullcoh},
so we can correct the lift by an additive $1$-cochain.
The differences of corrected lifts modulo changes of section
that are trivial at level $j$ form
$H^1(\cT,\mathfrak g\otimes\LL^j)=\mathfrak g/j\mathfrak g$.
Automorphisms in the same kernel form
$H^0(\cT,\mathfrak g\otimes\LL^j)=0$. Induction from the
framing proves all assertions.
\end{proof}

For a smooth proper example take the bundle of projective lines
$\mathbf P(\OO\oplus\mathcal E_p)$ on the tower. It is trivial
through $\cT_p$ by the frame given by $c_p$. Its first change
at $\cT_{p+1}$ is the image of the nonzero class of
Corollary~\ref{c:cor:pico} under
\[
  \Z\longrightarrow\operatorname{Lie}(\mathrm{PGL}_2),
  \qquad 1\longmapsto [\diag(0,1)] .
\]
This inclusion is split by $[A]\mapsto A_{22}-A_{11}$, also
at $2$. Thus the bundle is nontrivial at $\cT_{p+1}$ even
after forgetting the framing. Indeed any automorphism of the
trivial projective line over $\cT_p$ comes from
$\mathrm{PGL}_2(\Z)$ by affineness of the automorphism group
and $\operatorname{Fun}_p(\Z)=\Z$, so it lifts and can be removed from
a proposed trivialization. This variation is carried by the
descent isomorphisms of a geometrically constant curve.

\partlead{III}{Arithmetic differentials and the Witt graph}{The centre moves under Frobenius. After constructing a
neighbourhood stable under the power maps, we compare prime
symbols with arithmetic differentials. The graph of the centre
then supplies a complex on which the divided Frobenius maps act.
We identify its deformation functor and its exact range of descent.}

\secmark{A neighbourhood stable under the power maps}{A neighbourhood stable under the power maps}\label{c:sec:ystack}

The class of Corollary~\ref{c:cor:twist} does not extend to
$\mathcal X$, and $F_p$ generally moves the centre of the
tower. We give a full fpqc substack $\mathcal Y\subset\mathcal X$
on which the class has an explicit extension and all the
$F_m$ act. The construction permits a comparison of actual
lines. It also exhibits a factor in the comparison which the
restriction to any single formal fibre misses.

\subsection{Dividing the high ghosts}

For a set $S$ of primes and $N\ge1$ define
$\mathcal Y_{S,N}$ by the following conditions on an oriented
vector $d\in\W(R)$, with $t=w_1(d)$.
\begin{enumerate}
\item For $p\in S$ require $t^N\in pR$.
\item Require $w_k(d)$ to be a unit if $k$ has two distinct
prime divisors or $k=q^a$ with $q\notin S$ and $a\ge1$.
\item For $k=p^a\ge2N$ with $p\in S$, choose $b$ with $t^N=pb$
and impose the unit condition
\begin{equation}\label{c:eq:highghost}
                 \theta_k(d):=c_k(d)+t^{k-N}b\ \in R^\times .
\end{equation}
\end{enumerate}
The scalar is independent of the choice since
$t^{k-N}\in pR$. It satisfies $p\theta_k=w_k$. The formula is
unchanged on increasing $N$ to $N'$ when $k\ge2N'$, by taking
$b'=t^{N'-N}b$. Moreover
\[
           \theta_k(d*g)=\theta_k(d)w_k(g).
\]
Indeed use $b'=w_1(g)^N b$ and the transformation rule for
$c_k$. Thus the conditions are invariant under changes of
orientation. They are fpqc local, since divisibility by $p$
can be checked after faithfully flat extension and the
normalized scalars are independent of choices.

The bound $2N$ avoids an ambiguity over rings with torsion.
For example, take $N=p$, $R=\F_p$ and $t=0$. Division of
$t^N$ by $p$ allows every $b\in R$, so the expression at $k=N$
would depend on $b$ even on the Hodge--Tate locus. We need
canonical trivializations only for sufficiently large indices.

Let $\mathcal Y_S$ be the fpqc local union over $N$ and
$\mathcal Y$ the fpqc local union over $S$. We make no claim
of Zariski openness. Write $\Pi$ for the set of all primes.
We have $\cT_n\subset\mathcal Y_{\Pi,n}$, taking $b=0$ in
\eqref{c:eq:highghost}. On the overlap of two pieces whose sets
differ at $p$, the prime $p$ is invertible. Indeed modulo $p$
the element $w_p=t^p$ would be both nilpotent and a unit.

\begin{example}
The two inclusions
$\bigcup_n\cT_n\subset\mathcal Y\subset\mathcal X$
are strict. Fix $p$ and let $R$ be the localization of
$\Z_{(p)}[T]/(T^N-p)$ at $(p,T)$. In \eqref{c:eq:bigdec} take
first component $[T]+V(1)$ and every other component $1$.
For $k=p^a\ge2N$ the normalized ghost is $1+T^{k-N}$, a unit.
The vector defines a point of $\mathcal Y_{\{p\},N}$. Its
parameter $T$ is not nilpotent, since $T^N=p$ and the ring
is flat over $\Z_{(p)}$. For the other inclusion, a rational
Witt vector with $w_6=0$ cannot belong to any of these pieces.
\end{example}

\begin{lemma}\label{c:lem:yfrobenius}
For $p\in S$ and $h=p^r$, $r\ge1$, the map $F_h$ carries
$\mathcal Y_{S,N}$ into $\mathcal Y_{\{p\},N}$. There one has
\begin{equation}\label{c:eq:highshift}
             \theta_k(F_h d)=\theta_{hk}(d)
                    \qquad(k=p^a\ge2N).
\end{equation}
If $p\notin S$ the image lies in the unit locus
$[U/U]\subset\mathcal Y_{\varnothing}$. The same holds for
$F_m$ with $m$ divisible by two distinct primes.
\end{lemma}
\begin{proof}
For $p\in S$ write $t'=w_h(d)=t^h+p c_h(d)$ and let
$\delta_l=((t')^l-t^{hl})/p$ denote the integral polynomial
obtained by expansion. The ghost identity gives
$c_k(F_h d)=c_{hk}(d)-\delta_k$ by cancellation on the
universal polynomial ring. Given $t^N=pb$, take
$b'=t^{hN-N}b+\delta_N$, so $(t')^N=pb'$. Directly,
\[
 (t')^{k-N}b'-t^{hk-N}b
   =(t')^{k-N}\delta_N+t^{hN}\delta_{k-N}=\delta_k .
\]
This proves \eqref{c:eq:highshift} even with $p$-torsion. All
other required invertibilities follow from $w_iF_h=w_{ih}$.
In the remaining cases every ghost of the image is a unit.
\end{proof}

\subsection{The lines and their comparisons}

For each $p$ define $\cD_p$ by taking a free line on each
piece. On an overlap identify its frame for $p\in S$ with
$p$ times the frame for $p\notin S'$. Use the inverse
identification in the other direction and the identity when
membership agrees. This is a cocycle by the overlap calculation.
Equivalently the frames map to $p$ and $1$, respectively, under
a specified map $\cD_p\to\OO$. Put
\begin{equation}\label{c:eq:yline}
 \cP_{p,a}=\mathcal E_{p^a}\otimes\cD_p^\vee\quad(a\ge1),
 \qquad
 \cP_p=\bigotimes_{a\ge1}\cP_{p,a},\qquad
 \cB=\mathcal E_1\otimes\bigotimes_p\cP_p .
\end{equation}
Here is the meaning of the tensor products. In the chosen frame
of $\cD_p$, trivialize $\cP_{p,a}$ by $w_{p^a}$ if $p\notin S$.
If $p\in S$ and $p^a\ge2N$, trivialize it by $\theta_{p^a}$.
The two rules agree on overlaps because $\theta_{p^a}=w_{p^a}/p$
there and the dual frame contributes $p^{-1}$.
On each $\mathcal Y_{S,N}$ this leaves only finitely many
factors. The compatibility under increasing $N$ gives lines
on the entire substack by descent.

More explicitly, on a bounded piece one tensors the factors
with $p^a<2N$ in the definition of $\cB$, together with
$\mathcal E_1$. For two different bounds, use the larger
cutoff and contract the additional factors by their specified
trivializations. At a common bound all frame changes are
finite products. Increasing the cutoff leaves the transition
maps unchanged under contraction, so the cocycle condition
can be checked on three pieces at any common larger cutoff.
This description applies to pullbacks of the products as
well, using \eqref{c:eq:highshift}.

\begin{theorem}\label{c:th:ystack}
The line $\cB$ restricts to \eqref{c:eq:globaltwist} on the tower.
There are canonical isomorphisms
\begin{align}
  F_{p^r}^*\cB &\simeq \cD_p\otimes
              \bigotimes_{a\ge r}\cP_{p,a}\qquad(r\ge1),
                  \label{c:eq:yprime}\\
  \cB &\simeq \mathcal E_1\otimes
            \bigotimes_p\big(F_p^*\cB\otimes\cD_p^\vee\big).
                  \label{c:eq:yglobal}
\end{align}
For $m$ having at least two prime divisors, $F_m^*\cB$ is
canonically trivial. The comparisons are compatible with
iteration. On $\mathcal Y_{\{p\}}$ they give
$\cB\simeq\mathcal E_1\otimes F_p^*\cB$, recovering the
normalized Breuil--Kisin comparison on $\Sigma$.
\end{theorem}
\begin{proof}
On the tower all primes belong to $\Pi$ and the high
trivializations are $c_k$. This proves the restriction claim.
Lemma~\ref{c:lem:yfrobenius} shows that $F_p$ preserves membership
of $p$ and removes every $q\ne p$ from the target set. Hence
\[
 F_p^*\cD_p=\cD_p,\qquad
 F_p^*\cP_{p,a}=\cP_{p,a+1},\qquad
 F_p^*\cP_{q,a}\simeq\OO\quad(q\ne p).
\]
In the last isomorphism use the unit $w_{pq^a}$.
The trivializations for large $a$ are respected by
\eqref{c:eq:highshift}. Since
$F_p^*\mathcal E_1=\mathcal E_p=\cD_p\otimes\cP_{p,1}$,
this proves \eqref{c:eq:yprime} and \eqref{c:eq:yglobal}.
Iteration at the same prime shifts the indices. When two
different primes occur the image lies in the unit locus,
where the comparison uses $w_m$ on the first factor and the
specified trivializations on all others, independently of
the order of iteration.
For instance when $p\ne q$, the line $F_q^*\cD_p$ is
trivialized by the frame for $p\notin S$ on the target.
The first remaining factor of $F_q^*F_p^*\cB$ is then
trivialized by $w_p(F_q d)=w_{pq}(d)=w_q(F_p d)$.
The factors with higher indices are already contracted
by their specified trivializations.

On $\mathcal Y_{\{p\}}$ use the chosen frame of $\cD_p$
and the trivializations of $\cP_q$ for $q\ne p$. This piece
contains $\Sigma$ by \eqref{c:eq:bigtyp} on $p$-nilpotent rings.
Consider the point over $\Z_{(p)}$ with first $p$-typical
component $p$ and all other components $1$. It belongs to
$\mathcal Y_{\{p\},1}$, since $t=p$ and
$\theta_{p^a}=1$ for every $a\ge1$. This point is fixed by
$F_p$ and gives a preferred frame of $\cB$. The comparison
takes that frame to the frame of $\mathcal E_1$ mapping to
$p$, tensored with the original frame of $\cB$.
On $\Sigma$ this is the normalization at the de Rham point in
\cite[\S4.9.3--4.9.4]{Dr}. By Corollary~\ref{c:cor:twist} the
line has the desired class, and by \cite[Lemma 4.8.1]{Dr}
the isomorphism preserving this frame is unique. The two
comparisons agree there and hence on $\Sigma$.
\end{proof}

\smallhead{The period chart}
The map of Theorem~\ref{c:th:atlas} on the mixed
$(p,\xi_p)$-adic formal chart factors through
$\mathcal Y_{\{p\}}$, since both $p$ and $\xi_p$ become
nilpotent on its affine tests. The first line pulls back to
the ideal $(\xi_p)$ with its indicated generator. Thus on this
formal chart the comparison reads
\[
   \cB_{\cA_p}\simeq(\xi_p)\otimes_{\cA_p}
                          \ph^*\cB_{\cA_p}.
\]
The argument uses the formal topology. Divisibility of a power
of $\xi_p$ by $p$ in $\cA_p$ itself would be a different
condition.

\smallhead{The necessity of the factor $\cD_p$}
On $\mathcal Y_\Pi$ all the lines $\cD_p$ have specified frames,
so \eqref{c:eq:yglobal} simplifies to
$\cB\simeq\mathcal E_1\otimes\bigotimes_p F_p^*\cB$,
using pullbacks from $\mathcal Y$.
On the whole of $\mathcal Y$ one cannot identify $F_p^*\cB$
with $\cP_p$. Glue two copies of $\Sp\Z_{(p)}$ along $\Sp\Q$.
On the first use the preceding point with first component $p$,
and on the second use the unit vector in
$\mathcal Y_{\varnothing}$. Over $\Q$ the two vectors are
units, hence uniquely isomorphic in $\mathcal X$. This gives
a test scheme mapping to $\mathcal Y$. The pullback of $\cD_p$
has transition $p$ between the copies. Its class has infinite
order because every change of frame on either copy has
$p$-adic valuation zero. Now apply \eqref{c:eq:yprime} with $r=1$.

\secmark{Arithmetic differentials from Frobenius}{Frobenius differentials}\label{c:sec:fw}

The class \eqref{c:eq:famproper} measures variation through the
order of definition. It vanishes on families already over
$\Z$ or a localization. A second question makes sense for
exactly these families. Does the special-fibre Frobenius lift
over the arithmetic displacement from the Hodge--Tate point
to its power translate? We give a global coefficient module
and a functorial extension for that question. The local
differentials and their relation to the Deligne--Illusie class
are the established theory of total $p$-differentials and
Frobenius--Witt differentials \cite{DKRZ,Saito}.
Our use of the Witt neighbourhood specifies the coefficient
line and the comparison of the local extensions.

\subsection{The coefficient from the translated divisor}

On $\cT$ write $i_p:\cT_{\F_p}\hookrightarrow\cT$.
Let $Y$ be smooth and separated over $\Z$, write
$Y_p=Y\times\Sp\F_p$ and let $F_{Y_p}$ denote absolute
Frobenius. The same constructions work over $\Z[1/N]$
using $p\nmid N$. Use $\mathcal Z=Y\times\cT$,
$\mathcal Z_p=Y_p\times\cT_{\F_p}$, and write $i_p$ also for the
immersion $\mathcal Z_p\to\mathcal Z$. On products omit the pullbacks
from the two factors. Define
\begin{equation}\label{c:eq:frobdir}
   \mathcal D_{\rm fin}=\bigoplus_p i_{p*}\LL^p
                        \quad\text{on }\cT,\qquad
   \mathcal V_Y=\bigoplus_p i_{p*} F_{Y_p}^*\Omega^1_{Y_p/\F_p}
                        \quad\text{on }\mathcal Z.
\end{equation}
The first module is the sum of the lines from the intersections
$F_p\iota$ with $\iota$ in Proposition~\ref{c:prop:biginter}.
The divided conormal isomorphism of Section~\ref{c:sec:fullcoh}
identifies each summand with $i_{p*}\OO$ via $1\mapsto s_{p,p}$.
The same section is used on $\mathcal Z_p$.
The direct sum prescription gives finite support for each
individual section on an affine chart. A family of extension
classes for all $p$ need not have finite support.

For a flat $\Z$-algebra $A$, put $\bar A=A/pA$. In a
$\bar A$-module consider symbols $w(x)$, $x\in A$, whose
values obey
\begin{align}
  w(x+y)&=w(x)+w(y)
       +\frac{x^p+y^p-(x+y)^p}{p}\,w(p),\notag\\
  w(xy)&=\bar x^p w(y)+\bar y^p w(x),\qquad
  w(m)=\frac{m-m^p}{p}\,w(p)\quad(m\in\Z).
                                                        \label{c:eq:fw}
\end{align}
The quotients are integral polynomials or integers reduced
modulo $p$. In particular $w(p)$ is a generator symbol, and
$w$ need not be additive. The symbols depend only on $x$
modulo $p^2$, by \eqref{c:eq:fw}. They localize by the product
and inverse rules, giving the sheaf of total differentials
$\mathcal F_p(Y)$ on $Y_p$. For instance on localizing at
$f$ the forced value on $x/f$ is
$\bar f^{-p}w(x)-\bar x^p\bar f^{-2p}w(f)$, which satisfies
the same rules by clearing denominators.

\begin{theorem}\label{c:th:fw}
There is a functorial exact sequence on $\mathcal Z$
\begin{equation}\label{c:eq:finKS}
  0\longrightarrow\mathcal D_{\rm fin}|_{\mathcal Z}
     \longrightarrow \mathcal D_{\rm fin}(Y)
     \longrightarrow \mathcal V_Y\longrightarrow 0 .
\end{equation}
Its summand on $\mathcal Z_p$ has $w(p)=s_{p,p}$ in its coefficient
line. In this frame its class is the pullback of the
Deligne--Illusie class of $Y\bmod p^2$, with the convention
for differences of splittings below. The class vanishes
precisely when $Y\bmod p^2$ admits a global Frobenius lift.
In particular the entire extension splits if and only if
such lifts exist separately at all primes under consideration.
\end{theorem}

\begin{proof}
On $Y_p$ the quotient of $\mathcal F_p(Y)$ by $w(p)$
represents additive Frobenius derivations and is therefore
$F_{Y_p}^*\Omega^1_{Y_p/\F_p}$. On an affine smooth open
there exists a lift $\widetilde F:A/p^2\to A/p^2$ of
Frobenius by formal smoothness. It gives a retraction of
the submodule generated by $w(p)$ via
\[
             \delta_{\widetilde F}(x)
                   =(\widetilde F(x)-x^p)/p\bmod p .
\]
Flatness makes division with values modulo $p$ well defined.
The map obeys \eqref{c:eq:fw} and has $\delta_{\widetilde F}(p)=1$.
Thus the submodule is free of rank one. Conversely each
retraction with this value gives a Frobenius lift by
$x\mapsto x^p+p\delta(x)$ by the same rules.

Pull the resulting short exact sequence to $\mathcal Z_p$ and push
out the kernel by $1\mapsto s_{p,p}$, an isomorphism. Push
forward along $i_p$ and sum over the primes to obtain
\eqref{c:eq:finKS}. Functoriality follows from the symbol
presentation and the natural maps on Frobenius pullbacks
of differentials. On an overlap, the second local retraction
minus the first gives the Frobenius derivation
\[
    x\longmapsto
     \frac{\widetilde F_2(x)-\widetilde F_1(x)}{p}
                \,s_{p,p}.
\]
This is the Deligne--Illusie cocycle in our convention for
retractions. Its ordering is the negative of that for $c_{12}/p$
in \cite[\S3]{DKRZ}. Taking differences of sections of the
quotient instead reverses the sign.
A splitting pulls back along the neutral point to one on
$Y_p$, and conversely every splitting there pulls back to
the product. The components detect splitting of the sum by
inclusion and projection, since the maps are diagonal and
pushforward along a closed immersion is fully faithful on
modules. This proves all assertions.
\end{proof}

\smallhead{The two points of the base}
In the $p$-typical presentation $F(V(1))=p$ as a Witt
vector. Thus the image of the neutral Hodge--Tate object under
the ambient Frobenius is the de Rham point
\cite[Proposition 3.6.6]{BL}. Modulo $p^2$ it lies on the
first thickening, with parameter $p$. A lift of special-fibre
Frobenius between the two pullbacks of the constant family
$Y$ amounts precisely to a lift on $Y\bmod p^2$.
The divided conormal map identifies the difference direction
$(p)/(p^2)$ with $\LL^p$ as above. The construction uses the
ambient correspondence. It is consistent with the splitting
of $\cT_2$ and with the rigidity of Theorem~\ref{c:th:fullfamilies}.

\begin{corollary}\label{c:cor:fwcurve}
For a smooth proper curve with geometrically connected special
fibre of genus $g\ge2$ the class in Theorem~\ref{c:th:fw} at
that prime is nonzero.
\end{corollary}
\begin{proof}
A lift would give by differentiation and division by $p$ a map
\[
           F_{Y_p}^*\Omega^1_{Y_p/\F_p}
                           \longrightarrow\Omega^1_{Y_p/\F_p}.
\]
It is nonzero. After an unramified base extension with
semilinear Frobenius choose a local parameter $u$ at a rational
point on the special fibre, lifted to the completed smooth
local ring. The pullback of $u$ is $u^p+p f$. The image of
$du$ under the divided differential is $u^{p-1}du+df$,
whose coefficient of $u^{p-1}du$ is $1$ in characteristic $p$.
But the source has degree $p(2g-2)$ and the target has degree
$2g-2$, so no nonzero map exists.
\end{proof}

For example, the smooth projective Fermat quartic over
$\Z[1/2]$ has this nonzero class at every odd prime. Smoothness
follows from its partial derivatives, and adjunction gives
genus three. Its ordinary class in \eqref{c:eq:famproper} after
base change from $\Z[1/2]$ vanishes. Thus the two lifting
problems can be distinguished on the same curve.
The sheaf $\mathcal D_{\rm fin}$ vanishes rationally.
Accordingly this construction alone supplies no differential
direction at infinity.

\secmark{From the Frobenius coefficient to the prime symbol}{Frobenius and logarithms}\label{c:sec:primebridge}

The two coefficient systems used for the prime $p$ have
different weights. We make the comparison on the normalized
cyclotomic quotient. On $\cS$ use the natural differential
$\Omega$ of Section~\ref{c:sec:normalized}. Its $p$-torsion
is $\Lambda_p$ on $\cS_p$.

\begin{theorem}\label{c:th:primebridge}
There is a canonical isomorphism on $\cS_p$
\begin{equation}\label{c:eq:primebridge}
       q_{1,1}^*\LL^p\xrightarrow{\ \sim\ }\Lambda_p,\qquad
           q_{1,1}^*s_{p,p}\longmapsto d\log p .
\end{equation}
Here the right side uses the logarithmic structure of
Proposition~\ref{c:prop:logd}. The boundary of the image
under \eqref{c:eq:dbock} is the linearization of $\kappa_p$.
The isomorphism to $\Lambda_p=q_{1,1}^*\LL$ cannot be the
pullback of a map $\LL^p\to\LL$ on $\cT_{\F_p}$.

On $\cS$ the sum of the coefficient comparisons gives
\[
  \OO_{\cS}\otimes_{\Z}\Omega^{\log}_\Z
     \xrightarrow{\ \sim\ }
        \bigoplus_p\Omega[p]\ \subset\ \Omega .
\]
In particular, after pullback prime by prime, the extension
\eqref{c:eq:finKS} can be read with coefficients in this
submodule of the ordinary differential of the quotient.
\end{theorem}

\begin{proof}
Use the proof of Proposition~\ref{c:prop:logd}. Under
$\Lambda_p=M_{p,1}/p\to M_{p,1}[1/p]/M_{p,1}$,
$y\mapsto y/p$, the element $d\log p$ has representative
$\alpha_p/\theta_p(b)$ modulo $p$ in $M_{p,1}$, with $b$
as in \eqref{c:eq:primegenerator}. Since $\theta_p(b)$ is a
unit, it is a basis. It is $G$-invariant by the naturality
of $d\log$ and the comparison of ordinary and logarithmic
differentials on $B$. The source already has its canonical
basis from the Frobenius translate. This proves the claimed
map and the boundary identification. But
$H^0(\cT_{\F_p},\LL^{1-p})=0$ by \eqref{c:eq:torsioncoh},
since $1-p$ is a unit modulo $p$. Finally sum over primes
using $\Omega^{\log}_\Z=\bigoplus_p\F_p\,d\log p$.
\end{proof}

The comparison concerns the coefficient of $w(p)$. The
operations themselves obey different rules. In the $p$th
component the total differential of an integer $m$ becomes
$((m-m^p)/p)d\log p$, whereas the logarithmic differential
of $m\ne0$ has coefficient $v_p(m)$ modulo $p$. For instance
at $p=3$, $m=2$, the two coefficients are $1$ and $0$.
There is no implication that the ordinary additive derivative
of $p$ is nonzero.

\begin{corollary}\label{c:cor:ranktwo}
For the restricted product topology of Corollary~\ref{c:cor:adcoh}
there is a split injection
\[
  \mathbb A_0^2\lhook\joinrel\longrightarrow
                   H^1_{\cts}(G,M_1\otimes\Q).
\]
Its two generators are the tuple of classes $[z_{p,1}]$ and
the tuple of linearizations of $\kappa_p$, respectively.
The algebra $\mathbb A_0$ admits no unital ring map to $\R$.
\end{corollary}
\begin{proof}
At every odd prime the first class generates the bottom
$\F_p$ and the second has a nonzero component at level two
by Corollary~\ref{c:cor:primetame}. Projecting onto the two
components and inverting this two-by-two matrix gives a
left inverse. Passing to products modulo direct sums removes
the exceptional prime $2$. For the last assertion every
$\F_p$ contains $x,y$ with $x^2+y^2=-1$, since for odd $p$
the two sets of squares and of $-1$ minus squares each have
$(p+1)/2$ elements. The assertion at $2$ is immediate.
Taking tuples gives the same identity in $\mathbb A_0$,
impossible in $\R$.
\end{proof}

Thus a rational space retained by the finite adeles already
contains two independent families. A real specialization by
a ring homomorphism on their coefficient algebra is excluded.
This leaves open constructions using other comparison data.

\secmark{The relative complex with prescribed ends}{Prescribed ends}\label{c:sec:scope}

We summarize the compatibility requirements that survive the
calculations. The normalized quotient carries an intrinsic
complex whose reductions are shifted lines. The Witt quotient
has a single integral line and a Frobenius-stable enlargement.
The map between their finite charts pulls the Witt conormal
back to the correct line, but the differential of this map
is zero by \eqref{c:eq:zerodiff}. In particular one cannot use
that differential to identify the two cotangent theories.
The relative complex retains the cyclotomic summand by
Proposition~\ref{c:prop:relcomparison}, using the specified
lift to obtain its projection.

\begin{proposition}\label{c:prop:globalrel}
On $\cT$ put $P=L_{\cT/\Z}$ and
$\mathcal K=\LL[1]\oplus P[1]$. Then
\[
  R\operatorname{Hom}_{\cT}(P,\LL)=0,\qquad
  q_{1,s}^*(\mathcal K|_{\Sigma_{1,s}})
     \simeq L_{\mathfrak U_{1,s}/\Sigma_{1,s}} .
\]
The second statement uses the projection of
Proposition~\ref{c:prop:relcomparison}. Among triangles with
specified ends $\LL[1]\to\mathcal K\to P[1]$, the split
triangle is unique up to unique isomorphism of extensions.
The same vanishing and uniqueness hold over $\Z/p^s$.
\end{proposition}
\begin{proof}
Write $\pi:\cT\to\Sp\Z$. On the neutral gerbe $P$ is
$\pi^*(e^*L_{\HH/\Z})[-1]$, where $e$ is the identity
of the band. Indeed conjugation by the commutative band is
trivial. Now $R\pi_*\LL=0$ by Theorem~\ref{c:th:fullcoh},
also after reduction by \eqref{c:eq:torsioncoh}. Derived
adjunction proves the vanishing in all degrees, which
kills both the extension class and the ambiguity of a
splitting. Flatness of the band identifies the reduction
of $P$ with $L_{\Sigma_{1,s}/(\Z/p^s)}$. Apply the splitting
of the transitivity triangle in Proposition~\ref{c:prop:relcomparison}
and the conormal comparison $q_{1,s}^*\LL=\Lambda_{p^s}$.
\end{proof}

Thus one can descend the relative complex with its two
specified ends. The same vanishing rules out obtaining a
nonzero class $P\to\LL[1]$ from this construction on the Witt
base. The distinction matters for universality as a differential.

For families there are three distinct tests.
Theorem~\ref{c:th:properfamilies} tests extension through the
order of definition with Galois action.
Corollary~\ref{c:cor:formalfamilies} classifies variation on
the Witt tower for moduli with unramified affine diagonal.
Theorem~\ref{c:th:fw} tests lifting Frobenius on the family.
The comparison \eqref{c:eq:primebridge} relates their coefficient
systems at the primes. Its two sides have different weights
before pullback.

We next realize this split object as a graph complex.
The graph retains the ambient map, making it possible to
compare extensions even when the ordinary differential vanishes.

\secmark{The Witt stack and the graph complex}{The graph complex}\label{w:sec:ghost}

\subsection{The lines of the ghost coordinates}
Keep $\cX=[\W/U]$, $U=\W^\times$, $t=w_1(d)$, $b_j=\Phi_j(1)$
and the unit conditions on $c_j=(w_j(d)-t^j)/b_j$ for $j>1$
from \eqref{c:eq:bigD}. Denote by $i_n:\cT_n\to\cX$ the inclusion
and set $i=i_1$. For an arrow $d\mapsto d*g$, let a frame of
$\cE_j$ pull back to $w_j(g)$ times the frame at $d$.
It carries a map $\epsilon_j:\cE_j\to\OO$ given by $w_j(d)$.
Then
\[
 F_m^*(\cE_j,\epsilon_j)=(\cE_{mj},\epsilon_{mj}),\qquad i^*\cE_1=\LL .
\]
On the centre the frame for $j>1$ divided by $c_j$ is global
and $\epsilon_j$ in this frame is $b_j$. The conormal $\LL$
is framed at the neutral object of Theorem~\ref{c:th:big} by $t$.
We write $[x]$ for the Teichm\"uller vector, and $d_a$ for
Witt coordinates as in $w_j(d)=\sum_{a\mid j}a d_a^{j/a}$.

\subsection{The integral differentials}

The two effects of a prime power on the graph have different
origins. On the centre the $p^a$th ghost takes the value $p$
in its frame, for every $a\ge1$. Differentiation of this ghost
in the ambient coordinates introduces the factor $p^a$.
To distinguish the two we first construct a basis of forms on
the whole Witt scheme and then restrict it to the centre.

For a map $f:S\to\cX$ let $\Gamma(f)=(1,f):S\to S\times\cX$.
We use relative cotangent complexes, without assuming that
this graph is a closed immersion. Transitivity for the first
projection and its section gives
\[
             L_{\Gamma(f)}\simeq f^*L_{\cX/\Z}[1].
\]
The graph complex at order $n$ and its translates are
\[
 \cK_n=L_{\Gamma(i_n)},\qquad
 \cK_n(m)=L_{\Gamma(F_m i_n)},\qquad
 \cK=\cK_1.
\]
Write $C_j=[\cE_j\xrightarrow{\epsilon_j}\OO]$ in degrees
$-1,0$. We choose the sign on the degree-zero term of the
shifted complex so that the differential displayed here
has positive sign. The conormal is oriented by the equation
of the second factor minus its value on the first.

\begin{theorem}\label{w:th:ghost}
There are natural presentations
\begin{align}
  L_{\cX/\Z}[1]&\simeq\bigoplus_{j\ge1}C_j,\qquad
  \cK_n(m)\simeq\bigoplus_{j\ge1} i_n^*C_{mj},\label{w:eq:kghost}\\
  \cK&\simeq\LL[1]\oplus\OO_\cT
       \oplus\bigoplus_p\bigoplus_{a\ge1}\OO_\cT/p .
             \label{w:eq:splitK}
\end{align}
In the first presentation the differential of $F_m$ after
shift is $m$ times the inclusion of the summands indexed by
multiples of $m$. The inclusions give integral maps
$\partial_m:F_m^*L_{\cX/\Z}[1]\to L_{\cX/\Z}[1]$ satisfying
\[
        \partial_{ml}=\partial_m\circ F_m^*\partial_l .
\]
All these formulas hold after derived base change. In particular
the divided map is defined even when $m$ annihilates the
ordinary differential.
\end{theorem}

\begin{proof}
On the affine presentation the unshifted complex is
\[
 [\,\Omega^1_{\W/\Z}\longrightarrow
           \OO_\W\otimes e^*\Omega^1_{U/\Z}\,]
\]
in degrees zero and one, with arrow the differential along
the orbit, evaluated at the unit $e$. To see this, pull the
transitivity triangle for $\W\to\cX$ to the presentation.
Its self-relation is $\W\times U$, and relative cotangents
for the projection are the differentials of $U$. Pulling to
the identity gives the indicated map by the other projection,
the action. The action on the second term is coadjoint,
hence trivial. Equivalently one can first use finite
divisor-closed truncation sets. Both atlases there are smooth
over $\Z$, and the equivariant complexes pull back with the
usual maps of differentials. Their filtered colimit computes
the displayed complex. Indeed on every affine term of the
nerve, the coordinate algebras are filtered colimits and
cotangent complexes commute with those colimits after
extension of scalars \cite{Stacks}. The same transitivity
calculation therefore applies to the infinite presentation.
This is the affine nerve convention for cotangent complexes
used throughout the paper.

The following bases are integral,
\[
 \omega_j=\frac{\mathrm d w_j}{j}=
       \sum_{a\mid j} d_a^{\,j/a-1}\,\mathrm d d_a,\qquad
 \eta_j=\left.\frac{\mathrm d w_j}{j w_j}\right|_{e}.
\]
Indeed the change of basis is triangular with diagonal one
on $\W$, and $w_j(e)=1$. On $\W\times U$ the product rule is
\[
   \omega_j(d*g)=w_j(g)\omega_j(d)+w_j(d)\omega_j(g).
\]
Here the notation means equality of pulled-back one-forms.
Check it over $\Q$ and use torsion-freeness of the universal
module of differentials. In the notation of
Section~\ref{c:sec:big}, this is differentiation of
$\chi_j(f_d\star f_g)=\chi_j(f_d)\chi_j(f_g)$. Thus the first basis has characters
$w_j(g)$ for the action at fixed $g$, and the orbit map sends
$\omega_j$ to $w_j(d)\eta_j$. This gives the first presentation.
It is essential to divide the forms before passing to any
special fibre.

Pulling the one-forms back by $F_m$ gives
$m\omega_{mj}$ and $m\eta_{mj}$ respectively, by the same
integral calculation. Removing the common factor on these
free terms gives the inclusion with its stated composition
law. The division takes place on the free terms of the
presentation before passage to the derived category.
Pull back to the graphs, and use the frames $1/c_j$
on $\cT$ for $j>1$. The first differential is zero there,
and each subsequent differential is $b_j$. The latter is
regular or a unit by flatness. This proves \eqref{w:eq:splitK}.
For derived base change retain the two-term resolutions.
\end{proof}

\subsection{The projection at the centre}

For $P=L_{\cT/\Z}$, transitivity for the graph projected
to its second factor gives
\[
          \LL[1]\longrightarrow\cK\longrightarrow P[1].
\]
The first arrow is the first conormal inclusion in
\eqref{w:eq:splitK}, since the relation $t$ has differential
$\omega_1$. In particular $\cK$ is the complex of
Proposition~\ref{c:prop:globalrel}. The projection to this line
also comes from an extension of the graph. The vector
$s(t)$ with ghosts $t,0,0,\ldots$ for $t^2=0$ is integral
with Witt coordinates $(t,0,\ldots)$. Witt subtraction of
$s(t)$ retracts $\cT_2$ onto $\cT$, since
$s(t)*g=s(tw_1(g))$. Combining the retraction with $i_2$
extends the graph. Its conormal projection is the identity
on the first summand. It agrees with the coordinate projection
by the vanishing $R\Hom_\cT(P,\LL)=0$ of
Proposition~\ref{c:prop:globalrel}. Section~\ref{w:sec:cmp} will
identify this projection on the cyclotomic charts.
In Section~\ref{w:sec:inertia} we will recover the complementary
summand $P[1]$ from the equations on the stabilizer of the zero
Witt vector. In that calculation the prime powers arise from
additive torsion in typical Witt groups.

\secmark{Frobenius intersections and the coefficient of a prime}{Frobenius intersections}\label{w:sec:intersection}

Let $h>1$. Intersect the graph of $F_h i$ in $\cT\times\cX$
with $\cT\times\cT$ via $1\times i$. Denote the intersection
over the first factor by $Z_h$. Its derived structure and its
cotangent coefficient are particularly simple.

\begin{proposition}\label{w:prop:intersection}
The intersection $Z_h$ is Tor-independent. One has
\[
 Z_h=
  \begin{cases}
  \cT_{\F_p}& h=p^r,\ r\ge1,\\
  \varnothing& h\text{ has at least two distinct prime divisors}.
  \end{cases}
 \qquad
 i^*C_h\simeq\OO_{Z_h}
\]
with pushforward to $\cT$ understood. In the first case
the first term of $\cK_1(h)$ maps by $\partial_h$ onto this
summand of $\cK$. At $Z_h$ the map on conormals is
\begin{equation}\label{w:eq:divframe}
 \LL^{\otimes h}\xrightarrow{\ \sim\ }(p)/(p^2),\qquad
       t^h\longmapsto p\,c_h(d),\qquad
       s_h=c_h(d)^{-1}t^h\longmapsto [p].
\end{equation}
Here $t^h$ denotes a tensor of conormal frames.
\end{proposition}
\begin{proof}
Proposition~\ref{c:prop:biginter} computes the fibre product
with the translated centre. Its regular equation or unit
$w_h(d)=b_h c_h(d)$ gives exactly the resolution $i^*C_h$
of \eqref{w:eq:kghost}. The equality $w_h(g)=w_1(g)^h$ modulo $p$ identifies
$\cE_h$ there with $\LL^{\otimes h}$. Evaluation of the
equation modulo $p^2$ gives \eqref{w:eq:divframe}.
\end{proof}

There is an equivalent description by a connecting map.
Derived reduction of the summand $i^*C_h$ modulo $p$
has zero differential in its frame $1/c_h$.
The Bockstein from degree $-1$ to degree zero sends $s_h$
to $1$, by lifting the differential and dividing by $p$.
This is the same identification as \eqref{w:eq:divframe} with
$[p]$ as basis. In particular the coefficient in the graph
extension of Section~\ref{w:sec:graphfrob} comes from an
individual summand of the relative complex.

\begin{corollary}\label{w:cor:tail}
For $r\ge1$ the divided map from $\cK_1(p^r)$ has image
$\bigoplus_{a\ge r} \OO_\cT/p$ in \eqref{w:eq:splitK}, with the
index $p^a$ on the $a$th copy. The ordinary map is zero in
the derived category. For $h$ with two distinct prime divisors
the source $\cK_1(h)$ is acyclic.
\end{corollary}
\begin{proof}
Retain just the indices divisible by $h$. For $h=p^r$ the
surviving differentials are all multiplication by $p$.
Multiplication by $h$ on each such complex is homotopic to
zero by the degree $-1$ homotopy $p^{r-1}$. The other indices
have unit differential, so can be contracted independently.
\end{proof}

This description also provides a way of obtaining the
summands without choosing a basis for a direct sum of
isomorphic sheaves. In the presentation \eqref{w:eq:kghost}
let $P_m$ be the projector onto the multiples of $m$.
Then $P_mP_l=P_{\lcm(m,l)}$. For a fixed $j$, the operator
$\sum_{d\ge1}\mu(d)P_{jd}$ is the projector onto the single
index $j$, where $\mu$ is the M\"obius function. The sum
is locally finite on sections of the direct sum on an
affine chart. Its value at index $u$ is zero for $j\nmid u$
and is $\sum_{d\mid u/j}\mu(d)$ otherwise. All projectors
respect the descent arrows. Thus a prime and every one of
its powers can be separated using the divided maps with
their coordinate projections.

The same selection of indices occurs in the rotation norms of
\cite[\S2]{AG}. More precisely, for $f=f_d$ put
$\mathcal N_m f=(1-Z^m)\star f$. Its $j$th ghost is
$m\ind_{m\mid j}w_j(d)$. Consequently the induced map on the
ambient integral forms $\omega_j$ of Section~\ref{w:sec:ghost}
is multiplication by $m\ind_{m\mid j}$, as one checks before
specialization. On this basis its divided action is exactly
the selection rule of $P_m$. The construction on complexes
above uses the individual summands, so it requires no division
by $m$ on the special fibre.

\secmark{Recovering the torus from the zero object}{The torus in the inertia}\label{w:sec:inertia}

We explain why the same torus occurs in the construction of
the deformation space and of the metric. The input is the
multiplicative Witt stack with its Frobenius endomorphisms.
We first use only the stabilizer at its absorbing object.
The centre $\cT$ and this object are different.

Let $o$ be the zero Witt vector viewed in $\cX$, and let
$I_o$ be its automorphism group. Multiplication descends
to a symmetric monoidal operation on $\cX$, with the product
of the units as its operation on arrows. The substack of
objects locally isomorphic to $o$ is intrinsic to this
operation. Indeed these are precisely the objects $x$ for
which multiplication by any object, also after base change,
gives an object locally isomorphic to $x$. For the converse
multiply by $o$. As $I_o$ is commutative, the identifications
of stabilizers by local choices of isomorphisms are independent
of these choices. The induced $F_m$ on $I_o$ are well defined
for the same reason. Write $[m]_{I_o}$ for the $m$th power
in this group.

\subsection{The flat part and the cyclotomic tower}

\begin{theorem}\label{w:th:inertiatorus}
There is a largest closed subgroup of $I_o$, flat over $\Z$,
on which $F_m=[m]_{I_o}$ for all $m$. It is a split torus
$U_*$ of rank one. On the Witt presentation its inclusion is
\[
             \Gm\longrightarrow\W^\times,\qquad
                              t\longmapsto[t].
\]
The character on the first ghost line restricts to a
primitive character. The kernels $D_n^*=\ker(F_n|_{U_*})$
and the closures $Z_n^*$ of the exact-order loci in their
generic fibres are finite flat. For $n\mid l$ the map
$F_{l/n}:Z_l^*\to Z_n^*$ is well defined and
\begin{equation}\label{w:eq:intrinsictower}
     D_n^*=\sum_{d\mid n} Z_d^*\quad\text{as Cartier divisors},
  \qquad
     \varprojlim_n Z_n^*\simeq\Sp\Z[\mu_\infty].
\end{equation}
The action of $\widehat\Z^\times$ is induced by powers on the
tower and is the cyclotomic action on the right.
\end{theorem}
\begin{proof}
All Witt units fix $o$. Over $\Q$ the ghosts identify
$I_o$ with a product of copies of $\Gm$. For a point
$(x_j)_{j\ge1}$ the equations are $x_{mj}=x_j^m$.
Projection to $x_1$ identifies their scheme-theoretic
equalizer with $\Gm$, since $x_j=x_1^j$ determines the entire
point over any rational algebra. It suffices to impose the
equations for prime $m$ by composition.

Take the scheme-theoretic closure in $I_o$. In the integral
Witt coordinates the Teichm\"uller map is the closed immersion
$u_1=t$, $u_j=0$ for $j>1$. Its coordinate ring is
$\Z[t^{\pm1}]$, torsion-free, and its generic fibre is the
equalizer just found. Thus it is exactly the closure.
The equations hold integrally by flatness. Any flat closed
subgroup satisfying them factors through this closure,
since the defining ideal vanishes on its generic fibre.
Equivalently one saturates the equations by the nonzero
integers before base change. This construction keeps its
meaning over rings with torsion without a ghost injectivity
assumption there. The first character is $w_1([t])=t$.

In this coordinate $D_n^*$ has equation $t^n-1$, and the
primitive closure has equation $\Phi_n(t)$ by monicity.
This proves the divisor identity, including in residue
characteristics dividing $n$. The factorization of the
power map through $Z_n^*$ holds generically, and hence
integrally by flatness of $Z_l^*$. On coordinate rings,
choosing compatible primitive roots identifies the direct
system with $\Z[\zeta_n]\subset\Z[\zeta_l]$. This proves
\eqref{w:eq:intrinsictower}. An element of $\widehat\Z^\times$
acts at each level by any representative of its residue
class, giving the asserted action. All changes of the
compatible roots occur in this way.
\end{proof}

Define the group of the tower using only its power
automorphisms, namely the inverse system $(\Z/n)^\times$.
Its action above gives a quotient independent of the chosen
roots, with the change of roots as an action arrow. No
assertion about the abstract automorphism group of a set of
geometric points is needed. The tower need not be a torsor
on $\Sp\Z$ at the ramified fibres. This is a reason for
taking a quotient stack.

Two consequences will be used. First the scheme with action
underlying the cyclotomic charts in Section~\ref{w:sec:cmp}
is obtained from \eqref{w:eq:intrinsictower} before completion.
Second the ideals of $Z_n^*$, with their maps to the structure
sheaf, give all the primitive pairs of
Section~\ref{w:sec:metric}. Replacing a primitive coordinate
by its inverse preserves these ideals. On complex points the
closure of $\bigcup_n D_n^*(\C)$ in $U_*(\C)$ is the maximal
compact circle, since rational angles are dense. Thus the
compact group supplying the Haar probability in
Section~\ref{w:sec:arch} is recovered from the same inertia
group. We use ordinary complex realization here. Merely
taking an inverse limit of finite sets with the profinite
topology would give a different group.

\subsection{The integral equalizer and the character of the band}

Retain all the equations before passing to the flat closure.
The ordinary scheme-theoretic equalizer is
\[
        E=\{x\in I_o:F_m(x)=[m]_{I_o}(x)\text{ for every }m\ge1\}.
\]
On series the condition is $f_{F_m(x)}=f_x^{\star m}$.
The first ghost $w_1:E\to\Gm$ has the Teichm\"uller section
of Theorem~\ref{w:th:inertiatorus}. On the other hand, the
band $\HH$ of the centre acts on the conormal by the character
$z=w_1|_{\HH}$ of Theorem~\ref{c:th:big}. Write
$\HH_1=\ker(z:\HH\to\Gm)$. For the infinite typical Witt group
put
\[
  W_p[p]=\ker(p:W_p\longrightarrow W_p)
\]
where $p$ denotes repeated \emph{addition}. Both $W_p$ and
this kernel are defined over $\Z$.

\begin{addedthm}[The integral equalizer]\label{w:th:integralequalizer}
There are isomorphisms of commutative group schemes over $\Z$
\[
    E\simeq U_*\times\HH_1
      \simeq\Gm\times\prod_p W_p[p].
\]
The first factor is the flat closure of $E_\Q$. In the fibre
at $p$ the second factor is the kernel of typical Frobenius on
the additive Witt group. Its underlying scheme has coordinates
$y_0,y_1,\ldots$ subject to $y_i^p=0$ for every $i$.
\end{addedthm}

\begin{proof}
For each prime $p$ let $\rho_p$ denote restriction to the
indices $1,p,p^2,\ldots$. This ring map exists over $\Z$
even though the whole decomposition \eqref{c:eq:bigdec}
requires localization. For a Witt unit $x$ put $a=w_1(x)$.
There is a unique expression
\[
             \rho_p(x)=[a](1+V y_p)
\]
because the kernel of the first typical coordinate is the
image of the injective Verschiebung $V$. Products and powers
on the right use the typical Witt ring.

Write $y=y_p$. Since $\rho_p F_p=F\rho_p$, $FV=p$ and
$(Vy)^k=p^{k-1}V(y^k)$ for $k\ge1$, the equation
$F\rho_p(x)=\rho_p(x)^p$ is equivalent to
\[
       py=V((py)K_p(y)),\qquad
       K_p(Y)=\sum_{k=1}^p
          \frac{\binom pk p^{k-1}}p\,Y^{k-1}\in\Z[Y].
\]
Indeed cancel $[a^p]$ on both sides and expand $(1+Vy)^p$.
The last coefficient of $K_p$ is $p^{p-2}$, so the formula
also works at $2$. If the first $r$ coordinates of $py$
vanish, the same is true of its product with $K_p(y)$, by
truncation. Applying $V$ adds one zero. Starting at $r=0$
proves $py=0$. Conversely this suffices for the equation.
For $py=0$ we have $(Vy)(Vy')=pV(yy')=0$ for any $y'$.
Thus $1+Vy$ is a unit with inverse $1-Vy$, and multiplication
of such units adds the parameters.

We have obtained a homomorphism
$E\to\Gm\times\prod_p W_p[p]$. For $x\in\HH_1$ we have
$a=1$ and $F\rho_p(x)=1$, so $py_p=0$ directly. This gives
a second homomorphism $\HH_1\to\prod_p W_p[p]$.
Both are isomorphisms, as can be checked on coordinate rings
over every $\Z_{(p)}$. Indeed $W_\ell[\ell]$ is trivial there
for $\ell\ne p$ by the typical ghost isomorphism with $\ell$
inverted. In \eqref{c:eq:bigdec} write $X_u=\rho_p F_u(x)$
for the blocks, $p\nmid u$. The two inverse constructions
over $\Z_{(p)}$ are
\[
 \begin{array}{c|cc}
       &X_1& X_u\quad(u>1,\ p\nmid u)\\ \hline
   E   &[a](1+Vy_p)&X_1^u\\
   \HH_1&1+Vy_p&1 .
 \end{array}
\]
For $E$ the displayed values are forced by $F_u(x)=x^u$.
Conversely the block at $u$ of $F_{p^b h}(x)$ for $p\nmid h$
is $F^b(X_{hu})=X_u^{p^b h}$. For $\HH_1$ the table is exactly
the stabilizer calculation in Section~\ref{c:sec:big}, together
with $z=1$. The torus corresponds to $y_p=0$ at every prime.
Finally over an $\F_p$-algebra we have $p=VF$ on $W_p$, with
$V$ injective and $F$ the coordinatewise $p$th power.
\end{proof}

For example over $\F_p[\epsilon]/(\epsilon^2)$ one may take
$y_i=\epsilon b_i$ independently for every $i$, with
$b_i\in\F_p$. All these variations disappear on passing to
$U_*$. The table also explains the role of the two objects
of $\cX$. The copy of $\HH_1$ in $E$ and the stabilizer
subgroup $\HH_1\subset U$ generally have different higher
blocks. In particular the displayed isomorphism does not
intertwine their ambient $F_m$ actions. For $m>1$ Frobenius
is trivial on the stabilizer subgroup and acts by the $m$th
power on $E$. In fact $E\cap\HH=1$ inside $U$. Over any
ring a point of the intersection satisfies $x^2=F_2(x)=1$
and $x^3=F_3(x)=1$, whence $x=1$.

\subsection{From the equalizer to the graph complex}

For a group scheme $J$ write $C(J)=\mathbf L e_J^*L_{J/\Z}$,
where $e_J$ is its identity section. All pullbacks of
complexes in this calculation are derived. The equations
at the zero vector recover the part of the graph complex
complementary to the conormal of the centre.

\begin{addedpropb}[The cotangent complex at the identity]\label{w:prop:equalizercotangent}
In the Witt coordinates and conormal frames of
Theorem~\ref{w:th:ghost} one has
\[
 \begin{aligned}
 C(E)&\simeq C(\HH)\simeq
 \Z\ \oplus\ \bigoplus_p\bigoplus_{r\ge1}
                       [\Z\xrightarrow{p}\Z],\\
 \cK&\simeq\LL[1]\oplus
           (\OO_\cT\otimes^{\mathbf L}_{\Z}C(E)).
 \end{aligned}
\]
The brackets are in degrees $-1,0$. With $B=\Z[\mu_\infty]$,
$K=B\otimes\Q$ and $\Omega=\Omega^1_{B/\Z}$, the complex
of \eqref{w:eq:defglobalcomplex} likewise satisfies
\[
 \cD\simeq\Omega\oplus\big((K/B)[-1]\otimes^{\mathbf L}_{\Z}C(E)\big).
\]
\end{addedpropb}

\begin{proof}
First compute $C(\HH)$ keeping track of the character $z$.
Over $\Z_{(p)}$ the band is the kernel of
$F:W_p^\times\to W_p^\times$ in the first block, with
all other blocks equal to $1$. Since $F$ is flat by
Section~\ref{c:sec:big}, its ordinary fibre over $1$ is also
its derived fibre. The cotangent triangle at the identity
therefore gives the two-term complex of free modules
\[
 \bigoplus_{j\ge0}\Z_{(p)}\eta_{p^j}
     \longrightarrow \bigoplus_{j\ge0}\Z_{(p)}\eta_{p^j},
 \qquad \eta_{p^j}\longmapsto p\,\eta_{p^{j+1}} .
\]
Here the $\eta$'s denote the integral basis of
Section~\ref{w:sec:ghost} on the typical block. The map is
injective, so $C(\HH)$ is concentrated in degree zero.
Globally the form $\eta_1$ restricts to $d\log z$ at the
identity. For $r\ge1$ the restriction of $\eta_{p^r}$ to
$\HH$ vanishes after localization at any $\ell\ne p$,
since $F_{p^r}$ is constant there on $\HH$ and
$F_{p^r}^*\eta_1=p^r\eta_{p^r}$ with $p$ a unit.
The restrictions thus give an isomorphism
\[
 \Z\,d\log z\oplus
 \bigoplus_p\bigoplus_{r\ge1}(\Z/p)\,\eta_{p^r}
        \ \xrightarrow{\ \sim\ }\ H^0(C(\HH)),
\]
as may be checked at all primes.

Next $\HH_1$ is cut out inside $\HH$ by the regular element
$z-1$, since $\OO(\HH)\subset\Q[z^{\pm1}]$. Thus $C(\HH_1)$
is the cofiber of $\Z\to C(\HH)$ sending $1$ to $d\log z$.
It retains precisely the displayed torsion terms. The product
of Theorem~\ref{w:th:integralequalizer} with the flat factor
$U_*$ restores the free term, now with generator $d\log a$.
This proves the assertion about $C(E)$, resolving each
$\Z/p$ by multiplication by $p$.

Explicitly the form for $p^r$ on the kernel is
$\mathrm d y_{p,r-1}$, where $y_{p,j}$ is coordinate $j$ of
$y_p$. On the full unit scheme the identity
\[
 w_{p^r}(x)=a^{p^r}\bigl(1+p\,w_{p^{r-1}}(y_p)\bigr)
\]
gives $\mathrm d y_{p,r-1}=\eta_{p^r}-\eta_1$ at $1$.
Differentiate and cancel $p^r$ in the free module on the
ambient scheme before imposing the equalizer equations.
On $\HH_1$ the $\eta_1$ term vanishes. This identifies the
index $r$ in both presentations.

Proposition~\ref{c:prop:globalrel} identifies
$L_{\cT/\Z}[1]$ with the pullback of $C(\HH)$ to the neutral
gerbe. The conormal splitting of Section~\ref{w:sec:ghost}
now gives the formula for $\cK$. For $\cD$ use the ordinary
coefficient actions of Section~\ref{w:sec:globaldeform}.
Multiplication by $p$ on $K/B$ is surjective with kernel
$B/pB$ via $b\mapsto b/p\bmod B$. Tensoring the resolution
with $(K/B)[-1]$ therefore gives $B/pB$ in degree zero.
The free term gives $(K/B)[-1]$, as required.
\end{proof}

\smallhead{Ordinary and derived fibres}
The proposition compares complexes with the indicated indexing.
It does not transport the divided Frobenius maps or replace
the specified comparison in the deformation problem. In
particular, when reducing the integral complex modulo $p$
one must keep the two-term resolutions. Already for the
length-one kernel $\Sp\Z[y_0]/(py_0)$ the ordinary fibre is
an affine line, with cotangent space $\F_p$ at the origin.
The derived reduction of the integral cotangent complex at
that point has a copy of $\F_p$ in each of degrees $-1,0$.
The extra term detects the failure of flatness.

\secmark{The graph on the cyclotomic charts}{Cyclotomic comparison}\label{w:sec:cmp}

The comparison of the two relative cotangent complexes comes
from a square of morphisms. The square at a finite level has
an extra cotangent term. We remove it using a thicker chart,
with a canonical choice of the required nullhomotopy. At the
first level this construction recovers the two summands of
Proposition~\ref{c:prop:globalrel} and the projection used there to
evaluate the Kodaira--Spencer map.

\subsection{Charts at finite precision}

Fix a prime $p$. Put $B=\Z[\mu_\infty]$, $\widehat B_p=\lim_s B/p^sB$
and $G=\Gal(\Q(\mu_\infty)/\Q)=\prod_\ell\Z_\ell^\times$.
Let $\underline G$ be the inverse limit of its finite constant
quotients. We use the cyclotomic prism of \eqref{c:eq:ainf}--\eqref{c:eq:np},
\[
 \cA_p=W_p(\widehat B_p^\flat),\qquad
 T^{1/p^a}=[(\zeta_{p^{a+r}}\bmod p)_{r\ge0}],\qquad
 \xi=\Phi_p(T^{1/p}) .
\]
Here $W_p$ is the $p$-typical Witt functor, $\zeta_m=\exp(2\pi i/m)$,
and the tilt is the inverse limit of $B/pB$ under Frobenius.
The quotient by $\xi$ is $\widehat B_p$. The ring $\cA_p$ is
$p$-torsion free and $\xi$ is regular modulo every $p^s$.
The action of $G$ commutes with the Witt Frobenius $\ph$ and
is continuous in the $(p,\xi)$-adic topology. For $n,s\ge1$
write
\[
 A=\Z/p^s,\qquad A_{p,n}=\cA_p/(\xi^n),\qquad
 \mathfrak U_{n,s}=[\Sp(A_{p,n}/p^s)/\underline G],
 \qquad \Sigma_{n,s}=\cT_n\times\Sp A .
\]
Every element at this precision has open stabilizer, so the
action defines a morphism of the stated affine group scheme.

Recall how to obtain the maps
$q_{n,s}:\mathfrak U_{n,s}\to\Sigma_{n,s}$
of Theorem~\ref{c:th:atlas} and Section~\ref{c:sec:two}. In the decomposition of
the big Witt ring over $\Z_{(p)}$, use the point
$(\lambda_p(\xi),1,1,\ldots)$, reduced coordinate by coordinate.
Here $\lambda_p:\cA_p\to W_p(\cA_p)$ is the Witt section with
ghosts $(\ph^i)_{i\ge0}$. Its value at $\xi$ has first coordinate
$\xi$ and unit second coordinate $(\ph(\xi)-\xi^p)/p$.
Indeed the latter is an integral polynomial in $T^{1/p}$ with
value $1-p^{p-1}$ at $1$, and $T^{1/p}-1$ is nilpotent modulo
$(p^s,\xi^n)$. For $u\in G$ put $b_u=\sigma_u(\xi)/\xi$ in
$\cA_p$. This is a unit since $G$ preserves the specialization
ideal. The arrow for $u$ is $(\lambda_p(b_u),1,1,\ldots)$.
The identity $b_{uv}=b_u\sigma_u(b_v)$ gives descent. Each
coordinate is locally constant at finite precision. These
formulas show that the equation $t$ pulls back to $\xi$ in
the indicated frames, also on the relations.

Write $N_{n,s}$ for the line on $\mathfrak U_{n,s}$ defined by
$(\xi^n)/(\xi^{2n})$ in $\cA_p/p^s$, with its natural action.
In particular $N_{1,s}=\Lambda_{p^s}$ in the notation of Section~\ref{c:sec:normalized}.
We have
\begin{equation}\label{w:eq:localjetcmp}
 L_{\mathfrak U_{n,s}/A}\simeq N_{n,s}[1],\qquad
 N_{n,s}\simeq q_{n,s}^*(\mathcal E_1^{\otimes n}|_{\Sigma_{n,s}}).
\end{equation}
For the first formula, $L_{(\cA_p/p)/\F_p}=0$ since Frobenius
acts invertibly and its differential is zero on a simplicial
polynomial resolution. Tor-independent base change modulo $p$
and the finite filtration of $A$ by powers of $p$ now give
$L_{(\cA_p/p^s)/A}=0$. Apply transitivity to the quotient by
the regular element $\xi^n$. The comparison respects the action
by naturality, and the vertex maps on the affine nerve are
ind-\'etale. The second formula follows from the arrows above.
Under the first formula, the transition from order $m$ to order
$n\le m$ is induced by inclusion of the ideals. In particular
it is zero for $m\ge2n$. This is the finite precision version of
Proposition~\ref{c:prop:localcot}.

\subsection{Comparison by the graph}

In this subsection abbreviate
\[
 X=\cX_A,\qquad S=\Sigma_{n,s},\qquad U=\mathfrak U_{n,s},
 \qquad i=i_{n,A},\qquad q=q_{n,s}.
\]
All products are over $A$ and pullbacks of complexes are derived.
Write $P=L_{S/A}$ and $\mathcal K_{n,A}=L_{\Gamma(i)}$.
The presentation in Theorem~\ref{w:th:ghost} commutes with reduction
to $A$. The regular equation $t^n$ after the localizations defining
$S$ gives
\[
 L_{S/X}=C[1],\qquad C=\mathcal E_1^{\otimes n}|_S .
\]
Indeed on the primitive atlas one first localizes the polynomial
algebra, an operation with zero relative cotangent complex,
and then takes the regular quotient. Pullback of $t^n$ along
arrows gives the indicated character.

\begin{theorem}\label{w:th:cmp}
There is a natural equivalence
\[
       q_{n,s}^*\mathcal K_{n,A}
               \xrightarrow{\ \sim\ } L_{\mathfrak U_{n,s}/\Sigma_{n,s}}
\]
compatible with the maps of cotangent complexes for changes
of $n$ and $s$. It identifies the following transitivity
triangles, displayed through their first three terms,
\begin{equation}\label{w:eq:cmptri}
\begin{array}{ccccc}
 q^*C[1] &\longrightarrow& q^*\mathcal K_{n,A}
                          &\longrightarrow& q^*P[1]\\
 \downarrow\scriptstyle{\sim} && \downarrow\scriptstyle{\sim}
                         &&\Vert\\
 L_{U/A}&\longrightarrow& L_{U/S}&\longrightarrow&q^*P[1].
\end{array}
\end{equation}
The left map takes the class of $t^n$ to that of $\xi^n$.
\end{theorem}

\begin{proof}
Choose $m\ge2n$ and write $V=\mathfrak U_{m,s}$,
$j:U\hookrightarrow V$, $w=i_{m,A}q_{m,s}:V\to X$.
The square
\begin{equation}\label{w:eq:cmpgraph}
\begin{array}{ccc}
 U &\xrightarrow{\ h=(q,j)\ }& S\times V\\
 \downarrow\scriptstyle q && \downarrow\scriptstyle{1\times w}\\
 S &\xrightarrow{\ \Gamma(i)\ }& S\times X
\end{array}
\end{equation}
is Cartesian on ordinary stacks. Indeed on the chart of $V$
pullback of $S$ imposes just $\xi^n=0$, since the required
invertibilities already hold. The same calculation applies
to the arrows. We will use the natural cotangent map of
this square, without assuming Tor-independence.

Project to the second factor in each row. Transitivity gives
a morphism of triangles
\[
\begin{array}{ccccc}
 q^*C[1]&\longrightarrow&q^*\mathcal K_{n,A}
          &\longrightarrow&q^*P[1]\\
 \downarrow &&\downarrow &&\Vert\\
 L_{U/V}&\longrightarrow& L_h&\longrightarrow&q^*P[1].
\end{array}
\]
To compare the lower row with that of \eqref{w:eq:cmptri}, put
$D=j^*L_{V/A}$ and $E=L_{U/A}$. In the derived category,
with functorial cofibres understood, we have
\begin{align*}
 L_{U/V}&=\operatorname{cofib}(D\xrightarrow{dj} E),\\
 L_h&=\operatorname{cofib}(q^*P\oplus D
                              \xrightarrow{(dq,dj)} E),\\
 L_{U/S}&=\operatorname{cofib}(q^*P\xrightarrow{dq} E).
\end{align*}
By \eqref{w:eq:localjetcmp}, $dj$ is zero and its nullhomotopy
is unique up to contractible choice. Indeed both $D$ and $E$
are lines shifted by one, so their mapping space is discrete.
Projection off $D$ now gives the morphism of triangles
\[
\begin{array}{ccccc}
 L_{U/V}&\longrightarrow&L_h&\longrightarrow&q^*P[1]\\
 \downarrow &&\downarrow &&\Vert\\
 E &\longrightarrow&L_{U/S}&\longrightarrow&q^*P[1].
\end{array}
\]
Equivalently the middle vertical map removes the summand $D[1]$
coming from the second factor. Only the left vertical map needs
to be identified with truncation. For higher $n$ truncating the
middle term could discard information about $P$.

In fact $L_{U/V}\to E$ identifies $\tau_{\ge-1} L_{U/V}$
with $E$. The truncation is the shifted conormal of $j$,
and the inverse $E\to\tau_{\ge-1}L_{U/V}$ evaluates the defining
relation $\xi^n$ on its lift to the larger ring. Thus the
identification is the identity on
$(\xi^n)/(\xi^{2n})$ since $m\ge2n$. The left composite in
the two diagrams is therefore the ordinary conormal map,
$[t^n]\mapsto[\xi^n]$, an isomorphism by \eqref{w:eq:localjetcmp}.
This proves \eqref{w:eq:cmptri} and the assertion about the
middle terms.

All maps before removing $D$ are maps of diagrams of stacks
and their transitivity triangles. The removal is natural since
the nullhomotopies on the shifted lines are unique. Increasing
$m$ gives the same comparison, by applying this observation to
the transition of charts over $U$. For two orders one can use
a common $m$ at least twice the larger order. The same diagrams
reduce in $s$, since the chart rings before reduction are
$p$-torsion free and the conormal lines commute with reduction.
This gives the stated compatibilities.
\end{proof}

\subsection{The projection and the Kodaira--Spencer map}

Take $n=1$, $m=2$. Write $S_+=\Sigma_{2,s}$ and
$r:S_+\to S$ for the first retraction. In the $p$-typical
presentation it sends $[t]+V(v)$ to $V(v)$, with $V$ here
denoting Verschiebung. The formula respects the arrows
because $t^p=0$. Set $q_+=r q_{2,s}$.

The graph extends across $S\hookrightarrow S_+$ by the map
$(r,i_{2,A}):S_+\to S\times X$. It defines a projection
\[
 \rho_\Gamma:\mathcal K_{1,A}\longrightarrow L_{S/S_+}
                       \longrightarrow \LL|_S[1],
\]
where the second arrow truncates to the shifted conormal.
Its composite with $C[1]\to\mathcal K_{1,A}$ is the identity,
by the equation $t$. On the cyclotomic side $q_+$ defines
\[
 \rho:L_{U/S}\longrightarrow L_{U/V}
                              \longrightarrow N_{1,s}[1].
\]

\begin{corollary}\label{w:cor:cmpks}
Theorem~\ref{w:th:cmp} identifies $q^*\rho_\Gamma$ with $\rho$.
In particular it gives the splitting with prescribed projection
\[
 L_{U/S}\simeq N_{1,s}[1]\oplus q^*P[1].
\]
For every representable smooth family $f:Y\to U$ the composite
\[
 \Omega^1_{Y/U}\xrightarrow{\operatorname{KS}_{/S}}
 f^*L_{U/S}[1]\xrightarrow{f^*\rho[1]} f^*N_{1,s}[2]
\]
is the obstruction obtained by evaluating
$\operatorname{KS}_{/A}$ on the cyclotomic square-zero extension
$U\hookrightarrow V$.
\end{corollary}
\begin{proof}
The morphism $(q_+,1):V\to S\times V$ extends $h$.
Its composite with $1\times w$ is $(r,i_{2,A})q_{2,s}$.
Consequently the map
\[
 L_h\longrightarrow L_{U/V}\longrightarrow N_{1,s}[1]
\]
restricts along $q^*\mathcal K_{1,A}\to L_h$ to $q^*\rho_\Gamma$,
and along $L_{U/S}\to L_h$ to $\rho$. The extra summand
$D[1]$ in the proof of Theorem~\ref{w:th:cmp} is a line shifted
by two, so every map from it to $N_{1,s}[1]$ vanishes.
The two projections therefore agree under the comparison.

By transitivity for $Y\to U\to S\to\Sp A$,
$\operatorname{KS}_{/S}$ is $\operatorname{KS}_{/A}$ followed
by the shift of the lower left arrow in \eqref{w:eq:cmptri}
pulled back to $Y$. Composing that arrow with $\rho$ gives
the class of $U\hookrightarrow V$ over $A$. This proves the
formula, with smoothness ensuring that the indicated pullbacks
along $f$ need no higher tensor terms.
\end{proof}

At arbitrary $n$ the same functoriality identifies
$\operatorname{KS}_{/S}$ with $\operatorname{KS}_{/A}$ followed
by the shifted conormal arrow into $q^*\mathcal K_{n,A}$.
In the coordinates of Theorem~\ref{w:th:ghost} this arrow is
given by $d(t^n)=nt^{n-1}\,dt$ in the first component.
Indeed the first Witt coordinate is additive, and its orbit
differential sends this expression to $nt^n=0$ on $S$.
Equivalently this calculation pulls back from the $n$th power
map on $[\mathbb A^1/\Gm]$ classifying the equation with its
line. In characteristic $p$ the arrow is zero if $p\mid n$.
Thus the comparison of complexes at all orders does not
supply the first-order projection at every order.

\subsection{A family detecting the projection}

The first projection can give a nonzero obstruction for every
prime. We use $s=n=1$ and $V=\mathfrak U_{2,1}$.
First we claim
\begin{equation}\label{w:eq:cmpfunctions}
 \im\big(\Gamma(V,\OO)\longrightarrow\Gamma(U,\OO)\big)=\F_p.
\end{equation}
Put $e=p-1$, $x_a=T^{1/p^{a+1}}-1$ modulo $p$ for $a\ge0$,
so $\bar\xi=x_0^e$. After taking invariants under the factors
away from $p$, the chart of $V$ has ring
\[
  \varinjlim_a \F_p[x_a]/x_a^{2ep^a},\qquad x_a=x_{a+1}^p .
\]
Indeed inverse Frobenius identifies the quotient by $\bar\xi^p$
with $B/pB$ and sends $\bar\xi^2$ to
$(\zeta_{p^2}-1)^{2e}$. At a finite cyclotomic level the
prime-to-$p$ factor is a finite \'etale torsor under its unit
group, so invariants remove this factor also after quotient by
the indicated power. The remaining presentation follows from
$\Phi_{p^{a+2}}$ modulo $p$. All transitions are injective.

For $a\ge1$ put $x=x_a$, $z=x^p$. Write an invariant as
$\sum_{i=0}^{p-1}(1+x)^i f_i(z)$, a free basis expansion over
$\F_p[z]/z^{2ep^{a-1}}$. The zero index is stable under every
unit, as is the sum of the others. Take $\gamma=1+cp$ with
$c=1$ for odd $p$ and $c=2$ at $2$. For $i>0$ the equation
is $(1+z)^{ci}\sigma_\gamma f_i=f_i$. Since
$\sigma_\gamma z-z$ starts in degree $p$ for odd $p$ and
degree $4$ at $2$, the substitution error on a lift of a
nonzero $f_i$ to power series has order strictly greater
than $\ord_z f_i+c$. Before truncation the difference
$(1+z)^{ci}\sigma_\gamma f_i-f_i$ therefore starts in
degree $\ord_z f_i+c$, with leading coefficient $i$ times
that of $f_i$ for odd $p$, and the same coefficient at $2$.
Vanishing after truncation gives
\[
                 \ord_z f_i\ge 2ep^{a-1}-c .
\]
For odd $p$, and at $2$ for $a\ge2$, these terms vanish on
$U$, where $x^{ep^a}=0$. Descend successively to the zero
index. At odd $p$ this leaves $\F_p[x_0]/x_0^e$ on $U$,
whose invariant elements are constants by the tame action
on the first nonconstant term. At $2$ the remaining invariant
in $\F_2[x_1]/x_1^4$ has zero linear coefficient by the
substitution $x_1\mapsto x_1/(1+x_1)$, proving \eqref{w:eq:cmpfunctions}.

Choose $a_0\in\F_p$ different from $0,1728$ and put
\[
 \eta=\left(\prod_{\omega\in\mu_e(\Z_p)}
                    \sigma_\omega x_1\right)^e,\qquad J=a_0+\eta
                 \quad\text{on }U .
\]
Here the substitutions are supported at $p$.
The product is tame invariant. A principal unit congruent to
$1$ modulo $p$ changes each factor by a multiple of $x_1^p$.
Since $\eta$ has order $e^2$ in $x_1$ and $e^2+e=ep$, it
is invariant on $U$, nonzero and nilpotent. By
\eqref{w:eq:cmpfunctions} the boundary
$\delta J\in H^1(U,N_{1,1})$ for the square-zero extension
is nonzero. The map $J:U\to\mathbb A^1_{\F_p}$ has derived
differential $\OO_U\to L_{U/\F_p}$. Evaluating it on the extension
class gives $\delta J$, since this is the obstruction to
lifting the map to the affine line. On the chart choose
any lift $\widetilde J$. Differences
$\sigma_u(\widetilde J)-\widetilde J$ on the arrows represent both
classes. Thus the obstruction is visible on the relation
even though the chart itself admits a lift.

Let $f:Y\to U$ be the pullback of the elliptic family
$y^2+xy=x^3-36x/(j-1728)-1/(j-1728)$ by this parameter.
The identities
\[
        c_4=\frac{j}{j-1728},\qquad
        \Delta=\frac{j^2}{(j-1728)^3}
\]
give a smooth section of the $j$-map on the indicated
open even at $2,3$, where one may take $a_0=1$. Hence its
Kodaira--Spencer vector in the $j$-coordinate generates
$R^1 f_*T_{Y/U}$, also after forgetting the origin.
Indeed evaluation of global vector fields at the origin
is an isomorphism on each fibre, so the sequence for
the marked point leaves $H^1$ unchanged (Section~\ref{c:sec:families}).
Under the edge map
\[
 H^2(Y,T_{Y/U}\otimes f^*N_{1,1})\longrightarrow
 H^1(U,R^1 f_*T_{Y/U}\otimes N_{1,1})
\]
the class of Corollary~\ref{w:cor:cmpks} maps to $\delta J$ in
this basis. Indeed the class is the product of the pulled-back
Kodaira--Spencer vector with $f^*(\delta J)$ by transitivity,
and truncation to $R^1 f_*$ gives the stated formula since
higher direct images vanish. Thus the obstruction is nonzero
even for the underlying family of smooth proper curves.

\secmark{A global deformation problem on the cyclotomic quotient}
 {Global deformations}\label{w:sec:globaldeform}

The comparison at finite precision comes from a morphism on
the entire cyclotomic quotient once we allow a target recording
all finite reductions. We determine its marked square-zero
extensions. The correction for general coefficients is a
derived inverse limit of torsion groups. We will see why a
product and a direct sum, both with zero Tate module, can give
different answers. A divisible torsion module detects the
failure of any ordinary cotangent description for unrestricted
coefficients.

\subsection{The map and its thickenings}

Put $K=B\otimes\Q$ and
\[
  \cS=[\Sp B/\underline G],\qquad \cS_N=\cS\times\Sp(\Z/N),
  \qquad
  \cT^{\rm f}(R)=\prod_p\lim_s\cT(R/p^sR).
\]
Here the limit of groupoids includes the transition isomorphisms.
We use ordinary quotient rings, even on rings with torsion.
This defines an fpqc stack since a faithfully flat covering
remains so after reduction. The stack is terminal on rational
algebras and agrees with $\cT$ on $p$-nilpotent rings.
Since $\cS_{p^s}=\mathfrak U_{1,s}$, the $q_{1,s}$ define
a single morphism
\begin{equation}\label{w:eq:defglobalmap}
                     Q:\cS\longrightarrow\cT^{\rm f}.
\end{equation}
Indeed on an $R$-point one forms the comparison on each
reduction. Conversely a map to $\cT^{\rm f}$ determines these
comparisons by restricting to $p^s$-torsion test rings.
This map cannot come from a map $\cS\to\cT$,
as the latter would give a single line on $\cS$ reducing
to the conormal at every precision (Corollary~\ref{c:cor:noalgebraicline}).

A coefficient $M$ on $\cS$ means a quasi-coherent module,
equivalently a $B$-module with discrete continuous semilinear
$G$-action. Consider square-zero thickenings of $\cS$ over
$\Z$ in fpqc stacks with affine diagonal and an affine fpqc
atlas. The reduction and its ideal $M$ are marked. We also
consider thickenings with a map to $\cT^{\rm f}$ and a specified
identification with $Q$ on reduction. Write $\cD_Q(M)$ for
the latter groupoid. Isomorphisms respect all markings.
We work in the derived category of these coefficients. On a
module $\RG(\cS,-)$ is computed by continuous group cochains.
Indeed locally constant cochain functors are exact, and
positive cohomology is effaced by embedding in the module
of locally constant functions on $G$ coinduced from the
underlying $B$-module, by the usual contracting homotopy.

\begin{lemma}\label{w:lem:defatlas}
Every such thickening of $\cS$ over $\Z$ is canonically
a quotient $[\Sp B'/\underline G]$ for an equivariant square-zero
extension $B'\to B$ by $M$. Its groupoid is equivalent to
that of module extensions of $\Omega=\Omega^1_{B/\Z}$ by $M$
on $\cS$. Forgetting the map to $\cT^{\rm f}$ from $\cD_Q(M)$
admits a functorial section.
\end{lemma}

\begin{proof}
Lift the finite quotient torsors of $\Sp B\to\cS$ to the
thickening. They lift uniquely with their markings, by invariance
of finite \'etale algebras under nilpotent thickening on the
atlas and its relations \cite[Tag 09ZL]{Stacks}. Their inverse
limit is an affine fpqc $\underline G$-torsor. Indeed the
coordinate algebras are a filtered union of faithfully flat
algebras with faithfully flat transitions, and the torsor
identities pass to the limit.

Its total stack is a square-zero thickening of $\Sp B$ and
is affine. To see this last point take an affine fpqc atlas
$\Sp R$ of the total stack, with reduction $\Sp R_0$.
On its affine nerve the ideal has the Amitsur complex of
$M$ for $B\to R_0$. Thus the global functions $B'$ surject
onto $B$ with kernel $M$, since this complex has zero $H^1$.
Moreover $M\otimes_B R_0\to\ker(R\to R_0)$ is an isomorphism
by descent. Hence $R$ is faithfully flat over $B'$ by the
nilpotent flatness criterion \cite[Tag 051C]{Stacks}.
The map from $R\otimes_{B'}R$ to the ring of the relation
is an isomorphism on reduction and on the ideals, so is an
isomorphism. This proves affineness. Uniqueness of the lifted
torsors applies also to arrows, giving the assertion on marked
presentations.

The cotangent complex on the cyclotomic nerve is $\Omega$ in
degree zero (Sections~\ref{c:sec:chart}--\ref{c:sec:normalized}). In fact the vertex maps are
ind-\'etale and the conormal calculation on $B$ gives
\[
    \Omega=K/\mathfrak D,\qquad
    \mathfrak D=\sum_p(\zeta_p-1)^{-1}B .
\]
Use the natural action on differentials. The module extension
attached to $B'$ is
\[
 0\longrightarrow M\xrightarrow{d}\Omega^1_{B'/\Z}\otimes_{B'} B
                   \longrightarrow\Omega\longrightarrow0 .
\]
Injectivity follows by transitivity from $H^{-1}(L_{B/\Z})=0$.
Conversely, for a module extension $E\to\Omega$ take the ring
$\{(b,x)\in B\oplus E:x\mapsto db\}$ with square-zero
multiplication on the second summand. The universal derivation
gives the comparisons in both directions. Each is the identity
on the kernel and quotient, proving the equivalence on groupoids.

For the section put $M_s=M/p^sM$ at $p$.
The kernel of $B'/p^s\to B/p^s$ is $M_s$ by flatness of $B$
over $\Z$. There is a unique equivariant map
\[
                 A_{p,2}/p^s\longrightarrow B'/p^s
\]
lifting the residue map. In the cyclotomic presentation it
suffices to lift $B$ through the group ring $\Z[\Q]$,
where $T^a\mapsto\exp(2\pi i a)$, killing the square of the
kernel and $p^s$ (Theorem~\ref{c:th:univ} and \eqref{c:eq:finchart}). The map
sends $T^a$ for $a\in\Q$ to the $p^s$th power of any lift
of $\exp(2\pi i a/p^s)$. The power
kills the ambiguity because the ideal is square-zero and
annihilated by $p^s$. These maps give the desired section
by composition with $r q_{2,s}$ from Section~\ref{w:sec:cmp}.
Uniqueness of the ring maps gives compatibility in $s$.
A map of coefficients acts by pushout of the ring extension
and pullback of its lift along the induced map of quotients.
Uniqueness gives compatibility with these operations as well.
\end{proof}

\subsection{The torsion complex and the lifting functor}

Write $B$, $K/B$ also for the corresponding sheaves with their
ordinary coefficient actions. Define
\begin{equation}\label{w:eq:defglobalcomplex}
 \cD=\Omega\ \oplus\ (K/B)[-1]\ \oplus\
                     \bigoplus_p\bigoplus_{a\ge1} B/pB .
\end{equation}
For a complex $C$ of abelian groups let $\mathcal P(C)$ denote
the Picard groupoid of its truncation in degrees $-1,0$.
Explicitly its objects are degree-zero cocycles and an arrow
is a degree-minus-one primitive of their difference, modulo
boundaries. Write $\mathbf{R}\Hom$ for derived global Hom.

The boundedness condition below enters only when we compare
ordinary with derived reductions. At each prime their difference
is controlled by the tower $M[p^s][1]$ with transition $p$,
as computed in \eqref{w:eq:defdefect}. Proposition~\ref{w:prop:defnogo}
shows what fails for general coefficients. Theorem~\ref{w:th:derivedtarget}
retains the derived reductions and applies to all $M$.

\begin{theorem}\label{w:th:defglobal}
The complex $\cD$ is characterized by vanishing after
rationalization and its compatible derived restrictions
\begin{equation}\label{w:eq:defrestr}
 \cD|_{\cS_{p^s}}\simeq q_{1,s}^*\cK
                      \simeq L_{\cS_{p^s}/\Sigma_{1,s}} .
\end{equation}
Suppose that, for each $p$, the $p$-primary torsion of $M$
is killed by some power of $p$, allowed to depend on $p$.
Then there is a natural equivalence
\begin{equation}\label{w:eq:defexal}
 \cD_Q(M)\simeq
       \mathcal P\big(\mathbf{R}\Hom_{\cS}(\cD,M[1])\big).
\end{equation}
Forgetting the lift of $Q$ uses the inclusion $\Omega\to\cD$,
and the section of Lemma~\ref{w:lem:defatlas} uses the projection
$\cD\to\Omega$. The latter projection reduces to the graph
projection of Corollary~\ref{w:cor:cmpks}.
\end{theorem}

\begin{proof}
\smallhead{Reconstruction}
The derived reductions of $\Omega$ and $K/B$ are respectively
$\Omega[p^s][1]=N_{1,s}[1]$ and $(B/p^s)[1]$, by divisibility.
For $B/pB$ retain the resolution by multiplication by $p$.
Thus \eqref{w:eq:defrestr} follows from Theorems~\ref{w:th:ghost}
and~\ref{w:th:cmp}, with the indicated first projection.
For any complex $C$ on $\cS$ with $C\otimes\Q=0$ we have
\[
 C\simeq C\otimes_B^{\mathbf L}(K/B)[-1]
   \simeq \varinjlim_{N} (C\otimes_B^{\mathbf L}B/N)[-1].
\]
The first formula uses the triangle for $B\to K$, the second
the presentation of $K/B$ by $b\bmod N\mapsto b/N\bmod B$.
For $N\mid L$ the transition is obtained from the restriction
at $L$ by tensoring over $B/L$ with $B/N\to B/L$,
$b\mapsto (L/N)b$. Thus the maps are determined by the
compatible derived restrictions, which one recovers at general
$N$ by the Chinese remainder theorem. This proves uniqueness
with the comparisons specified. Here the comparisons are
coherent in the derived category enhanced by complexes,
and the filtered colimits are derived colimits.

\smallhead{The fibre over a fixed thickening}
For a complex $D$ of coefficients write
\[
 \Theta_p(D)=\RG(\cS,D)[1]\ \oplus\
      \prod_{a\ge1}\cofib\big(p:\RG(\cS,D)\to\RG(\cS,D)\big).
\]
The products in this formula are products of complexes of
abelian groups. For arbitrary $M$, without a boundedness
condition, the fibre of the forgetful map is
\begin{equation}\label{w:eq:defactual}
 \mathcal P\left(\prod_p R\!\lim_s\Theta_p(M_s)\right).
\end{equation}
Indeed, use the section above and take the difference from it
in the commutative gerbe $\cT=B\HH$. At precision $p^s$ a
difference is a $W_p^\times$-torsor with a trivialization of
its Frobenius pushforward, marked trivial on reduction. This
uses the presentation $\HH=\ker(F:W_p^\times\to W_p^\times)$
and faithful flatness of $F$ (Sections~\ref{c:sec:big} and~\ref{c:sec:obstruction}).

On the lifted affine chart choose an orientation lifting the
given one on reduction. Such choices exist. Over a faithfully
flat trivializing ring lift each Witt coordinate of the chosen
section. The discrepancies lie in an additive kernel, so can
be killed coordinate by coordinate by exactness of the
Amitsur complex. In coordinates of the Witt difference from
$1$, the kernel is $\prod_{i\ge0}M_s$ with addition, and
Frobenius acts by
\[
                  (b_i)_{i\ge0}\longmapsto(p b_{i+1})_{i\ge0}.
\]
Indeed the linear part of ghost $i$ at additive zero is
$p^i b_i$. The calculation over the universal torsion-free
ring gives the equality of integral linear terms.

Consequently the orientation arrows form an additive
one-cocycle $a$, and the trivialization is a zero-cochain $b$
with $db=F(a)$. Changes of orientation add $(dh,F(h))$.
These are exactly the objects and arrows of
$\mathcal P(\Theta_p(M_s))$, using $(b,-a)$ in the usual
cone convention. The coordinates are dual to
the graph frames of Theorem~\ref{w:th:ghost}. In fact at $V(1)$
the unit variation $h$ in Witt differences pairs with
$\eta_{p^a}$ as $h_a$ for $a\ge0$. For $a\ge1$ the form
$\omega_{p^a}/c_{p^a}$ on the centre in the variable $v$
of $V(v)$ is
\[
        \frac{\mathrm d w_{p^{a-1}}(v)}
             {p^{a-1}w_{p^{a-1}}(v)} .
\]
It pairs with a Witt difference at $v=1$ as its coordinate
$a-1$. These identities follow before reduction from the
ghost formula. Thus the index $a$ of the displayed cofiber
corresponds to the graph summand for $p^a$.

On each affine nerve term
the coordinates are independently locally constant, so one
takes the product \emph{after} forming the cochains for each
coordinate. This avoids any assertion about exact products
in the category of discrete $G$-modules. Finally the cochains
reduce surjectively as $s$ decreases, by lifting their finitely
many values in each coordinate. Compatible objects up to
isomorphisms may be made strictly compatible by lifting the
changes of orientation successively. These termwise surjective
towers compute derived limits, proving \eqref{w:eq:defactual}.
The description is functorial in the thickening since all
kernel calculations use only $M_s$. In particular the section
identifies the total groupoid with the product of this fibre
and the absolute module extension groupoid.

\smallhead{Passage to derived reduction}
Put $M_s^{\mathbf L}=\cofib(p^s:M\to M)$.
Writing $\cD'=\cD/\Omega$ for the complementary summands
in \eqref{w:eq:defglobalcomplex}, we have
\begin{equation}\label{w:eq:defderived}
 \mathbf{R}\Hom_{\cS}(\cD',M[1])
          \simeq \prod_p R\!\lim_s\Theta_p(M_s^{\mathbf L}).
\end{equation}
For $(K/B)[-1]$ use its filtered presentation above and
the two-term resolution of $B/p^s$ to get the first summands
$\RG(\cS,M_s^{\mathbf L})[1]$, with the reduction transitions.
Each $B/pB$ contributes $\cofib(p:\RG(\cS,M)\to\RG(\cS,M))$.
In this last expression one can replace $M$ by the tower
$M_s^{\mathbf L}$ and take the derived limit. Indeed after
forming the cofiber of $p$ the extra source terms of
$p^s:M\to M$ have transition multiplication by $p$, which
is nullhomotopic on the cofiber of $p$. Their derived limit
is zero. This proves \eqref{w:eq:defderived}.

The fibre of $M_s^{\mathbf L}\to M_s$ is $M[p^s][1]$,
with transition multiplication by $p$. Hence the precise
correction from \eqref{w:eq:defderived} to the complex in
\eqref{w:eq:defactual} is the fibre
\begin{equation}\label{w:eq:defdefect}
                \prod_p R\!\lim_s\Theta_p(M[p^s])[1].
\end{equation}
If $p^{e_p}$ kills the $p$-primary torsion, the map
$p^{e_p}:M[p^{s+e_p}]\to M[p^s]$ is zero for every $s$.
Thus the tower at each fixed $p$ is pro-zero, so this fibre
vanishes. No common bound on the $e_p$ is needed.
The absolute module extension groupoid is
$\mathcal P(\mathbf{R}\Hom_{\cS}(\Omega,M[1]))$ by the
description of extensions in an abelian category. Together
with Lemma~\ref{w:lem:defatlas} this gives \eqref{w:eq:defexal}.
\end{proof}

\subsection*{The torsion tower beyond the bounded case}

Fix a prime $p$. Unlike reduction modulo $p^s$, the transition
in the torsion tower sends $x$ to $px$. Put
\[
 A_p(M)=R\!\lim_s\RG(\cS,M[p^s]),\qquad
             M[p^{s+1}]\xrightarrow{p}M[p^s].
\]

\begin{addedprop}\label{w:prop:tatecomparison}
The comparison of the complexes in \eqref{w:eq:defderived}
and \eqref{w:eq:defactual} is an equivalence if and only if
$A_p(M)=0$ for every $p$. In particular this vanishing suffices
for \eqref{w:eq:defexal}. When $M$ is coinduced from a discrete
$B$-module $N$, the condition is precisely
\[
 \lim_s N[p^s]=0,\qquad \lim\nolimits_s^1 N[p^s]=0
                       \quad\text{for all }p .
\]
\end{addedprop}
\begin{proof}
In the derived category of abelian groups the fibre
\eqref{w:eq:defdefect} is
\[
 \prod_p \left(A_p(M)[2]\ \oplus\
     \prod_{a\ge1}\cofib\big(p:A_p(M)\longrightarrow A_p(M)\big)[1]
      \right).
\]
Indeed derived limits commute with products and fibres, and
therefore with finite cofibres by stability. In particular
$A_p(M)[2]$ is a retract of the fibre. This proves both
implications at the level of complexes. For the implication
about groupoids apply the Picard truncation and the splitting
in Lemma~\ref{w:lem:defatlas}.

In the coinduced case take $M$ to be the locally constant
functions $f:G\to N$ with
\[
        (b f)(g)=g(b)f(g),\qquad (h f)(g)=f(gh).
\]
The $p^s$-torsion consists of the functions into $N[p^s]$.
Evaluation at the identity on invariants gives
$\RG(\cS,M[p^s])\simeq N[p^s]$ in degree zero. Indeed
the homogeneous cochains identify by evaluation with all
locally constant functions $G^{q+1}\to N[p^s]$ in degree $q$,
with alternating omission differential. Inserting the identity
as first argument contracts the augmented complex. The derived
limit is therefore represented in degrees $0,1$ by
\[
 \prod_{s\ge1} N[p^s]\longrightarrow\prod_{s\ge1} N[p^s],
        \qquad (x_s)_s\longmapsto(x_s-px_{s+1})_s .
\]
This is the fibre of identity minus the shift on the product,
whose kernel and cokernel give the two asserted groups.
\end{proof}

\smallhead{Two coefficients with zero Tate module}
For a fixed $p$ compare the $B$-modules
\[
 N_{\Pi}=\prod_{n\ge1} B/p^nB,\qquad
 N_{\oplus}=\bigoplus_{n\ge1} B/p^nB.
\]
Give both the discrete topology and coinduce as above. For a fixed $n$
the tower of torsion in $B/p^nB$ is pro-zero, since $n$
successive transitions have zero composite. Thus both ordinary
limits vanish by projection onto each component. For $N_{\Pi}$
both derived groups vanish as well, since the two-term complex
is a product of the acyclic complexes for the individual
components. All other primes contribute zero. This supplies
an example of \eqref{w:eq:defexal} with unbounded torsion.

For $N_{\oplus}$ put $y_s=1\bmod p^s$ in summand $s$, zero
elsewhere. If $y_s=x_s-px_{s+1}$, then
\[
 x_1=y_1+p y_2+\cdots+p^{n-1}y_n+p^n x_{n+1}
                       \quad(n\ge1).
\]
Its component $n$ would be $p^{n-1}\bmod p^n$ for every $n$,
contradicting finite support. Thus $\lim^1_s N_{\oplus}[p^s]$
is nonzero. After coinduction this gives a class in degree
$-1$ of the comparison fibre, through the summand $A_p(M)[2]$.
It survives as an automorphism on the derived side which
becomes trivial on the ordinary side. Indeed the complex in
\eqref{w:eq:defactual} has no cohomology in degree $-2$, so
the long exact sequence gives injectivity from degree $-1$ of
the fibre to degree $-1$ of \eqref{w:eq:defderived}.

\smallhead{The universal class at a fixed exponent}
Put $\Lambda_N=\Omega[N]$ on $\cS_N$, also viewed on $\cS$.
The absolute extension of Lemma~\ref{w:lem:defatlas}
associated to the identity on $\Lambda_N$ has ring
\[
  E_N=\{(b,x)\in B\oplus\Omega:\ Nx=db\}.
\]
It corresponds to $0\to\Lambda_N\to\Omega\xrightarrow N\Omega\to0$.
With the lift supplied by that lemma its class is
\[
 \cD\longrightarrow\Omega\longrightarrow
           \cofib(N:\Omega\to\Omega)=\Lambda_N[1].
\]
The last arrow is the connecting map of the displayed
extension. To fix its sign, in the cone convention
$d(y,x)=(dy+Nx,-dx)$ identify $\Lambda_N[1]$ with the
cone by $k\mapsto(0,-k)$, so the boundary has the positive
extension convention. Thus the specified class
is recovered from an equation on the global quotient.
Every absolute extension by an $N$-torsion module is its
pushout along a unique map $\Lambda_N\to M$, by multiplying
lifts in the module extension by $N$ (Theorem~\ref{c:th:normalized}).
The functorial lift respects these pushouts. Other choices of
lift are measured by \eqref{w:eq:defactual}.

\subsection{Derived coefficient tests and families}

There is an all-coefficient version if one retains the linear
complexes before taking groupoids. Denote the complex inside
\eqref{w:eq:defactual} by $T(M)$. Choose an exact sequence
$0\to V_1\to V_0\to M\to0$ of coefficients with $V_i$ flat
over $\Z$. For example take $V_0$ free over $B$ on the set
of elements of $M$ with its induced action. Then
\[
 \cofib\big(T(V_1)\longrightarrow T(V_0)\big)
          \simeq \mathbf R\Hom_{\cS}(\cD',M[1]).
\]
Indeed the terms are covered by Theorem~\ref{w:th:defglobal},
and taking the cofiber before reduction gives exactly the
derived coefficient in \eqref{w:eq:defderived}. This procedure
is independent of the resolution. Its comparison with the
ordinary fibre has the explicit defect \eqref{w:eq:defdefect}.

\begin{corollary}\label{w:cor:defmapping}
For any bounded below complex $M$ of coefficients let $M_{p^s}^{\rm der}$
denote derived restriction to $\cS_{p^s}$. Restriction induces
an equivalence
\begin{equation}\label{w:eq:defmapping}
 \mathbf R\Hom_{\cS}(\cD,M)\simeq
 \prod_p R\!\lim_s
 \mathbf R\Hom_{\cS_{p^s}}\!
       \left(L_{\cS_{p^s}/\Sigma_{1,s}},M_{p^s}^{\rm der}\right).
\end{equation}
\end{corollary}
\begin{proof}
Apply derived Hom to the filtered presentation of $\cD$ in
the reconstruction argument. The dual of $(B/N)[-1]$ is
$B/N$ by the two-term resolution. The dual of the transition
from $N$ to $L$ is reduction modulo $N$, as one sees by
lifting the transition with multipliers $1,L/N$ in the two
degrees. Thus each term on applying Hom is derived Hom on
$\cS_N$ between the two restrictions, by adjunction.
The map from $\cD\otimes_B^{\mathbf L}(B/N)[-1]$ to $\cD$
is induced by the boundary for multiplication by $N$, dual
to $B\to B/N$. The resulting comparison is therefore
restriction itself. Decompose by primes and use
\eqref{w:eq:defrestr}.
\end{proof}

For a smooth representable $f:Y\to\cS$ the map
\[
 \Omega^1_{Y/\cS}\xrightarrow{\operatorname{KS}_{/\Z}}
       f^*\Omega[1]\longrightarrow f^*\cD[1]
\]
restricts to the Kodaira--Spencer map over $\Sigma_{1,s}$
at each precision. Indeed $Y$ and $\cS$ are flat over $\Z$,
so transitivity commutes with the reductions. Now apply the
left square of \eqref{w:eq:cmptri}. Consequently evaluation
against a map $\cD\to M[1]$ reduces to evaluation against
the corresponding system in \eqref{w:eq:defmapping}. In this
statement one retains derived reduction of $M$ even when
the family is flat.

\subsection{Two tests of the construction}

\begin{proposition}\label{w:prop:defnogo}
No complex on $\cS$ gives \eqref{w:eq:defexal} naturally for
all $M$ with the ordinary finite reductions in \eqref{w:eq:defglobalmap}.
\end{proposition}
\begin{proof}
Put $J=K/B$ with its ordinary action. The fibre
\eqref{w:eq:defactual} is trivial on $J$, since $J$ is divisible.
The absolute extension groupoid on $J$ has no nonidentity
automorphisms either. Indeed $\Hom_{\cS}(\Omega,J)=0$.
A map on the $p$-primary parts gives compatible maps
$\Omega[p^s]\to J[p^s]$, hence on taking Tate modules
a $G$-equivariant map from $\pi_p^{-1}\widehat B_p$ with
action $u_p\sigma_u$ to $\widehat B_p$ with its ordinary action,
where $\pi_p=\zeta_p-1$ (Sections~\ref{c:sec:normalized} and~\ref{c:sec:derived}). Its multiplier
$z$ satisfies $\sigma_u(z)=u_p z$. Project to each finite
$p$-power level $r\ge1$ by normalized trace, keeping the roots
of order prime to $p$. This projection is integral since at
level $l\ge r$ it retains exactly the monomials
$\zeta_{p^l}^i$ with $p^{l-r}\mid i$. The unit supported at $p$
with component $1+p^r$ fixes the projected coefficients,
forcing the projection of $z$ to vanish. These projections
converge to the identity by density. The map is therefore zero
at every finite level.

On the other hand $M=B/pB$ has a nonzero class of lifts
of the split thickening, from the invariant $1$ in the first
degree-zero Witt coordinate of \eqref{w:eq:defactual}. Indeed
$pM=0$, so no change of orientation alters this coordinate.
These classes are compatible at all precisions at $p$.
Nor can an automorphism of the underlying extension identify
this lift with the zero lift, since $\Hom_{\cS}(\Omega,M)=0$
by divisibility of $\Omega$.
The resulting class becomes trivial in $\cD_Q(J)$ under
$b\bmod p\mapsto b/p\bmod B$. For any representing complex,
the sequence
\[
             0\longrightarrow B/pB\longrightarrow J
                     \xrightarrow p J\longrightarrow0
\]
would force injectivity on isomorphism classes at the first
map by the long exact sequence, since the automorphism group
at the last term is zero. This proves the assertion.
\end{proof}

\begin{proposition}\label{w:prop:defnonconstant}
The lift to $\mathfrak U_{2,s}$ used for the projection can
be distinguished from the lift by a constant character of $G$
already at $s=1$, with the comparison on reduction fixed.
The difference of their first lines at the full tower of
precisions has exact order $p$ as a marked first-order class.
\end{proposition}
\begin{proof}
Put $\pi_p=\zeta_p-1$. In the neutral frame the original comparison has first
multiplier $u_p\pi_p/\sigma_u(\pi_p)$. Recall the change of
frame of Theorem~\ref{c:th:glift}. For odd $p$ put
\[
 \beta=\frac1{p-1}\sum_{\delta\in\mu_{p-1}(\Z_p)}
          \delta\,\sigma_\delta(\pi_p^{-1}),\qquad b=\pi_p\beta .
\]
Then $b\equiv1\bmod\pi_p$, and the change by $b$ turns the
multiplier into the principal unit character $\langle u_p\rangle$.
At $2$ take $b=1$, $\beta=1/\pi_2$ and the character $u_2$.
These are changes and characters in $\HH$, since the divided
powers of $b-1$ and of the character minus one are integral.
The resulting character gives the alternative lift on every
chart via the neutral object.

Set $Y=T^{1/p}$ and lift $b$ by any polynomial $b(Y)$
over $\Z_p$ with $b(\zeta_p)=b$. In the rational third jet
put $z=\log T$, so $\sigma_u(z)=u_pz$, and use the separable constant lift of
$\zeta_p$, so $Y=\zeta_p\exp(z/p)$. We have
\[
 \xi b(Y)=\frac{T-1}{Y-1}b(Y)
       =\beta z(1+\lambda z)\bmod z^3,\qquad
 \lambda=\frac12+\frac{\zeta_p}{p}
                      \left(\frac{b'(\zeta_p)}b-\frac1{\pi_p}\right).
\]
At $2$ use $b(Y)=1$, giving $\lambda=1/4$. The first line
of the Witt lift has multiplier $\sigma_u(\xi)/\xi$.
Changing its frame by $b(Y)$ and dividing by the constant
character therefore gives the additive cocycle
\[
        u\longmapsto u_p\sigma_u(\lambda)-\lambda
                 \quad\text{in }\pi_p^{-1}\widehat B_p
\]
in the fractional coordinate of $z$. The ratio was integral
before taking this coordinate. Since $p\lambda$ is in the
lattice, the class is killed by $p$. For the unit supported
at $p$ with component $1+p$ the value is $p\lambda$, and
$\pi_p p\lambda$ reduces to $-1$ at every geometric point
over $p$, including at $2$. This unit acts trivially on the
geometric fibre of the lattice, so a coboundary would give
zero there. This proves both claims.
\end{proof}

\secmark{A derived target for the deformation functor}{The derived target}\label{w:sec:derivedtarget}

We now realize \eqref{w:eq:defmapping} by actual lifts over a
target that retains derived reductions. This clarifies which
part of the ordinary obstruction in Proposition~\ref{w:prop:defnogo}
comes from discarding homotopies. We also remove the choice
of the compatible primitive roots from the definition of the
base point.

\subsection{The choice of cyclotomic coordinate}

The ring $B$ is the integral closure of $\Z$ in the extension
of $\Q$ generated by all roots of unity, and $\underline G$
is the group of the extension with its profinite topology.
Replacement of an algebraic closure induces an isomorphism
of these quotient presentations, unique up to the action
arrows. At $p$ use the tilt and its Witt vectors from
Section~\ref{w:sec:cmp}, with the specialization
$\theta:\cA_p\to\widehat B_p$ and $I_p=\ker\theta$.
The Witt section $\lambda_p$ is determined by the ring
Frobenius and its powers since $\cA_p$ has no $p$-torsion.
In the first $p$-typical factor take the image under
$\lambda_p$ of a generator of $I_p$ and in each other
factor take the unit. Reduce to the required order and
precision. The calculation with $\xi$ in
Section~\ref{w:sec:cmp} proves that this is a point in the
required neighbourhood. Replacing $\xi$ by $b\xi$ changes
the point by the arrow $\lambda_p(b)$ in the first factor.
For two successive changes these arrows compose by the ring
law. They commute with the action arrows by the formula for
$b_u$ there. Thus the chosen presentation realizes a
point defined by the ideal with its maps, also on the
relations. The same applies to the first retraction, since
it is defined by the Witt operations. This is independence
by specified isomorphisms. The point can still have
automorphisms.

\subsection{Coherent lifts}

For a finite divisor-closed set $J$ containing $1$, write
$\cT_J^{\rm cut}$ for the centre of Section~\ref{w:sec:ghost}
retaining just the coordinates in $J$ and imposing the
corresponding finitely many unit conditions. This notation
refers to truncation of Witt vectors, independently of
the order of a thickening. Its atlas is a localization of
a polynomial scheme and its group is smooth affine of finite
presentation. We use its derived quotient with the same
smooth presentation on simplicial commutative rings.
For such a ring $R$ use the target
\begin{equation}\label{w:eq:targetdef}
 \mathbf T(R)=
  \prod_p\operatorname*{holim}_{s,J}
    \cT_J^{\rm cut}\big(R\otimes_\Z^{\mathbf L}\Z/p^s\big).
\end{equation}
All limits of spaces retain the transition homotopies. Maps
from the quotients in this section are computed by descent
on the affine nerve, using the restriction of $\mathbf T$
to ordinary rings.

\smallhead{Two facts on derived rings and finite quotients}
We recall precisely the infinitesimal input used here. If a
simplicial ring $D$ has only $\pi_0=D_0$ and $\pi_1=D_1$,
its first Postnikov invariant exhibits it as
\[
      D\simeq D_0\times^h_{D_0\oplus D_1[2]}D_0 ,
\]
with maps given by a derivation and the zero derivation
\cite[Lemma 2.2.1.1]{HAG}. The notation $\oplus$ in this
display denotes a split square-zero algebra. More generally
consider a ring $A$ and maps $A\rightrightarrows A\oplus P[1]$
given in this way, for a connective module $P$. For a
finite smooth quotient presentation as above, with stack
$Z$ and point $x$ over $A$, lifts of $x$ to the homotopy
pullback form the space of nullhomotopies of
\[
               x^*L_Z\longrightarrow L_A\longrightarrow P[1]
\]
over the given base. This is the infinitesimal pullback
property of derived Artin stacks
\cite[Proposition 1.4.2.5 and Corollary 2.2.3.3]{HAG}.
Indeed evaluation on this square gives a homotopy pullback
of spaces. In the fibre over $x$ its two maps give the
displayed derivation and zero, so a point of the fibre is a
path between them. We apply this result separately at each
finite cut $J$.

\smallhead{Descent and ordinary reduction}
We justify fpqc descent for this restriction. For ordinary $R$
put $D=R\otimes_\Z^{\mathbf L}\Z/p^s$. Its only possible
homotopy groups are $D_0=R/p^s$ and $D_1=R[p^s]$. Both
commute with flat base change in $R$. Apply the two facts
with $A=D_0$ and $P=D_1[1]$ over $\Z/p^s$. For a point $x$
of the finite quotient over $D_0$ its space of refinements
is the space of paths to zero of the induced map
$x^*L\to D_1[2]$.
This description commutes with flat base change. The finite
cotangent is perfect, so the mapping spaces satisfy descent
by the Amitsur calculation, and the same holds for the path
spaces. The ordinary quotient satisfies fpqc descent for
torsors with equivariant maps. This proves descent at each
finite level and hence for the limit.

For an ordinary ring, passing to $\pi_0$ of the argument of
each finite stack gives a map to $\cT^{\rm f}(R)$.
Indeed compatible systems of ordinary finite presentations
are the full presentation. To see this on an affine base,
take the inverse limit of their frame torsors. The projections
on the groups of Witt units are smooth surjections. They are
open localizations of coordinate projections, and a unit
over a field extends successively, since each new ghost
has invertible leading coefficient or is a power of an
earlier nonzero ghost in that field. Thus the frame torsors
have faithfully flat affine transition maps. Their limit
trivializes all frames fpqc locally. Objects and arrows in
frames are determined by their finite coordinates, giving
the asserted equivalence by descent. On the flat affine
nerve of $\cS$ the derived reductions are ordinary. Thus
$Q$ defines a map $\mathbf Q:\cS\to\mathbf T$.

For an arbitrary coefficient module $M$ let
$\operatorname{Def}_{\mathbf Q}(M)$ be the space of marked
square-zero thickenings of Lemma~\ref{w:lem:defatlas} together
with a lift of $\mathbf Q$ to the thickening. More explicitly,
over a marked extension take the homotopy fibre of restriction
of maps into \eqref{w:eq:targetdef} at $\mathbf Q$.
The underlying thickenings are still ordinary. The rings used
to test maps out of them in \eqref{w:eq:targetdef} need not be.
Write $\operatorname{Map}$ for the derived mapping space of
modules.

\begin{theorem}\label{w:th:derivedtarget}
For every quasi-coherent $M$ on $\cS$ there is a natural
equivalence of spaces
\begin{equation}\label{w:eq:derivedtarget}
 \operatorname{Def}_{\mathbf Q}(M)\simeq
             \operatorname{Map}_{\cS}(\cD,M[1]).
\end{equation}
The map forgetting the lift is restriction along
$\Omega\to\cD$. Over a fixed extension, passage to ordinary
reductions induces on differences of lifts the map
\eqref{w:eq:defderived} to \eqref{w:eq:defactual}, before
truncation to the groupoid on the ordinary side. In particular
this passage is an equivalence if $A_p(M)=0$ for every $p$,
as holds when the $p$-primary torsion is bounded at each prime.
\end{theorem}

\begin{proof}
A marked extension corresponds to
$d:\Omega\to M[1]$ by Lemma~\ref{w:lem:defatlas}, with its
automorphisms retained. Indeed the mapping space is already
$1$-truncated. On each affine nerve term with ring $A$ the
extension classified by the corresponding derivation has
ring the homotopy pullback
\[
             A\times^h_{A\oplus M_A[1]}A
\]
using the derivation and the zero derivation, with $M_A$
the module on that term. This is the square-zero description
of extensions by the cotangent complex
\cite[\S\S1.2.1, 1.4.2]{HAG}. To verify the class, let
$E_A\to\Omega_A$ be the module extension on this nerve term.
Taking split square-zero algebras preserves the corresponding
homotopy pullback of connective modules, giving
\[
 A\oplus E_A\simeq
 (A\oplus\Omega_A)\times^h_{A\oplus M_A[1]}A .
\]
Pull back along the graph of the universal derivation
$A\to A\oplus\Omega_A$. Since $E_A\to\Omega_A$ is surjective,
the result is the discrete ring of pairs $(a,e)$ with
$e\mapsto da$ of Lemma~\ref{w:lem:defatlas}. By composition
of pullbacks this is exactly the claimed derived extension,
naturally on arrows.

Reduction by derived tensor with $\Z/p^s$ preserves
this square. Indeed the underlying module square is a fibre
square in the stable category, derived tensor is exact there,
and the lower right term has the same $\pi_0$ as the adjacent
terms, also after reduction. Hence the stable pullback
remains connective. The split algebra reduces to the split
algebra on the derived reduction of its module, as one sees
by resolving the module simplicially by free $A$-modules
and using flatness of $A$ over $\Z$. Relative to $\Z/p^s$ the reduced
derivation is the base change of $d$.

Fix $p,s$ and write $U=\cS_{p^s}$,
$M'=M_{p^s}^{\rm der}$, $q_J:U\to\cT_J^{\rm cut}\otimes\Z/p^s$
for the truncation of the comparison. Suppress the base
$\Z/p^s$ on the absolute cotangents in the next display.
The infinitesimal pullback property recalled above applies
on each term of the affine nerve. It identifies a lift of
$q_J$ with a nullhomotopy of
\[
 q_J^*L_{\cT_J^{\rm cut}\otimes\Z/p^s}
       \longrightarrow L_U\ \xrightarrow{d_s}\ M'[1] .
\]
This description over affines passes to the quotient by
taking limits. The finite cotangents are perfect and $L_U$
is a shifted line, so the maps are computed by continuous
cochains before passing to the limit over $J$.
This uses no representability statement about
the infinite target.

Take the compatible system of these paths. At fixed $p,s$
the cotangents pulled back from finite quotients have
filtered colimit $q_{1,s}^*L_{\Sigma_{1,s}/(\Z/p^s)}$
by the affine nerve computation in Theorem~\ref{w:th:ghost},
now imposing $t=0$. Mapping out of this colimit takes
the limit of the path spaces. Moreover restriction gives
\[
 \operatorname{Map}_{\cS}(\Omega,M[1])
    \simeq\prod_p\operatorname*{holim}_s
                  \operatorname{Map}_U(L_U,M'[1])
\]
by the proof of Corollary~\ref{w:cor:defmapping} applied to
the rationally zero complex $\Omega$. Thus allowing $d$ to
vary and retaining the paths gives the product of limits of
$\operatorname{Map}_U(L_{U/\Sigma_{1,s}},M'[1])$ by
transitivity. Another application of that corollary
proves \eqref{w:eq:derivedtarget}. The first arrow in the
transitivity triangle gives the asserted forgetful map.

On differences of lifts the map to the ordinary problem is
induced by $M'\to M/p^s M$ at each level, by naturality
in the square-zero ideal. These are precisely the two
calculations of $\Theta_p$ in Section~\ref{w:sec:globaldeform}.
Their comparison is an equivalence under the stated
vanishing hypothesis by Proposition~\ref{w:prop:tatecomparison}. The
forgetful map on either side has a section, by the splitting
of $\cD$ and Lemma~\ref{w:lem:defatlas}, respectively.
The equivalence on differences therefore proves the
equivalence of the total spaces in this case.
\end{proof}

For instance, at the split point one obtains
\[
 \pi_2\operatorname{Def}_{\mathbf Q}(M)
       =\Hom_{\cS}(K/B,M).
\]
The right side contains the identity for $M=K/B$, whereas
it vanishes under the boundedness hypothesis by divisibility
on each primary part. This gives a concrete higher homotopy
lost by ordinary reduction. For the coinduced direct sum
in Section~\ref{w:sec:globaldeform} this $\pi_2$ vanishes,
since a compatible system in the Tate module must vanish
pointwise on $G$. The discrepancy there occurs already on
$\pi_1$.

Thus the same global complex represents a deformation
problem for arbitrary coefficient modules. The problem
includes the map $\mathbf Q$ as part of the object.
Forgetting that map leaves the absolute differential
$\Omega$ of the cyclotomic quotient. Neither statement
makes $\cD$ the ordinary cotangent of $\Sp\Z$ over itself.

\smallhead{Descent of the whole complex}
One may ask whether the other summands allow the conormal
obstruction to disappear when one forgets the splitting of the
graph complex. In fact the same finite bound applies to the
entire object.

\begin{proposition}\label{w:prop:complexdescent}
Write $B_m=\Z[\zeta_m]$, $H_m=\ker(G\to(\Z/m)^\times)$ and
$d=\max\{v_p(m),r_p\}$, where $r_p=1$ for odd $p$ and $r_2=2$.
On $[\Sp(B/p^sB)/\underline H_m]$ the restriction of
$q_{1,s}^*\cK$ is the derived pullback of a complex on
$\Sp(B_m/p^s B_m)$ if and only if $s\le d$. This tests
the complex alone, without specifying its projection or a
splitting. In particular, for no fixed $m$ does the restriction
of $\cD$ to $[\Sp B/\underline H_m]$ come by pullback from
a complex on $\Sp B_m$.
\end{proposition}
\begin{proof}
Put $R=B/p^s B$. The map $B_m/p^sB_m\to R$ is faithfully
flat, since $B$ is a filtered union of rings of cyclotomic
integers faithfully flat over $B_m$ at levels divisible by $m$.
Thus every cohomology module of a derived pullback, evaluated
on the chart, is generated over $R$ by its $H_m$-invariants.
In fact the elements $1\otimes v$ already suffice. This property
passes to every equivariant quotient.

By \eqref{w:eq:splitK}, using the two-term resolutions at $p$,
the cohomology in degree $-1$ is
\[
     \Lambda_{p^s}\ \oplus\
         \bigoplus_{a\ge1}\ker(p:R\longrightarrow R).
\]
Its projection onto the first term is equivariant. By
Proposition~\ref{c:prop:finiteobstruction} the submodule generated
by invariants of that term is $p^{\max(s-d,0)}\Lambda_{p^s}$,
which proves necessity. For $s\le d$ the line has an invariant
basis by the same proposition. The remaining summands of the
complex are $R$ and copies of $[R\xrightarrow{p}R]$, all with
their ordinary coefficient actions. Replacing $R$ by
$B_m/p^sB_m$ in this presentation gives the desired complex.
Finally, derived pullback commutes with further restriction
modulo $p^s$. Apply \eqref{w:eq:defrestr} and choose $s>d$.
\end{proof}

At a composite precision $N$ the least cyclotomic level in the
divisibility order is therefore
\[
   m(N)=\prod_{\substack{p^s\Vert N\\s>r_p}}p^s .
\]
Indeed the Chinese remainder theorem splits the source, target
and complex over the prime-power factors of $N$. The criterion
is exactly $m(N)\mid m$. For instance precision $12$ already
works at level one, whereas precision $72$ requires level $72$.
The comparison from the Witt stack uses a different relation
and is consistent with this obstruction.

\addtocontents{toc}{\protect\clearpage}
\partlead{IV}{Families and Frobenius correspondences}{For a smooth family the graph of a morphism between two
special fibres has a conormal extension. Its class varies
with the target. We compute the variation for Frobenius,
assemble all the prime components in a single Witt extension
and determine how far the iterated graphs descend.}

\secmark{A graph construction for families}{Graphs of families}\label{w:sec:graphfamily}

A variation of the base point of a family asks for a lift of
the identity between two fibres. Lifting Frobenius asks the
same question with a different map between the fibres. We use
the conormal of the graph in both cases. Composition will give
a formula for the change in the Frobenius obstruction when the
target varies.

\subsection{The square-zero correspondence functor}

Let $f:Y\to S$ be smooth and separated. On a square-zero pair
$D_0\hookrightarrow D$ with ideal $J$ consider the functor of
triples
\[
  (s,t,g),\qquad s,t:D\to S,\qquad
  g:Y_{s,0}\longrightarrow Y_{t,0}\quad\text{over }D_0,
\]
where $Y_s=Y\times_{S,s}D$ and $Y_{s,0}=Y_s\times_D D_0$,
and similarly for $t$. Maps of pairs act by pullback. We also
use the construction for smooth separated schemes $Y_s,Y_t$
over $D$ given directly. On a stack base we use the same
functor on affine charts with descent data. Denote the ideal
of the graph of $g$ in $Y_s\times_D Y_t$ by $I_g$, and
write $J_s=J\otimes_{\OO_{D_0}}\OO_{Y_{s,0}}$.

\begin{theorem}\label{w:th:family}
The correspondence functor carries a natural exact sequence
on the source of the graph,
\begin{equation}\label{w:eq:graphfamily}
 0\longrightarrow J_s\longrightarrow I_g/I_g^2
       \longrightarrow g^*\Omega^1_{Y_{t,0}/D_0}\longrightarrow0 .
\end{equation}
Its retractions onto $J_s$ correspond to lifts $Y_s\to Y_t$
of $g$ over $D$. Write
\[
 o(g)\in H^1(Y_{s,0},g^*T_{Y_{t,0}/D_0}\otimes J_s)
\]
for the class of the torsor of retractions, with differences
taken in the order second minus first. For composable maps
$g,k$ on the reduction of three smooth separated $D$-schemes,
\begin{equation}\label{w:eq:graphchain}
        o(k\circ g)=g^*o(k)+(dk)_*o(g).
\end{equation}
Here $(dk)_*$ uses the tangent map of $k$ pulled back by $g$.
\end{theorem}
\begin{proof}
Modulo the ideal of $D_0$, the graph is a section of the
smooth first projection, so its conormal is the displayed
quotient. The kernel is generated by the image of $J_s$.
Locally on $Y_s$ a lift of $g$ exists by smoothness of $Y_t$.
Evaluation along its graph maps $I_g$ to $J\OO_{Y_s}=J_s$
by flatness, and kills $I_g^2$. The composite on $J_s$ is
the identity, proving injectivity on the left.

Two local lifts differ by a derivation on target functions
with values in $J_s$, and every such derivation changes a
given lift to another. Their retractions differ by exactly
the corresponding homomorphism from the quotient in
\eqref{w:eq:graphfamily}. Thus evaluation identifies the two
torsors, proving the assertion globally. Using differences
of sections of the quotient instead of retractions would
reverse the sign of the class. Under a map of square-zero
pairs the sequence pulls back and is pushed out by the map
on the ideals. Indeed the graph ideals map naturally, and
the two end terms after pushout are identified. The quotient
is locally free, so this argument needs no flatness of the
map of pairs.

To verify \eqref{w:eq:graphchain}, choose local lifts of both
maps, refining the cover of the first source by the inverse
images of the opens used for $k$. On functions the difference
of the composites is
\[
 \widetilde g_j^*(\widetilde k_j^*-\widetilde k_i^*)
       +(\widetilde g_j^*-\widetilde g_i^*)\widetilde k_i^* .
\]
In the first term the outside map acts on the ideal by $g^*$.
In the second the derivation acts on the reduction of the
inside function. These are the two terms in the formula.
\end{proof}

\subsection{The identity and the arithmetic derivation}

Take $S=\Sp A$ over $\Z$, an $A$-module $M$ and a derivation
$d:A\to M$. Use $D=\Sp(A\oplus M)$ with split square-zero
multiplication, $D_0=S$, and
\[
           s^\#(b)=(b,0),\qquad t^\#(b)=(b,db),\qquad g=1_Y .
\]
Then \eqref{w:eq:graphfamily} is the pushout of the ordinary
cotangent sequence
\[
 0\to f^*\Omega^1_{A/\Z}\to\Omega^1_{Y/\Z}
                   \to\Omega^1_{Y/S}\to0
\]
along $f^*d$. Indeed on common affine charts
$x\mapsto[1\otimes x-x\otimes1]$ is a derivation into the
graph conormal. It restricts to $d$ on scalars and induces
the identity on the relative differentials. The extension
is consequently the evaluation of the Kodaira--Spencer map
\begin{equation}\label{w:eq:graphks}
  \Omega^1_{Y/S}\longrightarrow f^*L_{A/\Z}[1]
                    \xrightarrow{f^*d[1]} f^*M[1]
\end{equation}
by transitivity \cite[\S1.4]{IllFam}. We write
$\operatorname{KS}_d(Y)$ for its class in the retraction
convention of Theorem~\ref{w:th:family}. Differences of quotient
sections give its negative, since a local section $s$ defines
the retraction $1-s\pi$ for the quotient map $\pi$. This description works
even when $A$ is singular. Smoothness of $f$ makes the
cotangent sequence locally split.

For clarity recall the coefficient used for the cyclotomic
orders in Proposition~\ref{c:prop:orderob} and Theorem~\ref{c:th:properfamilies}.
Let $H\subset G$ be open, $F=\Q(\mu_\infty)^H$, and
$R_n=R_n(F)[1/N]$ the order of level $n$ after inverting $N$.
It consists of the elements of $R_1=\OO_F[1/N]$ whose
constant Taylor polynomial modulo $z^n$ lifts to the group
ring $\Z[1/N][\Q]$ under the map below.
For a prime $\ell\nmid N$ put
$\pi_\ell=\zeta_\ell-1$ and
\[
 M_{\ell,n}=\pi_\ell^{-n}\widehat B_\ell,\qquad
 U_n=\left(\bigoplus_{\ell\nmid N}
       M_{\ell,n}[1/\ell]/M_{\ell,n}\right)^H,\qquad
 u*c_\ell=u_\ell^n\sigma_u(c_\ell).
\]
The action on $R_n$ is trivial. The derivation
$d_n:R_n\to U_n$ records the coefficient of $z^n$ of a lift
with terms of degrees $1,\ldots,n-1$ zero in the Taylor map
$T^a\mapsto e^{2\pi i a}\exp(az)$, modulo the indicated
lattices. Its kernel is $R_{n+1}$. In particular
$d_1\zeta_m$ has representative $\zeta_m/m$ whenever the
root belongs to $R_1$. With these coefficients
\eqref{w:eq:graphks} is exactly the test of \eqref{c:eq:famproper}
for the next equivariant lift of a smooth proper scheme
already defined over $R_n$.

\secmark{Frobenius graphs and moving targets}{Frobenius graphs}\label{w:sec:graphfrob}

\subsection{The conormal of a Frobenius graph}

Now let $Y$ be smooth and separated over $\Z$, allowing a
localization away from $p$. Set $Y_p=Y\times\Sp\F_p$ and
write $F_{Y_p}$ for absolute Frobenius. For $r\ge1$ put
$h=p^r$ and use the square-zero pair
$\Sp\F_p\hookrightarrow\Sp(\Z/p^2)$ with both schemes the
reduction of $Y$ modulo $p^2$. The graph of $F_{Y_p}^r$
in $Y\times_{\Z}Y$ has ideal $I_r$. Its conormal
$E_r(Y)=I_r/I_r^2$ is unchanged by reducing the ambient
scheme modulo $p^2$, since $p\in I_r$. Hence
Theorem~\ref{w:th:family} gives
\begin{equation}\label{w:eq:graphEr}
 0\longrightarrow\OO_{Y_p}\xrightarrow{1\mapsto[p]}E_r(Y)
       \longrightarrow (F_{Y_p}^r)^*\Omega^1_{Y_p/\F_p}
                \longrightarrow0 .
\end{equation}
The source projection specifies the module structure on the
graph. In an affine open put
\[
           \Delta_r(x)=[1\otimes x-x^h\otimes1]\in E_r(Y).
\]
Its image in the quotient is the pullback of $dx$. The left
frame is $[p]=\Delta_r(p)$.

\begin{proposition}\label{w:prop:graphsymbols}
The module $E_r(Y)$ is presented locally by $[p]$ and
$\Delta_r(x)$ subject to the following relations, with bars
denoting reduction modulo $p$,
\begin{align}
 \Delta_r(x+y)&=\Delta_r(x)+\Delta_r(y)
          +\frac{x^h+y^h-(x+y)^h}{p}\,[p],\notag\\
 \Delta_r(xy)&=\bar x^h\Delta_r(y)+\bar y^h\Delta_r(x),
                   \label{w:eq:graphsymbols}\\
 \Delta_r(m)&=\frac{m-m^h}{p}\,[p]\qquad(m\in\Z).\notag
\end{align}
For $r=1$ the sequence is the sequence of total
$p$-differentials. Its retraction class is the
Deligne--Illusie class of $Y\bmod p^2$.
\end{proposition}
\begin{proof}
The quotients are integral before reduction. The formulas
follow by expanding in the graph ideal and dropping products
of two elements of the ideal. Modulo $[p]$ the abstract
presentation represents derivations with scalar action
$x\mapsto\bar x^h$, hence gives the right term in
\eqref{w:eq:graphEr}. Its submodule generated by $[p]$ maps
isomorphically to the left term by injectivity there. This
proves the presentation. At $r=1$ it agrees with the total
$p$-differentials of \cite{DKRZ} and the Frobenius--Witt
description of \cite{Saito}. Evaluation on a local lift
$\widetilde F$ of Frobenius sends
\[
            \Delta_1(x)\longmapsto
                    \frac{\widetilde F^*(x)-x^p}{p}\bmod p .
\]
On overlaps we take $(\widetilde F_j^*-\widetilde F_i^*)/p$.
This is the Deligne--Illusie cocycle in our retraction
convention, with the opposite ordering to $c_{ij}/p$ in
\cite[\S3]{DKRZ}.
\end{proof}

\smallhead{The two Witt points}
Use the constant family $Y\times\cX\to\cX$ and take
$D=\cT_{\Z/p^2}$, $D_0=\cT_{\F_p}$, with base maps
$s=i$ and $t=F_h i$ restricted to $D$.
On the reduction use $F_{Y_p}^r$ on the $Y_p$ factor and the
identity on $D_0$. This gives the pullback of
\eqref{w:eq:graphEr}. In the $p$-typical component the neutral
object $V(1)$ has image $p$ under every positive power of Witt
Frobenius. The parameter of the translated point therefore
generates $(p)/(p^2)$. In the divided conormal frame of
\eqref{c:eq:spj} the identification is
\[
      [p]\longmapsto s_h
       = c_p(d)^{-h/p}\,t_0^h\bmod p ,
\]
where $d$ is the oriented Witt vector and $t_0$ denotes its
first coordinate as a conormal frame. Indeed its transition
multiplier $(w_1(u)^p/w_p(u))^{h/p}$ is $1$ modulo $p$.
This realizes the coefficient of \eqref{w:eq:graphEr} on
the intersection of the two divisors.

\subsection{Changing the lift of the base Frobenius}

Suppose $Y\xrightarrow{f} S\to\Sp\Z$ are smooth separated
maps. Let $\phi$ lift $F_{S_p}$ on $S\bmod p^2$ and set
$\delta_\phi(b)=(\phi^* b-b^p)/p\bmod p$.
Write $F_Y=F_{Y_p}$ in this subsection. Define
\begin{equation}\label{w:eq:graphrelative}
 E_{1,\phi}(Y/S)=E_1(Y)\big/
   \big\langle \Delta_1(f^*b)-f^*\delta_\phi(b)[p]\big\rangle .
\end{equation}
The relations range over local base functions $b$.

\begin{proposition}\label{w:prop:graphvariation}
There is a natural exact sequence
\[
 0\longrightarrow\OO_{Y_p}\xrightarrow{1\mapsto[p]}
 E_{1,\phi}(Y/S)\longrightarrow
               F_Y^*\Omega^1_{Y_p/S_p}\longrightarrow0.
\]
Its retractions classify lifts of Frobenius on $Y\bmod p^2$
over $\phi$. For another lift $\phi'$ put
$D_{\phi',\phi}=(\phi'^*-\phi^*)/p\bmod p$, regarded as a
section of $F_{S_p}^*T_{S_p/\F_p}$. The retraction classes
satisfy
\begin{equation}\label{w:eq:graphvariation}
        o_{\phi'}-o_\phi=\partial(f^*D_{\phi',\phi}),
\end{equation}
where $\partial$ is the connecting map of the Frobenius
pullback of the relative tangent sequence
\[
 0\longrightarrow T_{Y_p/S_p}\longrightarrow T_{Y_p/\F_p}
              \longrightarrow f^*T_{S_p/\F_p}\longrightarrow0 .
\]
Both classes map to the same absolute Deligne--Illusie class.
\end{proposition}
\begin{proof}
In Theorem~\ref{w:th:family} take $D=S\bmod p^2$, $s=1$,
$t=\phi$ and $g$ the relative Frobenius on the special fibre.
The fibre product defining the ambient scheme of the graph
imposes $1\otimes f^*b=f^*\phi^*b\otimes1$ on functions.
Modulo the square of the graph ideal these equations give
exactly \eqref{w:eq:graphrelative}. This proves the sequence and
the description of its retractions.

Choose local lifts of Frobenius over $\phi$ and $\phi'$. On
each open their difference divided by $p$ is a section of
$F_Y^*T_{Y_p/\F_p}$ lying above $f^*D_{\phi',\phi}$.
Its \v Cech differential is the difference of the two relative
cocycles, giving \eqref{w:eq:graphvariation}. The absolute
cocycles are obtained simply by forgetting the condition on
the base. Equivalently, on the special fibre the two targets
are identified, and \eqref{w:eq:graphchain} evaluates their
difference by composing the relative Frobenius with that
identity.
\end{proof}

\subsection{Cyclotomic variation of the target}

We give a coefficient map for which the variation formula
recovers the class \eqref{w:eq:graphks} of a cyclotomic order.
Fix $p\nmid N$. Choose $b\ge1$ ($b\ge2$ if $p=2$) such that
the element $\gamma$ supported at $p$ with
$\gamma_p=1+p^b$ belongs to $H$. Set $a=b+v_p(n)$.

\begin{lemma}\label{w:lem:graphcoefficient}
The $p$-component of $U_n$ is killed by $p^a$. There is an
$R_n$-linear map
\begin{equation}\label{w:eq:graphcoefficient}
  \lambda:U_n\longrightarrow B/pB,\qquad
           [c]\longmapsto \pi_p^n p^a c_p\bmod p ,
\end{equation}
where $c_p$ represents the $p$-component in fractional
coordinates and $\widehat B_p/p=B/pB$.
\end{lemma}
\begin{proof}
On the twisted rational module $M_{p,n}[1/p]$ the inverse
of $\gamma-1$ takes $M_{p,n}$ into $p^{-a}M_{p,n}$.
Indeed the orbit calculation of the proof of Theorem~\ref{c:th:derived}
applies with bottom level $b$ and with the prime-to-$p$ roots
retained as fixed coefficients. At the bottom the scalar is
$(1+p^b)^n-1$, of valuation $a$. On a higher level $l>b$,
eliminating successive entries of an orbit of length $L$
leaves a multiplier
\[
           (1+p^b)^{nL}\eta-1
\]
where $\eta$ has order $p^{\min(b,l-b)}$. Its valuation is
$v_p(\eta-1)\le1$, strictly below $v_p((1+p^b)^{nL}-1)$.
Thus the inverse on higher orbits loses at most one power of
$p$, uniformly through completion. For an invariant coset,
$(\gamma-1)c_p$ lies in the lattice, proving the bound.
Changing representatives adds an element of $p^a\widehat B_p$
after the scaling in \eqref{w:eq:graphcoefficient}. Linearity
uses the inclusion $R_n\subset B[1/N]$.
\end{proof}

Set $D=\Sp(B/p^2B)$ and $D_0=\Sp(B/pB)$. Let
$v:\Sp R_n\to S$ be a point of the base of a smooth separated
family and let $t,t':D\to S$ be its composites with the two
ring maps
\begin{equation}\label{w:eq:graphtargets}
 R_n\rightrightarrows B/p^2B,\qquad
 x\longmapsto x,\qquad x\longmapsto x+p\lambda(d_n x).
\end{equation}
The second is a ring map by the derivation rule. We identify
$B/pB$ with the ideal $(p)/(p^2)$ by multiplication by $p$.
Suppose $s:D\to S$ satisfies $F_{S_p}s_0=t_0$, so relative
Frobenius gives a common map
\[
     g:Y_{s,0}\longrightarrow Y_{t,0}=Y_{t',0}.
\]
Denote its obstructions for the two targets by $o_{s,t}(g)$
and $o_{s,t'}(g)$.

\begin{theorem}\label{w:th:graphcyclotomic}
Write $\rho:Y_{t,0}\to Y_v$ for base change to $B/pB$.
The two classes satisfy
\begin{equation}\label{w:eq:graphcyclotomic}
  o_{s,t'}(g)-o_{s,t}(g)
       =g^*\!\left(\lambda_*\,\rho^*
                       \operatorname{KS}_{d_n}(Y_v)\right)
       \quad\text{in }H^1(Y_{s,0},g^*T_{Y_{t,0}/D_0}).
\end{equation}
\end{theorem}
\begin{proof}
The homomorphism
\[
             R_n\oplus U_n\longrightarrow B/p^2B,\qquad
             (x,u)\longmapsto x+p\lambda(u)
\]
maps the two structure homomorphisms of the identity test
to \eqref{w:eq:graphtargets}. By base change in
Theorem~\ref{w:th:family} the obstruction to lifting the
identity between the targets is
$\lambda_*\rho^*\operatorname{KS}_{d_n}(Y_v)$.
Compose $g$ with this identity and apply \eqref{w:eq:graphchain}.
Its tangent map is the identity, proving the formula.
\end{proof}

The map in \eqref{w:eq:graphcoefficient} depends on the chosen
precision and the cyclotomic frame. The formula uses only
the image of the arithmetic class in these coefficients.
In particular no Frobenius lift of the ramified order
$R_n$ is assumed.

\subsection{A nonzero change of obstruction}

Take $p=5$ and consider over
$S=\Sp\Z[j,1/(j(j-1728))]$ the elliptic family
\begin{equation}\label{w:eq:graphcurve}
   Y=E(j)\colon\qquad y^2+xy=x^3-\frac{36}{j-1728}x
                                      -\frac1{j-1728}.
\end{equation}
Its discriminant is $j^2/(j-1728)^3$ and its invariant is $j$,
by \cite[Chapter III, \S1]{SilvermanFam}. The classifying map
is therefore a section of the $j$-map on this open. Its
differential is an isomorphism of lines. This identifies the
Kodaira--Spencer direction with the $j$-coordinate also for
the unpointed curve, since
$H^1(T_E(-0))\to H^1(T_E)$ is an isomorphism by evaluation
of invariant vector fields at the origin in \eqref{c:eq:ellfamily}.

Use two base Frobenius lifts modulo $25$,
\[
   \phi^*(j)=j^5,\qquad
   (\phi')^*(j)=j^5+5(j^5-1)j^5 .
\]
They preserve the localization since their reductions are
Frobenius. At $s^*(j)=\zeta_{25}$ in $B/25B$ the first
target is $t^*(j)=\zeta_5$. Take $n=1$, $F=\Q(\zeta_5)$
and invert the absolute norm of $\zeta_5-1728$, prime to $5$.
Then $v^*(j)=\zeta_5$ defines the required $R_1$-point.
For its fixing subgroup $H$ one can take $b=a=1$.
The representative $\zeta_5/5$ of $d_1\zeta_5$ gives
\[
    \lambda(d_1\zeta_5)=(\zeta_5-1)\zeta_5
                    =s_0^*D_{\phi',\phi}(j)\ne0
                     \quad\text{in }B/5B ,
\]
since $v_5(\zeta_5-1)=1/4$. Thus $t'=\phi's$ is exactly
the second target of \eqref{w:eq:graphtargets}.

It remains to check that relative Frobenius preserves this
nonzero class. The target tangent line bundle is trivial by
translation, so it suffices to check pullback on $H^1(\OO)$.
This is a map of invertible modules commuting with base change.
At every geometric point over $5$ the parameter is $j=1$.
Completing the square gives the plane cubic
\[
          G=y^2z-x^3-4x^2z-3xz^2-3z^3=0.
\]
By the cubic resolution the generator of $H^1(\OO)$ corresponds
to $1/(xyz)$ in $H^2(\mathbf P^2,\OO(-3))$. Frobenius sends
it to $G^4/(xyz)^5$, since taking fifth powers in the resolution
replaces $G$ by $G^5$ and comparison multiplies by $G^4$.
Only the coefficient of $x^4y^4z^4$ survives in cohomology.
It is $\binom42(4^2+2\cdot3)=2$ in $\F_5$. Hence relative
Frobenius induces an isomorphism over $B/5B$. As a morphism
over $D_0$ it preserves the base scalars, including the
nonzero nilpotent $(\zeta_5-1)\zeta_5$. The right side of
\eqref{w:eq:graphcyclotomic} is nonzero. By base change in
Theorem~\ref{w:th:family} the two classes on the left are
the restrictions of $o_{\phi'}$ and $o_\phi$. We have thus
obtained distinct relative obstructions with the same absolute
image in Proposition~\ref{w:prop:graphvariation}.

\secmark{Iteration of the Frobenius graph}{Iteration of the Frobenius graph}\label{w:sec:iterate}

Fix $p$, put $h=p^r$ with $r\ge1$, and write $F$ for
absolute Frobenius on the special fibre $Y_p$ of a smooth
separated scheme $Y$ over $\Z$ or a localization in which
$p$ is not inverted. The extensions \eqref{w:eq:graphEr}
for different $r$ are related by canonical maps. We first
describe these maps on the graphs, then on the coefficient
lines. Lifting a higher power of Frobenius can be strictly
easier than lifting Frobenius itself.

\subsection{Composition on conormals and lifts}

\begin{theorem}\label{w:th:iterate}
For $r\ge1$ and $l\ge0$ there is a canonical isomorphism of
extensions on $Y_p$
\begin{equation}\label{w:eq:graphiter}
            (F^l)^* E_r(Y)\ \simeq\ E_{r+l}(Y).
\end{equation}
It preserves the frame $[p]$, takes the pullback of $\Delta_r(x)$
to $\Delta_{r+l}(x)$ and is compatible with addition of the
indices of pullback. In particular the obstruction for $F^r$
is the pullback by $F^{r-1}$ of the obstruction for $F$.

There is a canonical injection from the sheaf of lifts of
$F^r$ modulo $p^2$ to that of lifts of $F^{r+1}$ modulo $p^2$.
Its image consists exactly of the lifts whose divided differential
\[
           (F^{r+1})^*\Omega^1_{Y_p/\F_p}
                           \longrightarrow\Omega^1_{Y_p/\F_p}
\]
vanishes.
\end{theorem}
\begin{proof}
Work locally on a smooth affine open with ring $A$. The
conormal of the special-fibre graph can be computed modulo
$p^2$ because $p$ belongs to its ideal. Choose any ring lift
$B_l$ of $F^l$ on $A/p^2$, which exists by smoothness.
Pull back on the first factor by $B_l$ and leave the second
factor fixed. On the generators of the graph ideal this gives
\[
 p\longmapsto p,\qquad
 1\otimes x-x^{p^r}\otimes1
 \longmapsto
 1\otimes x-B_l(x)^{p^r}\otimes1
 =1\otimes x-x^{p^{r+l}}\otimes1 \pmod {p^2}.
\]
Indeed changing $x^{p^l}$ by a multiple of $p$ does not
change its $p^r$th power modulo $p^2$. The scalar map on the
graph is $F^l$. The induced conormal map is independent of
the lift on all generators, so it glues. It is an isomorphism
on both ends of the sequence, hence also in the middle.
The generator formulas prove compatibility with composition.

For a lift $B_r$ write $B_r(x)=x^{p^r}+p\delta_r(x)$, with
$\delta_r(x)$ defined modulo $p$ by flatness. On the ring
side, compose with any local lift $B_1$ on the left. Then
\begin{equation}\label{w:eq:liftiterate}
         B_1(B_r(x))=x^{p^{r+1}}+p\delta_r(x)^p\pmod{p^2}.
\end{equation}
The formula is independent of $B_1$ and glues even when
$B_1$ exists only locally. It is injective in $B_r$ since
$Y_p$ is reduced. For any lift $B$ of $F^a$, its differential
is divisible by $p$ and gives a well-defined map $dB/p$ on
the special fibre by local freeness of differentials.
The right side of \eqref{w:eq:liftiterate} has zero divided
differential because $r+1\ge2$.

Conversely, from a lift with zero divided differential subtract
the image of a local lift of $F^r$. The difference on functions
is $pD$ for an additive $F^{r+1}$-derivation $D$ with $dD(x)=0$.
On a smooth $\F_p$-scheme the kernel of $d$ on functions
consists locally of $p$th powers. Indeed in \'etale coordinates
the monomials with exponents between $0$ and $p-1$ form a
basis over $p$th powers, by the relative Frobenius isomorphism
for \'etale maps. Differentiation in each coordinate leaves only
the constant monomial in the kernel. Thus $D(x)=D_0(x)^p$
uniquely. Taking roots in the addition and product rules
shows that $D_0$ is an $F^r$-derivation. Adding $pD_0$ to
the chosen local lift gives the desired preimage. These
preimages glue by uniqueness.
\end{proof}

\smallhead{The class measured by the divided differential}
Write $V_r=(F^r)^*T_{Y_p/\F_p}$ and let $B^1$ be the image
of $d:F_*\OO_{Y_p}\to F_*\Omega^1_{Y_p/\F_p}$. The kernel
calculation in the proof gives, by the projection formula,
\begin{equation}\label{w:eq:liftboundary}
     0\longrightarrow V_r\longrightarrow F_* V_{r+1}
        \longrightarrow V_r\otimes B^1\longrightarrow0 .
\end{equation}
If $B$ lifts $F^{r+1}$, the section $dB/p$ corresponds by
adjunction to a section $\eta_B$ of $V_r\otimes B^1$.
For the connecting homomorphism of \eqref{w:eq:liftboundary}
one has
\[
                     \partial(\eta_B)=-o(F^r).
\]
Indeed choose local lifts $A_i$ of $F^r$, write $A'_i$ for
their images by \eqref{w:eq:liftiterate}, and put
$D_i=(B-A'_i)/p\bmod p$. These are local sections of
$F_*V_{r+1}$. Their images in $V_r\otimes B^1$ represent
the divided differential since $dA'_i/p=0$.
On overlaps $D_j-D_i$ is minus the $p$th power, on functions,
of $(A_j-A_i)/p\bmod p$. This is precisely the negative of
the obstruction cocycle under the first arrow of
\eqref{w:eq:liftboundary}. In particular the divided differential
of a higher lift can detect an obstruction at the preceding
power even when the higher obstruction has vanished.

\subsection*{The first liftable power on a fixed model}

Let $X$ be smooth, proper and geometrically connected over
$\F_p$. Fix a smooth lift $\widetilde X$ over $\Z/p^2$
with an identification of its reduction with $X$. All graph
and iteration arguments above apply to this lift, since they
use only the rings modulo $p^2$. The problem here is to lift
$F^r:X\to X$ to an endomorphism of this \emph{same} model.
Put
\[
 V=H^1(X,\OO_X),\qquad W=F^*:V\longrightarrow V,\qquad
 V=V_{\rm nil}\oplus V_{\rm inv}.
\]
The two summands are the stable kernel and stable image of
$W$ on this finite-dimensional $\F_p$-space. Set
$\nu=\min\{a\ge0:W^a V_{\rm nil}=0\}$, so $\nu=0$ if
$W$ is invertible. Write $\Omega_X=\Omega^1_{X/\F_p}$.

\begin{addedthm}[First lifting exponent]\label{w:th:firstpower}
If $F^r$ lifts on $\widetilde X$ for some $r\ge1$, then
$r\ge1+\nu$. If $\Omega_X$ is a trivial vector bundle, the
set of liftable positive exponents is either empty or exactly
$\{r:r\ge1+\nu\}$. When $\Omega_X$ is trivial and $W$ is
nilpotent, the first liftable exponent on every smooth model
modulo $p^2$ is $1+\nu$.
\end{addedthm}
\begin{proof}
Let $o=o(F)\in H^1(X,F^*T_X)$ be the obstruction on the
given model, with the convention of Theorem~\ref{w:th:family}.
Consider the image
\[
 S=\im\left(H^0(X,\Omega_X)\longrightarrow V,\qquad
            \omega\longmapsto\langle o,F^*\omega\rangle\right).
\]
Here $F^*\omega$ is a section of the pullback bundle before
applying the differential of $F$. The main point is
\[
                         S+WV=V .
\]

\smallhead{The two Cartier sequences}
Let $B^1$ and $Z^1$ denote the exact and closed forms inside
$F_*\Omega_X$. We use
\[
 \begin{split}
 0&\longrightarrow\OO_X\xrightarrow{F} F_*\OO_X
                  \xrightarrow{d} B^1\longrightarrow0,\\
 0&\longrightarrow B^1\longrightarrow Z^1
                  \xrightarrow{C}\Omega_X\longrightarrow0 .
 \end{split}
\]
We recall the degree-one calculation to keep track of the
obstruction on the fixed lift. Compare the Cartier isomorphism
and the lifting classes in \cite[\S\S2.4, 3.3]{AWZ}.
The first sequence follows from the kernel calculation in
Theorem~\ref{w:th:iterate}. In \'etale coordinates $x_i$ the
de Rham complex over the subring of $p$th powers decomposes
as the tensor product of the one-variable complexes with
bases $x_i^j$ and $x_i^j dx_i$ for $0\le j<p$. Each splits
into the isomorphisms $x_i^j\mapsto jx_i^{j-1}dx_i$ for
$1\le j<p$ and the two remaining generators $1,x_i^{p-1}dx_i$.
Consequently $Z^1/B^1$ has basis the classes of $x_i^{p-1}dx_i$.

On an affine open choose a lift $A_i$ of Frobenius on functions.
The map $\Omega_X\to F_*\Omega_X$ adjoint to $dA_i/p$ takes
the form
\[
          dx\longmapsto x^{p-1}dx+
              d\left(\frac{A_i(\tilde x)-\tilde x^p}{p}
                                            \bmod p\right)
\]
for any lift $\tilde x$ of $x$. Its image lies in $Z^1$, since
a coefficient $f$ acts on the image by $f^p$. Modulo $B^1$
it is independent of the chosen Frobenius lift, and by the
basis calculation it is an isomorphism onto $Z^1/B^1$. Its
inverse on that quotient defines $C$. Thus we have also
produced local splittings of the second sequence.

\smallhead{The image of the obstruction}
The first sequence gives $H^0(X,B^1)=\ker W$ and an injection
$V/WV\hookrightarrow H^1(X,B^1)$, since Frobenius acts
bijectively on the global constants $\F_p$. The boundary
$\partial:H^0(X,\Omega_X)\to H^1(X,B^1)$ of the second
sequence satisfies
\[
 \dim\im\partial
   =h^0(\Omega_X)-h^0(Z^1)+h^0(B^1)
   \ \ge\ \dim\ker W=\dim V/WV ,
\]
using $Z^1\subset F_*\Omega_X$. But on overlaps the difference
of our splittings on $\omega$ is
\[
  d\left\langle (A_j-A_i)/p\bmod p,\ F^*\omega\right\rangle .
\]
Indeed this holds on $dx$ by the formula above, and on $f\,dx$
by $d(f^p)=0$. Hence $\partial$ factors as contraction with
$o$, followed by $V\to V/WV\hookrightarrow H^1(X,B^1)$.
The dimension bound forces surjectivity onto $V/WV$, proving
the assertion about $S$. Equality in the dimension bound
also gives $h^0(X,Z^1)=h^0(X,\Omega_X)$. In particular
every global one-form on this liftable $X$ is closed.

\smallhead{Iteration}
Project $S$ to $S_{\rm nil}\subset V_{\rm nil}$. Iterating
$V_{\rm nil}=S_{\rm nil}+W V_{\rm nil}$ shows that the
$W$-iterates of $S_{\rm nil}$ span $V_{\rm nil}$. By
\eqref{w:eq:graphiter} the contractions of $o(F^r)$ with
$(F^r)^*\omega$ are $W^{r-1}\langle o,F^*\omega\rangle$.
Thus if $F^r$ lifts, $W^{r-1}S=0$, so $W^{r-1}$ kills
$V_{\rm nil}$ and $r\ge1+\nu$.

If $\Omega_X$ is trivial, use a global frame. The contractions
with its members give all components of the obstruction class.
An invertible component, if nonzero, survives every pullback.
If the projection of $S$ to $V_{\rm inv}$ vanishes, then
$W^\nu S=0$ and all components vanish at exponent $1+\nu$.
Theorem~\ref{w:th:family} gives the lift, and
\eqref{w:eq:liftiterate} gives all higher ones.
\end{proof}

The criterion also describes how the answer changes as the
model varies. Here a marking means the given identification
of the special fibre, and isomorphisms must preserve it.

\begin{addedcorb}\label{w:cor:powerlocus}
Suppose $\Omega_X$ is trivial of rank $d$ and $X$ has a
smooth lift over $\Z/p^2$. Choose a global frame. Among the
marked smooth lifts up to isomorphism, those admitting a
positive power of Frobenius form a nonempty affine subspace
with translation space $V_{\rm nil}^{\oplus d}$ inside the
torsor under $H^1(X,T_X)=V^{\oplus d}$. The first exponent
on this subspace is $1+\nu$.
\end{addedcorb}
\begin{proof}
Choose one model as origin. Affine opens stay affine under
nilpotent thickenings. On a common affine cover, lifts
of the same open are isomorphic with their markings by smoothness.
Indeed a lift of the identity is already an isomorphism since
it induces the identity on the reduction and the ideal $(p)$.
Changes of gluing are therefore maps on functions
$g_{ij}=1+pD_{ij}$ with $D_{ij}$ derivations on $X$.
Composition adds the derivations. The cocycle condition and
changes of local identifications give precisely the torsor
under $H^1(X,T_X)$, since the affine intersections are affine.

Use the convention that $g_{ij}$ transports functions from
chart $j$ to chart $i$, relative to the original gluing.
Transporting the local lift $A_j$ gives
\[
        (g_{ij}A_j g_{ij}^{-1})(\tilde x)
               =A_j(\tilde x)-p(D_{ij}x)^p\pmod{p^2},
\]
since $D_{ij}(x^p)=0$. On a form $\omega=\sum_k f_k\,dx_k$
the contraction changes by
\[
  -\sum_k f_k^p(D_{ij}x_k)^p=-\langle D_{ij},\omega\rangle^p .
\]
In the chosen frame the obstruction
tuple in $V^{\oplus d}$ thus changes by $-W$ on each component
of the class of $(D_{ij})$. Its invertible projection can be
cancelled uniquely by a change in $V_{\rm inv}^{\oplus d}$,
and is unaffected by any change in $V_{\rm nil}^{\oplus d}$.
Apply Theorem~\ref{w:th:firstpower}.
\end{proof}

For example these statements apply to an abelian variety
by the frame of invariant differentials. The subspace concerns
smooth models modulo $p^2$. It imposes no choice of group
law or of a further lift to characteristic zero.

\subsection{The coefficient frame and its lift length}

On the Witt side the same iteration acts on the frames. In the
$p$-typical presentation $d=[t]+V(v)$, the scalar $c_{p^r}(d)$
is the $(r-1)$st ghost of $v$, where the first ghost has index
zero. Thus on $\cT_{\F_p}$
\begin{equation}\label{w:eq:iterframes}
      c_{p^r}\equiv c_p^{p^{r-1}}\pmod p,\qquad
      s_h=c_h^{-1}t_0^h=s_{p,h}
          =s_p^{\otimes p^{r-1}} .
\end{equation}
Consequently \eqref{w:eq:graphiter} still holds after identifying
the coefficient $[p]$ with $s_h$ on the product with the Witt
base, using Frobenius on both special-fibre factors. This
comparison needs no lift of Frobenius preserving a fixed
integral thickening.

\begin{proposition}\label{w:prop:iterlength}
The frame $s_h$ of $\LL^h$ lifts to a frame modulo $p^s$
on $\Sigma_{1,s}$ exactly for $s\le r$. Its pullback to the
cyclotomic relation lifts on $\mathfrak U_{1,s}$ exactly for
$s\le r+r_p$, where $r_p=1$ for odd $p$ and $r_2=2$.
\end{proposition}
\begin{proof}
A lift through precision $r$ is given in the conormal frame by
\[
                       c_p^{-p^{r-1}}t_0^h \pmod {p^r}.
\]
Indeed its multiplier on an arrow $g$ is
$(w_1(g)^p/w_p(g))^{p^{r-1}}$, congruent to $1$ modulo $p^r$
by successive binomial expansion. Its reduction is
\eqref{w:eq:iterframes}. The calculation of finite weights in
proof of Theorem~\ref{c:th:drinfeld} gives
$\Pic(\Sigma_{1,s})=\Z/p^s$, with $\LL$ of weight one,
which proves sharpness.

On the cyclotomic chart $c_p=1$ at $t=0$, since
$\ph(\xi)$ specializes to $p$. The displayed lift therefore
pulls back to $[\xi]^h$. Write $\pi_p=\zeta_p-1$, so $[\xi]$
has fractional coordinate $\pi_p^{-1}$.
By Proposition~\ref{c:prop:finiteobstruction} and \eqref{c:eq:tamebeta} the line $N_{1,s}$
has order $p^{\max(s-r_p,0)}$. The cited computation supplies
a basis $\beta_p$ of the underlying lattice on the chart with
multiplier in $1+p^{r_p}\Z_p$. Thus $\beta_p^h$ is invariant
through precision $r+r_p$. For odd $p$ one has
$\pi_p\beta_p\equiv1\bmod\pi_p$, so
$(\pi_p\beta_p)^h\equiv1\bmod p^r$ by the binomial theorem,
using $(\pi_p^{p-1})=(p)$. At $2$ one has
$\pi_2\beta_2=-\zeta_4$, whose $2^r$th power is $1$ for
$r\ge2$ and $-1\equiv1\bmod 2$ for $r=1$. This proves that
the prescribed frame lifts and that no higher precision is possible.
\end{proof}

The two precisions also distinguish two integral boundaries.
Write $\partial_a$ for the Bockstein of multiplication by
$p^a$ on $\LL^h$ and $\widetilde s_h$ for the displayed lift
modulo $p^r$. In $H^1(\cT,\LL^h)$ one has
\[
               \partial_1(s_h)
                       =p^{r-1}\partial_r(\widetilde s_h).
\]
Indeed the same integral local lifts can be used in the two
boundary calculations, dividing their differences by $p$ and
$p^r$, respectively. By Theorem~\ref{c:th:fullcoh} the group is
cyclic of order $p^r$ and the integral invariants vanish.
The lift $\widetilde s_h$ has order $p^r$ since it is a basis
on the neutral object. Thus its boundary generates the group,
whereas the boundary of the special-fibre frame has order $p$.

\subsection{Two behaviours for curves}

\begin{corollary}\label{w:cor:itercurves}
Suppose $C=Y_p$ is a smooth proper geometrically connected
curve of genus $g\ge2$. No positive power of its Frobenius
lifts on $Y\bmod p^2$.
\end{corollary}
\begin{proof}
For $a\ge1$ the degree of $(F^a)^*\Omega^1_C$ is
$p^a(2g-2)>2g-2$. Hence any divided differential must vanish.
By Theorem~\ref{w:th:iterate} a lift of any positive power would
give a lift of $F$. For that lift the divided differential is
nonzero. After an unramified extension, extend the lift
semilinearly by Witt Frobenius on the constants. At a rational
point in the resulting special fibre choose a lifted parameter
$x$ and write $B_1(x)=x^p+p f$. The image of $dx$ under the
divided differential is $x^{p-1}dx+df$ in the completed local
ring. The coefficient of $x^{p-1}dx$ is $1$ in characteristic
$p$, a contradiction.
\end{proof}

\begin{example}[A supersingular elliptic curve]\label{w:ex:iterell}
Take the smooth projective elliptic curve $Y$ over $\Z[1/2]$
with equation $y^2=x^3-x$ and $p\equiv3\bmod4$. On this
model $F$ does not lift modulo $p^2$, but $F^r$ lifts for
every $r\ge2$.
\end{example}
\begin{proof}
Put $f=x^3-x$, $k=(p-1)/2$ and $C=Y_p$. Use the two affine
charts above the standard cover of the $x$-line, with
coordinates $(x,y)$ and $(1/x,y/x^2)$. The \v Cech quotient
for $H^1(C,\OO_C)$ has basis $y/x$. Indeed Laurent polynomials
in $x$ contribute nothing, and in the summand
$y\F_p[x,x^{-1}]$ the two charts remove all powers except
$x^{-1}$. The Frobenius image is $y f^k/x^p$.
Its coefficient at $y/x$ vanishes because the exponents in
$f^k$ are $k+2i$, while $k$ is odd and $p-1$ is even.
Thus Frobenius acts by zero on $H^1(C,\OO_C)$, the
supersingular case. Here $\nu=1$ and $\Omega_C$ is trivial.
Theorem~\ref{w:th:firstpower} gives the exact threshold $2$
on every smooth model modulo $p^2$.

There is a direct proof of the obstruction using global
regularity. The regular differential
$\omega=dx/y=y^{-p}f^k\,dx$ is exact as a rational differential.
Indeed $3k<2p-1$ and the coefficient at $x^{p-1}$ vanishes,
so $f^k$ has a polynomial primitive in characteristic $p$.
If a lift existed, write $B_1(x)=x^p+p a$ at the generic point.
The divided differential would send $F^*\omega$ to the regular
differential
\[
                    y^{-p}(x^{p-1}dx+da).
\]
This is not exact even rationally. Multiplication by $y^p$
preserves exactness, whereas $x^{p-1}dx$ has no primitive in
$\F_p(C)$. In fact the rational part of
$d(b(x)+c(x)y)$ is $b'(x)dx$ since $dy/y=f'(x)dx/(2f(x))$,
and its Laurent coefficient at $x^{p-1}dx$ is zero.
This contradicts $H^0(C,\Omega^1_C)=\F_p\,\omega$.

One can identify the first higher lift explicitly. Pairing
$x$ and $-x$ in the quadratic character sum gives
$\#C(\F_p)=p+1$, since $f(-x)=-f(x)$ and $-1$ is a nonsquare.
The Frobenius polynomial \cite[Chapter V, \S\S1--2]{SilvermanFam}
gives $F^2=[-p]$ on $C$. Thus multiplication by $-p$ on $Y$
lifts $F^2$ and has divided differential sending
$(F^2)^*\omega$ to $-\omega$. Every lift of $F^2$ gives this
same differential. Indeed two lifts of $F^a$ differ by $pD$,
with $D$ a global section of $(F^a)^*T_C$. Its value on the
frame $(F^a)^*\omega$ is a constant $c$, so $D(x)=c\,y^{p^a}$
at the generic point and $dD(x)=0$. For $a\ge3$ the same
argument, now using \eqref{w:eq:liftiterate} to obtain a lift with
zero divided differential, shows that all divided differentials
vanish.
\end{proof}

\secmark{The extension carried by the prime-power summands}{An extension on the centre}\label{w:sec:assemble}

The conormals can be collected into one extension whose kernel
is determined by the graph of $i$. For a smooth separated
$Y/\Z$ write $Z=Y\times\cT$ and
$j_p:Y_p\times\cT_{\F_p}\hookrightarrow Z$.
Omit pullbacks from the notation, and omit primes inverted
on the base. Define
\begin{align*}
 \cD_Y&=\operatorname{tors} H^0(\cK|_Z)
     =\bigoplus_{h=p^r,\ r\ge1}j_{p*}\OO ,\\
 \cV_Y&=\bigoplus_{h=p^r,\ r\ge1}
       j_{p*}(F_{Y_p}^r)^*\Omega^1_{Y_p/\F_p}.
\end{align*}
Here torsion means integer torsion as a subsheaf. The indexing
of the first sum is given by the projectors in
Section~\ref{w:sec:intersection}. Each copy of $\OO$ is the
degree-zero quotient of $i^*C_h$ and has the distinguished
generator $1$. Denote by $\cG_Y$ the corresponding sum
of $j_{p*}E_r(Y)$, with the coefficient identified by
$[p]\mapsto s_h\mapsto 1$ using \eqref{w:eq:divframe} and
its Bockstein.

\begin{proposition}\label{w:prop:assembly}
The natural extension
\begin{equation}\label{w:eq:assembly}
  0\longrightarrow\cD_Y\longrightarrow\cG_Y
    \longrightarrow\cV_Y\longrightarrow0
\end{equation}
defines a functorial morphism $\kappa_Y:\cV_Y\to\cK|_Z[1]$
in the derived category. Its restriction to a summand of
the source followed by projection to the corresponding
coefficient is the graph obstruction pushed forward by $j_p$.
The morphism vanishes precisely when $Y\bmod p^2$ admits
a Frobenius lift for every prime under consideration.
\end{proposition}
\begin{proof}
The morphism is the connecting morphism of
\eqref{w:eq:assembly}, with sign chosen for retractions,
followed by the inclusion of $\cD_Y[1]$ in $\cK|_Z[1]$ from
\eqref{w:eq:splitK}. The latter inclusion uses the inverse
of each resolution onto its cokernel in the derived category.
The constructions on symbols commute with maps of smooth
schemes, with the induced maps on differentials. If the
morphism is zero, include a single source and project the
target onto its matching summand. The resulting extension
splits. Both its terms and its middle term are killed by
$p$, so the splitting is already a splitting over the
closed fibre. Pull back by the neutral object of the gerbe
to obtain a splitting on $Y_p$. Taking $r=1$ suffices for
necessity. Conversely a lift at each $p$ gives lifts of
its iterates and thus splittings of the full direct sum.
\end{proof}

In this construction the shift and the support have different
roles. The cyclotomic obstruction of Corollary~\ref{w:cor:cmpks}
uses the degree $-1$ term of $\cK$ and is a degree-two
obstruction for a family. The morphism $\kappa_Y$ uses the
torsion of degree zero and measures lifting maps in degree
one. The change-of-target formula \eqref{w:eq:graphcyclotomic}
compares the two deformation problems after a specified
change of coefficients. The map $\kappa_Y$ is not the
ordinary Kodaira--Spencer map of the constant family over
$\cT$, which would vanish identically.

\secmark{A single Witt extension for Frobenius lifts}{A single Witt extension}\label{w:sec:Wfamily}

The graph classes of Proposition~\ref{w:prop:assembly} come from
one square-zero extension of the structure sheaf of $Y$. Its
cotangent sequence represents a lifting functor with arbitrary
coefficients. The construction also treats a smooth family
with prescribed Frobenius lifts on the base.

\subsection{The ring and its sections}

Let $Y$ be smooth and separated over $\Z[1/N]$. Work with
sheaves on the Zariski site of $Y$, omitting $p\mid N$.
Write $i_p:Y_p\to Y$, $F_p^Y=F_{Y_p}$,
$q_{p,r}=i_p\circ(F_p^Y)^r$ and
$\overline{\OO}_p=i_{p*}\OO_{Y_p}$. Denote length two
$p$-typical Witt vectors by $W_{2,p}$. Form the pullback of
sheaves of rings
\begin{equation}\label{w:eq:Wfamilyring}
 \cP_Y=\OO_Y\times_{\prod_p\overline{\OO}_p}
                       \prod_p W_{2,p}(\overline{\OO}_p),
 \qquad
 \cJ_Y=\prod_p q_{p,1*}\OO_{Y_p}.
\end{equation}
The two maps to the middle ring are reduction and first Witt
coordinate. Write an element as $(x,(a_p))$, using the second
Witt coordinate at each prime. Put $\tau(x)=(x,0)$ and
$V(a)=(0,a)$. In these coordinates
\begin{align*}
 \tau(x)\tau(y)&=\tau(xy),&
 \tau(x)+\tau(y)&=\tau(x+y)+V((C_p(x,y))_p),\\
 \tau(x)V(a)&=V((\bar x^p a_p)_p),&
 C_p(x,y)&=\frac{x^p+y^p-(x+y)^p}{p}\bmod p .
\end{align*}
Thus $V$ identifies $\cJ_Y$ with the square-zero kernel of
$\rho:\cP_Y\to\OO_Y$. Equivalently $\cP_Y$ is the quotient of
$\W(\OO_Y)$ retaining coordinate $1$ and the prime coordinates
modulo their respective primes. Indeed the formulas follow
from the ghosts $x_1^p+p x_p$, and on each affine open all
the indicated coordinates lift. For the length two Witt
description of total differentials see \cite[\S2.3]{DKRZ}
and \cite[\S\S1--2]{Saito}.

\smallhead{A geometric pushout}
Let $W_{2,p}(Y_p)$ denote the scheme with the same space as
$Y_p$ and structure sheaf $W_{2,p}(\OO_{Y_p})$. On an affine
open with ring $A$ this is $\Sp W_{2,p}(A)$. Indeed the first
coordinate has square-zero kernel, and localization at the
Teichm\"uller lift of $f$ acts on this kernel by inverting $f^p$.
There is a pushout in locally ringed spaces
\begin{equation}\label{w:eq:Wfamilypushout}
  (|Y|,\cP_Y)=
      Y\amalg_{\coprod_p Y_p}\coprod_p W_{2,p}(Y_p).
\end{equation}
The pushout of the spaces is $|Y|$. Maps to a locally ringed
space glue uniquely by the pullback of rings
\eqref{w:eq:Wfamilyring}. The maps on stalks remain local
because $\rho$ has nilpotent kernel. For finitely many primes
the same construction gives a scheme, as localization then
commutes with the finite product in the kernel.

A section of $\rho$ as rings is exactly a choice, for every
$p$, of a lift $\Phi_p$ of $F_p^Y$ on $Y\bmod p^2$.
In fact the section is $x\mapsto(x,(\delta_p(x))_p)$, where
\begin{equation}\label{w:eq:Wfamilysection}
             \Phi_p^*x=x^p+p\delta_p(x)\pmod {p^2}.
\end{equation}
These formulas are inverse by the ring laws and flatness over
$\Z$. In particular the displayed endomorphism factors through
reduction modulo $p^2$, since it preserves integers. Its
underlying map on the special fibre is the identity on points.
This proves the assertion on sheaves. Thus the lifts are
classified by retractions of the single thickening
\eqref{w:eq:Wfamilypushout}. Sections exist on each smooth
affine open by formal smoothness at each prime.

\subsection{The represented functor}

Put
\[
  \cA_Y=\OO_Y\otimes_{\cP_Y}\Omega^1_{\cP_Y/\Z}.
\]
For an $\OO_Y$-module $M$ and a map $\lambda:\cJ_Y\to M$
write $\cP_{Y,\lambda}$ for the square-zero pushout. Explicitly
it is the quotient of $\cP_Y\ltimes M$ by the ideal of pairs
$(V(a),-\lambda(a))$, where $\cP_Y$ acts on $M$ by $\rho$.

\begin{theorem}\label{w:th:Wfamily}
There is a functorial exact sequence
\begin{equation}\label{w:eq:Wfamilycot}
  0\longrightarrow\cJ_Y\xrightarrow{\epsilon}\cA_Y
        \longrightarrow\Omega^1_{Y/\Z}\longrightarrow0,
          \qquad \epsilon(a)=-dV(a).
\end{equation}
The set of sections of $\cP_{Y,\lambda}\to\OO_Y$ as rings is
naturally
\[
         \{r:\cA_Y\to M\text{ linear}\mid r\epsilon=\lambda\}.
\]
Its obstruction is $\lambda_*\eta_Y$, where
$\eta_Y:\Omega^1_{Y/\Z}\to\cJ_Y[1]$ is the class of
\eqref{w:eq:Wfamilycot} in the retraction convention. When the
obstruction vanishes, sections form a torsor under
$\Hom_Y(\Omega^1_{Y/\Z},M)$.

For every $h=p^r$, pull back \eqref{w:eq:Wfamilycot} by
$q_{p,r}$ and push out the kernel by the adjoint of
\begin{equation}\label{w:eq:Wfamilyeval}
     \cJ_Y\longrightarrow q_{p,r*}\OO_{Y_p},\qquad
                      a\longmapsto a_p^{p^{r-1}} .
\end{equation}
The resulting sequence is canonically \eqref{w:eq:graphEr}.
Consequently $\eta_Y$ determines $\kappa_Y$, and each vanishes
if and only if the other does.
\end{theorem}
\begin{proof}
The conormal sequence is exact on the left since $\rho$ has
local sections. A map $r$ in the statement gives the section
\[
           x\longmapsto[(z,r(dz))],\qquad \rho(z)=x .
\]
Changing $z$ by $V(a)$ changes the pair by
$(V(a),-\lambda(a))$. The derivation rule gives
multiplicativity. Conversely, subtracting $[(z,0)]$ from the
value of a section at $\rho(z)$ gives an $M$-valued derivation
of $\cP_Y$ with value $-\lambda(a)$ on $V(a)$. These operations
are inverse. The assertions on the obstruction and translations
follow by applying $\Hom_Y(-,M)$ to \eqref{w:eq:Wfamilycot},
or by taking differences of local retractions.

The map \eqref{w:eq:Wfamilyeval} is linear with the indicated
scalar actions. The quotient in \eqref{w:eq:Wfamilycot} is
locally free, so pullback preserves exactness. In the pushout
send $\Delta_r(x)$ to the image of $d\tau(x)$ and $[p]$ to
the new kernel generator. The sign of $\epsilon$ gives the
positive correction term $C_p$ on differentiating the addition
formula. After \eqref{w:eq:Wfamilyeval} this term is
\[
         C_p(x,y)^{p^{r-1}}=
            \frac{x^{p^r}+y^{p^r}-(x+y)^{p^r}}p\bmod p .
\]
Indeed replace $(x+y)^{p^{r-1}}$ by
$x^{p^{r-1}}+y^{p^{r-1}}$ before raising to the $p$th power
modulo $p^2$. Multiplication gives the required twisted
product rule. For integers use
$m=\tau(m)+V(((m-m^p)/p\bmod p)_p)$ and
$m^{p^r}\equiv m^p\bmod p^2$ for $r\ge1$.
This proves all relations of \eqref{w:eq:graphsymbols} and
gives the identity on both end terms. In particular for
$r=1$ the retraction evaluated at $d\tau(x)$ gives
$\delta_p(x)$ with the sign in \eqref{w:eq:Wfamilysection}.
For larger $r$ the evaluation gives exactly the successive
powers in \eqref{w:eq:liftiterate}.

Taking the graph extensions so obtained to $Y\times\cT$ with
the frames of \eqref{w:eq:divframe} gives \eqref{w:eq:assembly}
and hence $\kappa_Y$. The vanishing assertion follows from
the section description and Proposition~\ref{w:prop:assembly}.
\end{proof}

\smallhead{Products and cohomology}
The primitive comparisons identify the entire obstruction
group,
\begin{equation}\label{w:eq:Wfamilycoh}
 \Ext^1_Y(\Omega^1_{Y/\Z},\cJ_Y)
 \ \simeq\ \prod_p H^1(Y_p,(F_p^Y)^*T_{Y_p/\F_p}).
\end{equation}
Indeed tensor by the finite locally free tangent sheaf
commutes with products. Each factor after tensoring is the
pushforward of the indicated tangent module by $q_{p,1}$.
These are quasi-coherent sheaves acyclic on affine opens.
Resolve the factors individually by injective sheaves of
modules. The product complex is still an injective resolution.
Its terms are injective by adjunction to the exact diagonal
functor, and exactness in positive degrees follows on the
affine basis, since products of abelian groups are exact.
Taking global sections proves \eqref{w:eq:Wfamilycoh} without
a quasi-compactness assumption on $Y$.

The product in \eqref{w:eq:Wfamilyring} is a sheaf product.
On $Y=\mathbb A^1_\Z$ the kernel is not quasi-coherent.
For the coordinate $x$ the tuple $(x^{-p^2})_p$ on $D(x)$
cannot come from localization of global sections, since
one denominator $x^m$ acts at $p$ by $x^{mp}$. Thus the
locally ringed space in \eqref{w:eq:Wfamilypushout} need not
be a scheme. On $\Sp\Z$ the kernel has generic stalk
$(\prod_p\F_p)/(\bigoplus_p\F_p)$, by taking the colimit
over the complements of finite sets of primes. In passing to
$\kappa_Y$ we evaluate at each prime power before forming
the direct sum. This operation does not identify the product
sheaf with a sheaf supported on the closed fibres.

\subsection{Prescribing the lifts on the base}

Let $f:Y\to S$ be smooth and separated between schemes as
above. Fix a section of $\rho_S$ and denote by
$r_S:\cA_S\to\cJ_S$ the corresponding retraction.
Functoriality gives vertical maps from the pullback by $f$
of \eqref{w:eq:Wfamilycot} for $S$ to the sequence for $Y$.
Write $\alpha:f^*\cJ_S\to\cJ_Y$ for the map on kernels.
The quotient
\[
           \cA_{Y/S,r_S}
            =\cA_Y/\im(f^*\ker r_S\to\cA_Y)
\]
fits into an exact sequence
\begin{equation}\label{w:eq:Wfamilyrelative}
 0\longrightarrow\cJ_Y\longrightarrow\cA_{Y/S,r_S}
          \longrightarrow\Omega^1_{Y/S}\longrightarrow0 .
\end{equation}
Indeed $f^*\ker r_S$ projects isomorphically to
$f^*\Omega^1_{S/\Z}$, which embeds in $\Omega^1_{Y/\Z}$
by smoothness. Retractions of \eqref{w:eq:Wfamilyrelative}
are exactly choices of lifts on $Y$ compatible with those
on $S$. To see this, a retraction on $Y$ must restrict on
$f^*\cA_S$ to $\alpha f^*r_S$, which on $d\tau(x)$ is the
compatibility in \eqref{w:eq:Wfamilysection}. This is
equivalent to killing $f^*\ker r_S$. At $r=1$ the evaluation
\eqref{w:eq:Wfamilyeval} therefore gives the quotient
\eqref{w:eq:graphrelative}.

If $r_S$ changes by $v:\Omega^1_{S/\Z}\to\cJ_S$, the
retraction class of \eqref{w:eq:Wfamilyrelative} changes by
$\partial(\alpha f^*v)$ for the connecting map
\[
 \Hom_Y(f^*\Omega^1_{S/\Z},\cJ_Y)
       \longrightarrow\Ext^1_Y(\Omega^1_{Y/S},\cJ_Y).
\]
In fact the differences of local retractions for the two
choices give local extensions of $\alpha f^*v$ to
$\Omega^1_{Y/\Z}$, whose overlap differences compute both
sides. This is a simultaneous form of \eqref{w:eq:graphvariation}.

\subsection{Commutation and integral lifting}

A commuting family of integral Frobenius lifts, as in
the description of $\Lambda$-structures on flat schemes
\cite[Introduction]{Borger}, gives sections at the
primes under consideration. There are additional obstructions
in the reverse direction.

\begin{proposition}\label{w:prop:Wfamilycommute}
Let $u:Y\to Y$ be a fixed endomorphism, and write $u_0$ for
its reduction at $p$, $F=F_p^Y$ and $T=T_{Y_p/\F_p}$.
Suppose $F$ admits a lift $\Phi$ modulo $p^2$. There is a
canonical class in
\[
 \operatorname{coker}\!\left(
   H^0(Y_p,F^*T)\xrightarrow{(du_0)_*-u_0^*}
   H^0(Y_p,(u_0F)^*T)\right)
\]
whose vanishing is equivalent to existence of a lift
commuting with $u$ modulo $p^2$.
\end{proposition}
\begin{proof}
The maps $u\Phi$ and $\Phi u$ agree modulo $p$.
The difference of their pullbacks, in that order, divided
by $p$ defines a section of $(u_0F)^*T$. Replacing $\Phi$
by its translate by $\eta\in H^0(Y_p,F^*T)$ changes the
section by $(du_0)_*\eta-u_0^*\eta$, by the same calculation
as \eqref{w:eq:graphchain}. All lifts are obtained by these
translations.
\end{proof}

\smallhead{The equivariant extension}
The preceding cokernel has an interpretation on $Y$. Equip
modules $M$ with a semilinear action of the given endomorphism,
that is, a map $u^*M\to M$. These form an abelian category,
as is seen using the exact inverse image of sheaves $u^{-1}$
to write the semilinear maps. Functoriality makes
\eqref{w:eq:Wfamilycot} an extension in this category.
Its class vanishes there precisely when all the lifts
\eqref{w:eq:Wfamilysection} can be chosen to commute with $u$
at their respective precisions.

Indeed suppose first that $\eta_Y=0$ and choose a retraction
$r$. Denote the actions on $\cJ_Y,\cA_Y,\Omega^1_{Y/\Z}$ by
$v,b,a$, respectively. Then $rb-vu^*r$ factors through
$u^*\Omega^1_{Y/\Z}$, and changing $r$ by $\delta$ on the
quotient changes this defect by $\delta a-vu^*\delta$.
Under adjunction its $p$-component on $dx$ is
$\delta_p(u^*x)-u^*\delta_p(x)$, exactly the difference
of pullbacks divided by $p$ above. The components can be
corrected independently because $\cJ_Y$ is a product.
This proves the assertion, since an equivariant splitting
in particular forces $\eta_Y=0$.

\begin{example}
On $\mathbb A^1_\Z$ the lifts $x\mapsto x^p$ commute. Prescribe
instead the integral $3$-lift $u(x)=4x^3-3x-3$. Modulo $4$ it
is $x+1$, so $u^2(x)=x+2$. Every $2$-lift modulo $4$ has
the form $x^2+2f(x)$ and is unchanged on replacing $x$ by
$x+2$. It cannot commute even with $u^2$. Thus the class of
Proposition~\ref{w:prop:Wfamilycommute} can be nonzero when
$\eta_Y=0$.
\end{example}

\begin{example}
Even without a prescribed lift the primary obstruction can
vanish without integral lifts. Take the projective conic
\[
              x^2+xy+y^2+z^2=0\quad\text{over }\Z[1/3].
\]
The equation is monic in $z$, giving flatness, and the three
derivatives have no common zero on the conic, including
at $2$, where they are $y,x,0$. Each geometric
fibre is a projective line, so the groups on the right of
\eqref{w:eq:Wfamilycoh} vanish by extension to an algebraic
closure and $H^1(\mathbf P^1,\OO(2p))=0$. Yet an integral
lift over $\Z[1/3]$, or even over $\Z_{(2)}$, of Frobenius
at $2$ would have degree $2$ on the generic
fibre. Indeed the pullback of $\OO(1)$ has degree $4$ at
$2$, and the degree is constant by constancy of the Hilbert
polynomial for a flat coherent sheaf in this projective family.
On the real fibre the fixed divisor of a degree two
map would have degree three, as seen by intersecting the graph
with the diagonal over $\C$. This is impossible because the
conic has no real point and its nonreal points come in
conjugate pairs.

In fact there are lifts over every $\Z_p$ for $p\ne3$.
At $2$ the special fibre contains $[1:0:1]$. At odd $p$
diagonalize the form as $aX^2+bY^2+cZ^2$ over $\F_p$.
The sets $\{ax^2:x\in\F_p\}$ and
$\{-c-by^2:y\in\F_p\}$ intersect, since each has $(p+1)/2$
elements. Lift a smooth point by Hensel's lemma and choose
coordinates over $\Z_p$ sending it to $[0:0:1]$.
Smoothness there makes the coefficient of $Z$ a primitive
linear form, which we can take to be $X$. The equation is
now $XZ+a'X^2+b'XY+c'Y^2=0$, with $c'$ a unit by smoothness
of the special fibre. A change of $Z$ gives $XZ=Y^2$.
Raising all three coordinates to the $p$th power gives the
desired lift. Thus even compatible lifts through all powers
of each prime separately do not imply an integral lift.
\end{example}

\secmark{An obstruction to functorial Frobenius descent}{Frobenius descent}\label{w:sec:fwdescent}

Shimada compares arithmetic Kodaira--Spencer classes with
obstructions to lifting Frobenius, also over a prescribed
base lift \cite[Theorems 3.3, 3.9 and 4.2]{ShiKS}.
We test one interpretation of \cite[Conjecture 8.1]{ShiCot}
by specifying the transition maps in a functorial Frobenius
pullback of modules. This is a question about naturality even
on polynomial rings. The lifting exponent of
Theorem~\ref{w:th:firstpower} instead concerns the vanishing
of a graph class for one fixed scheme. Here the local
extension may split objectwise while its transition maps
still obstruct descent.

Fix $p$, put $k=\F_p$ and let $R$ run through polynomial rings
over $\Z_{(p)}$ in zero, one or two variables with all
$\Z_{(p)}$-algebra homomorphisms. Write $R_0=R/p$ and
$F_R$ for Frobenius on $R_0$. For $f:R\to S$ let $f_0$ be
its reduction modulo $p$. Let $V_R=F\Omega_R$ be the
module of Frobenius--Witt differentials. In the notation
of \eqref{w:eq:graphEr} this is the middle term for $r=1$,
with $w(a)=\Delta_1(a)$ and $e=w(p)$. It is free over $R_0$
on $e$ and the $w(x_i)$ for the variables. By
\eqref{w:eq:graphsymbols} we have
\begin{equation}\label{w:eq:fwcarry}
 w(x+y)=w(x)+w(y)+P(x,y)e,\qquad
 P(x,y)=\frac{x^p+y^p-(x+y)^p}{p}\bmod p .
\end{equation}
The quotient is taken over $\Z$ before reduction.

\begin{theorem}\label{w:th:fwdescent}
There is no system of $R_0$-modules $M_R$ with functorial
additive maps $M(f):M_R\to M_S$ for $f:R\to S$, satisfying
$M(f)(a m)=f_0(a)M(f)(m)$, and natural additive isomorphisms
\[
  F_R^*M_R=R_0\otimes_{F_R,R_0}M_R
                      \xrightarrow{\ \sim\ }V_R .
\]
Here the tensor product uses the relation
$ab^p\otimes m=a\otimes bm$ and the transition is
$a\otimes m\mapsto f_0(a)\otimes M(f)(m)$.
\end{theorem}

\smallhead{The module-linear case}
First assume that the isomorphisms are $R_0$-linear.
Choose a basis at the constant ring mapping to $e$.
Its image in $M_R$ generates a free summand for
$R=\Z_{(p)}[x]$. Indeed the map from the free line is
injective with projective cokernel of rank one after
faithfully flat Frobenius pullback, hence also before pullback.
Complete this image to a basis over the principal ideal
domain $k[x]$. The second basis vector after pullback has image
$u w(x)+a(x)e$ for $u\in k^\times$ and $a\in k[x]$.

The two inclusions into the polynomial ring in $x,y$ give
the corresponding basis there, using the common first vector
once. This can again be checked after Frobenius pullback.
All transition coefficients in these pulled-back bases are
$p$th powers. But under substitution $x\mapsto x+y$ the
coefficient on $e$ of the second vector is
\[
          uP(x,y)+a(x+y)-a(x)-a(y).
\]
Its coefficient on $x^{p-1}y$ is $-u$, since the term of
degree $p$ in $a$ contributes no mixed monomial.
This contradicts membership in $k[x^p,y^p]$.

\begin{proof}[Proof for additive comparisons]
Transport the $R_0$-action on $F_R^*M_R$ to $V_R$ and denote
it by $\diamond$. Juxtaposition still denotes the original
scalar action. They agree on $k$ by additivity.
Transport also the canonical connection
\[
  \nabla(a\otimes m)=da\otimes(1\otimes m),\qquad
  \nabla:V_R\longrightarrow
           \Omega^1_{R_0/k}\otimes_{R_0}(V_R,\diamond).
\]
This is well defined since $d(b^p)=0$. It satisfies the
Leibniz rule for $\diamond$. The given map $V(f)$ is also
$f_0$-semilinear for $\diamond$, and
$\nabla V(f)=(df_0\otimes V(f))\nabla$ by the tensor formula.
In one variable the
$dx$-component $D$ satisfies $D^p=0$, since it differentiates
the first tensor factor alone. Also $\nabla e=0$ by naturality
from the constant ring.

Write $\nabla(xe)=dx\otimes U(x)$. For any polynomial
substitution $x\mapsto z$, write $U(z)$ for the image of
$U(x)$ by the given map of the $V_R$. Thus
$\nabla(\bar z e)=d\bar z\otimes U(z)$. Substituting
$x+y$ and using additivity gives
\[
   (dx+dy)\otimes U(x+y)=dx\otimes U(x)+dy\otimes U(y).
\]
Comparing coefficients in the free differential module gives
$U(x)=U(y)$ in $V_{\Z_{(p)}[x,y]}$. Now evaluate at $y=0$.
This gives $U(x)=c e$ for $c\in k$, since substitution of
zero factors through the constant ring.

In fact $c\ne0$. Translation $x\mapsto x+p$ acts trivially
on the scalar ring $k[x]$ and fixes $e$. Thus it fixes
$x\diamond e$. In the original basis it sends $w(x)$ to
$w(x)+e$ by \eqref{w:eq:fwcarry}, so its fixed elements are
exactly $k[x]e$. Write $x\diamond e=b(x)e$ in that basis.
The Leibniz rule and substitution of any integral lift of $b$
give
\[
      dx\otimes e=\nabla(x\diamond e)=\nabla(b(x)e)
                  =db(x)\otimes c e .
\]
The left side is nonzero, proving the assertion.

Finally put $\nabla w(x)=dx\otimes W(x)$. Apply $\nabla$ to
\eqref{w:eq:fwcarry}, using $\nabla(Pe)=dP\otimes c e$
by substitution. The $dx$ and $dy$ coefficients on the left
both equal $W(x+y)$. Since
$P_x=x^{p-1}-(x+y)^{p-1}$ and likewise for $P_y$, we get
\[
       W(x)+c\,x^{p-1}\diamond e=W(y)+c\,y^{p-1}\diamond e .
\]
Evaluation at $y=0$ now gives
$D w(x)=(b_0-c x^{p-1})\diamond e$ for some $b_0\in k$.
The Leibniz rule yields $D^p w(x)=-c(p-1)!\,e\ne0$,
a contradiction also at $p=2$.
\end{proof}

The preceding proof uses only the graph presentation. For a
comparison with the Frobenius--Witt cotangent complex, the
obstruction also applies to complexes $K_R$ of $R$-modules
with semilinear transitions if the comparison
\[
       F_R^*(K_R\otimes_R^{\mathbf L}R_0)
                         \simeq F\mathbb L_R
\]
is natural even just on underlying complexes of abelian groups.
Indeed Frobenius is flat on polynomial rings over $k$, so
degree zero gives the forbidden system with
$M_R=H^0(K_R\otimes_R^{\mathbf L}R_0)$
by \cite[Proposition 5.1]{ShiCot}.
The conclusion concerns the specified functorial pullbacks.
An objectwise choice of a Frobenius antecedent for a free
module is always possible. The argument imposes no obstruction
on a theory with different transition data.

\subsection{The connection on the first graph extension}\label{w:sec:graphconnection}

The obstruction has a geometric explanation with the ordinary
scalar action. Let $Y$ be smooth and separated over $\Z_{(p)}$,
$X=Y_p$, $F=F_X$ and $\Omega=\Omega^1_{X/k}$. Write
$E=E_1(Y)$ and let $\pi:E\to F^*\Omega$ be the graph quotient.
The sequence \eqref{w:eq:graphEr} for $r=1$ is the fundamental
extension of Ogus and Vologodsky \cite[(1.4.1), Proposition 1.14]{OV}.
Indeed the torsor of lifts of $F$ modulo $p^2$ is the torsor of
retractions of this sequence. Its sheaf of affine-linear functions
identifies with $E$ by evaluation, as one sees after choosing
a local retraction. The symbol $w(a)$ evaluates at a lift
$\widetilde F$ to $(\widetilde F^*a-a^p)/p\bmod p$.

\begin{proposition}\label{w:prop:fwconnection}
The connection of \cite[Proposition 1.14]{OV} is the unique
connection on the first graph extension natural for all such
$Y$ and their morphisms. It is integrable, with
\[
  \nabla e=0,\qquad
  \nabla w(a)=-\bar a^{p-1}d\bar a\otimes e,\qquad
  \psi:E\longrightarrow F^*\Omega\otimes E,\quad
  \psi(v)=\pi(v)\otimes e ,
\]
where $\psi$ denotes the $p$-curvature. Thus its kernel and
its image recover the two ends of the graph extension.
\end{proposition}

\begin{proof}
The formula for $\nabla$ respects addition by differentiating
$P$ in \eqref{w:eq:fwcarry}. It respects products by
$d(\bar a^p)=0$ and the ordinary product rule, and it respects
the integer relations. It therefore defines a natural connection
by the symbol presentation. It is integrable since
$d(\bar a^{p-1}d\bar a)=0$. Conversely, for any natural
connection $e$ is horizontal and the calculation with $x+y$
in Theorem~\ref{w:th:fwdescent} gives
$\nabla w(x)=dx\otimes (b_0-x^{p-1})e$, now with $c=1$.
Applying this formula to $xy$ and comparing the $dx$ coefficient
with the product relation gives $b_0(y-y^p)=0$, so $b_0=0$.
Pullback along functions to the affine line forces the formula
on every open affine of $Y$.

For a derivation $D$ in characteristic $p$ one has
\[
       D^{p-1}(z^{p-1}Dz)=z^{p-1}D^p z-(Dz)^p .
\]
Indeed expand $D^p(z^p)/p$ first in the integral differential
polynomial ring on $z$. Distributing all derivatives to one
factor gives the first term. One derivative on each gives
$(p-1)!(Dz)^p$. All other allocations occur in cyclic orbits
of length $p$ with multinomial coefficients divisible by $p$,
so disappear after division and reduction. Hence
$(\nabla_D^p-\nabla_{D^p})w(a)=(D\bar a)^p e$.
The operator on the left is $\OO_X$-linear by the iterated
Leibniz rule and kills $e$. This proves the formula for
$\psi$, including at $2$.
\end{proof}

In the splitting given by $\widetilde F$, the lift of
$F^*d\bar a$ is $w(a)-((\widetilde F^*a-a^p)/p)e$ modulo $p$.
Its covariant derivative is
$-(d\widetilde F^*a/p)\otimes e$ modulo $p$,
as in \cite[Proposition 1.10]{OV}. Thus the first graph
extension has square-zero $p$-curvature, nonzero wherever
$X$ has positive relative dimension. A connection obtained
by Frobenius pullback would have zero $p$-curvature.

\subsection{How many Frobenius pullbacks are possible?}

For $r>1$, \eqref{w:eq:graphiter} gives a natural connection
on $E_r$ with zero $p$-curvature. Compare Ohkawa's pullback
in \cite[(6.5) and Theorems 6.8--6.9]{Ohk} with $m=r-1$ and
trivial log structures. Uniqueness follows as above. With
$i=p^{r-1}$ the addition polynomial for $\Delta_r$ is $P^i$
modulo $p$, as is seen by replacing $x,y$ in $P$ by $x^i,y^i$
and using $(x^i+y^i)^p\equiv(x+y)^{ip}\bmod p^2$.
Thus its differential vanishes. The substitutions $x+y,xy$
as above give $\nabla\Delta_r(x)=dx\otimes b_0 e$ and then
$b_0(y-y^{p^r})=0$. Higher divided derivatives detect the
limit of this descent.

\begin{theorem}\label{w:th:fwdepth}
For $r\ge1$ the largest $d\ge0$ for which $E_r$ on the
polynomial rings of Theorem~\ref{w:th:fwdescent} admits a natural
additive comparison with $(F_R^d)^*M_R$, with the same
semilinearity requirement, is $r-1$.
\end{theorem}
\begin{proof}
Equation~\eqref{w:eq:graphiter} gives $d=r-1$. Any $d\ge r$
would give $d=r$ by absorbing the extra pullbacks into $M_R$.
Suppose such a comparison exists. Transport the scalar action
as before and set $i=p^{r-1}$. On the first tensor factor take the
coefficient of $T^i$ under $x\mapsto x+T$, modulo $T^{p^r}$.
This operator $H_x$ is well defined since $p^r$th powers are
fixed. It satisfies $H_x^p=0$ by iteration of divided
derivatives, since $(pi)!/(i!)^p$ is divisible by $p$.

Again $x\diamond e=b(x)e$ by translation by $p$, and substitution
of $x+y$ gives $b(x+y)=b(x)+b(y)$. Thus $b(x)=b_0x+g(x^p)$
over $k$, by differentiation. For every polynomial $f$ in
$x,y$, $H_x(f^{p^r}e)=0$ by naturality under substitution
$x\mapsto f^{p^r}$, since the substituted first factor has
no terms of positive degree below $p^r$ in $T$. Since
$f^i\diamond e=b(f^i)e=(b_0 f^i+g(f)^{p^r})e$, we obtain
\[
 b_0 H_x(f^i e)=H_x(f^i\diamond e)=(\partial_x f)^i\diamond e ,
\]
using $e$ from the constant ring. Taking $f=x$ gives $b_0\ne0$.
Under $x\mapsto x+y$ the one-variable operator intertwines
with both $H_x$ and $H_y$ by the tensor formula. Applying
them to the addition relation and using the display for $f=P$
gives
\[
 b_0 H_x\Delta_r(x)+x^{i(p-1)}\diamond e
             = b_0 H_y\Delta_r(y)+y^{i(p-1)}\diamond e .
\]
Evaluating at $y=0$ shows
the common value is constant times $e$. As
$H_x(x^{ij}\diamond e)=j x^{i(j-1)}\diamond e$ for $j\ge1$, this
yields $b_0 H_x^p\Delta_r(x)=-(p-1)!\,e\ne0$, a contradiction.
\end{proof}

\partlead{V}{The Archimedean comparison}{The class of $T-1$ measures an integral index at finite
places and a period at infinity. We recover the power torus
from the Witt action, use the determinant norm to compare
its divisor lines, and determine which arrows preserve their
Hermitian metrics.}

\secmark{The complex period and the Tate lattice}{The complex period}\label{c:sec:arch}

The class $\tau=[T-1]$ has fractional coordinate $1$.
At infinity its norm can be specified by a complex one-parameter
group. At a finite prime it spans a submodule of the conormal
with a computable index. We first describe the arithmetic lines
on the normalized quotient $\cS$ that measure this index.

\subsection{Arithmetic lines on the normalized quotient}

Since $\cS_\Q=\Sp\Q$, denote by $\widehat{\Pic}(\cS)$ the group
of isometry classes of lines on $\cS$ with a conjugation-invariant
Hermitian norm on the complexification of their generic fibre.
We normalize degrees on a number ring by dividing by the field
degree, counting all complex embeddings separately.

\begin{theorem}\label{c:th:arpic}
There are canonical isomorphisms
\[
  \Pic(\cS)\simeq
      \bigoplus_p\frac{(p-1)^{-1}\Z[1/p]}{\Z},
  \qquad
  \widehat{\Pic}(\cS)\xrightarrow{\ \sim\ }\Pic(\cS)\oplus\R ,
\]
where the second map records the class and normalized degree.
\end{theorem}
\begin{proof}
A rational trivialization identifies the pullback of a line to
$B$ with a finitely generated $G$-stable fractional ideal
in $K$, with the ordinary action on coefficients.
The ideal is extended from a finite level $B_m$, by taking
a common level of its generators. Membership is equivalent
to the valuation inequalities of the ideal, as can be checked
in any common finite cyclotomic overfield by the ideal criterion
for a Dedekind domain. Normalize valuations by $v_p(p)=1$.
Transitivity on places over $p$ gives one lower bound $a_p$
there, equal to zero for almost all $p$.

The ramification indices at $p$ are $\phi(p^r)$ at levels
$p^r l$ with $p\nmid l$ and $r\ge1$. This follows from the
Eisenstein polynomial of $\zeta_{p^r}-1$ and the unramified
extension by $\zeta_l$. Hence $a_p\in(p-1)^{-1}\Z[1/p]$.
Conversely all finite tuples of such bounds occur by taking
products of integral powers of $\zeta_{p^r}-1$, since each is
a unit away from $p$. Their fractional ideals are stable under
the ordinary action and have discrete continuous orbit maps.

Write $h=-\log\norm{1}$ in the rational trivialization.
Multiplying the fractional ideal by $c\in\Q^\times$ changes
$a_p$ by $v_p(c)$ and $h$ by $\log|c|$ for the transported
metric. Thus
\begin{equation}\label{c:eq:archdeg}
                \degh=h-\sum_p a_p\log p
\end{equation}
is independent of the trivialization. This is the normalized
degree at any defining level, by summing the local ideal
exponents with their residue degrees. The tuples of changes of
the $a_p$ are precisely the integral tuples of finite support.
The remaining free choice of $h$ prescribes the degree uniquely.
\end{proof}

For later use put $\pi_p=\zeta_p-1$ and
$\cJ_p=(\pi_p)\subset B$ with the ordinary action and the
metric inherited from the unit line. Its $(p-1)$st power is
$(p)$, its Picard order is $p-1$, and its degree is
$-\log p/(p-1)$. The exponent is also seen directly on a
geometric fibre over $p$. Its inertia $U_p$ acts on the basis
$\pi_p$ by the reduction of $\sigma_u(\pi_p)/\pi_p$, namely
$u_p\bmod p$. This detects the full order even after restricting
to $\cS_{p^s}$.

\subsection{The choice of a complex parameter}

Use the additive group $\C$ with its usual coordinate $z$ and
the distinguished point $1$. Require holomorphic homomorphisms
$F_a:\C\to\C^\times$, $a\in\Q$, with
\[
             F_{a+b}=F_a F_b,\qquad F_a(1)=e(a).
\]
These data determine $F_a(z)=\exp(2\pi i a z)$ uniquely.
Indeed differentiation of the group law gives $F_a'=c_a F_a$
for $c_a=F_a'(0)$. Thus $F_a(z)=\exp(c_a z)$
with $c_a=a c_1$. Then $c_1=2\pi i k$ for an integer $k$,
and evaluation for $a=1/m$ forces $k\equiv1\bmod m$ for all $m$.
If $e(a)$ is replaced by $e(ua)$ for $u\in G$, the same argument
requires the integer $k$ to represent $u$ in $\widehat\Z$.
This occurs only for $u=\pm1$.

At the embedding $\sigma_u$ use the translated germ
$T^a\mapsto e(ua)\exp(2\pi i a h)$ at $h=0$. At the original
embedding $h=z-1$. Pullback of $x\tau$ gives the conormal
$2\pi i\sigma_u(x)\,dh$. Giving $dh$ norm one specifies
\begin{equation}\label{c:eq:periodnorm}
                    \norm{x\tau}_u=2\pi|\sigma_u(x)|.
\end{equation}
Conjugation exchanges $u$ and $-u$ and sends $h$ to $-\bar h$.
The norm of $\tau$ is the absolute period of $d\log T$ on
the positively oriented unit circle.

We specify the action for this metric. At level $m$ put
$X=T^{1/m}$ and let $\mathfrak D_m=\alpha_m B_m\tau$ be the
conormal of $\Phi_m(X)=0$ in the coordinate $d\log T$ of
\eqref{c:eq:coeff}. For positive $k$ prime to $m$, pullback by
$X\mapsto X^k$ takes $x\tau$ to $k\sigma_k(x)\tau$ by
differentiation. Dividing by $k$ gives the ordinary action
on the fractional ideal, which preserves the norm. It is
integral by the ideal formula below and depends only on
$k\bmod m$. These maps agree under change of level.
The completed action \eqref{c:eq:action} retains the factor $u_p$.

\begin{proposition}\label{c:prop:archdisc}
With the ordinary coefficient action and metric
\eqref{c:eq:periodnorm}, put $d_m=[\Q(\zeta_m):\Q]$ and
$\Delta_m=|\operatorname{disc}(\Q(\zeta_m))|$. Then
\begin{equation}\label{c:eq:archdisc}
 \degh(\mathfrak D_m)
 =-\log(2\pi)+\sum_{p\mid m}\frac{\log p}{p-1}
 =\log\frac{m}{2\pi}-\frac{\log\Delta_m}{d_m}.
\end{equation}
Multiplication identifies
$\mathfrak D_m\otimes\bigotimes_{p\mid m}\cJ_p$ with $B_m\tau$
isometrically, taking each ideal at level $m$.
\end{proposition}
\begin{proof}
For $p\mid m$ the factorization \eqref{c:eq:fm} identifies
$\alpha_m B_m$ locally at $p$ with $\pi_p^{-1}B_m$.
For $p\nmid m$ the polynomial $\Phi_m$ is separable modulo
$p$, so $\alpha_m$ is a unit there. This proves the
isometry and the first equality by \eqref{c:eq:archdeg}.
The finite conormal sequence is
\[
 0\longrightarrow\mathfrak D_m\longrightarrow
       m^{-1} B_m\tau\longrightarrow \Omega^1_{B_m/\Z}
       \longrightarrow0 .
\]
Indeed $d\log X=d\log T/m$, and the derivative of $\Phi_m$
gives the first arrow. Its cokernel has order $\Delta_m$
by the determinant of multiplication by $\Phi_m'(\zeta_m)$
in the integral power basis. The middle term has degree
$\log(m/(2\pi))$, proving the second equality.
\end{proof}

Thus at every $k>1$ the intersection of
Proposition~\ref{c:prop:biginter} satisfies
\[
   \log b_k=\sum_{m\mid k}\mu(k/m)
                  \left(\degh(\mathfrak D_m)+\frac{\log\Delta_m}{d_m}\right).
\]
Indeed the constant period cancels in M\"obius inversion.
The conormal term alone contributes $\log p/(p-1)$ at $k=p$
prime and zero otherwise. The degrees in \eqref{c:eq:archdisc}
are unbounded on cofinal levels, by divergence of $\sum_p 1/p$.
The corrected lines $B_m\tau$ have common degree $-\log(2\pi)$
at every level. This uses only finite products.

The freedom in the choice of norms can be described exactly.
For a system of norms invariant under the ordinary coefficient
action and compatible with the transition isomorphisms on
generic fibres, $\norm{\tau}$ is independent of the embedding
by Galois transitivity. It is also independent of the level
since $\tau$ comes from $m=1$. Conversely any common positive
value gives such a system and all give the same intersection
numbers. The unit norm for $dh$ in the complex parameter above
selects the value $2\pi$.

\subsection{The Betti lattice and descent at a finite place}

Put $\Z_{\rm B}(1)=\ker(\exp:\C\to\C^\times)=2\pi i\Z$.
The division maps $v\mapsto\exp(v/N)$ identify its profinite
completion with $\lim_N\mu_N(\C)$, with the usual power maps.
The transported $G$-action multiplies by $u_p$ on the $p$-part.
Only $\{\pm1\}$ preserves the original diagonal lattice, since
these are its only automorphisms.

Fix $p$, put $R=\widehat B_p$ and set
$N_p=R\otimes_{\Z_p}(\Z_{\rm B}(1)\otimes_\Z\Z_p)$
with this completed action on the second factor and the
usual action on $R$.
Thus the basis $2\pi i$ transforms by $u_p$. Statements on the
$p$-formal quotient mean compatible statements on all
$\cS_{p^s}$. The arrows of Theorem~\ref{c:th:atlas} give maps
$\cS_{p^s}\to\cT$ under which $\LL$ becomes $\Lambda_{p^s}$.
Indeed each Witt coordinate of the arrow reduced modulo $p^s$
is a locally constant function on $G$ with values in $B/p^s$,
as required by the action groupoid.

\begin{theorem}\label{c:th:betti}
Writing $\Omega=\Omega^1_{B/\Z}$, logarithmic differentiation
of the division maps gives a $G$-equivariant inclusion
\begin{equation}\label{c:eq:betticomp}
 N_p\lhook\joinrel\longrightarrow
 T_p\Omega=\lim_s\Omega[p^s]=M_{p,1},\qquad
 2\pi i\longmapsto(d\log\zeta_{p^s})_s=\tau .
\end{equation}
It identifies the source with $M_{p,1}\otimes\cJ_p$ by
multiplication. On $\cS_{p^s}$ the source line has order
$(p-1)p^{\max(s-r_p,0)}$, where $r_p=1$ for odd $p$ and
$r_2=2$. For $j>0$ its $j$th tensor power,
together with the comparison map to $\Lambda_{p^s}^{\otimes j}$,
descends from an arrow of lines into $\LL^j$ on the Witt base
at $p$ if and only if $p-1\mid j$.
\end{theorem}
\begin{proof}
In Theorem~\ref{c:th:normalized} the element $d\log\zeta_{p^s}$
has fractional coordinate $1/p^s$ modulo $\mathfrak D$.
It thus gives $1$ in the completed coordinate of
\eqref{c:eq:action}. Since $\tau=\pi_p[\xi_p]$ the comparison
is injective with image $\pi_p M_{p,1}$. This is the
cyclotomic calculation of the integral $d\log$ comparison
in \cite[\S8]{BMS}. Its normalized logarithmic index at finite
levels containing $\zeta_p$ is $\log p/(p-1)$. The reduction
modulo $p^s$ is multiplication by $\pi_p$ in the indicated
bases. Its kernel is $(p^s/\pi_p)R/p^sR$ and its cokernel
is $R/\pi_pR$. In particular the reduced map need not be
injective. The order of the source follows from
Proposition~\ref{c:prop:finiteobstruction} and the coprime
orders of the two factors $\Lambda_{p^s}$ and $\cJ_p$.

At a geometric point in characteristic $p$, the inertia $U_p$
maps into $\HH(\overline{\F}_p)=\{1\}$, by the description
as a kernel of Witt Frobenius. The fibre of the source power
has inertia character $u_p^j\bmod p$. Thus $p-1\mid j$ is
necessary even to descend the source as an abstract line.
If $j=(p-1)l$, the inclusion of the power before reduction
has image $p^l M_{p,j}$. Division by $p^l$ after this inclusion
identifies the source with $M_{p,j}$ equivariantly. Under that
isomorphism the arrow is pulled back from multiplication by
$p^l$ on $\LL^j$. The isomorphism reduces at every $s$.
\end{proof}

If one retains only the image after reduction modulo $p^s$,
that submodule descends to $\cT_{\Z/p^s}$ exactly when
$j\ge s(p-1)$ or $p-1\mid j$. Indeed on the neutral object
of $\bH$ a submodule of the weight line is an ideal of
$\Z/p^s$, necessarily stable under the scalar action. Thus every
such submodule is $p^a\LL^j$ for $0\le a\le s$. On the
cyclotomic chart one compares $(\pi_p^j)$ with $(p^a)$ modulo
$p^s$. The valuation of $\pi_p$ is $1/(p-1)$, giving the
criterion, with zero image in the first case.

No positive power of the source descends at all primes.
On the normalized quotient the unbounded orders also
exclude a line on $\cS$ realizing the Tate system at even one
fixed $p$, by Theorem~\ref{c:th:arpic}. This parallels
Corollary~\ref{c:cor:noalgebraicline} for the target.
The relative factor $\cJ_p$ does extend to $\cS$. A single
line on $\cS$ cannot realize these relative factors at all
primes simultaneously, since every class in
Theorem~\ref{c:th:arpic} has finite support and $\cJ_p$ has
nontrivial geometric inertia for every odd $p$.

\smallhead{A root of the prime divisor}
For $d\ge1$ let $\mathcal R_{p,d}$ be the $d$th root stack of
the divisor $(p)$ on $\Sp\Z$. In the ideal convention it carries
a line $\mathcal V\to\OO$ with its $d$th tensor power identified
with $(p)\to\OO$ \cite[Definition 2.2.1]{CadArch}.
Set $g=\gcd(j,p-1)$ and $d=(p-1)/g$. The comparison of
$j$th powers comes from
\[
   \LL^j\otimes\mathcal V^{\otimes j/g}
                 \longrightarrow\LL^j
        \qquad\text{on }\cT\times_{\Sp\Z}\mathcal R_{p,d}.
\]
Indeed $\cS$ maps to the root stack by $\cJ_p^g\to\OO$,
with its ideal-power identification. Pull back this datum to
$\cS_{p^s}$ and combine it with the map to $\cT$ above.
The formula follows from \eqref{c:eq:betticomp}. This root index
is minimal among such root stacks, since the extra geometric
inertia for an index $a$ is $\mu_a$, and the required character
has order $d$. For any finite set of places one can take the
product of the corresponding root stacks and tensor their
corrections, each of which is trivial away from its own prime.

\smallhead{The limitation at infinity}
At every complex point of $\cT$ the stabilizer $\C^\times$
acts on $\LL^j$ by $z^j$. For $j\ne0$, even $z=2$ precludes a
positive Hermitian norm invariant under all arrows. The root
stacks just used do not change this stabilizer at infinity.
The metric \eqref{c:eq:periodnorm} belongs to the cyclotomic
lines with the specified complex parameter and the ordinary
coefficient action. Its relative factors have degree
\eqref{c:eq:archdeg} independently of this choice.

\secmark{Hermitian ghost lines and the cyclotomic factorization}{Hermitian ghost lines}\label{w:sec:metric}

We give a complex realization of all the power maps at once.
It keeps the Hermitian lines and their isometries, including
the automorphisms over a vanishing ghost. Two families on
$\Gm$ enter the construction. The pair defined by $T^j-1$
comes from a single integral Witt vector as $j$ varies.
Extracting the factors $\Phi_j(T)$ gives a second integral
family of line maps. Its lift to the Witt stack requires a
separate test.

\subsection{Integral factorization of the ghost pairs}

Write $\mathcal Q=\prod_{j\ge1}[\mathbb A^1/\Gm]$ over $\Z$.
Use the convention that a pair is a line $L$ with a map
$s:L\to\OO$. The tensor product of pairs uses multiplication
in $\OO$. There is a ghost morphism
\[
       \operatorname{gh}:\cX\longrightarrow\mathcal Q,\qquad
       d\longmapsto(\cE_j\longrightarrow\OO)_{j\ge1}.
\]
In an orientation the map on the $j$th basis is $w_j(d)$.
For $d'=d*g$ the pullback of the new basis is $w_j(g)$ times
the old one. Write $F_k$ also for the shift
$(F_k y)_j=y_{jk}$ of a sequence of pairs. Then
$\operatorname{gh}$ commutes with $F_k$ and is an equivalence
over $\Q$. Indeed there the triangular ghost formulas
identify the Witt ring with the product ring. On an affine
base any sequence of lines admits simultaneous frames fpqc
locally, by taking the product of the frame torsors. This is
faithfully flat since its algebra is the filtered union of
the finite tensor products with faithfully flat transitions.

Put $(D y)_j=\bigotimes_{d\mid j}y_d$. On $\Gm$ with coordinate
$T$ take
\begin{equation}\label{w:eq:metricfamilies}
 a(T)=[T]-1_{\W}\ \in\W(\Z[T^{\pm1}]),\qquad
 \beta_j(T)=\bigl(\OO\xrightarrow{\ \Phi_j(T)\ }\OO\bigr) .
\end{equation}
The subtraction is Witt subtraction. View $a$ as a map to $\cX$
and $\beta$ as a map to $\mathcal Q$. Write $P_k(T)=T^k$.

\begin{proposition}\label{w:prop:metricfactor}
One has $P_k^*a=F_k a$ and $D\beta\simeq\operatorname{gh}(a)$.
This factorization into pairs is unique up to unique
isomorphism on $\Gm$. For a prime $p$ it satisfies
\begin{equation}\label{w:eq:metricpower}
 P_p^*\beta_j\simeq\beta_{jp}\otimes
              \beta_j^{\otimes\ind_{p\nmid j}} .
\end{equation}
The point $\beta(1)$ is the ghost of the neutral object of
$\cT$ in $\cX$ with the frames of Section~\ref{c:sec:big}. For every
$p$ the family $\beta$ over $\mathbb G_{m,\F_p}$ has no lift to
$\cX_{\F_p}$.
\end{proposition}
\begin{proof}
The ghosts of $a$ are $T^j-1$. Ghost injectivity on the
torsion-free universal ring gives the power identity.
The polynomial factorizations
\[
     T^j-1=\prod_{d\mid j}\Phi_d(T),\qquad
     \Phi_j(T^p)=\Phi_{jp}(T)\Phi_j(T)^{\ind_{p\nmid j}}
\]
give the stated isomorphisms in the polynomial frames.
For the second identity, a root whose $p$th power has order
$j$ has order $jp$, or order $j$ if $p\nmid j$. All roots
are simple over $\C$ and the polynomials are monic.
In any factorization the component maps are injective, since
each occurs in a tensor product whose map is injective.
They thus identify the lines with invertible ideals. Cancelling
the factors for the proper divisors determines each remaining
ideal and its identification uniquely. This argument precedes
specialization to a zero of a ghost.

For $j>1$ put $b_j=\Phi_j(1)$. On $\cT$ the equation
$w_j(d)=b_j c_j(d)$ and the unit $c_j(d)$ give the frame in
which the pair has value $b_j$. The first pair has value zero
and its line has the chosen frame on the neutral object. These
are precisely the pairs $\beta_j(1)$. In characteristic $p$
every Witt orientation satisfies $w_p=w_1^p$. Thus the image
ideals of its pairs satisfy $(w_p)=(w_1)^p$ even after descent,
since equality of ideals is fpqc local. For $\beta$ the two
ideals are $(T-1)^{p-1}$ and $(T-1)^p$ in $\F_p[T^{\pm1}]$.
They are distinct.
\end{proof}

The ambient stack is important here. For instance, at a
primitive sixth root of unity the sixth pair of $\beta$ has
zero map. Its complex Witt lift lies outside the neighbourhood
of Section~\ref{c:sec:ystack}, where every ghost of index divisible by
two distinct primes is a unit.

\subsection{The groupoid of Hermitian pairs}

On a smooth manifold $Y$ let $\mathcal P^{\rm h}(Y)$ be the
groupoid of smooth Hermitian complex lines $L$ with a smooth
complex-linear map $s:L\to Y\times\C$. The target has its
usual unit norm. Arrows are isometries commuting with the
maps. Pullback and descent give a stack on smooth manifolds.
Define
\begin{equation}\label{w:eq:metricstack}
    \cX^{\rm h}=\prod_{j\ge1}\mathcal P^{\rm h}
        \simeq\prod_{j\ge1}[\C/S^1],\qquad
    F_k((L_j,s_j)_j)=(L_{kj},s_{kj})_j .
\end{equation}
The equivalence uses unitary frames. Forgetting the norms gives
a morphism to $\prod_j[\C/\C^\times]$, the smooth complex
ghost presentation of $\cX$. All smoothness conditions on
sequences are coordinatewise. We impose no bounds on the
coordinates. In a frame $e_j$ put
\[
             r_j=\norm{s_j}=\frac{|s_j(e_j)|}{\norm{e_j}} .
\]
Over a point the radii classify objects up to isometry. The
stabilizer is a product of circles over just the indices
where $r_j=0$. In particular the radii alone would lose the
automorphism group at the first ghost of $\beta(1)$.

\begin{proposition}\label{w:prop:metriccofree}
Let $Y$ have a smooth action $A_k$ of the multiplicative monoid
of positive integers. Evaluation at the first index induces an
equivalence from the groupoid of equivariant maps
$Y\to\cX^{\rm h}$ to $\mathcal P^{\rm h}(Y)$.
\end{proposition}
\begin{proof}
For a pair $y$ take $(A_j^*y)_{j\ge1}$ with the canonical
isometries furnished by $A_j A_k=A_{jk}$. Conversely the
equivariance isometries $A_k^*x\simeq F_k x$ evaluated at
index one identify $A_k^*x_1$ with $x_k$. Their cocycle
condition makes the resulting isomorphism equivariant.
An arrow is forced at every $k$ by pulling back its first
component, and every such pullback family is an arrow.
\end{proof}

This is the cofree property for the power maps. It concerns a
choice of norms on a family. A norm on the original weight-one
line invariant under all complex Witt arrows would still
contradict the scalar stabilizer at the zero pair (Section~\ref{c:sec:arch}).

\subsection{The metric and its normalization}

On $\C^\times$ use the holomorphic lines in
\eqref{w:eq:metricfamilies} and their polynomial frames.
For a holomorphic frame $e$, flatness of the metric means
that $\log\norm{e}$ is harmonic. We say it has logarithmic
growth at the two ends if
$\big|\log\norm{e(T)}\big|=O(1+\lvert\log|T|\rvert)$ as $T$ tends
to zero or infinity. These conditions will be imposed on just
the first pair of $a$. Denote the frames of the ghost pairs
of $a$ and of $\beta$ by $e_j^a$ and $e_j^\beta$, respectively.

\begin{theorem}\label{w:th:metric}
There is a unique system of metrics on these pairs with the
following properties.
\begin{enumerate}
\item The first metric of $a$ is flat with logarithmic growth
at the two ends. Inversion $T\mapsto T^{-1}$ acts isometrically
by the identification of the first pair given by
$T^{-1}-1=-T^{-1}(T-1)$.
\item The power identities $P_k^*a=F_k a$ and the factorization
$D\beta=\operatorname{gh}(a)$ in the indicated frames are
isometries.
\item With $T=\exp(2\pi i h)$, the first radius satisfies
\begin{equation}\label{w:eq:metricnorm}
                 \lim_{h\to0}\frac{r_1(a(T))}{|h|}=1 .
\end{equation}
\end{enumerate}
For $\phi$ Euler's function, the metrics are
\begin{equation}\label{w:eq:metricform}
 \norm{e_j^a(T)}=2\pi |T|^{j/2},\qquad
 \norm{e_j^\beta(T)}
       =(2\pi)^{\ind_{j=1}} |T|^{\phi(j)/2}.
\end{equation}
They are compatible with complex conjugation. Inversion on
every pair and the comparisons \eqref{w:eq:metricpower} are
isometric. With just the first two conditions the same
classification holds with an arbitrary common constant
$C>0$ in place of $2\pi$.
\end{theorem}
\begin{proof}
Pull back the logarithm of the first frame norm along
$z\mapsto e^z$. This is an entire harmonic function of growth
$O(1+|z|)$. Its second derivatives vanish, by the interior
derivative estimates on disks of radius tending to infinity.
By $2\pi i$-periodicity it is of the form
$\log C+\lambda\operatorname{Re}z$. Inversion gives
\[
           \norm{e_1^a(T^{-1})}=|T|^{-1}\norm{e_1^a(T)},
\]
so $\lambda=1/2$. By Proposition~\ref{w:prop:metriccofree} the
$j$th norm of $a$ is $C|T|^{j/2}$. The factorization requires
\[
          \prod_{d\mid j}\norm{e_d^\beta(T)}=C|T|^{j/2}.
\]
It determines the norms successively, giving the second
formula of \eqref{w:eq:metricform} with constant $C$ by
$\sum_{d\mid j}\phi(d)=j$. Since $T-1=2\pi i h+O(h^2)$
the limit in \eqref{w:eq:metricnorm} is $2\pi/C$.

Conversely the formulas have all the required properties.
Reciprocity gives
$|\Phi_j(T^{-1})|=|T|^{-\phi(j)}|\Phi_j(T)|$
and the corresponding frame change is a unit even at the
zeros. Equation~\eqref{w:eq:metricpower} respects the exponents
by $p\phi(j)=\phi(jp)+\ind_{p\nmid j}\phi(j)$ and respects
the constant since $jp>1$. The isometries compose coherently
because they are the polynomial frame identifications.
\end{proof}

There is an alternative characterization by a single power
map. In Theorem~\ref{w:th:metric} one may replace flatness and
the growth condition by
\[
          H(T^k)=H(T)^k,\qquad
          H(T)=\frac{\norm{e_1^a(T)}}{\norm{e_1^a(1)}}
\]
for any one fixed $k>1$. This condition on the normalized
first frame is additional to the shift of indices in part~2.
Indeed $f(z)=\log H(e^z)$ satisfies $f(kz)=k f(z)$, so
$f(z)=\lim_{n\to\infty} k^n f(z/k^n)=df_0(z)$ by real
differentiability. Periodicity and inversion now give the
same exponent $1/2$. Conversely \eqref{w:eq:metricform}
satisfies this rule for every $k$.

Some such hypothesis is necessary for uniqueness. For example,
without either of these conditions on the first frame
one can multiply the first norm by
$\exp(f(\log|T|))$ for any even smooth function $f$ of compact
support with $f(0)=0$, then impose the power and factorization
rules again. Both inversion and \eqref{w:eq:metricnorm} persist.

\subsection{The potentials on the complex cylinder}

Let $h=x+iy\in\C/\Z$. Define
$A_j(h)=\log r_j(a(e^{2\pi i h}))$ and
$G_j(h)=\log r_j(\beta(e^{2\pi i h}))$ as locally integrable
functions. The factorization and \eqref{w:eq:metricform} give
\begin{equation}\label{w:eq:metricgreen}
 A_j(h)=\log\frac{|\sin(\pi jh)|}{\pi},\qquad
 G_j(h)=\sum_{d\mid j}\mu(j/d) A_d(h).
\end{equation}
Here $\mu$ is the M\"obius function. The formula is an equality
off the zeros and hence also of distributions. For the Euclidean
Laplacian $\Delta=\partial_x^2+\partial_y^2$ we obtain
\begin{equation}\label{w:eq:metriclap}
 \frac{\Delta G_j}{2\pi}
       =\sum_{a\in(\Z/j)^\times}\delta_{a/j},\qquad
 \int_0^1 G_j(x+iy)\,dx
       =\pi\phi(j)|y|-\ind_{j=1}\log(2\pi).
\end{equation}
For $j=1$ the point on the right of the first identity is $0$.
Indeed each zero of $\Phi_j(e^{2\pi i h})$ is simple, the frame
logarithm is harmonic, and $\Delta\log|h|=2\pi\delta_0$.
For the mean of $A_d$ factor out the exponential of larger
absolute value in the sine. The remaining term has mean zero
by the power series for $\log(1-z)$ inside the unit disc.
The boundary value follows by dominated convergence, using
$|1-r e^{it}|^2=(1-r)^2+4r\sin^2(t/2)$ for $1/2\le r\le1$.
Thus the mean is $\pi d|y|-\log(2\pi)$, giving
\eqref{w:eq:metriclap} by inversion.

At $h=0$ the singularities in the second formula of
\eqref{w:eq:metricgreen} cancel for $j>1$. Indeed
$A_d(h)=\log|h|+\log d+o(1)$ there. Consequently
\begin{equation}\label{w:eq:metriclambda}
 \log r_1(F_j\beta(1))=G_j(0)
           =\sum_{d\mid j}\mu(j/d)\log d
           =\log b_j=\Lambda(j)\qquad(j>1).
\end{equation}
This recovers the finite intersection degree of
Section~\ref{c:sec:big}. A change of $C$ in Theorem~\ref{w:th:metric}
cancels from every one of these values. The first radius at
the zero itself vanishes, and its normalization is encoded in
the first-order limit \eqref{w:eq:metricnorm}.

In fact the whole radius sequence of $F_k\beta(1)$ is
$(b_{kj})_{j\ge1}$ for $k>1$. For $k=p^a$ this is $p$
at $j=1,p,p^2,\ldots$ and $1$ elsewhere. For $k$ divisible
by distinct primes every radius is $1$. Thus the isometry
classes distinguish the primes. Forgetting the metrics makes
all these translates isomorphic, since all their complex
ghost maps are invertible.

\secmark{Integral comparison with the complex period}{Integral comparison}\label{w:sec:bridge}

The failure of a Witt lift of $\beta$ in
Proposition~\ref{w:prop:metricfactor} poses a compatibility
question. Can the metric pairs be compared with the
integral graph before evaluation at a point? We give such
a comparison on cyclotomic charts. It has a single integral
correction in index one, even when the number of ghost
coordinates retained is arbitrarily large.

\subsection{The divided ghost comparison}

Let $C'_j$ on $\cQ$ be the two-term complex of its universal
$j$th pair in degrees $-1,0$. By the one-coordinate quotient
calculation, $L_{\cQ/\Z}[1]=\bigoplus_j C'_j$.
The differential of $\Gh:\cX\to\cQ$ on the $j$th summand
is $j$ times the identification $\Gh^*C'_j=C_j$.
Indeed its two forms are $\mathrm d w_j$ and
$\mathrm d\log w_j$ at the unit, in the coordinates of
Theorem~\ref{w:th:ghost}. Thus there is a specified integral
isomorphism
\begin{equation}\label{w:eq:divghost}
    \Gh^*L_{\cQ/\Z}[1]\ \simeq\ L_{\cX/\Z}[1]
\end{equation}
given by the divided forms. The ordinary shift of indices
on the left corresponds to $\partial_m$ on the right.
The factors $j$ in the actual differential account for
the factor $m$ in the actual Frobenius differential, since
$mj=m\cdot j$.

\subsection{The integral charts}

Let $J$ be a finite nonempty divisor-closed subset of the
positive integers and let $m\ge1$ contain all primes occurring
in $J$ as factors. On the torus of coordinate $X$ put $T=X^m$.
Use the integral Witt vector
\begin{equation}\label{w:eq:integralwitt}
     d_m(X)=\Phi_m([X])\in\W(\Z[X^{\pm1}])
\end{equation}
with polynomial evaluation in the Witt ring. It satisfies
$F_a d_m(X)=d_m(X^a)$ for every $a$. We use the finite
projection to the coordinates in $J$ near $\Phi_m(X)=0$.
This means that we impose no invertibility conditions on the
other coordinates. A germ here can be taken in the localization
at the elements that become units in $B_m=\Z[\zeta_m]$,
where $\zeta_m=\exp(2\pi i/m)$.

\begin{theorem}\label{w:th:bridge}
For $j\in J$ there are maps of pairs
\begin{equation}\label{w:eq:Gcompare}
  \beta_j(X^m)\longrightarrow \Gh(d_m(X))_j,\qquad
  e_j^\beta\longmapsto G_{m,j}(X)e_j,\qquad
  G_{m,j}(X)=\frac{\Phi_j(X^m)}{\Phi_{mj}(X)} .
\end{equation}
Here $e_j$ is the basis of the oriented $j$th line.
On the germ all maps with $j>1$ are isomorphisms.
At $X=\zeta_m$ the first map is multiplication by
\[
  G_{m,1}(\zeta_m)=\frac{m}{\zeta_m\Phi_m'(\zeta_m)}
                         =\alpha_m^{-1}.
\]
It is injective, with image ideal
$\prod_{p\mid m}(\zeta_p-1)B_m$. Under the divided
identification \eqref{w:eq:divghost} the induced map of
sums of complexes for $j\in J$, evaluated on the centre,
has cofiber
\begin{equation}\label{w:eq:onlydefect}
           \left(B_m/G_{m,1}(\zeta_m)B_m\right)[1].
\end{equation}
The maps are transitive for $m\mid M$ after $X=Y^{M/m}$
and compatible with restriction of $J$.
\end{theorem}
\begin{proof}
The $j$th ghost of \eqref{w:eq:integralwitt} is
$\Phi_m(X^j)=\Phi_{mj}(X)$ because every prime of $j$ divides
$m$. This last identity follows by successive substitutions
$X\mapsto X^p$ with $p$ dividing the index. Over $\Z[X]$
one has
\[
        \Phi_j(X^m)=
        \prod_{d/\gcd(d,m)=j}\Phi_d(X)
\]
by partitioning the roots by their exact order. The factor
$d=mj$ occurs. This proves polynomiality and the map of pairs.

Suppose a factor with $d\ne mj$ vanishes at $\zeta_m$ modulo
a prime over $\ell$. Write $v_{\ell'}$ for the prime-to-$\ell$
part of a positive integer $v$. Reduction of $\Phi_d$ has
as roots exactly those of order $d_{\ell'}$, since
$\Phi_{\ell^a b}\equiv\Phi_b^{\phi(\ell^a)}\bmod\ell$
for $\ell\nmid b$. Thus $d_{\ell'}=m_{\ell'}$.
For $j>1$ the equation $d/\gcd(d,m)=j$ forces
$j=\ell^r$, $r>0$, and $v_\ell(d)=v_\ell(m)+r$.
Hence $d=mj$, a contradiction. This proves the unit assertion.

At $j=1$ differentiate $X^m-1=\Phi_m(X)G_{m,1}(X)$.
For $p\mid m$ write $m=p^a b$, $p\nmid b$.
In the factorization of $\Phi_p(X^{m/p})$ the only factor
vanishing at $\zeta_m$ modulo $p$ is $\Phi_m(X)$.
Indeed its indices are $p^a d$ with $d\mid b$, and reduction
requires $d=b$. Thus
\[
 \Phi_p(X^{m/p})=\Phi_m(X)u_{m,p}(X),\qquad
 G_{m,1}(X)=(X^{m/p}-1)u_{m,p}(X)
\]
with $u_{m,p}(\zeta_m)$ a unit at every place over $p$.
Away from $m$ separability of $X^m-1$ gives invertibility
of $G_{m,1}(\zeta_m)$. These local computations prove the
ideal formula. At the centre the first differential of
each complex is zero in index one, and the degree-zero
map is the identity. All other terms are isomorphisms, giving
\eqref{w:eq:onlydefect}.

For $m\mid M$, the polynomial
$H(Y)=\Phi_m(Y^{M/m})/\Phi_M(Y)$ is integral by the same
root factorization. The identity
\[
          d_m(Y^{M/m})=d_M(Y)*H([Y])
\]
is an identity of Witt vectors. In coordinate $j\in J$
the multiplier is $H(Y^j)$, and
$G_{m,j}(Y^{M/m})H(Y^j)=G_{M,j}(Y)$.
These identities compose by cancellation in polynomial rings.
The multiplier at $j=1$ need not be a unit, so this is a
comparison of pairs and complexes. It does not assert an
isomorphism in the Witt stack at every prime.
\end{proof}

\subsection{Comparison with the local Witt point}

Fix $p\mid m$. On the completed chart of Section~\ref{w:sec:cmp}
use the compatible Teichm\"uller root
$X=T^{1/m}=[(\zeta_{mp^r}\bmod p)_{r\ge0}]$.
The $p$-typical component of $d_m$ is
$\lambda_p(\Phi_m(T^{1/m}))$. Consequently the equation
from the proof of Theorem~\ref{w:th:bridge} gives
\[
       \lambda_p(\xi)=
           (d_m)_{\rm typ}*\lambda_p(u_{m,p}(T^{1/m})).
\]
The rightmost factor is a unit. Its first coordinate is a
unit on the centre at $p$ and thus in the completed ring.
All its ghosts are units by reduction modulo $p$ and
completeness. The other components at indices in $J$ are
units on this chart, by \eqref{w:eq:Gcompare} and
$\Phi_j(1)=b_j$ for $j$ prime to $p$, $j>1$, or divisible
by more than one prime. Thus after restriction to $J$ and
choice of that change of orientation we obtain precisely the
chart of the graph comparison. Transport of the Galois arrows
uses the same change of frame. In the first component the
ratio $\sigma_u(\xi)/\xi$ changes by the coboundary of
$u_{m,p}(T^{1/m})$, as required. All statements apply on every
finite jet. One can enlarge $m$ with $J$, since at a fixed
$p\mid m$ all the succeeding changes at index one are units
at $p$ by the ideal formula.

In particular, at $m=p$ the first component has ghosts
\[
       \Phi_p(T^{1/p}),\quad
       \Phi_p(T),\quad\Phi_{p^2}(T),\quad\Phi_{p^3}(T),\ldots .
\]
Thus every positive shift in this component is literally
a sequence of the primitive complex polynomials. The correction
is at the initial position.

\subsection{The action on the first comparison}

There is a distinction between the preceding change of
Witt orientation and the action on the source of the first
comparison. Put $R=\widehat B_p$ and $\pi_p=\zeta_p-1$.
Let $\Z_p(1)=\lim_s\mu_{p^s}$ with the $p$th power
transitions, and let $\varepsilon=(\zeta_{p^s})_s$.
On the completed centre the first comparison, in conormal
coordinates after the change of orientation, is
\begin{equation}\label{w:eq:tgcomp}
 R\otimes_{\Z_p}\Z_p(1)\longrightarrow (\xi)/(\xi^2),
 \qquad 1\otimes\varepsilon\longmapsto
           \tau=[T-1]=\pi_p[\xi].
\end{equation}
Indeed $G_{m,1}(X)$ takes the source frame to the class
of $X^m-1$ in the conormal, since the target equation is
$\Phi_m(X)$. Substituting $X=T^{1/m}$ and using
$T-1=(T^{1/p}-1)\xi$ gives the formula, independently of
the conductor. For a positive integer $k$, the quotient
$(T^k-1)/(T-1)$ specializes to $k$. Passing to the limit
along integers tending to $u\in G$ gives
$\sigma_u\tau=u_p\tau$. This proves equivariance with
the indicated Tate action on the source. A constant
source frame would not give an equivariant comparison.

Multiplication by $\pi_p$ is injective since $R$ is
$p$-torsion free and $\pi_p^{p-1}$ generates $(p)$.
After reduction modulo $p^s$ the kernel and cokernel in
these frames are, respectively,
\[
          (p^s/\pi_p)R/p^sR,\qquad R/\pi_pR .
\]
The exponential identifies the $p$-completion of the
period lattice $2\pi i\Z$ with the underlying lattice of
$\Z_p(1)$ by $2\pi i\mapsto\varepsilon$. The action just
calculated is on this completion. Under the cyclotomic
differential comparison of Theorem~\ref{c:th:betti},
$\tau$ corresponds to $(\mathrm d\log\zeta_{p^s})_s$ in
$\lim_s\Omega^1_{B/\Z}[p^s]$. Thus the same first comparison
has a description by logarithmic differentiation.

\subsection{The metric and its index}

Keep $j\in J$ throughout. This restriction matters even
at the centre. If a prime $q$ does not divide $m$, then
$\Phi_m(\zeta_m^q)=0$ whereas $\Phi_q(1)=q$.
Use $X=\zeta_m\exp(2\pi i h/m)$ at the chosen embedding, so
$T=\exp(2\pi i h)$. Equip the lines of \eqref{w:eq:integralwitt}
on the complex germ with the metrics transported by
\eqref{w:eq:Gcompare}. This is possible since every $G_{m,j}$
is nonzero there at $h=0$. The metric on the first frame is
\begin{equation}\label{w:eq:normalperiod}
   \norm{e_1}_{h=0}=2\pi|\alpha_m|,\qquad
    \left.\frac{\mathrm d}{\mathrm dh}\Phi_m(X)\right|_{h=0}
                              =2\pi i\alpha_m .
\end{equation}
Thus the first conormal comparison is isometric for the
complex differential with $\norm{\mathrm dh}=1$. The
calculation holds at every embedding, with its conjugate
value of $\alpha_m$. For $j>1$ the normalized integral
frame $e_j/c_j$ has length one on the centre, since
$G_{m,j}(\zeta_m)c_j=1$. The divisor transition maps in
Theorem~\ref{w:th:bridge} are isometries on these complex germs
by their transitivity.

Write $d_m^{\,0}=[\Q(\zeta_m):\Q]$ and let $\Delta_m$ be the
absolute field discriminant. With all embeddings counted,
\begin{equation}\label{w:eq:indexheight}
 \begin{split}
 \frac{\log |B_m/G_{m,1}(\zeta_m)B_m|}{d_m^{\,0}}
   &=\sum_{p\mid m}\frac{\log p}{p-1}
     =\log m-\frac{\log\Delta_m}{d_m^{\,0}},\\
 -\frac{1}{d_m^{\,0}}\sum_{\sigma}\log\norm{e_1}_\sigma
   &=-\log(2\pi)+\sum_{p\mid m}\frac{\log p}{p-1}.
 \end{split}
\end{equation}
Indeed $(\zeta_p-1)^{p-1}$ generates $(p)$, up to a unit.
The norm of $\Phi'_m(\zeta_m)$ has absolute value $\Delta_m$
by the power basis discriminant formula. Now use
\eqref{w:eq:normalperiod}. The correction in the first
degree is precisely the normalized size of the cofiber in
\eqref{w:eq:onlydefect}. Thus the two metrics and the finite
index measure the same comparison, without an infinite
sum over primes.

\subsection{The analytic product at a prime}

The same primitive factors have a second normalization on the
open $p$-adic unit disc about $1$. Write $q=T^{1/p}$, put
$\xi(q)=\Phi_p(q)$ and use $\ph(q)=q^p$. In this subsection
we evaluate analytic functions of $q$ over $\C_p$.

\begin{proposition}\label{w:prop:analyticperiod}
Uniformly on each closed subdisc $|q-1|_p\le r<1$ one has
\begin{equation}\label{w:eq:analyticperiod}
 \prod_{a=0}^{k-1}\frac{\ph^a(\xi)}p
   =\frac{q^{p^k}-1}{p^k(q-1)}
     \ \longrightarrow\ \ell(q)=\frac{\log q}{q-1}.
\end{equation}
For $u\in\Z_p^\times$ the ratio $\ell(q^u)/\ell(q)$
extends across the zeros and at $q=\zeta_p$ is exactly
the first conormal multiplier of \eqref{w:eq:tgcomp}.
\end{proposition}
\begin{proof}
The product telescopes. With $z=q-1$, the coefficient
of $z^{n-1}$ in the middle expression is
$\binom{p^k-1}{n-1}/n$ for $n\ge1$. It tends $p$-adically
to $(-1)^{n-1}/n$ and its absolute value is at most $n$.
This proves the convergence, including the removable value
at $1$. The ratio is $u(q-1)/(q^u-1)$ by the logarithm
law. The binomial power map has inverse the power $1/u$
on the disc, so the ratio is an analytic unit. Its value
at $\zeta_p$ is $u\pi_p/(\zeta_p^u-1)$, as required.
\end{proof}

The analytic function $\ell$ also occurs in the cyclotomic
calculation of rational analytic prismatization
\cite[Proposition 4.8.1]{ALRS}. Here one obtains it from
the finite products of the very equations used for the
integral comparison. This identifies a function and its
change of frame. An identification of the ambient stacks
would require a separate comparison theorem.

\secmark{An arithmetic diagram and its coefficients}{Arithmetic coefficients}\label{w:sec:simul}

We specify the category in which the realizations are
simultaneous. We use a diagram of stacks with a comparison
over $\C$. We make no identification of the smooth stack at
infinity with an algebraic stack over $\Z$.

\subsection{The diagram}

For any algebraic stack occurring here use the complex
points of its presentation and smooth descent to denote
its smooth realization by a subscript $\mathrm{sm}$. In the
case of $\cX$ one can equivalently use the product of the
smooth ghost pairs, since the change of coordinates and
its inverse involve finitely many variables per coordinate.
The comparison diagram is
\begin{equation}\label{w:eq:diagram}
\begin{array}{ccc}
  \cT^{\rm h}&\xrightarrow{\ i^{\rm h}\ }&\cX^{\rm h}\\
   \downarrow &&\downarrow\\
  \cT_{\rm sm}&\xrightarrow{\ i_{\rm sm}\ }&\cX_{\rm sm}.
\end{array}
\end{equation}
Define the top left by vanishing of the first map and
$r_j=b_j$ for $j>1$. Every higher pair has its unique frame
mapping to $b_j$, of norm one. The first is a Hermitian
line with zero map. Thus $\cT^{\rm h}=B S^1$, and the left
vertical arrow is extension of structure group to $\C^\times$.
The inclusions of the centre and the right vertical comparison
commute with complex conjugation. We include all the maps
$F_m i^{\rm h}$ in the diagram, lying over the corresponding
maps $F_m i$ after forgetting metrics. The shifts act on
the ambient stack. For $m>1$ they move the centre.

Here are explicit conventions for coefficients. A metrized
bundle on either column consists of an algebraic vector bundle
on the integral stack and a smooth Hermitian bundle upstairs
carrying a conjugate-linear isometric involution over complex conjugation,
with a conjugation-compatible identification of the latter's
underlying bundle with the pullback of the smooth realization
of the former. Maps must agree after forgetting the metrics.
We specify when a map is isometric. We use complexes of such
bundles with their actual differentials and allow filtered
unions of finite direct sums, recording the finite summands
and their inclusions. No Hilbert completion is used. A
quasi-isomorphism of the underlying complexes need not preserve
the norms of the differentials. In particular we keep the
two-term presentation of $C_j$ at infinity even when it
is acyclic. The same definition applies on the graphs by
identifying their domains with the source. Algebraic
base change to the finite charts always uses the integral
complex, including both terms of each resolution.

For each $n$ we take the complex realization of an algebraic
bundle on $\cT_n$ on its reduced complex centre. The
nilpotent directions in its presentation remain visible
through the bundles of conormals and their powers. The
complex on the top row of \eqref{w:eq:diagram} is the pullback
of the algebraic complex with the chosen term metrics. A
smooth real cotangent complex of the top row would be a
different object.

\begin{theorem}\label{w:th:simultaneous}
In this diagram the complexes $\cK_n(m)$ have simultaneous
realizations with the following properties.
\begin{enumerate}
\item At the finite charts, for $m=1$ the realization is
$L_{\mathfrak U_{n,s}/\Sigma_{n,s}}$ by the comparison
of graphs. The divided maps for all $m$ are split inclusions
of complexes in the given presentation, isometric onto
their summands at infinity.
\item The first conormal projection at $n=1$ gives the
cyclotomic extension class on every finite chart.
At the pointed complex chart $\beta(1)$ it gives the
value of $\mathrm d\log T$ at $1$ in the period coordinate.
The comparison on the underlying integral charts is
\eqref{w:eq:Gcompare} for the permitted indices. On the
completed centre the equivariant comparison in index one
has the Tate source of \eqref{w:eq:tgcomp}.
\item For $h=p^r$, the first summand of the translated graph
at $n=1$ gives the frame of the coefficient of $E_r(Y)$ by
the Bockstein of \eqref{w:eq:divframe}. The determinant norm
of that same two-term differential at infinity is $p$.
More generally, for $h>1$,
\begin{equation}\label{w:eq:oneequality}
 \log\norm{\epsilon_h}_{\beta(1)}
 =\log|\operatorname{coker}(\epsilon_h|_{\rm neutral})|
 =\log b_h=G_h(0).
\end{equation}
Here the middle term is calculated on the neutral object over
$\Z$, and the left side uses the norm of the line map.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the universal Hermitian line of index $j$ on the source
of its map to the unit line and the standard metric on the
target. Via \eqref{w:eq:divghost} these are metrics on the
individual terms in \eqref{w:eq:kghost}. Use orthogonal sums
at each finite stage. The shift of pairs then identifies
each of the translated terms isometrically with the
corresponding summand. All composition laws follow by the
index calculation in Theorem~\ref{w:th:ghost}. The unscaled
ordinary differential has the additional multiplier $m$.

For an arbitrary finite collection of these maps, put all
indices involved and their divisors into $J$, and choose $m'$
divisible by every prime in $J$. Apply
Theorem~\ref{w:th:bridge} at $m'$.
For a shift by $l$, its comparison at index $j$ is
$G_{m',lj}$, exactly the restriction of the comparison at
index $lj$ before shifting. This follows by applying $F_l$
to the Witt point and shifting the sequence of pairs.
One must distinguish the shifted family $F_l\beta$ from
$\beta(T^l)$, whose extra factors are described in
\eqref{w:eq:metricpower}. Transitivity in the conductor makes
the comparisons compatible under enlargement in the sense
of the transition maps of Theorem~\ref{w:th:bridge}. In
particular, after a shift $l>1$ every comparison on the
germ is an integral isomorphism.

The finite relative cotangent assertion and the identification
of the projection follow from Theorem~\ref{w:th:cmp} and
Corollary~\ref{w:cor:cmpks}. At infinity the derivative along
the pointed section is $2\pi i\,\mathrm dh$ in the first
frame, with $T=\exp(2\pi i h)$. Here $\mathrm d(T-1)$
and $\mathrm d\log T$ agree at $T=1$. The period $2\pi i$
is the integral of the latter around the positive unit
circle. Its comparison with the
cyclotomic frame is \eqref{w:eq:normalperiod}. Finally for
$h>1$ the normalized differential is $b_h$ on the neutral
object and the two frame norms there at infinity are one.
Now apply Proposition~\ref{w:prop:intersection},
\eqref{w:eq:assembly} and \eqref{w:eq:metriclambda}.
\end{proof}

A finite product illustrates the normalization. For $M>1$
take the tensor product of the line maps of indices $j\mid M$,
$j>1$. On the neutral object it is multiplication by
$\prod_{j\mid M,\ j>1} b_j=M$ in the normalized frames.
Its norm at the pointed complex chart is $M$. The missing first
factor in the identity $T^M-1=\prod_{j\mid M}\Phi_j(T)$ is
the vanishing factor $T-1$. Dividing by it and evaluating
at one computes the same number. There is no infinite
determinant in this statement.

\subsection{The normalized twist on the Frobenius orbit}

We check a compatibility with the actual line of
Theorem~\ref{c:th:ystack}. This requires a restriction at infinity.
On the integral side let $\cY\subset\cX$ be the substack of
that theorem. We recall the data of the construction that
will be used. On a piece indexed by a set $S$ of primes,
a line $\cD_p$ has a frame mapping to $p$ if $p\in S$, and
to $1$ otherwise. On an overlap one uses transition $p$
or its inverse when membership changes, where $p$ is a unit.
Put
\[
  \cP_{p,a}=\cE_{p^a}\otimes\cD_p^\vee,\quad
  \cP_p=\bigotimes_{a\ge1}\cP_{p,a},\qquad
  \cB=\cE_1\otimes\bigotimes_p\cP_p .
\]
On each bounded piece all but finitely many factors have
specified trivializations, given on the complex fibre by
$\epsilon_{p^a}$ divided by the map of $\cD_p$ to the unit
line. The products use those trivializations. The algebraic
construction, including division in the presence of torsion,
is in \eqref{c:eq:highghost}--\eqref{c:eq:yglobal}. The centre lies in $\cY$
and the ambient Frobenius maps preserve $\cY$.

In the metric groupoid restrict to objects over $\cY_{\rm sm}$
such that locally there are a set $A$ of primes and a bound
$N$ with
\begin{align*}
 r_j&=1 &&\text{if $j$ has at least two distinct prime factors},\\
 r_{p^a}&=p^{\ind_{p\in A}} &&\text{for $p^a\ge N$, $a\ge1$}.
\end{align*}
The set $A$ is uniquely determined by the tails and is locally
constant. It refers to the metrics, independently of any
algebraic presentation. The resulting substack contains
$\cT^{\rm h}$ and its translates. Under $F_{p^r}$ the new
set is $A\cap\{p\}$, and under a mixed index it is empty.
There is no assertion that the whole complex cylinder of
Section~\ref{w:sec:metric} lies in this substack.

\begin{proposition}\label{w:prop:twistmetric}
The metrics on $\cE_j$ extend to metrics on the indicated
products for which the algebraic comparisons
\[
  F_{p^r}^*\cB\simeq \cD_p\otimes\bigotimes_{a\ge r}\cP_{p,a},
 \qquad
  \cB\simeq\cE_1\otimes
              \bigotimes_p(F_p^*\cB\otimes\cD_p^\vee)
\]
are isometries. The mixed translates are isometrically
trivial. The metric on $\cD_p$ is forced by asking that
the specified trivializations be isometries for all sufficiently
large powers of $p$.
\end{proposition}
\begin{proof}
The complex map $\cD_p\to\OO$ is invertible. Give the
frame mapping to $1$ norm $p^{-\ind_{p\in A}}$. In this
frame the trivializations on the high factors are isometric
precisely when $r_{p^a}=p^{\ind_{p\in A}}$. On each piece
take a cutoff above both the algebraic and the metric
bounds. Enlarging it adds only isometrically trivial
factors, so the metrics glue and are independent of this
choice. Contractions at smaller algebraic cutoffs need
not preserve the metric. The prescribed norm on $\cD_p$
is unique by the same calculation.
The shift by $p^r$ preserves the metric of $\cD_p$, sends
$\cP_{p,a}$ to $\cP_{p,a+r}$ and trivializes the other
prime factors isometrically by the mixed-index condition.
The first remaining term is
$\cE_{p^r}=\cD_p\otimes\cP_{p,r}$. These identities give
both formulas, with coherence by composition of shifts.
On the centre $A$ contains every prime and the frame of
$\cD_p$ mapping to $p$ has length one. Thus $\cB$ restricts
there to the first metrized line after contraction of the
other factors. Its pointed frame has norm $2\pi$.
\end{proof}

\secmark{Power maps over the primitive divisors}{Primitive divisors}\label{w:sec:orbits}

In Section~\ref{w:sec:bridge} we increase the conductor when new
primes occur among the Witt indices. There is also a comparison
at one fixed conductor for every shift. Its natural domain
is the category of line maps on the integral torus, where
one can remove a common divisor before restricting to a
closed fibre. This construction allows us to test what
happens to the metrics under the power correspondences.

\subsection{Two maps from the same power correspondence}

Let $\cZ_m\subset\Gm$ be the Cartier divisor of $\Phi_m(X)$,
so $\cZ_m=\Sp B_m$. Its complex points are the primitive $m$th roots of
unity. For the graph of $P_m:X\mapsto X^m$ the inverse image
of $\cZ_j$ has a distinguished component $\cZ_{mj}$, with the
largest order of its roots. The map of ideals of these
divisors gives the first of two comparisons
\begin{equation}\label{w:eq:span}
 P_m^*\beta \xrightarrow{\ G_m\ } F_m\beta
       \xleftarrow{\ H_m\ } \Gh(d_m).
\end{equation}
The maps are in the category of sequences of pairs with
arbitrary maps of the source lines commuting with the
equations and the identity on the target. Thus these are
also maps of the corresponding two-term complexes.
Neither map is required to be invertible. Equip $F_m\beta$
with its own shifted metric from Theorem~\ref{w:th:metric}.

\begin{proposition}\label{w:prop:span}
The coefficients at $j$ in polynomial frames are
\[
 G_{m,j}(X)=\frac{\Phi_j(X^m)}{\Phi_{mj}(X)},\qquad
 H_{m,j}(X)=\frac{\Phi_m(X^j)}{\Phi_{mj}(X)}=G_{j,m}(X).
\]
They are integral for all $m,j$. For $a,b\ge1$ one has
\begin{equation}\label{w:eq:Gchain}
      G_{ab,j}(X)=G_{a,j}(X^b)G_{b,aj}(X).
\end{equation}
In particular the first maps commute with the compositions
of power correspondences and shifts. The second map removes
from the Witt ghost exactly the factors with indices
$md$ where $d\mid j$, $d<j$ and $\gcd(m,j/d)=1$.
\end{proposition}
\begin{proof}
A root of order $u$ has $m$th power of order $j$ just
when $u/\gcd(u,m)=j$. Equivalently $u=jd$ for $d\mid m$
and $\gcd(j,m/d)=1$. All multiplicities are one, by
separability in characteristic zero and monicity. This
proves the formula for $G$ and, on exchanging $j,m$, the
assertion about $H$. Insert $\Phi_{aj}(X^b)$ in the quotient
for $G_{ab,j}$ to get \eqref{w:eq:Gchain}. Since $G_{1,j}=1$,
these are the unit and composition identities, independent
of a factorization into primes.
\end{proof}

If every prime of $j$ divides $m$, then $H_{m,j}=1$.
Thus \eqref{w:eq:span} contains the comparison with the
actual Witt point of Theorem~\ref{w:th:bridge}. If $j=q$
for a prime $q\nmid m$, then $H_{m,q}=\Phi_m(X)$,
which vanishes on $\cZ_m$. Removing that factor on the torus
and then restricting makes sense. Cancelling it on $\cZ_m$
itself would be invalid. In particular this extension to
all $j$ does not give a Witt lift of $\beta$.

\subsection{The norm to the arithmetic base}

For a line $L$ on $\cZ_m$ its norm to $\Sp\Z$ is
$\det_\Z L\otimes(\det_\Z B_m)^\vee$. Over $\C$ this is
the tensor product of its fibres at all embeddings, with
the product metric. The same operation applies to maps
of lines. Write $d=\phi(m)$ and
$\beta_j(1)=(\OO\xrightarrow{b_j}\OO)$ for $j>1$,
with its two unit frames at infinity.

\begin{theorem}\label{w:th:orbits}
For all $m\ge1$ and $j>1$ the first comparison of
\eqref{w:eq:span} on $\cZ_m$ is an isomorphism of integral
pairs
\begin{equation}\label{w:eq:orbpair}
    \beta_j(1)|_{\cZ_m}\xrightarrow{\ \sim\ }
       (\OO_{\cZ_m}\xrightarrow{\Phi_{mj}(X)}\OO_{\cZ_m}).
\end{equation}
Its norm to $\Sp\Z$ is an isometry of pairs with the
shifted metric on the right. Consequently
\begin{align}
  \cZ_m\times_{\Gm}^{\mathbf R}\cZ_{mj}
    &=
     \begin{cases}
        \cZ_m\times\Sp\F_p & j=p^r,\ r\ge1,\\
        \varnothing & \text{otherwise},
     \end{cases}\label{w:eq:orbintersection}\\
  \frac1d\sum_{u\in(\Z/m)^\times}G_{mj}(u/m)
      &= \frac1d\log |B_m/\Phi_{mj}(\zeta_m)B_m|
       =\Lambda(j).\label{w:eq:orbnorm}
\end{align}
Here $G_{mj}$ denotes the logarithmic potential
of \eqref{w:eq:metricgreen}. When $j=p^r$, the Bockstein of
the intersection resolution in the frame transported by
\eqref{w:eq:orbpair} is the base change of the Bockstein of
$i^*C_j$ on the neutral object.
\end{theorem}

\begin{proof}
The argument with prime-to-$\ell$ orders in the proof of
Theorem~\ref{w:th:bridge} used no restriction on the primes
in $j$ for the unit assertion about $G_{m,j}$. Explicitly,
a factor $\Phi_v$ of $\Phi_j(X^m)$ meeting $\cZ_m$ in
characteristic $\ell$ must have $v_{\ell'}=m_{\ell'}$.
Then $v/\gcd(v,m)=j>1$ forces $v=mj$. Thus the remaining
product $G_{m,j}(\zeta_m)$ is a unit. The identity
\[
      G_{m,j}(\zeta_m)\Phi_{mj}(\zeta_m)=b_j
\]
proves \eqref{w:eq:orbpair}. The right equation is regular
since $B_m$ is free over $\Z$. Pulling back the Cartier
resolution gives \eqref{w:eq:orbintersection} with no higher
Tor. In the transported basis the differential for $p^r$
is exactly $p$, so dividing by $p$ and reducing gives the
claimed identity of connecting maps.

At each embedding both polynomial frames of
\eqref{w:eq:orbpair} have length one since $\lvert X\rvert=1$
and $mj,j>1$. The product of the absolute values of the
comparison coefficients is one by the norm of an algebraic
unit. This gives the isometry after taking the norm.
Taking logarithms of the equation above over all embeddings
gives \eqref{w:eq:orbnorm}. The finite cardinality is $b_j^d$
by the same integral comparison.
\end{proof}

Numerically \eqref{w:eq:orbnorm} is the divisible-index case
of the classical cyclotomic resultant formula \cite{Lou}.
The comparison of the two resolutions also fixes the
generator on their common special fibre. One can therefore
pull back the conormal extension \eqref{w:eq:graphEr} to
$Y_p\times(\cZ_m)_{\F_p}$ and use this intersection
for its coefficient. This works over the possibly nonreduced
special fibre, before taking its length.

\begin{example}
Take $m=10$ and $j=2$. Then $H_{10,2}=1$, $G_{10,2}=X^2+1$ and
$\Phi_{20}(\zeta_{10})=2/(1+\zeta_5)$. The two absolute values
$|1+\zeta_5|$ and $|1+\zeta_5^2|$ are different. Their
product is one, since conjugation pairs the four embeddings
and $\Phi_5(-1)=1$. Thus the finite intersection is exactly
the fibre at $2$, and the mean of the four logarithmic norms
is $\log 2$. The comparison with the shifted metric fails
to be an isometry at individual embeddings. This explains
the difference between the metric transported in
Section~\ref{w:sec:bridge} and the shifted metric used here.
\end{example}

\secmark{A norm characterization of the complex metric}{Norms along power maps}\label{w:sec:arch}

There are two norm operations on the torus. Taking the norm of
a comparison on $\cZ_m$ down to $\Sp\Z$ tests a product over
embeddings. Taking the norm along the finite power map $P_p$
tests a product in each fibre of that map. With a first derivative
in the mean at the unit circle and absolute continuity along it,
one isometry of the second kind forces flatness of the first
frame metric. The probability measure on the maximal compact subgroup
then supplies the normalization at the identity.

\subsection{The norm along an isogeny}

Use the pairs and frames of \eqref{w:eq:metricfamilies}.
Allow arbitrary continuous positive frame norms, keeping the
shift and factorization isometries of Theorem~\ref{w:th:metric}
and the inversion isometry on the first pair. Write
$H_j(X)=\norm{e_j^\beta(X)}$ and $H=H_1$. These assumptions
amount to
\begin{equation}\label{w:eq:archrelations}
  \norm{e_j^a(X)}=H(X^j)=\prod_{d\mid j}H_d(X),\qquad
  H(X^{-1})=|X|^{-1}H(X).
\end{equation}
In particular the metrics on all pairs are determined by $H$.

Let $\cN_k$ denote the determinant norm along $P_k$, with
product metrics over the complex fibres. For
$j'=j/\gcd(j,k)$ and $v=\phi(j)/\phi(j')$ there is a canonical
isomorphism of integral pairs
\begin{equation}\label{w:eq:archpush}
                  \cN_k\beta_j\simeq\beta_{j'}^{\otimes v}.
\end{equation}
Indeed, for $Y^k=X$ the norm of the equation is
\[
  \prod_{Y^k=X}\Phi_j(Y)=
                   (-1)^{(k-1)\phi(j)}\Phi_{j'}(X)^v .
\]
Each primitive $j'$th root occurs $v$ times among the $k$th
powers of primitive $j$th roots, by surjectivity of reduction
on units. The sign follows by taking the norm of each linear
factor. This identity over the generic point holds integrally
because the determinant is defined over $\Z[X^{\pm1}]$.
The equation determines the isomorphism uniquely, including
its sign. In particular for distinct primes $p,q$ the power
map $P_p$ permutes the primitive $q$th roots and gives the
comparison $\cN_p\beta_q\simeq\beta_q$.

Use logarithmic coordinates
$u(t,\theta)=\log H(\exp(t+i\theta))$ and normalized Lebesgue
measure on the angular variable. The two regularity assumptions
below hold in particular for $H$ of class $C^1$ near the unit
circle. Away from the circle we require only continuity.

\begin{theorem}\label{w:th:archrigidity}
Suppose $u(0,\cdot)$ is absolutely continuous and that for some
$v\in L^1(\R/2\pi\Z)$ one has
\[
  \norm{u(t,\cdot)-u(0,\cdot)-t v}_{L^1}=o(|t|)
                     \qquad(t\to0).
\]
Under \eqref{w:eq:archrelations} the following are equivalent.
\begin{enumerate}
\item For one pair of distinct primes $p,q$, the canonical
map $\cN_p\beta_q\simeq\beta_q$ is an isometry on $\C^\times$.
\item For some $C>0$ the norms are
\begin{equation}\label{w:eq:archclassified}
       H(X)=C|X|^{1/2},\qquad
       H_j(X)=C^{\ind_{j=1}}|X|^{\phi(j)/2}.
\end{equation}
\end{enumerate}
Under either condition the logarithms of all frame norms are
harmonic. No growth condition at zero or infinity is needed.
\end{theorem}
\begin{proof}
Put $f=\log H$ and, for $k\ge1$,
\[
         D_k(X)=\sum_{Y^k=X} f(Y)-f(X).
\]
Since $\log H_q(X)=f(X^q)-f(X)$ and $Y\mapsto Y^q$ identifies
the $p$th roots of $X$ with those of $X^q$, the isometry says
$D_p(X^q)=D_p(X)$. Every $X$ admits $q^n$th roots tending to
$1$, so $D_p$ is constant by continuity. Conversely this
constancy gives the isometry.

Summing over successive fibres gives constancy of $D_N$ for
$N=p^k$. Write $a_n(t)$ for the $n$th Fourier coefficient of
$u(t,\cdot)$ with character $e^{in\theta}$. In the sum over
the $N$th roots of $X$, substitution of
$(\theta+2\pi l)/N$ for the angle on the $l$th sheet gives the
coefficient $N a_{Nn}(t/N)$. For $n\ne0$ it follows that
\[
  a_n(t)=N a_{Nn}(t/N)
        =N a_{Nn}(0)+t\widehat v(Nn)+o(1)
                    \qquad(k\to\infty)
\]
at each fixed $t$. The error is bounded by $N$ times the
$L^1$ remainder at $t/N$, uniformly in the frequency. Integration
by parts gives $N a_{Nn}(0)=\widehat{\partial_\theta u(0,\cdot)}(Nn)/(in)$.
Both Fourier transforms tend to zero by the Riemann--Lebesgue
lemma. Thus $u$ is independent of the angle, by uniqueness of
Fourier coefficients and continuity.

For $n=0$ subtract the equality at $t=0$ to cancel the constant
$D_N$. This gives
\[
 a_0(t)-a_0(0)=N\big(a_0(t/N)-a_0(0)\big)
           \longrightarrow t\widehat v(0).
\]
Inversion now gives $\widehat v(0)=1/2$. The remaining formulas follow from
\eqref{w:eq:archrelations}. Conversely \eqref{w:eq:archclassified}
gives $D_p=(p-1)\log C$ for every $p$.
\end{proof}

For example, the single comparison at $p=2$, $q=3$ suffices.
This tests the norm of the equation $X^2+X+1$ along squaring
on the entire complex torus. The correction for arbitrary
powers now has a simple form.
Let $\Pi_C$ be the identity pair $\OO\to\OO$ with source
frame of norm $C$ and target frame of norm one. Then
\begin{equation}\label{w:eq:archperiod}
  \cN_k\beta_j\simeq
  \beta_{j'}^{\otimes v}\otimes
              \Pi_C^{\otimes(k\ind_{j=1}-v\ind_{j'=1})}
\end{equation}
is isometric. Indeed the product of the source frame norms
on the left is $C^{k\ind_{j=1}}|X|^{\phi(j)/2}$ and
$v\phi(j')=\phi(j)$. The isometries compose because the product
over a fibre can be taken in successive stages and the integral
pair isomorphism is unique. In particular
requiring \eqref{w:eq:archpush} to be isometric also at $j=1$
for some $k>1$ would force $C=1$.

\smallhead{Stability under a change of metric}
For twice differentiable logarithmic norms the same comparison
measures the departure from the classified metric. Write
\[
 h(t,\theta)=u(t,\theta)-u(0,0)-t/2,\qquad
 (P h)(t,\theta)=\sum_{l=0}^{p-1}
   h\left(\frac t p,\frac{\theta+2\pi l}p\right).
\]
Put $B=P h-h$ and $\Delta(t,\theta)=B(qt,q\theta)-B(t,\theta)$.
The term $t/2$ is fixed by $P$ and a constant contributes only
a constant to $B$. Thus $\Delta$ is the logarithm of the ratio
of the product of the $H_q$ over the $p$th roots to $H_q(X)$.
For a matrix-valued function use $\norm{\cdot}_R$ for the
supremum of its Euclidean operator norm on $|t|\le R$.

\begin{addedprop}[Stability of the determinant norm]\label{w:prop:archstability}
Assume \eqref{w:eq:archrelations} and let $u$ be $C^2$ on a
neighbourhood of $|t|\le R$, with $R>0$. For distinct primes
$p,q$ one has the sharp estimate
\[
 \norm{\nabla^2 h}_R
 \le \frac{p}{(p-1)(q^2-1)}\norm{\nabla^2\Delta}_{R/q}.
\]
For $|t|\le R$ and $|\theta|\le\pi$ this bounds $|h(t,\theta)|$
by the right hand side times $(t^2+\theta^2)/2$.
\end{addedprop}
\begin{proof}
Each of the $p$ sheets contributes a factor $p^{-2}$ to the
Hessian of $P h$. Consequently
$(1-1/p)\norm{\nabla^2 h}_R\le\norm{\nabla^2 B}_R$.
The map $(t,\theta)\mapsto(qt,q\theta)$ takes the strip of
width parameter $R/q$ onto the one of parameter $R$. Hence
\[
 q^2\norm{\nabla^2 B}_R
  \le \norm{\nabla^2\Delta}_{R/q}+\norm{\nabla^2 B}_{R/q}.
\]
Combining these inequalities gives the estimate. The function
$h$ vanishes at the origin and satisfies $h(-t,-\theta)=h(t,\theta)$
by inversion, so its gradient there vanishes as well. Integrate
twice on the segment from the origin. Equality in the Hessian
estimate holds for $u(t,\theta)=\log C+t/2+t^2$, since $P(t^2)=t^2/p$.
\end{proof}

\subsection{The normalization from Haar probability}

Let $K_\infty$ be the maximal compact subgroup of
$\Gm(\C)$. The Haar measure of total mass one gives a norm
on its real tangent line at the identity by evaluation of its
length density. This line spans the complex tangent space and
the norm extends uniquely to a Hermitian norm there. Use
the dual norm on the cotangent. For the source line $L$ of
$\beta_1$ there is a canonical identification
\[
   L|_1
       \xrightarrow{\ \sim\ }\mathfrak m_1/\mathfrak m_1^2
       \simeq T^*_1\Gm(\C),\qquad
       e_1^\beta(1)\longmapsto [X-1]\longmapsto
                       \mathrm d\log X\big|_1 .
\]
The first arrow is induced by the equation of the divisor.
Replacing the primitive character $X$ by $X^{-1}$ changes
the cotangent generator by a sign and preserves this norm.

In the coordinate $X=e^{i\theta}$ the Haar density is
$|\mathrm d\theta|/(2\pi)$. Thus $\partial_\theta$ has length
$1/(2\pi)$ and $\mathrm d\log X$ takes the value $i$ on it.
Making the displayed comparison isometric gives $C=2\pi$,
precisely \eqref{w:eq:metricnorm}. The orientation fixes the
sign of the period $2\pi i$. The metric itself has no such sign.

There is an equivalent test using only finite torsion sets and
the radius of the first map,
\begin{equation}\label{w:eq:archmin}
       \lim_{n\to\infty}
       n\min_{\zeta\in\mu_n,\ \zeta\ne1} r_1(a(\zeta))=1 .
\end{equation}
Indeed for any continuous positive $H$ the limit on the left
is $2\pi/H(1)$. The least value of $|\zeta-1|$ on this set is
$2\sin(\pi/n)$, and any sequence of minimizers of
$|\zeta-1|/H(\zeta)$ must tend to $1$, by compactness.
These two observations give matching lower and upper bounds.
Thus the Haar comparison specifies the absolute scale.
All the comparisons of Theorem~\ref{w:th:archrigidity} alone
are insensitive to that scale.

\subsection{Construction from the integral compactification}

There is a direct construction of the metrics, independent of
the rigidity argument. It uses the two boundary points and
the invariant differential of the torus. In particular it
works without choosing a branch of a square root or inverting
the prime two.

Put $\overline U=\mathbf P^1_\Z$, $U=\Gm$, $D=[0]+[\infty]$
and $\omega=1^*\Omega^1_{U/\Z}$, pulled back to the base
of a comparison when needed. Let $Z$ be an effective Cartier
divisor finite flat of degree $d$ on $\overline U$ disjoint
from the boundary. Write $a$ for its multiplicity at the
identity in the generic fibre and $\cI_Z=\OO(-Z)$.
Give $\omega$ its Haar norm at infinity. On $U$ the
restriction of $\OO(-D)$ has the distinguished section $1$.
Give this section norm one at every place. At finite places
use the integral lattice of $\omega$.

\begin{proposition}\label{w:prop:archcompact}
An integral isomorphism
\begin{equation}\label{w:eq:archcompact}
       \cI_Z^{\otimes2}\simeq
           \OO(-dD)\otimes\omega^{\otimes 2a}
                     \quad\text{on }\overline U
\end{equation}
exists, and any two give the same metric on $\cI_Z|_U$ by
taking the positive square root of the squared norm.
The resulting rule is multiplicative in sums of divisors,
invariant under inversion and compatible with pullback by
all $P_k$. For $Z=\cZ_j$ it gives exactly
\eqref{w:eq:metricform} on $\beta_j$ at infinity. On the finite
unit torus it gives the original model norm.
\end{proposition}
\begin{proof}
The equation of $Z$ on $U$ can be taken to be the monic
characteristic polynomial $P(X)$ of multiplication by $X$
on its finite free coordinate ring. Its constant term is
a unit. Indeed $X$ acts invertibly, and Cayley--Hamilton
gives a surjection from the monic quotient of rank $d$,
which is therefore an isomorphism. The divisor of $P$
on $\overline U$ is $Z-d[\infty]$. Hence multiplication by
$X^d/P(X)^2$ gives the indicated isomorphism after tensoring
with $(\mathrm d\log X|_1)^{\otimes 2a}$. Two such
isomorphisms differ by a global unit on $\overline U$,
necessarily $\pm1$. In particular the metric does not depend
on the polynomial presentation.

In the polynomial frame the norm at a place $v$ is
$|X|_v^{d/2}\norm{\mathrm d\log X|_1}_v^{a}$.
The parameters $(d,a)$ add on sums, are preserved by
inversion and become $(kd,a)$ under $P_k^*$, since the
generic power map is unramified at $1$. The last comparison
uses the same base line $\omega$ on both sides, with the
identity between them. The differential of $P_k$ on
invariant differentials would have the additional factor
$k$. For $\Phi_j$ we have $(d,a)=(\phi(j),\ind_{j=1})$.
The assertion follows from the Haar computation and
$\norm{\mathrm d\log X|_1}_p=1$.
\end{proof}

In geometric terms $D$ is the boundary of the smooth proper
compactification and the two boundary multiplicities in
\eqref{w:eq:archcompact} are forced to be equal by inversion.
The exponent of $\omega$ records the order of vanishing
at the identity. For products of the primitive pairs it is
forced by multiplicativity, unit norm for the nonvanishing
frames at $1$, and the conormal comparison at the simple
zero. Thus these metrized pairs can be constructed from
the integral power torus with its identity and its complex
realization. By Theorem~\ref{w:th:inertiatorus} the torus with all the
divisors used here is itself recovered from the zero
stabilizer with Frobenius.

\begin{corollary}\label{w:cor:intrinsicmetric}
The multiplicative Witt stack with Frobenius determines,
after ordinary complex realization and Haar probability
normalization, the Hermitian primitive pairs and their
products on $U_*$. In the primitive coordinate the lengths are
\[
       \norm{e_j^\beta(X)}
            =(2\pi)^{\ind_{j=1}}|X|^{\phi(j)/2}.
\]
This construction is invariant under isomorphisms of the
multiplicative stack respecting the Frobenius operations,
with the induced identifications of the pairs.
\end{corollary}
\begin{proof}
Such an isomorphism preserves the absorbing substack, hence
its commutative inertia, the flat closure and the order
divisors. An isomorphism of rank-one split tori extends to
the compactifications and carries the identity to the
identity. It carries the Haar probability on the compact
circle to the corresponding Haar probability. Now apply
Proposition~\ref{w:prop:archcompact}, including independence
of the integral isomorphism there.
\end{proof}

This construction assigns no invariant positive metric to
an arbitrary object of the original Witt quotient. In
particular the stabilizer acting on the first line at the
centre is still an obstruction to doing so.

\subsection{The remaining freedom for continuous metrics}

\begin{proposition}\label{w:prop:archcontinuous}
For continuous metrics satisfying \eqref{w:eq:archrelations},
fix one prime $q$. The maps $\cN_p\beta_q\simeq\beta_q$ are
isometric for all primes $p\ne q$ if and only if
\begin{equation}\label{w:eq:archcrease}
 H(X)=C|X|^{1/2}\exp\!\left(c\,\big|\log|X|\big|\right)
                       \qquad(C>0,\ c\in\R).
\end{equation}
Differentiability in the real radial direction at $1$ alone
then forces $c=0$. One may omit any finite set of primes $p$
from this test.
\end{proposition}
\begin{proof}
Let $b$ be the product of $q$ and the omitted primes.
Use $u$ as in Theorem~\ref{w:th:archrigidity}. The first
step of its proof gives constancy of $D_p$ for $p\nmid b$,
and hence of $D_k$ for every $k$ prime to $b$ by composition.
Write $a_n(t)$ for the $n$th Fourier coefficient of
$u(t,\theta)$ with normalized measure and character
$e^{in\theta}$. Taking the coefficient of index $n\ne0$
in the equation for $D_k$ gives
\[
             a_n(t)=k a_{kn}(t/k),\qquad
             a_{kn}(t)=a_n(kt)/k\quad((k,b)=1).
\]
Fix $n>0$. For $0<\delta<1$ and large $N$ put $M=\lfloor\delta N\rfloor$
and take the Fej\'er kernel
\[
          K_M(\theta)=\frac{1}{M}
               \left|\sum_{l=0}^{M-1}e^{il\theta}\right|^2 .
\]
It has normalized mass one and tends uniformly to zero outside
any neighbourhood of zero modulo $2\pi$, by the geometric sum
formula. In particular its convolutions approximate continuous
functions uniformly by trigonometric polynomials.

In $e^{-iN\theta}K_M(\theta)$ retain just the frequencies
$-k$ with $(k,b)=1$, then substitute $n\theta$ for $\theta$.
The resulting polynomials have bounded $L^1$ norm independently
of $N$. Indeed the frequency selection is a fixed linear
combination of translations by $2\pi l/b$, by finite Fourier
inversion, and the substitution preserves normalized measure.
All frequencies have absolute value at least $n(N-M)$.
Their integrals against $u(t/N,\theta)$ thus tend to zero.
One can first replace this function by $u(0,\theta)$ uniformly
and then approximate it by a fixed trigonometric polynomial.

Expanding the same integral and taking the Riemann sum in each
reduced residue class modulo $b$ gives
\[
  \sum_{\substack{|k-N|<M\\(k,b)=1}}
      \left(1-\frac{|k-N|}{M}\right)\frac{a_n(kt/N)}{k}
  \ \longrightarrow\
    \frac{\phi(b)}{b}\int_{1-\delta}^{1+\delta}
        \left(1-\frac{|v-1|}{\delta}\right)
                 \frac{a_n(vt)}{v}\,dv .
\]
Divide this zero integral by $\delta$ and let $\delta$ tend
to zero. This gives $a_n(t)=0$. By reality of $u$ the negative
coefficients vanish too, so $u(t,\theta)=a_0(t)$.

Now $w(t)=a_0(t)-a_0(0)$ satisfies $w(kt)=k w(t)$ whenever
$(k,b)=1$. Ratios of positive integers prime to $b$ are dense
in $\R_{>0}$, even using just integers congruent to $1$ modulo
$b$. By continuity $w$ is linear on each half-line.
Inversion gives $w(-t)=w(t)-t$,
yielding \eqref{w:eq:archcrease}. Conversely for every such
function $D_k$ is constant, proving the isometries. The two
slopes agree exactly for $c=0$.
\end{proof}

The extra term has a visible effect on the potentials. With
$C=2\pi$ it subtracts $2\pi c\phi(j)|y|$ from $G_j(x+iy)$
by \eqref{w:eq:archrelations}. Thus the first equation of
\eqref{w:eq:metriclap} acquires the term
$-2c\phi(j)\,\mathrm dx\,\delta_0(\mathrm dy)$ on the circle.
All values at torsion points of nonvanishing pairs stay fixed.

\begin{example}
For a finite set $S$ of tested primes, additional angular
dependence is possible. Take $q\notin S$ prime and let $A$
consist of the positive integers supported on $S$, including
$1$. In \eqref{w:eq:archclassified} multiply $H$ by
$\exp(v(\arg X))$ and recover the other norms by
\eqref{w:eq:archrelations}, where
\[
          v(\theta)=\sum_{m\in A}
              \frac{\cos(m\theta)-\cos(qm\theta)}{m}.
\]
The sum converges uniformly by the finite Euler product for
$\sum_{m\in A}1/m$. It is even and nonconstant, with $v(0)=0$.
For $p\in S$, summing over the $p$th roots kills the terms
with $p\nmid m$. The others give exactly the original series
by replacing $m$ by $m/p$. Thus $D_p$ stays constant for all
tested primes. This also applies to an infinite $S$ satisfying
$\sum_{p\in S}1/p<\infty$.
\end{example}

\subsection{The scope of isometry on primitive orbits}

\begin{proposition}\label{w:prop:archdistortion}
For any continuous metrics satisfying \eqref{w:eq:archrelations},
the isometries after taking the norm in Theorem~\ref{w:th:orbits}
hold for every $m\ge1$, $j>1$. Yet for each fixed $j>1$,
as $p$ ranges over primes not dividing $j$, the minimum
operator norm of \eqref{w:eq:orbpair} at the complex embeddings
for $m=p$ satisfies
\[
                 \min_{\zeta\in\cZ_p(\C)}
                        \norm{G_{p,j}(\zeta)}\asymp_{j,H} p^{-1}.
\]
In particular the inverse norms are unbounded, even if the
first metric can be chosen freely subject to
\eqref{w:eq:archrelations}.
\end{proposition}
\begin{proof}
The source frame of \eqref{w:eq:orbpair} has norm $H_j(1)=1$,
by induction on the divisors of $j$. For any prime $p\mid j$
write $mj=p^a n$ with $p\nmid n$. Then
\[
                H_{mj}(X)=\frac{H_n(X^{p^a})}{H_n(X^{p^{a-1}})}
\]
by \eqref{w:eq:archrelations}, cancelling the factors for
proper divisors of $n$. As $X$ runs over primitive $m$th
roots, $X^{p^{a-1}}$ runs with equal multiplicity over
the primitive roots of order $m/p^{v_p(m)}$. This follows
since $a-1\ge v_p(m)$. The $p$th power permutes the latter
roots, so the product of the target frame norms is also
one. The comparison coefficient has absolute norm one by
the integral unit calculation in Theorem~\ref{w:th:orbits}.

Now let $p\nmid j$. Equation~\eqref{w:eq:metricpower}, which
respects \eqref{w:eq:archrelations} by the same cancellation,
gives for primitive $p$th roots $\zeta$
\[
       \norm{G_{p,j}(\zeta)}
             =|\Phi_j(\zeta)| H_{pj}(\zeta)
             =\frac{|\Phi_j(\zeta)|}{H_j(\zeta)}.
\]
On the circle this last function is bounded above and below
by positive constants times the distance to the primitive
$j$th roots, since all zeros are simple. In angular coordinates
modulo one the distance between $a/p$ and $b/j$ for these
two sets is at least $1/(pj)$. Conversely rounding $pb/j$
to the nearest integer gives distance at most $1/(2p)$ for
large $p$, with numerator nonzero modulo $p$. This proves
both bounds.
\end{proof}

In particular the isometry of Theorem~\ref{w:th:archrigidity}
is an additional requirement on the power correspondence.
Even the Haar comparison together with all the product
isometries over primitive orbits leaves room to change
$H$ by an arbitrary smooth inversion-invariant factor equal
to one at the identity, extending it by \eqref{w:eq:archrelations}.

\newpage
\subsection{The coefficient at infinity}

Extending the normalized divisor metrics to a cohomological
realization raises a question about the coefficient field.
By \cite[Theorem~18.1]{AG}, real interpolation of the
effective integral systems of SHTUKA~I forces a direct sum
of uniform Tate powers. A simple example explains a second
constraint on possible coefficients.

\begin{proposition}[Serre's real coefficient obstruction]\label{prop:serre}
Let $E$ be a supersingular elliptic curve over $\overline{\F}_p$.
A contravariant realization that acts additively and unitally
on its rational endomorphisms cannot assign to $H^1(E)$ an
ordinary real vector space of dimension two.
\end{proposition}
\begin{proof}
Recall the example in \cite[\S9, p.~25]{SchP}. The rational
endomorphism algebra of $E$ becomes the Hamilton quaternion
algebra $\mathbb H$ over $\R$. The proposed action would give
a unital map $\mathbb H^{\mathrm{op}}\to M_2(\R)$ after
extension of scalars. The source is simple, so the map is
injective. Both dimensions are four, whereas the target has
nonzero zero divisors and the source is a division algebra.
\end{proof}

The alternative in the same example can be seen in a single
fibre. Equip $\C^2$ with the antilinear map
$J(z_1,z_2)=(-\overline z_2,\overline z_1)$. Then $J^2=-1$,
and the complex-linear maps commuting with $J$ are precisely
\[
  \left\{\begin{pmatrix}a&b\\-\overline b&\overline a\end{pmatrix}
                     : a,b\in\C\right\}\simeq\mathbb H .
\]
This removes the algebra obstruction in the example. It
does not construct a variation of such fibres over an
arithmetic family. In particular the twistor modification in
\cite[\S18]{AG} only uses the filtration supplied there.

\partlead{VI}{Duality, integral traces and conductors}{The residue pairing at the centre needs a real correction
in weight zero. The pairing on the power divisors is a finite
lattice calculation. We compare the resulting even and odd
groups with the period lattice and identify the ideals of
truncated graph intersections with conductors of Witt orders.}

\secmark{Duality at the Witt centre}{Duality at the Witt centre}\label{w:sec:dualcentre}

At $\cT$ opposite weights have a perfect linking pairing.
In weight zero the same trace has an adelic defect. We compute
the defect on perfect complexes and give a real correction on
bounded complexes of bundles. The correction only uses the
rational weight-zero summand, without a metric on any weight.

\subsection{The residue and the cup product}

Use the neutral object of Section~\ref{w:sec:ghost} and write
$\cT=\bH$, with
\[
  D=\OO(\HH)=\Z[z^{\pm1},x^{[n]}:n\ge1]\subset\Q[z^{\pm1}],
  \qquad x=z-1,\qquad x^{[n]}=x^n/n! .
\]
The character of $\LL$ is $z$. Set $J=\Q/\Z$ and put
$A(M)=\RG(\cT,M)$. We use the affine cobar complex.
Recall from Theorem~\ref{c:th:fullcoh} that for $j\ne0$
the sole possible cohomology of $A(\LL^j)$ is $\Z/|j|$
in degree one. The cohomology of $A(\OO)$ is $\Z$ in degree
zero and $J$ in degree two.

We fix the sign of the latter identification. For an
$\HH$-module $M$ let $\Theta$ be the derivative of its action
at $z=1$. The identity in degree zero and differentiation
in degree one give a comparison
\begin{equation}\label{w:eq:dualtheta}
             A(M)\longrightarrow [M\xrightarrow{\Theta}M]
                   \qquad\text{in degrees }0,1 .
\end{equation}
Our coboundary on vectors is $m\mapsto g m-m$.
For torsion $M$ this comparison is a quasi-isomorphism.
Indeed for a coinduced module $D\otimes B$ with $B$ torsion,
the right side has differential $z\partial_z$ on the regular
factor. Before inverting $z$ the module is the direct sum of
the $x^{[n]}B$. Multiplication by $x$ is locally nilpotent
by factorial divisibility, so inverting $z$ changes nothing.
The derivative shifts divided powers down one place. Thus
the differential is onto with kernel $B$, exactly the
cohomology on the left. The coinduced resolution, which
stays torsion, proves the assertion.

Define $\operatorname{res}:A(\OO)\to J[-2]$ by top truncation
and the composite
\[
 H^2(\cT,\OO)\xrightarrow{\ \partial^{-1}\ }
 H^1(\cT,\OO\otimes J)\xrightarrow{\ f\mapsto f'(1)\ }J ,
\]
where $\partial$ is the boundary for $\Z\subset\Q$.
It is invertible in degree two by \eqref{w:eq:dualtheta} and
exactness of invariants over $\Q$. In local terms, decompose
a class into its finitely many primary parts. If the part
at $p$ is the boundary of $f_p$ modulo $p^s$ under multiplication
by $p^s$, its contribution is $f_p'(1)/p^s\bmod\Z$.
This follows by the coefficient map $\Z/p^s\to J$ taking
$1$ to $1/p^s$.

For $j\ne0$ take the integral cocycle $u_j=(z^j-1)/j$ of
\eqref{c:eq:generator}. Then
\begin{equation}\label{w:eq:cuplink}
        \operatorname{res}(u_j\smile u_{-j})=1/j\bmod\Z .
\end{equation}
In fact the rational primitive of the product may be taken to
be $u_{-j}/j$ with trivial coefficients. Its coboundary at
$(g,h)$ is $(1-z(g)^{-j})u_{-j}(h)/j$, precisely the cup
product. Differentiate its reduction modulo $\Z$.
This proves perfectness and fixes the sign on reversing
the factors.

For $h=p^r$ the frames in Proposition~\ref{w:prop:iterlength}
give the two residues
\begin{equation}\label{w:eq:dualframes}
 \operatorname{res}\big(\partial_r(\widetilde s_h)\smile u_{-h}\big)
           =1/p^r,\qquad
 \operatorname{res}\big(\partial_1(s_h)\smile u_{-h}\big)
           =1/p\quad\text{in }J .
\end{equation}
Indeed both frames have coefficient $1$ at the neutral object
modulo the indicated power of $p$. Their boundaries there
are $(z^h-1)/p^r$ and $(z^h-1)/p$, respectively.
The pairing thus detects the lift length as well as the
special-fibre coefficient of the translated graph.

\subsection{An exact triangle for the defect}

For perfect complexes $E,F$ put $C(E,F)=R\Hom_\cT(E,F)$.
Write $\widehat\Z=\prod_p\Z_p$ and
$V=\widehat\Z/\Z$, an algebraic quotient with no topology
intended. This is a $\Q$-vector space. Indeed
$\widehat\Z/N=\Z/N$ for every $N>0$, so multiplication by
$N$ on $V$ is bijective. Equivalently
$V=(\widehat\Z\otimes\Q)/\Q$.

\begin{theorem}\label{w:th:dualdefect}
Composition, the trace of perfect complexes and the residue
induce the first arrow of a natural exact triangle
\begin{equation}\label{w:eq:dualdefect}
 C(E,F)\longrightarrow R\Hom_\Z(C(F,E),J)[-2]
       \longrightarrow
        R\Hom_\Q\big(C(F,E)\otimes\Q,V\big)
       \longrightarrow C(E,F)[1].
\end{equation}
The first arrow is an equivalence precisely when the two
rational cohomologies have disjoint sets of weights. This
includes the case in which either object is rationally zero.
\end{theorem}
\begin{proof}
We first justify generation of the perfect category by the
$\LL^j$ under finite cones, shifts and retracts. Pullback to
the flat neutral atlas detects boundedness and makes all
cohomology modules finitely generated over $\Z$. Their
truncations remain perfect since $\Z$ is regular of dimension
one. For a finite free representation intersect a rational
weight line with the lattice. This gives a saturated submodule
of that weight, stable under the coaction by flatness of $D$.
Proceed by induction on the free quotient. For the torsion
submodule it suffices to treat a representation over $\F_p$.
Write its action as a finite matrix sum
$\rho(z)=\sum_i R_i x^{[i]}$. Differentiating the group law
gives
\[
            R_0=1,\qquad R_{i+1}=R_i(\Theta-i).
\]
Since $R_i=0$ for large $i$, the minimal polynomial of
$\Theta$ splits over $\F_p$. An eigenline is stable under every
$R_i$ and has character $z^j$ for an integer lifting its
eigenvalue, by the recurrence. Such a line is the cone of
multiplication by $p$ on $\LL^j$. This proves generation.
It also suffices to check rational base change for $A$ on
the lines, where it follows termwise on the cobar complex.

Let $K(M)$ be the cofiber of the pairing map
\[
        A(M^\vee)\longrightarrow R\Hom_\Z(A(M),J[-2]).
\]
For $M=\OO$ the map on degree zero is the scalar inclusion
$\Z\to\operatorname{End}(J)=\widehat\Z$, and on degree two it
is the identity of $J$. Hence $K(\OO)=V[0]$.
For $M=\LL^j$, $j\ne0$, one has $K(M)=0$ by
\eqref{w:eq:cuplink} and injectivity of $J$.

There is a natural map
\[
         K(M)\longrightarrow R\Hom_\Q(A(M)\otimes\Q,V).
\]
Indeed pair the defining cofiber with $A(M)$. On the first
term use evaluation into $A(\OO)$. On the second term send a
functional $\lambda$ paired with $x$ to the functional
$a\mapsto\lambda(xa)$ on $A(\OO)$. These maps give a
commutative square by associativity of the cup product, hence
a pairing into $K(\OO)$. Here cofibers and tensor products
are derived. The adjoint map is an equivalence for $\OO$,
by evaluation at the unit, and for every other weight both
sides vanish. Exactness and generation prove the assertion.
Take $M=F^\vee\otimes E$ to obtain \eqref{w:eq:dualdefect}.
Rational representations of $\Gm$ split into weights and
$V\ne0$, for instance by uncountability. The criterion follows
by taking the graded Hom of the rational cohomologies.
\end{proof}

There is no perfect dualizing object for the uncorrected
$J$-valued duality on this whole category. Taking the two
inputs equal to $\OO$ would require a perfect object with
degree-zero cohomology of global sections $\widehat\Z$.
All cohomology groups of a perfect object are countable by
the generation argument. On the rationally zero subcategory,
the shift by two gives perfect duality with finite groups.
Indeed the cohomology modules on the atlas are then finite
and \eqref{w:eq:dualtheta} applies to each of them.

\subsection{The real correction}

Let $M$ now be a vector bundle, written as its finite free
module on the neutral atlas. Let $P$ be projection onto
the weight-zero space $M_\Q^0$ of $M_\Q$. For $k=\Q,\R$
form the complex in degrees $0,1,2$
\begin{equation}\label{w:eq:archcomplex}
       K_k(M)=\big[M\xrightarrow{\Theta}M
                         \xrightarrow{P}M_k^0\big].
\end{equation}
Then $K_\Q(M)$ computes $A(M)$. In fact the square of
\eqref{w:eq:dualtheta} for $M\to M_\Q$ is homotopy Cartesian
because the comparison on $M_\Q/M$ is an equivalence.
Over $\Q$ the bottom map includes the degree-zero invariants,
and its cofiber is $M_\Q^0[-1]$ by projection in degree
one. Taking the fibre of the resulting map on the top
right term gives \eqref{w:eq:archcomplex}.
For clarity, the boundary for $M\subset M_\Q$ identifies
$H^2(\cT,M)$ with $H^1(\cT,M_\Q/M)$. Differentiation therefore
identifies it with
\[
        M_\Q/(M+\Theta M_\Q)=M_\Q^0/PM .
\]
Thus in degree two a rational primitive of an integral
cocycle gives the class of its projected derivative modulo
$PM$, with the same boundary sign as for the residue.
The map on degree one is differentiation modulo $\Theta M$.

Both $K_k$ preserve short exact sequences of bundles, since
weight projection after scalar extension is exact. Give the
first two terms of $K_\R$ the discrete topology and the last
its real topology. For locally compact abelian groups use
the continuous dual into $\R/\Z$, with the compact-open
topology. Write $\Theta^+$ for the inverse of $\Theta$ on
the nonzero rational weights, extended by zero on weight zero.

\begin{theorem}\label{w:th:archdual}
There is a functorial pairing of complexes
\[
         K_\R(M)\times K_\R(M^\vee)\longrightarrow(\R/\Z)[-2]
\]
inducing perfect Pontryagin pairings on cohomology. The same
holds for the total complexes of bounded complexes of vector
bundles. On integral cohomology the pairing restricts to evaluation
followed by the residue in $J$.
\end{theorem}
\begin{proof}
We give the product before evaluation. For bundles $M,N$ put
$P_{MN}=P_{M\otimes N}$. Define the bilinear chain map
$K_k(M)\times K_k(N)\to K_k(M\otimes N)$ by ordinary tensor
product in total degrees zero and one and, in degree two, by
\[
\begin{array}{c|c}
 (0,2)& P_M m\otimes n\\
 (1,1)& P_{MN}(\Theta_M^+m\otimes n)\\
 (2,0)& m\otimes P_N n .
\end{array}
\]
All remaining components vanish. The Leibniz rule in degree
zero is the tensor rule for $\Theta$. In bidegree $(0,1)$ it
is the identity
\[
 P_{MN}(m\otimes n)
    =P_{MN}((1-P_M)m\otimes n)+P_Mm\otimes P_Nn .
\]
For bidegree $(1,0)$ use also that $P_{MN}$ kills
$\Theta_M\otimes 1+1\otimes\Theta_N$. The maps are continuous
for $k=\R$. We need only this binary operation.

Now put $N=M^\vee$, evaluate and reduce the top term of
$K_\R(\OO)$ modulo $\Z$. This pairs degrees $(0,2)$ and
$(2,0)$ by evaluation on weight zero and degrees $(1,1)$ by
\[
                       (m,n)\longmapsto
                \langle\Theta^+m,n\rangle\bmod\Z .
\]

Write $B=(M^\vee)^\HH$. The projection $PM$ is the full
dual lattice of $B$ in $M_\Q^0$. Indeed $B$ is saturated
in $M^\vee$, so every integral functional on it extends to
$M^\vee$. Consequently
\[
   H^2 K_\R(M)=M_\R^0/PM=\Hom(B,\R/\Z)
\]
as a compact torus, paired perfectly with $H^0 K_\R(M^\vee)$.
Replacing $\R$ by $\Q$ gives exactly $\Hom(B,J)$ and the
evaluation agrees with the derivative description of the
residue. Equivalently, the corrected group in degree two is
the topological pushout
\[
 \frac{H^2(\cT,M)_{\rm disc}\oplus M_\R^0}
      {\{(v\bmod PM,-v):v\in M_\Q^0\}} .
\]
The sum map to $M_\R^0/PM$ is open with the indicated kernel.
In particular the original torsion subgroup is dense in the
torus. Its discrete topology is not the subspace topology
when the torus has positive dimension.

Degree one is unchanged by the real correction. Its finite
group is $(M\cap\ker P)/\Theta M$. For $m$ in the numerator
the corresponding integral cocycle has rational primitive
$v=\Theta^+m$, since its derivative is $m$ and the
weight-zero component of a primitive can be discarded.
For a dual cocycle of derivative $n$, cupping this primitive
with the dual cocycle gives a primitive of the pairing with
derivative $\langle v,n\rangle$. This proves compatibility
with the residue. Perfectness follows from
\eqref{w:eq:dualdefect}, since $A(M)\otimes\Q$ is concentrated
in degree zero.

For bounded complexes totalize with the usual tensor signs.
The adjoint chain map to the shifted continuous dual is a
quasi-isomorphism by filtering by terms, since these filtrations
are degreewise split and the assertion holds for one bundle.
All images of the total differentials are closed. Their
matrices consist of integral maps on lattices, rational maps
on real spaces and rational maps from lattices to real spaces.
Modulo the image of the real subspace, a finitely generated
subgroup in rational coordinates is discrete. Pontryagin
duality for closed subgroups therefore identifies cohomology
of the dual with duals of cohomology. The induced continuous
bijections are topological isomorphisms by the open mapping
theorem for $\sigma$-compact locally compact groups.

For compatibility of products on complexes we give a natural
chain comparison. On normalized rational group cochains of
positive degree put
\[
 (hf)(g_1,\ldots,g_{n-1})=
    \operatorname{CT}_t\big(t^{-1}\cdot f(t,g_1,\ldots,g_{n-1})\big).
\]
Here $t^{-1}$ acts on the values and $\operatorname{CT}_t$
extracts the constant Laurent coefficient. Changing the
variable $t$ to $tg_1$ in the second term of the group
differential gives $dh+hd=1-\iota P$, where $\iota P$
projects to rational invariants in cochain degree zero.
The other internal terms cancel in pairs. A comparison from
the integral cochains to $K_\Q$ is the identity in degree zero,
$f\mapsto f'(1)$ in degree one, $c\mapsto P(hc)'(1)$ in
degree two, and zero above. Indeed $P(hdf)'(1)=Pf'(1)$.
The description by primitives above proves that it is a
quasi-isomorphism.

Let $\Delta$ be the difference of the two product maps to
$K_\Q(M\otimes N)$, comparing before or after taking cup
product. It vanishes through degree one by normalization.
Its only remaining component lands in the rational term in
degree two and kills boundaries. Extend that component to
the rational tensor of cobar complexes. With tensor signs,
$H=h_M\otimes1+\iota P_M\otimes h_N$ contracts this tensor
onto the tensor of the invariants. Thus $\Delta H$ gives a
homotopy after restriction to integral inputs. Naturality
allows totalization over bounded bundle complexes. Composing
with $K_\Q\to K_\R$ and evaluating gives the asserted
compatibility, since the trace on $K_\Q(\OO)$ is reduction
modulo $\Z$ on the top term.
\end{proof}

For a bounded complex $E$ of bundles, let $W=(E_\Q)^0$
denote the complex of weight-zero parts. The correction has
a presentation by a degreewise strict exact sequence of
locally compact complexes
\[
 0\longrightarrow W_{\rm disc}[-2]
   \xrightarrow{(i,-\mathrm{incl})}
 K_\Q(E)_{\rm disc}\oplus(W\otimes_\Q\R)[-2]
   \longrightarrow K_\R(E)\longrightarrow0 ,
\]
where $i$ includes the top row. The graph in the middle
term is closed by discreteness of the first factor and the
sum map is open. Thus the correction is a pushout along
the rational summand, with $W\simeq A(E)\otimes\Q$.

\begin{example}
The projected lattice $PM$ can differ from the invariant
lattice. Take the extension on $\Z e_1\oplus\Z e_2$ with
action matrix
\[
       \begin{pmatrix}z^j & u_j\\0&1\end{pmatrix},
                 \qquad j>1 .
\]
The cocycle identity makes this a representation. The
weight-zero space is spanned by $v=e_2-e_1/j$ and
$PM=\Z v$, whereas $M^\HH=j\Z v$.
Replacing $PM$ by $M^\HH$ would leave a kernel of order $j$
in the pairing with $\Z e_2^\vee$. The correction in
\eqref{w:eq:archcomplex} uses the lattice dictated by the
integral trace.
\end{example}

\subsection{Passage to all perfect complexes}

The correction can be used without choosing a permanent
bundle presentation. We include the resolution argument
because the stabilizer is not of finite type.

\begin{lemma}\label{w:lem:bundlemodel}
Every perfect complex on $\cT$ admits a bounded presentation
by vector bundles. The category of such complexes localized
at quasi-isomorphisms gives the perfect derived category.
\end{lemma}
\begin{proof}
A finite representation will mean a $D$-comodule finite as
a $\Z$-module, with torsion allowed. They form an abelian
category since $D$ is flat. The coalgebra $D$ is a filtered
union of finite free subcoalgebras. Indeed, take
\[
        C_{r,n}=z^{-r}\sum_{j=0}^n\Z x^{[j]},\qquad n\ge r\ge0 .
\]
The coproduct on $x^{[j]}$ is
$\sum_{a=0}^j x^{[a]}\otimes z^a x^{[j-a]}$, so both
degrees are at most $j$ in divided powers. The factor
$z^{-r}$ is group-like. Increasing both $r$ and $n$ by
one gives a containing coalgebra, by multiplication of
the numerator by $1+x$. This proves the assertion.

The coaction on a finite representation $M$ factors through
one of the $C_{r,n}$. In detail, finite presentation over
$\Z$ gives a factorization of the module map at some stage.
The counit and coassociativity identities hold after increasing
the stage, since tensor products commute with filtered
colimits and there are finitely many generators to check.
This argument avoids assuming purity of the inclusions.
Comodules for the finite free coalgebra are modules over
its dual algebra, by expansion in a dual basis. A surjection
onto $M$ from a finite sum of copies of the regular module
therefore gives a surjection from a bundle upon returning
to $D$. Its kernel is again a bundle, being finite free
over $\Z$.

We justify full faithfulness of the bounded derived category
of finite representations in the derived category of the
stack. For a bundle $P$ the cohomology functors
$H^i(\cT,P^\vee\otimes-)$ on finite representations are
effaceable in positive degrees, class by class. Embed $M$
by its coaction in the coinduced module on its underlying
abelian group. This kills the positive groups, since the
coinduced module is the pushforward from the affine neutral
atlas and $P$ pulls back to a finite free module. Equivalently
one contracts the coinduced cobar resolution. This module
is the filtered union of the images of $M\otimes C_{r,n}$,
finite subcomodules. Some image contains the embedded $M$,
and a given class is killed in a larger one, since the cobar
calculation commutes with filtered colimits. Hence these
functors agree with Yoneda Ext in finite representations by
universality of effaceable cohomological functors. Resolve
the first argument by the two bundles just constructed,
then use the truncation triangles in both arguments. This
proves full faithfulness. The essential image is the perfect
category by the generation argument of
Theorem~\ref{w:th:dualdefect}.

Finally, for a bounded complex $M^\bullet$ choose bundle
surjections $P_i\to M^i$. The direct sum of the complexes
$P_i\xrightarrow{1}P_i$ in degrees $i,i+1$ maps termwise
onto $M^\bullet$ by the chosen maps and their differentials.
The kernel is a bounded complex of bundles. The cone of
its inclusion gives the desired quasi-isomorphism to
$M^\bullet$. This replacement can be applied also to the
middle terms of roofs and their common refinements, proving
the localization assertion.
\end{proof}

\begin{corollary}\label{w:cor:perfectreal}
For all perfect $E,F$ on $\cT$, define
$\mathbb H^i_\R(E,F)=H^i K_\R(E^\vee\otimes F)$
on bounded bundle presentations. These are well-defined
locally compact groups with natural perfect pairings
\[
 \mathbb H^i_\R(E,F)\times\mathbb H^{2-i}_\R(F,E)
                                      \longrightarrow\R/\Z .
\]
Under the comparison from ordinary Ext the pairing is
composition, trace and residue followed by $J\to\R/\Z$.
\end{corollary}
\begin{proof}
A bounded acyclic bundle complex has bundle cycles,
as is seen on the atlas over $\Z$. Exactness of the three
rows in \eqref{w:eq:archcomplex} thus makes its corrected
total complex acyclic. Quasi-isomorphisms give topological
isomorphisms on cohomology by the closed-image and open
mapping arguments of Theorem~\ref{w:th:archdual}. Apply
Lemma~\ref{w:lem:bundlemodel} and that theorem to
$E^\vee\otimes F$ and its dual. Naturality of the pairing
and the tensor signs give the asserted trace comparison.
\end{proof}

\smallhead{The prime summands of the graph}
For $h=p^a>1$, the summand $i^*C_h$ of \eqref{w:eq:kghost}
is the resolution $[\OO\xrightarrow{p}\OO]$.
Its dual is the same summand shifted by $[-1]$.
Choose the self-duality whose pairing is multiplication
modulo $p$ followed by the positive Bockstein into $\OO[1]$.
The real correction is acyclic on its rational part.
The resulting degrees zero and one are both $\F_p$,
paired by $(u,v)\mapsto uv/p\bmod\Z$ using the degree-zero
frame and the degree-one derivative. To check the sign take
the two coefficient generators $e_{-1}\mapsto p e_0$ and use
the total differential $d_C+(-1)^i d_K$ in coefficient degree
$i$. In total degree one a representative of $v\bmod p$
is $e_0\otimes v-e_{-1}\otimes(v/p)$ in rows one and two.
The positive boundary to $\OO[1]$ sends $e_{-1}$ to $-1$
in the cone convention fixed above. Multiplication by $u$
and reduction modulo $\Z$ give the claimed value.
Across all prime powers the discrete direct sum thus pairs
with the compact product. The transpose of the divided
inclusion of Corollary~\ref{w:cor:tail} is projection onto the
same indices. This statement takes duals of the individual
finite summands before passing to the product.

\secmark{Duality on the full power divisors}{Duality on power divisors}\label{w:sec:lattices}

We turn from the centre to the divisors of the power
correspondences. Their union at a fixed level $N$ has coordinate
ring
\[
 A_N=\Z[X]/(X^N-1),\qquad \mu_N=\Sp A_N.
\]
We use the entire divisor, including the intersections in
positive characteristic. An $A_N$-lattice is a module $M$
finite free over $\Z$. It is a coherent sheaf on $\mu_N$
flat over $\Z$, or equivalently a lattice with an automorphism
$g_M$ satisfying $g_M^N=1$. The modules $B_m=A_N/(\Phi_m)$
for $m\mid N$ are distinguished examples. This section uses
the two-periodic resolution of a cyclic group, i.e. the
elementary cyclic case of Tate cohomology \cite{MiC}.
We give the formulas since the normalization of every
transition will matter.

\subsection{The finite pairings}

For lattices $M,L$ put
\[
 V=\Hom_\Z(M,L),\quad T(x)=g_L x g_M^{-1},\quad
 D=T-1,\quad S=1+T+\cdots+T^{N-1}.
\]
Write $V'$ for the reversed Hom space, with operators $T',D',S'$.
The integral trace pairing $\langle x,y\rangle=\operatorname{tr}(yx)$
identifies $V'$ with $V^\vee$, and $T'$ is the inverse adjoint
of $T$. Use the following two finite groups
\begin{equation}\label{w:eq:finiteTate}
 U_N^0(M,L)=\ker D/SV,\qquad
 U_N^1(M,L)=\ker S/DV .
\end{equation}
They are finite because $S/N$ projects to the invariants over
$\Q$. They are respectively $\Ext^2_{A_N}(M,L)$ and
$\Ext^1_{A_N}(M,L)$. Indeed the free resolution of $\Z$ over
$A_N$ alternates $X-1$ and $1+\cdots+X^{N-1}$, by cancellation
in $\Z[X]$. Tensor it over $\Z$ with $M$ using the diagonal
action. The new terms are free over $A_N$, since on the $X^i$
summand one can change the $M$ coordinate by $g_M^{-i}$.
Applying $\Hom_{A_N}(-,L)$ gives the two operators above.

\begin{theorem}\label{w:th:latticedual}
There are natural perfect pairings
\[
 U_N^i(M,L)\times U_N^i(L,M)\longrightarrow\Q/\Z
                       \quad (i=0,1).
\]
In degree zero the value on $a,b$ is
$\langle a,b\rangle/N$ modulo $\Z$. In degree one it is
$\langle x,b\rangle$ modulo $\Z$ for any rational solution
$Dx=a$. The first pairing is symmetric on interchange and
the second is skew-symmetric.
\end{theorem}
\begin{proof}
Put $P=S/N$. The invariant sublattice $V^T$ is saturated.
The lattice dual to $V^T$ in the rational invariant space
of $V'$ is $P'V'$. Indeed any integral functional on the
saturated sublattice extends to $V$ and may then be projected.
It follows that the annihilator of $V^T$ in $(V')^{T'}$ for
the first pairing is precisely $S'V'$. Interchanging the
lattices proves perfection.

In odd degree $\ker S$ is the intersection of $V$ with
$W=(1-P)V_\Q$, on which $D$ is invertible. A change of $x$
by an invariant pairs to zero with $b$. A change of $a$ by
$Dv$ adds the integer $\langle v,b\rangle$. A change of
$b$ by $D'v'$ adds $\langle -T^{-1}a,v'\rangle$, again
integral. If $\langle x,\ker S'\rangle\subset\Z$, extend
this integral functional on the saturated lattice $\ker S'$
to $V'$. It follows that $x$ differs from an element of $V$
by a rational invariant, so $a\in DV$. Conversely all such
$a$ annihilate the opposite group. On $W$ one has
\[
           (T-1)^{-1}+(T^{-1}-1)^{-1}=-1.
\]
Taking $x\in W$ this proves the sign on interchange, hence
also nondegeneracy on the other side. The statements are
functorial by cyclicity of the trace.
\end{proof}

\subsection{Passage up the power tower}

For $N\mid kN$ the map $X\mapsto Y^k$ makes $A_{kN}$ free
of rank $k$ over $A_N$. Write $I_k M=A_{kN}\otimes_{A_N}M$.
This is geometric pullback under the power map on the
torsion schemes. After restriction it splits as
$\bigoplus_{r=0}^{k-1}Y^rM$. Use the inclusion and
projection of the $r=0$ term.

\begin{proposition}\label{w:prop:inddual}
Pullback on the two groups \eqref{w:eq:finiteTate} is split
injective. Its adjoint is restriction of extensions followed
by taking the source and target of index zero. These
transitions compose for divisibility of levels. In particular
for fixed $M,L$ the discrete group
\[
 \varinjlim_k U_{kN}^i(I_k M,I_k L)
\]
has Pontryagin dual the profinite inverse limit of
$U_{kN}^i(I_k L,I_k M)$ under the adjoint maps. In addition
\begin{equation}\label{w:eq:indorder}
 |U_{kN}^i(I_k M,I_k L)|=|U_N^i(M,L)|^k.
\end{equation}
\end{proposition}
\begin{proof}
For odd degree an extension is split as an extension of
abelian groups. Write its generator in block form as
$\left(\begin{smallmatrix}g_L&a g_M\\0&g_M\end{smallmatrix}\right)$.
The order condition is $Sa=0$ and changing the splitting
changes $a$ by a coboundary. In the induced extension the
generator moves each term to the next, with the original
generator on crossing from $k-1$ to $0$. Thus the induced
cocycle has $a$ in block $(0,0)$ and is zero elsewhere.
If $Dx=a$, the repeated diagonal of $x$ solves the new
rational equation. Restriction of an opposite cocycle $b$
to the $k$th power of the generator gives
$\sum_{j=0}^{k-1}(T'_{\rm new})^j b$. Its $(0,0)$ block
is $b_{00}+\sum_{r=1}^{k-1}g_M b_{rr}g_L^{-1}$.
Evaluating against $x$ gives the trace against the
repeated diagonal modulo $\Z$, since $T^{-1}x-x=-T^{-1}a$
is integral.

For precision about even degree, use the adjunction
\[
 \Ext^i_{A_{kN}}(I_k M,I_k L)
  \simeq \Ext^i_{A_N}(M,\operatorname{Res} I_k L)
  \simeq \bigoplus_{r=0}^{k-1}\Ext^i_{A_N}(M,L),
                        \qquad i=1,2.
\]
It follows from inducing a free resolution and already
proves \eqref{w:eq:indorder}. Under this adjunction induction
is inclusion in factor zero by the unit of the adjunction.
On the cyclic resolutions the map to the right in even
degree evaluates an invariant map on the zeroth source
summand. Indeed in free coordinates put
$W=Y\otimes g_{I_kM}^{-1}$, so the differentials are
$W-1$ and $\sum_{j<kN}W^j$ with indices starting at zero.
The induced resolution uses $W^k$ on the zeroth summand.
The comparison to the full resolution is inclusion there
in even degrees and that inclusion followed by
$1+W+\cdots+W^{k-1}$ in odd degrees, by factorization of
$W^k-1$ and of the norm. This proves the claimed evaluation.
Consequently induction on $U^0$ repeats the same invariant
map on all diagonal blocks. Opposite invariant maps have
identical diagonal blocks by equivariance. The factor $k$
in the trace cancels the factor $k$ in the denominator,
giving adjointness also here. The adjoints retract induction,
and compose by uniqueness. A character on a discrete direct
limit is precisely a compatible system on its finite stages,
with the topology of pointwise convergence. This gives
the stated Pontryagin dual.
\end{proof}

\subsection{The coefficient of a primitive divisor}

In the following computation $m,n$ divide $N$. Put
$f_m=\Phi_m$ and $h_m=(X^N-1)/f_m$. The free resolution
of $B_m$ over $A_N$ alternates $f_m$ and $h_m$, by polynomial
cancellation. Thus
\begin{equation}\label{w:eq:branchExt}
\begin{array}{c|cc}
     & U_N^0(B_m,B_n)&U_N^1(B_m,B_n)\\ \hline
 m=n & B_m/h_m(\zeta_m)B_m&0\\
 m\ne n &0&\Z[X]/(f_m,f_n).
\end{array}
\end{equation}
For $m=n$ the factor $h_m(\zeta_m)$ is nonzero and for
$m\ne n$ it is $f_m(\zeta_n)$ that is nonzero. This is
why the parity changes between the two rows.

We describe the trace in the first row without relying
on any identification of periodic generators. The invariant
endomorphisms of $B_m$ are multiplications by $B_m$.
On them the degree-zero pairing of
Theorem~\ref{w:th:latticedual} is
\[
    (x,y)\longmapsto
     N^{-1}\operatorname{Tr}_{\Q(\zeta_m)/\Q}(xy)\bmod\Z.
\]
Its radical before quotient is $h_m(\zeta_m)B_m$.
Indeed the trace dual of the power basis ring is
$f'_m(\zeta_m)^{-1}B_m$. To see this, Lagrange interpolation
identifies the trace of $a(\zeta_m)/f'_m(\zeta_m)$ with
the leading coordinate in degree $\phi(m)-1$ of $a\bmod f_m$.
The resulting product pairing on the power basis is unimodular
by its unit antidiagonal and the zeros on one side. Now
differentiate $X^N-1$ to get
\begin{equation}\label{w:eq:conductorindex}
 h_m(\zeta_m)=\frac{N}{\zeta_m f'_m(\zeta_m)}
             =\frac{N}{m}G_{m,1}(\zeta_m).
\end{equation}
In particular when $N=m$ the self-pairing group is exactly
the module of the cofiber in \eqref{w:eq:onlydefect}, with
the shift removed. The off-diagonal group for $n=mj$, $j>1$,
is the degree-zero quotient of the target complex in
\eqref{w:eq:orbpair}, namely
$B_m/\Phi_{mj}(\zeta_m)B_m\simeq B_m/b_j B_m$.

There is also a simultaneous integral description. Put
$\widetilde A_N=\bigoplus_{m\mid N}B_m$ in $A_N\otimes\Q$,
and use the sum of the normalized field traces just displayed.
Then
\[
 \widetilde A_N^\vee=\bigoplus_{m\mid N}h_m B_m
    \ \subset\ A_N=A_N^\vee\ \subset\ \widetilde A_N .
\]
Indeed the form on $A_N$ takes the constant coordinate of a
product modulo $X^N-1$, so pairs $X^i$ with $X^{-i}$
unimodularly. The middle lattice modulo
$\widetilde A_N^\vee$ is its own annihilator in the finite
pairing on $\widetilde A_N/\widetilde A_N^\vee$. This
recovers a duality for the integral Chinese remainder map
studied in \cite{MS}, including at primes dividing $N$.

\subsection{The Tate line and the two finite trace groups}

We can now read the change of conormal lattice in the finite
duality groups. Write $h=q-1$ on the formal multiplicative group
and $\omega=(h)/(h^2)$. This is the fibre of the uniform Tate
line $(h)$. Identify $[h]$ with $\mathrm d\log q|_1$ and give it
the Haar norm $2\pi$. The comparison $q\mapsto q^s$ acts by $s$
on $\omega$, since $q^s-1\equiv sh\bmod h^2$. Thus on the $r$th
tensor power the multiplier is $s^r$ and the tensor frame has
norm $(2\pi)^r$. The corresponding twistor modification has
complex line $\OO_{\mathbb P^1_\C}(-r[0]-r[\infty])$ of
degree $-2r$ after base change to $\C$ by \cite[\S18]{AG}.
Its construction uses the filtration alone. The Haar normalization here concerns
the cotangent of the torus at its identity.

Write $d_m=\phi(m)$, $\Delta_m=|\operatorname{disc}\Q(\zeta_m)|$
and let $\mathfrak D_m$ be the conormal of the primitive
divisor $\cZ_m$ with the transported period metric. Put
$Q_m=U_m^0(B_m,B_m)$. Use the identification of $Q_m$ with
a quotient of the invariant endomorphism ring $B_m$.

\begin{proposition}\label{w:prop:crossperiod}
The power map $q=X^m$ induces a map on conormals, isometric
at every complex embedding, with exact sequence
\[
  0\longrightarrow B_m\otimes_{\Z}\omega
   \xrightarrow{\ \iota_m\ }\mathfrak D_m
   \longrightarrow Q_m\otimes_{B_m}\mathfrak D_m
   \longrightarrow 0 .
\]
For $r\ge1$ its $r$th tensor power has normalized logarithmic
index
\[
  \frac{\log|\operatorname{coker}(\iota_m^{\otimes r})|}{d_m}
  = r\,\frac{\log|Q_m|}{d_m}
  =r\sum_{p\mid m}\frac{\log p}{p-1}.
\]
For $k>1$ and $mk\mid N$ the odd groups are recovered from
the even groups and the discriminants by
\[
 \frac{\log|U_N^1(B_m,B_{mk})|}{d_m}
 =\sum_{a\mid k}\frac{\mu(k/a)}{d_a}
       \big(\log|Q_a|+\log\Delta_a\big)
 =\Lambda(k).
\]
\end{proposition}
\begin{proof}
Put $g_m=m/(\zeta_m\Phi_m'(\zeta_m))$. In the conormal basis
$[\Phi_m(X)]$, the image of $[h]$ is $g_m[\Phi_m(X)]$ by
factoring $X^m-1$. The basis has norm $2\pi/|\sigma(g_m)|$
at the embedding $\sigma$. The trace calculation for a
primitive divisor at level $m$ gives $Q_m=B_m/g_mB_m$.
This proves exactness and the isometry. The tensor power
has coefficient $g_m^r$. Taking its absolute norm and using
$(g_m)=\prod_{p\mid m}(\zeta_p-1)B_m$ proves the index formula.
Equally, the derivative formula for the discriminant gives
$|Q_a|\Delta_a=a^{d_a}$. The indicated sum is therefore the
M\"obius inversion of $\log a$. For the left side use
$U_N^1(B_m,B_{mk})=B_m/\Phi_k(1)B_m$ and $\log\Phi_k(1)=\Lambda(k)$.
\end{proof}

The comparison is at the identity of the power torus. It uses
the equation $q-1=X^m-1$, prior to any inverse Frobenius change
of the local leg. It supplies neither an invariant metric under
all complex scalar arrows nor a metric on an arbitrary multiplicity
space. The real correction in residue duality uses the real
weight-zero space and is independent of this normalization.

\secmark{Witt conductors and truncated graph intersections}{Witt conductors}\label{sec:conductor}

For the $m$th power map, $m>1$, consider two measurements.
One can intersect a graph with its translate and take the content of
the equation through degree $N$. One can also project a finite Witt
order onto a subset of its ghosts and take the conductor on the
$m$th branch. We identify the subset for each $N$. Only the
projection changes as $N$ increases. The order and its local
Frobenius comparisons remain fixed. We then allow any subset of
ghosts and compute every component of its conductor, including
at points where several prime parameters vanish.

\subsection{The coefficient ideal and the rotation projectors}

For $F\in1+Z\Z[[Z]]$ with linear coefficient $-1$, put
\[
  f_m(F)=F(Z^m)F(Z)^{-m}-1,\qquad
  (g_{N,m})=([Z^i]f_m(F):1\le i\le N),\qquad g_{N,m}>0.
\]
Indeed $f_m(F)$ is the restriction of $F(Z^m)/U^m-1$ to the
graph $U=F(Z)$, and its linear coefficient is $m$. By
\cite[(11.1) and Theorem~11.4]{AG},
\begin{equation}\label{eq:trunc}
 \log g_{N,m}=\log m-
       \sum_{\substack{d\mid m,\ d<m\\2\le d\le N}}\Lambda(d)
   =\Lambda(m)+\sum_{\substack{d\mid m\\N<d<m}}\Lambda(d).
\end{equation}
Thus the final positive generator is $e_m=\Phi_m(1)$ and
$\log e_m=\Lambda(m)$. We use ordinary coefficient ideals here.

Recall the convention of \cite[\S2, (2.2)]{AG} and
\cite{PM,BPR}. In the big Witt ring
ordinary multiplication of series is addition, and the eñe product
$\star$ multiplies the ghosts $\chi_i(F)=[Z^i](-ZF'/F)$.
For $V_d=1-Z^d$,
\[
 \chi_i(V_d)=d\,\ind_{d\mid i},\qquad
 V_d\star V_e=\gcd(d,e)V_{\lcm(d,e)} .
\]
In the truncation through degree $m$, take $V_d=0$ in additive
notation for $d>m$. The $V_d$ for $d\le m$ form a $\Z$-basis
of the ghost image $W_m^{\rm int}\subset\Z^m$ of $\W_m(\Z)$.
Indeed one eliminates the coefficients in increasing order by
multiplying the series by integral powers of $V_d$.

Over $\Z_{(p)}$, for $p\nmid d$ the rotation norm
$\mathcal N_d F=\prod_{\zeta^d=1}F(\zeta Z)$ multiplies
$\chi_i(F)$ by $d\ind_{d\mid i}$. The equality
$1+f_p(\mathcal N_d F)=\mathcal N_d(1+f_p(F))$ follows by
permuting the roots. Put
\[
 \cP_p(Z)=\prod_{p\nmid d}V_d^{\mu(d)/d},\qquad
 E_{u,a}=\cP_p(Z^{up^a})^{1/u}
             \quad(p\nmid u,\ a\ge0).
\]
The exponents act by the binomial series, integral over $\Z_{(p)}$
by $p$-adic approximation. By Möbius inversion
\[
 \chi_i(E_{u,a})=p^a\ind_{\{i=up^j,\ j\ge a\}},\qquad
 E_{1,0}\star F=\prod_{p\nmid d}(\mathcal N_d F)^{\mu(d)/d}.
\]
Thus $E_{u,0}$ are orthogonal idempotents with Witt sum $V_1$.
The product of two steps on distinct blocks vanishes, and
$E_{u,a}\star E_{u,b}=p^{\min(a,b)}E_{u,\max(a,b)}$ in additive
notation by multiplication of ghosts.
On a fixed block $u$, the ghosts $x_j$ in positions $up^j$ satisfy
$x_j-x_{j-1}\in p^j\Z_{(p)}$ for $j\ge1$. These congruences
suffice, since successive quotients $(x_j-x_{j-1})/p^j$ give
the exponents of $E_{u,j}$ after the initial exponent $x_0$.
Conversely these series generate all blocks by successive
elimination, since the first coefficient of $E_{u,a}-1$ is
$-1/u$ in degree $up^a$.

\subsection{The deformed order and the local lines}

For a fixed level $m$ let $S_m=\Z[t_\ell:\ell\le m\text{ prime}]$,
$\rho_\ell=1-t_\ell$ and $\rho(d)=\prod_\ell\rho_\ell^{v_\ell(d)}$.
Allow further prime variables if needed. Inside $S_m^m$ set
\[
 \mathbf b_d=\rho(d)V_d,\qquad
 \mathcal B_m=\bigoplus_{d\le m} S_m\mathbf b_d,\qquad
 \mathbf b_d\mathbf b_e=g\rho(g)\mathbf b_{\lcm(d,e)}
                       \quad(g=\gcd(d,e)),
\]
using ghost coordinates and the same truncation convention.
This finite free algebra specializes to $W_m^{\rm int}$ at the
origin. The componentwise action of $\psi_s(t_\ell)=t_\ell^s$
preserves it by
\begin{equation}\label{l:eq:multi}
  \psi_s(\mathbf b_d)=\prod_\ell [s]_{t_\ell}^{v_\ell(d)}
        \mathbf b_d,\qquad [s]_t=1+t+\cdots+t^{s-1}.
\end{equation}
On the open
$\mathcal U=\Sp S_m\setminus\bigcup_{\ell\ne r}V(\ell\rho_\ell,r\rho_r)$
the prime factors $\ell\rho_\ell$ generate pairwise comaximal
ideals. Hence $(d)^\natural=(d\rho(d))$ preserves finite sums,
intersections and products of nonzero integer ideals supported
on the chosen primes. This follows by taking minima, maxima and
sums of the prime exponents locally. The endomorphisms
$\psi_s$ act on the order over the full parameter ring.
They need not preserve $\mathcal U$. For example, with $m=3$
the rational point $t_2=t_3=-1$ is in $\mathcal U$ and
its image under squaring has $t_2=t_3=1$.

At $p$, choose a complete algebraically closed extension $C/\Q_p$,
a compatible system $\epsilon=(1,\zeta_p,\zeta_{p^2},\ldots)$ of
primitive roots and $A=\Ai(\OO_C)=W(\OO_{C^\flat})$ with Witt
Frobenius $\ph$. Adjoin $t_p$ if necessary.
In $A$ write $t_p=[\epsilon^{1/p}]$ for its image and
specialize all other variables to zero. This map factors through $\mathcal U$.
Writing $z_p=1-[\epsilon^{1/p}]$, the element
$\xi_p=\ph(z_p)/z_p$ generates the kernel of Fontaine's map
$\theta:A\to\OO_C$ \cite[Example~3.16]{BMS}. By \eqref{l:eq:multi}
the linearized comparison on the specialization $\mathcal B_{p,m}$ is
\begin{equation}\label{l:eq:diag}
  \Phi(1\otimes\mathbf b_d)=\xi_p^{v_p(d)}\mathbf b_d.
\end{equation}
It gives a finite free Breuil--Kisin--Fargues module, with
comparison invertible after inverting $\xi_p$, in the convention
of \cite[Definition~11.4.3]{SW}. In particular the image ideal
\[
 M_p((d))=d z_p^{v_p(d)}A,\qquad
 \ell_C(M_p((d)))=\ord_{\xi_p}\det\Phi=v_p(d)
\]
is an effective line with its inherited comparison. The order
is taken in $\Bd$, the $\xi_p$-adic completion of $A[1/p]$.
It measures the comparison in the indicated frame, even though
$p$ itself is a unit in $\Bd$. Multiplication of ideals induces
tensor product on these lines. A change of compatible primitive
roots replaces $z_p$ by a unit multiple. Indeed, for
$u\in\Z_p^\times$, $(1-t_p^u)/(1-t_p)$ is a unit by its
binomial expansion at $t_p=1$. The lattice thus depends only
on the ideal. Appendix~\ref{l:sec:graph} explains what additional
data one obtains by specializing the equation of the graph.

\subsection{Projection to a union of sections}

For $N\ge1$ put
\[
 I_{N,m}=\{1\}\cup\{i:i\mid m,\ m/i>N\},\qquad
 S_{N,m}=I_{N,m}\cup\{m\}.
\]
Let $O_{N,m}$ be the image of $W_m^{\rm int}$ on $S_{N,m}$.
The basis vectors indexed by $S_{N,m}$ restrict to a triangular
matrix with nonzero diagonal, so the order has finite index and
normalization $\Z^{S_{N,m}}$. Let $\delta_m$ denote the coordinate
idempotent at $m$. The $m$-component of the conductor is
\[
  \mathfrak f_{N,m}=\{x\in\Z:x\delta_m\in O_{N,m}\},
\]
since such a multiple stays in the order under multiplication by
the normalization. Equivalently, on the $m$th section it is the
ideal cut out by the union of the other retained sections.

\begin{theorem}[The conductor at every truncation]\label{th:conductor}
For every $m>1$ and $N\ge1$,
\begin{equation}\label{eq:cond}
 \mathfrak f_{N,m}=
  \left(\frac{m}{d}:d\mid m,\ d<m,\ d\le N\right)
     =(g_{N,m}) .
\end{equation}
For the same projection of $\mathcal B_m$ the ideal defined
by the same support condition on $\mathcal U$ is
$(g_{N,m})^\natural$. On the $p$-chart its image is the line
$M_p((g_{N,m}))$ of length $v_p(g_{N,m})$.
The integer ideals increase with $N$ and for $N>1$,
\begin{equation}\label{eq:condjump}
 \log|\mathfrak f_{N,m}/\mathfrak f_{N-1,m}|=
   \begin{cases}
       \Lambda(N)& N\mid m,\ N<m,\\
       0&\text{otherwise}.
   \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
The $i$th coordinate of $\sum a_jV_j$ is $\sum_{j\mid i}j a_j$.
Since $I_{N,m}$ is closed under divisors, vanishing on this
set is equivalent by induction to $a_j=0$ for all $j\in I_{N,m}$.
The possible values at $m$ therefore generate the ideal of the
$j\mid m$ with $j\notin I_{N,m}$. Put $j=m/d$. The valuation
of the resulting ideal at $p\mid m$ is
\[
 v_p(m)-\max_{\substack{d\mid m,\ d<m\\d\le N}}v_p(d)
 = v_p(m)-\#\{a\ge1:p^a\mid m,\ p^a<m,\ p^a\le N\},
\]
because the highest $p$-power dividing any eligible $d$ is
itself eligible. Equation~\eqref{eq:trunc} proves both identities.

For $\mathcal B_m$, replace $j$ in the triangular calculation
by $j\rho(j)$. The diagonal entries are still nonzero divisors,
also after the specified specialization to $A$. Preservation of
sums under $(\cdot)^\natural$ gives the value ideal on
$\mathcal U$, and \eqref{l:eq:diag} gives the local assertion.
\end{proof}

For $m=12$, the sets $I_{N,12}$ at $N=1,2,3,4$ are
$\{1,2,3,4,6\}$, $\{1,2,3,4\}$, $\{1,2,3\}$ and $\{1,2\}$,
giving generators $12,6,2,1$. At the last step both $3$ and
$4$ are available at coordinate $12$. For $m=8$ the generators
are $8,4,4,2$. Keeping coordinate $1$ forces the factor $2$
to persist.

\smallhead{Arbitrary projections over the full parameter ring}
Write $c_p=p\rho_p$ and let $T$ be a nonempty subset of
$\{1,\ldots,m\}$. This set need not be closed under divisors.
We first form the order at level $m$ and then project its
ghosts. Denote the image by $B_T=\operatorname{pr}_T\mathcal B_m$.
The triangular minor on the indices in $T$ has nonzero
determinant, so $B_T$ has full rank in $S_m^T$. The latter
is its normalization, being finite over the diagonal copy of
$S_m$ and integrally closed in the product of fraction fields.
For distinct $s,t\in T$ put
\[
 J_{s,t}=\left(c_p^{1+\min(v_p(s),v_p(t))}
                      :v_p(s)\ne v_p(t)\right)\subset S_m .
\]
Each generator is the value of the first $p$-power step that
separates the two positions, up to sign.

\begin{addedthm}[All ghost projections]\label{th:generalconductor}
For each such $T$ we have
\[
 B_T=\{x\in S_m^T:x_s-x_t\in J_{s,t}
                              \text{ for all distinct }s,t\in T\}.
\]
The conductor of $B_T$ in $S_m^T$ has component at $s$ given by
\[
 \mathfrak f_s(T)=\{z\in S_m:z\delta_s\in B_T\}
        =\bigcap_{t\in T\setminus\{s\}} J_{s,t},
\]
where $\delta_s$ is the coordinate idempotent and an empty
intersection gives $S_m$.
\end{addedthm}
\begin{proof}
The step $\mathbf b_d$ has value
$d\rho(d)=\prod_p c_p^{v_p(d)}$ on multiples of $d$ and zero
elsewhere. If $d$ divides just one of $s,t$, a prime at which
divisibility fails gives a generator of $J_{s,t}$ dividing this
value. This proves the required congruences and one inclusion
for $\mathfrak f_s(T)$.

Fix $s$. For each $t\ne s$ choose one prime $p$ with
$v_p(t)\ne v_p(s)$, and group the indices $t$ according to
that choice. For every prime used let $e_p$ be the largest
exponent among the chosen generators at $p$. As the choices
vary, the products $\prod_p c_p^{e_p}$ generate the intersection
in the statement. To see this, use the polynomial variables
$y_p=1-t_p$. For a fixed monomial $\prod_p y_p^{d_p}$ the
allowable coefficients in $J_{s,t}$ form the sum of the integer
ideals $(p^e)$ over its generators $c_p^e$ with $e\le d_p$.
An empty sum is zero. Intersection distributes over finite
sums of integer ideals by taking the maximum and minimum
of valuations. Thus the coefficients in the intersection are
generated by the least common multiples obtained by choosing
one allowable generator for each $t$. These are exactly the
coefficients supplied by the displayed products and their
monomial multiples.

We realize each product at $s$ with zero values elsewhere.
For a prime used in the choice let $h=v_p(s)$ and put
\[
 a=\max\big(\{0\}\cup
       \{1+v_p(t):t\text{ assigned to }p,\ v_p(t)<h\}\big).
\]
If every assigned index has lower valuation, take
$\mathbf b_{p^a}$. Otherwise take
\[
           c_p^{h+1-a}\mathbf b_{p^a}-\mathbf b_{p^{h+1}}.
\]
Here $p^{h+1}\le m$ because some assigned index has valuation
greater than $h$. In both cases the vector vanishes at every
index assigned to $p$, and has value $c_p^{e_p}$ at $s$.
Multiply these vectors in $\mathcal B_m$ over the primes used,
taking the unit for the empty product. This proves the other
inclusion for the conductor component.

Finally let $x$ satisfy all the congruences. By induction on
$|T|$ lift its restriction away from $s$ to $\mathcal B_m$,
starting with a constant on a singleton. The discrepancy at
$s$ lies in every $J_{s,t}$ by necessity of the congruences.
The supported vector just constructed corrects it. This proves
the image formula.
\end{proof}

In the case $T=S_{N,m}$ the triangular argument of
Theorem~\ref{th:conductor} gives the whole ideal
\[
   \mathfrak f_m(S_{N,m})=
      \big(j\rho(j):j\mid m,\ j>1,\ m/j\le N\big).
\]
Its double dual over $S_m$ is $(g_{N,m}\rho(g_{N,m}))$.
Indeed, in a factorial domain the dual of an ideal generated
by nonzero elements consists of the fractions whose denominators
in lowest terms divide the gcd of the generators. Taking the
dual again gives the principal ideal of that gcd. Here the
factors $p$ and $1-t_p$ occur with the same exponent in each
generator. The distinction already appears for $m=6$, $N=3$.
Only $1,6$ remain and the ideal is
$(2(1-t_2),3(1-t_3))$. It is proper, as evaluation at
$t_2=t_3=1$ shows, while its double dual is the unit ideal.
This accounts for the open set $\mathcal U$ in the principal
ideal formula.

\begin{addedcorb}[Elementary divisors of the integer projection]\label{cor:ghostindex}
Let $O_T=\operatorname{pr}_T W_m^{\rm int}$. For a fixed $p$
group the retained indices by their prime-to-$p$ part $u$.
Within each nonempty group write them in order as
$up^{a_1},\ldots,up^{a_r}$ with $a_1<\cdots<a_r$, allowing
$r$ and the $a_i$ to depend on $u$. Then
\[
    (\Z^T/O_T)[p^\infty]
      \simeq\bigoplus_u\bigoplus_{i=1}^{r-1}\Z/p^{a_i+1}\Z .
\]
\end{addedcorb}
\begin{proof}
Over $\Z_{(p)}$ use the block decomposition of
\cite[\S2]{AG}, recalled above. In each block the difference
between successive retained entries lies in $p^{a_i+1}\Z_{(p)}$
by summing the full step congruences. These conditions suffice.
Fill each gap with the value at its upper endpoint and extend
constantly before the first and after the last retained entry.
The only possible jump across the gap then occurs at height
$a_i+1$. The successive differences on the retained indices
are independent coordinates together with the first value.
Taking their residues gives the asserted quotient.
\end{proof}

For example, retaining heights $0,3,5$ in one block gives
elementary divisors $p$ and $p^4$. Thus the lower of two
successive heights determines the modulus, however many
intermediate coordinates are omitted.

\begin{corollary}[The final coincidence ideal]\label{l:th:coincidence}
For $1<n\le m$, on $\mathcal U$ the ideal
$J_{1,n}=(\chi_n(b)-\chi_1(b):b\in\mathcal B_m)$ is
$(e_n)^\natural$. Its image at $p$ is $M_p((e_n))$, and
\[
  \sum_p\ell_C(M_p((e_n)))\log p=\log e_n=\Lambda(n).
\]
\end{corollary}
\begin{proof}
Truncate to level $n$ and take $N\ge n$. Only $1,n$ remain.
Subtracting the first coordinate times the unit gives exactly
the support condition at $n$. Apply Theorem~\ref{th:conductor}.
\end{proof}

\smallhead{Operators on the local orders}
On a block $up^j$ the specialized step vectors are
$(p z_p)^a\ind_{j\ge a}$, extended by zero off the block.
Indeed, for $p\nmid u$ these are obtained by summing
$\mu(d)\mathbf b_{udp^a}/(ud)$ over $p\nmid d$ with $udp^a\le m$.
These form a basis, since the change of basis is triangular
with diagonal entries $1/u\in A^\times$. The difference ideal for two heights $a<b$ is
$((p z_p)^{a+1})$ by triangularity, and for distinct blocks it
is the unit ideal. The index map taking coordinate $j$ from $kj$
sends $\mathbf b_d$ at level $km$ to $g\rho(g)\mathbf b_{d/g}$
at level $m$, for $g=\gcd(k,d)$. In the reverse direction
$\rho(k)\otimes\mathbf b_d\mapsto\mathbf b_{kd}$ gives a map
from $\rho(k)A\otimes_A\mathcal B_{p,m}$ to $\mathcal B_{p,km}$.
Both maps commute with the comparisons by \eqref{l:eq:diag}.
Their composite starting at the lower level is multiplication
by $k$ after including the line $\rho(k)A$ into $A$.

The original Witt ring $\W_m(\Z)$ acts faithfully by its ghosts
on $A\oplus\bigoplus_{n=2}^m M_p((e_n))$ since the ghost scalars
are fixed by Frobenius. The action respects truncation and extends
to $\Z_{(p)}$ coefficients. For $m\ge p$ no embedding of the
integral order into $\mathcal B_{p,m}$ realizes this action by
internal multiplication. Indeed the image of $V_d$ satisfies
$x^2=dx$ and has coordinates in $\{0,d\}$. Within a block the
differences are divisible by $z_p$, which divides no nonzero
integer since $\theta\ph(z_p)=0$. Hence each such image is
constant on each block. Since the $V_d$ are a $\Z$-basis,
the image has $\Z$-rank at most the number of blocks,
strictly less than $m$.

\subsection{Two lengths on a single branch}

The difference ideal and the intersection of two graphs give
different lengths. Both can be read from the odd group of a
union of primitive divisors.

\begin{proposition}\label{prop:branchfiltration}
Let $p\nmid u$, $0\le a<b$, $m=up^a$, $n=up^b$ and $n\mid N$.
Put $D=\Phi_u(X)$ and
\[
 P_a=\Phi_u(X^{p^a})=\prod_{j=0}^a\Phi_{up^j}(X),\qquad
 L_a=\Z[X]/P_a .
\]
Then, as a module over $A_N$,
\begin{equation}\label{eq:blockgroup}
 \mathcal V=U_N^1(L_a,B_n)\simeq\F_p[X]/(D^{p^a}).
\end{equation}
Set $\mathcal V_{-1}=\mathcal V$ and
$\mathcal V_j=D^{p^j}\mathcal V$ for $0\le j\le a$.
Then $\mathcal V_a=0$, and the successive quotients are
\[
  \mathcal V_{j-1}/\mathcal V_j
       \simeq B_{up^j}/pB_{up^j}\simeq U_N^1(B_{up^j},B_n).
\]
The number of nonzero quotients is the comparison length
of the difference ideal of coordinates $m,n$ at level $n$.
The total dimension divided by $\phi(u)$ is the intersection
multiplicity $I_p(m,n)$ of Proposition~\ref{l:prop:pair}.
\end{proposition}
\begin{proof}
Since $P_a$ divides $X^m-1$, we can use the resolution of
\eqref{w:eq:branchExt} with factors $P_a$ and $(X^N-1)/P_a$.
The latter vanishes on $B_n$. Hence the odd group is
$\Z[X]/(P_a,\Phi_n)$. Under $Y\mapsto X^{p^a}$ we have
$\Phi_{up^{b-a}}(Y)\mapsto\Phi_n(X)$. In $\Z[Y]/\Phi_u(Y)$
the former generates $(p)$ by \eqref{w:eq:orbintersection}.
Extending this ideal to $L_a$ proves \eqref{eq:blockgroup},
since $P_a\equiv D^{p^a}\bmod p$.

Put $d_{-1}=0$ and $d_j=p^j$ for $j\ge0$. Multiplication by
$D^{d_{j-1}}$ identifies the $j$th quotient with
$\F_p[X]/(D^{d_j-d_{j-1}})$. This is $B_{up^j}/pB_{up^j}$
by reduction of the factorization of $P_j$. The second
isomorphism follows from \eqref{w:eq:branchExt} and
\eqref{w:eq:orbintersection} since $n/(up^j)=p^{b-j}$.
There are $a+1$ quotients, the exponent of $\xi_p$ in the
comparison for $((p z_p)^{a+1})$.
Their dimensions sum to $\phi(u)p^a$, and the count of lifts
in Appendix~\ref{l:sec:graph} gives $I_p(m,n)=p^a$.
\end{proof}

For $m=9$, $n=27$ and $p=3$, the powers of $X-1$ with
exponents $0,1,3,9$ cut out quotients of dimensions $1,2,6$.
Thus three congruence steps account for an intersection of
multiplicity nine. Keeping only the primitive divisor at $9$
gives the last quotient, of dimension six.

\partlead{VII}{The radial spectrum and Weil positivity}{Averaging the finite Euler form gives an operator on
characters. The index of the period lattice gives its correction.
The fixed orders of Part~I and the conductors of Part~VI then
recover the radial spectrum and the prime trace. We finish by
estimating the Weil form on the real line.}

\secmark{A positive Euler form and its Fourier spectrum}{The Euler form}\label{w:sec:energy}

The pairings of Theorem~\ref{w:th:latticedual} take values
in $\Q/\Z$, which has no compatible order. Positivity
enters through a different invariant of the same two
finite groups. Define the logarithmic Herbrand quotient
\begin{equation}\label{w:eq:chi}
    \chi_N(M,L)=\log |U_N^0(M,L)|-\log|U_N^1(M,L)|.
\end{equation}
For $z\in\mu_N(\C)$ write $a_M(z)$ for the multiplicity
of $z$ in $g_M$ over $\C$. We use the uniform probability
measure on $\mu_N(\C)$.

\begin{theorem}\label{w:th:energy}
For arbitrary $A_N$-lattices the form $\chi_N/N$ depends
only on their rational representations. In terms of the
multiplicities it extends to the following Hermitian form
on all complex functions on $\mu_N(\C)$,
\begin{equation}\label{w:eq:archenergy}
 {\cal E}_{N,\infty}(a,b)=
 \frac1{2N}\sum_{z\ne w}
       \log|1-z/w|\,(a(z)-a(w))\overline{(b(z)-b(w))}.
\end{equation}
This form is positive semidefinite with kernel the constants.
For $N>1$ it satisfies
\[
 {\cal E}_{N,\infty}(a,a)\ \ge\
    2\log 2\,\norm{a-\operatorname{mean}(a)}_2^2 .
\]
The bound is attained by a nonconstant function if $N$ is even.
On rational virtual representations the radical is the span
of the regular representation. Pullback by every power map
from level $N$ to level $kN$ preserves the normalized form.
\end{theorem}

\begin{proof}
Use $P=S/N$ and $W=(1-P)V_\Q$ as above. Write
$V_0=V\cap PV_\Q$, $V_1=V\cap W$, and
$c=[V:V_0\oplus V_1]$. Both $PV/V_0$ and
$(1-P)V/V_1$ have order $c$, by projection. Hence, with
$r=\dim PV_\Q$,
\[
  |U_N^0|=N^r/c,\qquad
  |U_N^1|=|\det(D|_W)|/c .
\]
The same lattice index cancels. In $\Hom_\Z(M,L)\otimes\C$ the
eigenvalues of $T$ are $w/z$ with multiplicities
$a_M(z)a_L(w)$. The diagonal therefore gives
$\log N\sum_z a_M(z)a_L(z)$ in $\chi_N$, and each
off-diagonal term has coefficient $-\log|1-z/w|$.
Since $\prod_{w\ne z}|1-z/w|=N$, expansion gives
\eqref{w:eq:archenergy}. This determinant calculation is also
a proof of additivity in both arguments.

The individual logarithms can be negative. Diagonalize by
the orthonormal characters $z\mapsto z^l$, $0\le l<N$.
The eigenvalue at zero vanishes. For $0<l<N$ put $x=l/N$.
The eigenvalue is
\begin{align}
  \lambda_\infty(x)
  &=\sum_{a=1}^{N-1}\log|1-e^{2\pi i a/N}|
                         (1-\cos(2\pi la/N))\notag\\
  &=\int_0^1\frac{(t^{x-1}+t^{-x})/2-1}{1-t}\,\mathrm dt
    =-\gamma-\tfrac12\bigl(\psi(x)+\psi(1-x)\bigr).
                                  \label{w:eq:digenergy}
\end{align}
Here $\psi=\Gamma'/\Gamma$ and $\gamma$ is Euler's constant.
This is the even part of Gauss's digamma formula
\cite[5.4.19 and 5.9.16]{DLMF}. To verify the integral
directly replace $e^{2\pi i a/N}$ inside the logarithm by
$u e^{2\pi i a/N}$ for $0<u<1$. The term $a=0$ contributes
zero. Expanding the logarithm and using the orthogonality
of the characters gives
\[
 \sum_{j\ge0}\left(
   \frac{u^{Nj+l}}{2(j+x)}
   +\frac{u^{Nj+N-l}}{2(j+1-x)}
   -\frac{u^{Nj+N}}{j+1}\right).
\]
Integrating the geometric series gives the integral in
\eqref{w:eq:digenergy} with upper limit $u^N$. Pass to
$u=1$, since the numerator vanishes at $t=1$ and the
endpoint zero is integrable. The arithmetic mean in the
numerator is at least $t^{-1/2}$, with strict inequality
for $x\ne1/2$ and $0<t<1$. Substitution $t=v^2$ gives
$2\log 2$ at $x=1/2$. This proves the bound and its
sharpness. Over $\Q$ the cyclotomic fields are precisely
the simple factors of $\Q[X]/(X^N-1)$, so constant
multiplicity is the regular direction. Finally $z^l$
pulls back to $z^{kl}$ with the same fraction $l/N$ and
unchanged norm. This proves power compatibility even on
the full complex function spaces.
\end{proof}

\subsection{The complex logarithm and the gamma multiplier}\label{w:sec:complexlog}

There is more information in the complex differences than
in their absolute values. For $w\in\mu_N(\C)$ different
from $1$, the number $1-w$ belongs to the open right
half-plane. Use the logarithm real on the positive axis
there. On functions on $\mu_N(\C)$ put
\[
  (D_N^{\rm or} f)(z)=\sum_{w\ne1}\operatorname{Log}(1-w)
                                   \big(f(z)-f(z/w)\big).
\]
The real logarithm of the absolute value is the even part
of this kernel under inversion of $w$.

\begin{proposition}\label{w:prop:complexlog}
The $D_N^{\rm or}$ are positive semidefinite Hermitian operators,
compatible with pullback in the tower. The eigenvalue on
constants is zero. At $0<l<N$ the eigenvalue on $z^l$ is
the value at $x=l/N$ of the holomorphic function
\begin{equation}\label{w:eq:complexlog}
   D(x)=\int_0^1\frac{t^{x-1}-1}{1-t}\,dt
                 =-\gamma-\psi(x),\qquad \operatorname{Re}x>0 .
\end{equation}
The average of $D_N^{\rm or}$ and its conjugate by inversion of
the argument is the operator of \eqref{w:eq:archenergy}.
In particular the archimedean multiplier for the zeta
explicit formula is determined by the oriented spectra
through
\begin{equation}\label{w:eq:complexarch}
 \operatorname{Re}\psi(1/4+it/2)-\log\pi
       =-\gamma-\log\pi-\operatorname{Re}D(1/4+it/2).
\end{equation}
\end{proposition}
\begin{proof}
The logarithm at $w^{-1}$ is the conjugate of the logarithm
at $w$, so the operator is Hermitian. Replace $w$ by $uw$
in the logarithm for $0<u<1$. In the power series calculation
of Theorem~\ref{w:th:energy} the multiplier in the sum is now
$1-w^{-l}$. Only the residue classes $l$ and $0$ contribute,
giving the eigenvalue
\[
       \sum_{j\ge0}\left(\frac{u^{Nj+l}}{j+x}
                            -\frac{u^{Nj+N}}{j+1}\right).
\]
The same integral calculation gives \eqref{w:eq:complexlog}
as $u$ increases to one. The integrand is positive for real
$0<x<1$ and the eigenvalue is unchanged by passing to a
multiple of $N$. The integral defines a holomorphic function
on the indicated half-plane by local domination. The dense
rational set in $(0,1)$ determines this extension uniquely.
Inversion replaces $x$ by $1-x$ on these fractions, giving
\eqref{w:eq:digenergy}. Finally \eqref{w:eq:complexarch} follows
from the integral for the digamma function.
\end{proof}

The value assigned to the constant character is separate
from analytic continuation at $x=0$, where $D$ has a pole.
The choice of character $z^l$ and translation by $w^{-1}$
fixes the orientation. Taking absolute values at the outset
would give only the symmetric combination. In particular
positivity on the rational interval alone cannot be used
as a sign assertion about \eqref{w:eq:complexarch}.

\subsection{The finite intersection weights}

Average \eqref{w:eq:archenergy} over simultaneous powering by
$(\Z/N)^\times$ and denote the resulting form by
$\mathcal E_{N,\rm av}$. For $z\ne w$ set $d=\ord(z/w)$.
The average of the logarithm is
\begin{equation}\label{w:eq:jump}
   \frac{\log|\Phi_d(1)|}{\phi(d)}=\frac{\Lambda(d)}{\phi(d)} .
\end{equation}
This is the normalized log index of the ideal of the difference
of the two points in the cyclotomic integer ring, since $w$
is a unit there. The average changes nothing on functions
depending only on the order of the argument. Write $a_m$
for the value of such a function on primitive $m$th roots.
On this subspace both forms equal
\begin{equation}\label{w:eq:radialenergy}
 \frac1N\sum_{\substack{mj\mid N\\j>1}}
         \phi(m)\Lambda(j)|a_{mj}-a_m|^2
\end{equation}
on the diagonal. Indeed
$-\chi_N(B_m,B_{mj})=\phi(m)\Lambda(j)$ by
\eqref{w:eq:branchExt} and Theorem~\ref{w:th:orbits}. Two
distinct indices can contribute off the diagonal only if their
prime-to-$p$ parts coincide at some $p$, by reduction of
the cyclotomic polynomials. The two indices are then
comparable under divisibility. The row sums vanish by the
regular representation. This proves \eqref{w:eq:radialenergy}
without prescribing diagonal terms by hand.

Put
\[
   c(n)=\sum_{p\mid n}\frac{\log p}{p-1}
       =\frac{\log |U_n^0(B_n,B_n)|}{\phi(n)},\qquad c(1)=0 .
\]
The second expression follows from \eqref{w:eq:conductorindex}
and \eqref{w:eq:indexheight}.
\begin{proposition}\label{w:prop:avgspec}
On the character $z^l$ of order $n=N/\gcd(N,l)$ the
operator of $\mathcal E_{N,\rm av}$ has eigenvalue
\begin{equation}\label{w:eq:avgspec}
                    \log n+c(n).
\end{equation}
Thus the geometric correction uses the first comparison
at the order of the Fourier character, independently of
the level at which this character is represented.
\end{proposition}
\begin{proof}
For $p^A\Vert N$ and $t=v_p(l)$ the mean of $z^l$ over
primitive $p^a$th roots is $1$ for $a\le t$, $-1/(p-1)$
for $a=t+1$ and zero otherwise. This follows by subtracting
the two complete character sums at levels $p^a,p^{a-1}$.
By \eqref{w:eq:jump} the contribution is $\log p$ times
the sum over $1\le a\le A$ of one minus this mean. If
$t<A$ this gives $(A-t+1/(p-1))\log p$. Otherwise it gives
zero, including when $l=0$. Sum over $p$.
\end{proof}

\subsection{The corrected operator on the inverse limit}

Set $K=\varprojlim_N\mu_N(\C)$ with transition maps
$P_k:\mu_{kN}\to\mu_N$. In this subsection $K$ denotes
this compact group. The chosen exponentials identify it
with $\widehat\Z$ with Haar probability measure. The characters
$\chi_x$ for $x=l/N\in\Q/\Z$ are $z_N^l$ at level $N$.
Let $n(x)$ be the order of $x$ and let $\mathsf P_j$ denote the
orthogonal projector onto characters with $j\mid n(x)$.
These are the spectral counterparts of the coordinate
projectors in Section~\ref{w:sec:intersection}.

\begin{theorem}\label{w:th:corrected}
On locally constant functions the averaged operator decomposes as
\begin{equation}\label{w:eq:corrected}
 L_{\rm av}=H+C,\qquad
 H=\sum_{j>1}\log\norm{\epsilon_j}_{\beta(1)}\,\mathsf P_j,\qquad
 C=\sum_p\frac{\log p}{p-1}\mathsf P_p .
\end{equation}
All three sums or operators are compatible with pullback.
Both $L_{\rm av}$ and $H$ have positive self-adjoint closures
with compact resolvent and kernel the constants. The
restriction of $H$ to the $\widehat\Z^\times$-invariant
subspace has simple spectrum $\{\log n:n\ge1\}$.
On this subspace
\begin{equation}\label{w:eq:radialzeta}
       \operatorname{Tr}(e^{-sH})=\zeta(s),\qquad \Re s>1 .
\end{equation}
\end{theorem}
\begin{proof}
Every sum in \eqref{w:eq:corrected} acts finitely at a fixed
level. By \eqref{w:eq:oneequality} and the divisor identity,
$H\chi_x=(\log n(x))\chi_x$. The correction on the same
character is $c(n(x))$ by definition. Thus
\eqref{w:eq:avgspec} proves the assertion. The characters
give an orthonormal basis, since they do so at each level
and the functions factoring through finite levels are dense.
For each of the real diagonal operators, closure on finite
sums is multiplication on the domain of sequences whose
product with the multiplier is square summable, by truncation.
This is the self-adjoint multiplication operator. For the two
asserted compact resolvents, the multipliers tend to infinity
outside finite sets. At a given order $n$ the units act
transitively on the $\phi(n)$ characters, giving one unit
vector
\[
             v_n=\frac1{\sqrt{\phi(n)}}\sum_{n(x)=n}\chi_x
\]
in the invariant subspace. This proves simplicity there and
the convergent trace identity. On the whole space the trace
instead has multiplicity $\phi(n)$ and equals
$\zeta(s-1)/\zeta(s)$ for $\Re s>2$, by the Euler factors.
\end{proof}

There is also a description of the subtraction of $C$ in
the original variable. At level $N$ let $p^A\Vert N$.
Then $\mathsf P_p$ is identity minus averaging over the
subgroup $\mu_{p^A}$ by translation, as is seen on characters.
Consequently the corrected form has, for a quotient of
order $p^a$, $1\le a\le A$, the strictly positive weight
\begin{equation}\label{w:eq:correctedjump}
         \frac{\log p}{\phi(p^a)}
                   -\frac{\log p}{(p-1)p^A}
\end{equation}
in place of \eqref{w:eq:jump}. Other nontrivial quotients
have weight zero. This proves positivity after subtraction
directly on the torsion points. The correction belongs to
the averaged operator. No inequality obtained by subtracting
it from each individual complex form is implied.

\begin{proposition}\label{w:prop:forcing}
The correction $c(n)$ is the unique function of the set of
prime divisors of $n$ whose subtraction makes the averaged
eigenvalue additive under all products. On the invariant
subspace put $S_a v_n=v_{an}$. Then
\[
    S_aS_b=S_{ab},\qquad S_aS_a^*=\mathsf P_a,\qquad
    H S_a=S_a(H+\log a).
\]
Sending the $j$th basis vector of $\ell^2(\NN_{>0})$ to
$v_j$ intertwines the divided index inclusions of the graph
with these shifts, at the level of their index spaces.
\end{proposition}
\begin{proof}
If $q(n)=\log n+c(n)-b(n)$ is completely additive and $b$
depends only on prime support, compare $q(n^2)$ with $2q(n)$.
This gives $b(n)=c(n)$. The identities follow on the basis
and extend by the diagonal domain description. In particular
the additive eigenvalue is also
$\lim_{r\to\infty}\lambda_{\rm av}(n^r)/r$,
where $\lambda_{\rm av}(m)=\log m+c(m)$.
\end{proof}

The index space can be defined without a vector bundle
completion. The counting basis consists of the individual
summands of \eqref{w:eq:kghost}, distinguished by the projectors
of Section~\ref{w:sec:intersection}. The map $j\mapsto aj$
on indices is the map on summands for $\partial_a$.
These shifts differ from pullback by the power endomorphism
on $K$, which sends $\chi_x$ to $\chi_{ax}$ and reduces
order $n$ to $n/\gcd(n,a)$. Here we keep the indices even
of acyclic complexes. This
construction gives no equivalence between a derived category
of sheaves and a category of Hilbert spaces.

The spectrum and trace in \eqref{w:eq:radialzeta} are familiar
from the Bost--Connes system \cite{BCon,CCM}. The calculation
here realizes that diagonal Hamiltonian using the Euler form
of the full power divisors and the conormal index. A heat
trace in its half-plane of absolute convergence gives no
restriction on the zeros of its analytic continuation.

\secmark{From finite jet indices to the prime trace}{Finite jets and the prime trace}\label{sec:tracebridge}

The order filtration and the spectral calculation arise from
different descent problems. We now compare them without a
limiting definition of the discriminant. We then apply the
comparison to all finite truncations of a graph.

\subsection{Two orders at each prime}

For a fixed $m$ let $F_m=\Q(\zeta_m)$, $B_m=\Z[\zeta_m]$,
$Q_m=U_m^0(B_m,B_m)$ and $I_n(m)=[B_m:R_n(F_m)]$.
The integer $n$ here denotes the order of the infinitesimal
neighbourhood. On the other hand $m$ indexes a primitive
divisor, or equivalently the order of a Fourier character.
Define
\[
  D(m)=\sum_{p\mid m}\frac{v_p(I_{p^2}(m))-2v_p(I_p(m))}
                                  {(p-1)^2}\log p,\qquad
  A(m)=\frac{D(m)+\log|Q_m|}{\phi(m)} .
\]

\begin{theorem}[Finite recovery of the spectrum]\label{th:jettrace}
For every $m\ge1$ we have
\[
 D(m)=\log|\operatorname{disc} F_m|,\qquad
 A(m)=\log m,\qquad
 L_{\rm av}v_m=\left(A(m)+\frac{\log|Q_m|}{\phi(m)}\right)v_m .
\]
In particular, for $k>1$ and $mk\mid N$,
\begin{equation}\label{eq:oddjet}
 \frac{\log|U_N^1(B_m,B_{mk})|}{\phi(m)}
              =\sum_{a\mid k}\mu(k/a) A(a).
\end{equation}
The correction passing from $L_{\rm av}$ to $H$ subtracts
one copy of the even index.
\end{theorem}
\begin{proof}
Fix $p\mid m$. Write $d_p=v_p(|\operatorname{disc}F_m|)$
and let $\rho_p$ be the rank outside the inertia invariants
of Section~\ref{c:sec:orderdisc}. At the two orders in question
\eqref{c:eq:orderpk} gives
\[
 \begin{pmatrix}v_p(I_p(m))\\v_p(I_{p^2}(m))\end{pmatrix}
 =
 \begin{pmatrix}p-1&-1\\p^2-1&-2\end{pmatrix}
 \begin{pmatrix}d_p\\ \rho_p\end{pmatrix}.
\]
The determinant is $(p-1)^2$. Subtract twice the first
row from the second. This also proves divisibility of the
numerator in $D(m)$, including the boundary case $p=2$.
There is no ramification outside the primes of $m$.
Proposition~\ref{w:prop:crossperiod} gives
$|Q_m|\,|\operatorname{disc} F_m|=m^{\phi(m)}$, proving
\eqref{main:finite}. The eigenvalue statement follows from
Proposition~\ref{w:prop:avgspec}. Finally the right hand side of
\eqref{eq:oddjet} is the Möbius inverse of $\log k$, and
the left hand side has this value by
\eqref{w:eq:branchExt} and \eqref{w:eq:orbnorm}.
\end{proof}

\begin{example}[The first ramified quadratic level]
For $m=3$ we have $B_3=\Z[\zeta_3]$,
$\rho_3=d_3=1$ and $v_3(I_3(3))=1$, $v_3(I_9(3))=6$.
Thus $(6-2)/4=1$. The even group has order $3$ since
$3/(\zeta_3\Phi'_3(\zeta_3))$ has absolute norm $3$.
Both terms in $\phi(3)A(3)$ are $\log3$. In the off-diagonal
calculation from $3$ to $12$ the group is $B_3/2B_3$.
Its order is $4$, giving $\log 2$ after division of the
logarithm by $\phi(3)$. Thus the fourth ghost has degree $\log 2$
also when based at a primitive third root.
\end{example}

For a comparison in degree four take $m=5$ or $10$.
Both give the field $\Q(\zeta_5)$. Formula~\eqref{c:eq:orderpowers}
gives three nontrivial elementary divisors, each $5^3$ at
order $5$ and each $5^{22}$ at order $25$. Thus the recovered
discriminant exponent is $(66-2\cdot9)/16=3$ in either presentation.

\subsection{A decreasing family of operators}

Work on the radial Hilbert space with orthonormal basis $v_m$ of
Theorem~\ref{w:th:corrected}. Write $\Pi_m$ for the orthogonal
projection onto $\C v_m$. Distinguish it from the divisibility
projection $\mathsf P_m$, whose range is the closed span of all
$v_{am}$. Put $\lambda_j=\log\norm{\epsilon_j}_{\beta(1)}$ for
$j>1$. We can also obtain $\lambda_j$ from \eqref{eq:oddjet}.
On the finite span of the basis set
\begin{equation}\label{eq:truncop}
 D_N=H-\sum_{2\le j\le N}\lambda_j(\mathsf P_j-\Pi_j),
 \qquad D_\infty=\sum_{j>1}\lambda_j\Pi_j.
\end{equation}
The subtraction excludes the diagonal occurrence $j=m$
when acting on $v_m$. This is the distinction between the
graph displacement at finite order and the full divisor sum.
To compare the operators with the graph coefficients put
\[
  G_N(s)=\sum_{m\ge2}\frac{\log g_{N,m}}{m^s}\qquad(\Re s>1).
\]
The series converges absolutely by \eqref{eq:trunc}.

\begin{theorem}[Truncated content and trace convergence]\label{th:tracelimit}
Take $g_{N,1}=1$. The operators have positive self-adjoint
closures, with
\[
 D_Nv_m=(\log g_{N,m})v_m,\qquad
 0\le D_\infty\le D_{N+1}\le D_N\le H .
\]
The inequalities hold as quadratic forms. On $\operatorname{Dom}H$
the operators converge pointwise in Hilbert norm to $D_\infty$.
For real $\sigma>1$ one has the exact trace-norm estimate
\begin{equation}\label{eq:traceerror}
 \big\|(D_N-D_\infty)e^{-\sigma H}\big\|_1
    =(\zeta(\sigma)-1)\sum_{j>N}\Lambda(j)j^{-\sigma}.
\end{equation}
For complex $s$ with $\Re s>1$ this gives
\begin{align}
  \operatorname{Tr}(D_Ne^{-sH})&=G_N(s),\label{eq:heatG}\\
  \operatorname{Tr}(D_\infty e^{-sH})
    &=\frac{\operatorname{Tr}(H e^{-sH})}
            {\operatorname{Tr}(e^{-sH})}
      =-\frac{\zeta'(s)}{\zeta(s)} .\label{eq:heatLambda}
\end{align}
\end{theorem}
\begin{proof}
On $v_m$ the difference $\mathsf P_j-\Pi_j$ is the indicator
of $j$ being a proper divisor of $m$. Now use
\eqref{eq:trunc}. More precisely, Theorem~\ref{th:conductor}
identifies $\exp(\langle D_Nv_m,v_m\rangle)$ for $m>1$
with the index $[\Z:\mathfrak f_{N,m}]$. The drop on passing
from $D_{N-1}$ to $D_N$ is exactly the logarithm of the
quotient in \eqref{eq:condjump}. The remaining weight at infinity is
$\Lambda(m)$, with $\Lambda(1)=0$. Taking maximal multiplication
domains gives the closures, since finite truncations approximate
in the graph norms. The eigenvalues decrease to the indicated
limit and are bounded by $\log m$. This proves the form
inequalities and convergence on $\operatorname{Dom}H$ by
dominated convergence.

For real $\sigma>1$ the diagonal of the difference after
multiplication by the heat operator is nonnegative. Its sum
can be taken in either order. The contribution for $j>N$ is
$\Lambda(j)\sum_{a\ge2}(aj)^{-\sigma}$. This proves
\eqref{eq:traceerror}. The same sum with $\sigma=\Re s$
bounds the error for complex $s$, locally uniformly on the
given half-plane. Summing the diagonal entries gives
\eqref{eq:heatG}. Finally
$\sum_{m\ge1}(\log m)m^{-s}=\zeta(s)\sum_j\Lambda(j)j^{-s}$
by absolute convergence and the divisor identity. Differentiating
\eqref{w:eq:radialzeta} proves \eqref{eq:heatLambda}.
\end{proof}

\subsection{Rotation projectors on the radial space}

The integral idempotents of Section~\ref{sec:conductor} pick out
the Euler factors on precisely the space used for the trace.
For this calculation we work over $\Z_{(p)}\subset\Q$, so that
no map from a completed $p$-adic coefficient field to $\C$
is needed. On the finite span of the $v_m$ define
$\pi(F)v_m=\chi_m(F)v_m$. This is a ring action since the
ghost maps are homomorphisms. A bounded ghost sequence gives
a bounded operator. In particular
\[
 \pi(V_d)=d\,\mathsf P_d,\qquad
 \pi(E_{u,a})v_m=p^a\ind_{\{m=up^j,\ j\ge a\}}v_m
                     \quad(p\nmid u).
\]
The rotation norm in Section~\ref{sec:conductor} is the pullback
of a determinant norm. In the finite free extension
$R[[x]]\to R[[z]]$, $x\mapsto z^d$, the determinant of
multiplication by $F(z)$ pulls back to
$\prod_{\zeta^d=1}F(\zeta z)$. One can check this after
splitting the generic fibre for polynomial $F$ with universal
coefficients and then pass to the limit by continuity of the
determinant. This is the norm operation of \eqref{w:eq:archpush}
in the power coordinate, before the change of metric.

\begin{proposition}\label{prop:radialblocks}
For a prime $p$ the projections $\pi(E_{u,0})$ are orthogonal
with strong sum the identity. Their ranges are the translates by
$S_u$ of the range for $u=1$. For $\Re s>0$ the trace on
each such range is
\[
 \operatorname{Tr}\left(e^{-sH}\big|_{\operatorname{im}\pi(E_{u,0})}\right)
                 =\frac{u^{-s}}{1-p^{-s}} .
\]
For a finite set of primes $S$ let $R_S$ be the strong product
of $1-\mathsf P_\ell$ over primes $\ell\notin S$. With the
two traces taken on its range, one has
\begin{align*}
 \operatorname{Tr}_{R_S}(e^{-sH})
   &=\prod_{p\in S}(1-p^{-s})^{-1},\\
 \operatorname{Tr}_{R_S}(D_\infty e^{-sH})
   &=\sum_{p\in S}\frac{\log p}{p^s-1}
     =\frac{\operatorname{Tr}_{R_S}(H e^{-sH})}
             {\operatorname{Tr}_{R_S}(e^{-sH})}.
\end{align*}
\end{proposition}
\begin{proof}
The diagonal formulas give the orthogonal decomposition by
the unique expression $m=up^j$. The shift identity follows
from Proposition~\ref{w:prop:forcing}. Summing the geometric
series gives the first trace. Finite products of the indicated
complementary projections have norm at most one and stabilize
on every basis vector, hence converge strongly. They retain
exactly the integers supported on $S$. For $S=\{p\}$ this is
the rotation projector $\pi(E_{1,0})$. In general unique
factorization gives the product formula. The diagonal of
$D_\infty$ retains only positive powers of individual primes,
giving the sum. Logarithmic differentiation of the finite
product gives the quotient. All the series in this calculation
converge absolutely on $\Re s>0$ for fixed $S$.
\end{proof}

The distinction between retaining a whole block and retaining
one coordinate is integral. At level $m$ the projector onto
$v_m$ on the first $m$ coordinates needs the multiplier $m$
over $\Z$, by \eqref{eq:cond} at $N=1$ and restriction to the
divisors of $m$. Indeed those divisors already force the
multiplier, and $V_m$ attains it even on the full truncation.
For the individual coordinate $up^a$ in the infinite
$p$-typical block the least nonnegative exponent $b$ with
$p^b\Pi_{up^a}$ in the image over $\Z_{(p)}$ is $a+1$.
The congruence at the next ghost forces this, and
$p E_{u,a}-E_{u,a+1}$ attains it in Witt additive notation.

\subsection{The explicit formula as a test of the limit}

For a smooth compactly supported $f$ on $\R$ put
$R_f(u)=\int f(x+u)\overline{f(x)}\,dx$. Since $R_f$ has
compact support, $R_f(H)$ has finite rank. The prime term of
\eqref{w:eq:primeW} is exactly
\begin{equation}\label{eq:Weiltrace}
  \mathcal P(f)=2\Re\operatorname{Tr}
                    \big(D_\infty e^{-H/2} R_f(H)\big).
\end{equation}
Indeed this is the diagonal sum on $v_m$. The least truncation
required to evaluate it is determined by the first multiple
of each prime power beyond that prime power itself.

\begin{addedprop}[Optimal cutoff for the prime trace]\label{prop:tracecutoff}
For $L>0$ put
\[
 N_*(L)=\max\big(\{1\}\cup
           \{p^a:p\text{ prime},\ a\ge1,\ 2p^a<e^L\}\big).
\]
Among integers $N\ge1$, the replacement of $D_\infty$ by
$D_N$ in \eqref{eq:Weiltrace} is valid for every smooth test
of support diameter at most $L$ exactly when $N\ge N_*(L)$.
\end{addedprop}
\begin{proof}
The autocorrelation vanishes for $|u|\ge L$, including the
endpoints since overlap there has measure zero. By
\eqref{eq:truncop} the change in the trace expression is
\[
 2\Re \sum_{\substack{j>N,\ k\ge2\\kj<e^L}}
      \frac{\Lambda(j)}{\sqrt{kj}}\,R_f(\log(kj)).
\]
Only prime powers $j$ contribute. The restriction $k\ge2$
comes from the subtraction of $\Pi_j$ from $\mathsf P_j$.
The sum is empty on the support of $\Lambda$ for
$N\ge N_*(L)$. If $N<N_*(L)$, take a smooth nonnegative
function supported on $[0,L]$ and strictly positive on its
interior. Every term is nonnegative, and the term
$j=N_*(L)$, $k=2$ is strictly positive.
\end{proof}

The finite spectral cutoff justifies this equality at
$1/2$ without analytic continuation. The estimate
\eqref{eq:traceerror} requires $\sigma>1$. Neither that bound
nor the positivity of $D_N$ controls the real part of an
arbitrary autocorrelation or the Archimedean contribution.
The next sections treat those terms directly.

\secmark{The matrix of prime power ratios}{Prime power ratios}\label{w:sec:matrix}

Fix an integer $N\ge1$ and put $L=\log N$. On the integers
from $1$ to $N$ join $m$ to $mk$ whenever $k>1$ is a prime
power and $mk\le N$. The symmetric matrix of interest is
\begin{equation}\label{w:eq:matdef}
 (R_N)_{m,mk}=(R_N)_{mk,m}=\frac{\Lambda(k)}{\sqrt k}
       \qquad(k>1,\ mk\le N),
\end{equation}
with all other entries zero. Equivalently this is the
compression to $v_1,\ldots,v_N$ of the bounded operator
\[
   \sum_{2\le k\le N}\frac{\Lambda(k)}{\sqrt k}(S_k+S_k^*)
\]
of Proposition~\ref{w:prop:forcing}. The normalization $k^{-1/2}$
is the one that occurs in the explicit formula on the
logarithmic axis. All edges can be read on the same finite
flat scheme $\mu_Q$ over $\Z$. Indeed take $Q=\lcm(1,\ldots,N)$,
so that all the indices divide $Q$. The Euler pairing gives
\[
           -\chi_Q(B_m,B_{mk})=\phi(m)\Lambda(k)
                \qquad(k>1,\ mk\le N).
\]
We first identify the Dirichlet form that occurs with these
edge weights, then estimate the largest eigenvalue.

\subsection{The form on the divisor graph}

For $x\ge1$ put
\[
 A(x)=\sum_{k\le x}\frac{\Lambda(k)}{k},\qquad
 \delta(x)=\log x-A(x),\qquad x_m=N/m .
\]
For $a\in\C^N$ write $b_m=\sqrt m\,a_m$. From here on $b_m$
is a rescaled vector entry. The cyclotomic value previously
denoted by $b_j=\Phi_j(1)$ enters the coefficients through
$\Lambda(j)=\log\Phi_j(1)$ for $j>1$.
The Dirichlet form $E_N$ and the matrix satisfy
\begin{equation}\label{w:eq:matform}
\begin{split}
 E_N(b)
 &=\sum_{\substack{mk\le N\\ k>1}}
      \frac{-\chi_Q(B_m,B_{mk})}{mk\,\phi(m)}\,|b_{mk}-b_m|^2
   =\sum_{mk\le N}\frac{\Lambda(k)}{mk}|b_{mk}-b_m|^2,\\
 L\norm{a}_2^2-a^*R_Na
 &=E_N(b)+\sum_{m\le N}|a_m|^2\delta(x_m).
\end{split}
\end{equation}
For the second identity expand the squares. The $|b_{mk}|^2$
terms contribute $\sum_n|a_n|^2\log n$ by the divisor identity
$\sum_{k\mid n}\Lambda(k)=\log n$. The $|b_m|^2$ terms
contribute $\sum_m |a_m|^2 A(x_m)$, and the cross terms
give $-a^*R_Na$. Thus the diagonal correction measures the
effect of the cutoff $mk\le N$.

\begin{lemma}\label{w:lem:matdelta}
For every real $x\ge1$ one has $\delta(x)\ge0$, with equality
only at $1$.
\end{lemma}
\begin{proof}
It suffices to check integers since $A$ is constant between
successive integers. We use the elementary estimate
\begin{equation}\label{w:eq:matcheb}
   \Psi(t)=\sum_{k\le t}\Lambda(k)
            \le 2t\log 2-\log t-1\qquad(t\ge1).
\end{equation}
For integers $1\le n\le8$ one checks
$3n\,\lcm(1,\ldots,n)\le4^n$, which suffices since
$\Psi(n)=\log\lcm(1,\ldots,n)$. For larger $n$,
\[
 \Psi(n)-\Psi(\lceil n/2\rceil)
            \le \log\binom{n}{\lfloor n/2\rfloor}.
\]
Indeed each prime power in the difference contributes one
to the corresponding prime exponent in the factorial ratio.
The binomial coefficient is at most $2^{n-1}$ for even $n$
and $2^{n-2}$ for odd $n\ge9$. The central coefficient divided
by $2^n$ decreases along each parity, starting at $1/2$ for
$n=2$ and $126/512$ for $n=9$. Induction now gives
\eqref{w:eq:matcheb}, since $\log(n/\lceil n/2\rceil)\le\log 2$.
The right side is increasing, which gives the real bound.

For an integer $M\ge2$ write $\{y\}$ for the fractional part.
The divisor identity yields
\[
 M A(M)=\log(M!)+\sum_{k\le M}\Lambda(k)\{M/k\}
   \le \log(M!)+M\int_{M/2}^M\frac{\Psi(t)}{t^2}\,dt .
\]
The integral with its prefactor weights each $\Lambda(k)$
by $\min(1,M/k-1)$. Concavity of $\log t$ gives
$\log(M!)\le M\log M-M+1+\tfrac12\log M$ by the trapezoid
rule. Inserting \eqref{w:eq:matcheb} and integrating gives
\[
 M\big(A(M)-\log M\big)
  \le -(1-2\log^2 2)M-\tfrac12\log M+2\log 2-1<0 .
\]
The last expression decreases with $M$ and is negative at
$2$, since
\[
  \log 2=2\sum_{r\ge0}\frac{3^{-2r-1}}{2r+1}
       <\frac23+\frac{2}{81}\sum_{s\ge0}9^{-s}=\frac{25}{36}.
\]
\end{proof}

\subsection{The largest eigenvalue}

Write $\gamma$ for Euler's constant and use the convention
$\gamma_1=\lim_{M\to\infty}
(\sum_{n\le M}(\log n)/n-\tfrac12\log^2 M)$ for the first
Stieltjes constant.

The error in the weighted prime sum will enter twice, first
through its average and then through its mean square. Put
\[
        g(x)=A(x)-\log x+\gamma=\gamma-\delta(x).
\]
The estimates of Fiori, Kadiri and Swidinsky
\cite[(1.5) and Corollary~1.4]{FKS} for $\Psi$ give more than
the decay needed here by partial summation. We give a direct
argument to specify the analytic input to the matrix calculation.

\begin{addedlemma}\label{w:lem:primeweightdecay}
For every fixed $B>0$ one has
$g(x)=O_B((1+\log x)^{-B})$ for $x\ge1$.
\end{addedlemma}
\begin{proof}
\smallhead{A narrow zero-free strip}
Take $T$ large and set $D=\log(2T)$ and $u=cD^{-9}$ with
$0<c<1$ an absolute constant to be chosen. For $\Re s>0$ and
integer $M\ge1$, partial summation gives the continuation
\[
 \zeta(s)=\sum_{n\le M} n^{-s}+\frac{M^{1-s}}{s-1}
                -s\int_M^\infty\{y\}y^{-s-1}\,dy .
\]
In particular the constant term at $1$ is $\gamma$, by letting
$M$ increase after subtracting the pole. For $s=\sigma+it$,
$|\sigma-1|\le u$ and $3\le |t|\le 2T$, take $M=\lceil 2T\rceil$.
Since $M^u$ is bounded, the finite sum is $O(D)$ and the two
remaining terms are $O(1)$. Differentiation costs at most one
additional factor $D$, so $|\zeta'(s)|\ll D^2$.

For $\sigma>1$ the logarithm of the Euler product and
$3+4\cos v+\cos(2v)=2(1+\cos v)^2\ge0$ give
\[
  \zeta(\sigma)^3|\zeta(\sigma+it)|^4
                     |\zeta(\sigma+2it)|\ge1 .
\]
At $\sigma=1+u$, for $3\le |t|\le T$, this yields
$|\zeta(1+u+it)|\gg u^{3/4}D^{-1/4}=c^{3/4}D^{-7}$.
The change along the horizontal segment of length $2u$ is
$O(cD^{-7})$. Choosing $c$ small therefore gives a lower
bound $\gg D^{-7}$ throughout the strip at these heights.
For each fixed $t\ne0$ the product inequality also excludes a
zero at $1+it$, since the left side would tend to zero as
$\sigma\downarrow1$. Compactness
and the simple pole now cover $|t|\le3$ for all large $T$.
Thus in the rectangle $|\sigma-1|\le u$, $|t|\le T$ there
are no zeros and
\[
       \left|\frac{\zeta'(s)}{\zeta(s)}\right|
               \ll D^9+|s-1|^{-1}\qquad(s\ne1).
\]

\smallhead{The weighted sum}
Set $X=\lfloor x\rfloor+1/2$, $\ell=\log X$,
$\alpha=1/\ell$ and $T=\ell^{B+4}$. For large $x$ we have
$0<\alpha<u$. For $y>0$, $y\ne1$, the truncated kernel satisfies
\[
 \frac{1}{2\pi i}\int_{\alpha-iT}^{\alpha+iT}
                  \frac{y^z}{z}\,dz
   =\ind_{\{y>1\}}+
      O\left(y^\alpha\min\left(1,\frac1{T|\log y|}\right)\right).
\]
Indeed close the segment by a semicircle centred at $\alpha$,
to the left for $y>1$ and to the right for $y<1$. On the arc
$|z|\ge T-\alpha$ and the remaining exponential factor is
$\exp(-T|\log y|\sin\theta)$ for $0\le\theta\le\pi$.
Use $\sin\theta\ge 2\theta/\pi$ on the first half and reflect.

Apply the kernel with $y=X/k$, weighted by $\Lambda(k)/k$.
For $X/2<k<2X$ the total error is
$O((\ell/T)\sum_{X/2<k<2X}|X-k|^{-1})=O(\ell^2/T)$
since the distances are half-integers. Outside this range use
$X^\alpha=e$ and
$\sum_{k\ge1}\Lambda(k)k^{-1-\alpha}
=-\zeta'(1+\alpha)/\zeta(1+\alpha)=O(\ell)$.
Consequently
\[
 A(x)=\frac{1}{2\pi i}\int_{\alpha-iT}^{\alpha+iT}
         -\frac{\zeta'(1+z)}{\zeta(1+z)}
                       \frac{X^z}{z}\,dz+O(\ell^2/T).
\]
Move the line to $\Re z=-u$. The residue at zero is
$\ell-\gamma$ since the negative logarithmic derivative is
$1/z-\gamma+O(z)$. The horizontal integrals are $O(D^9/T)$
and the new vertical integral is $O(e^{-u\ell}D^{10})$, using
$\int_{-T}^T |{-u+it}|^{-1}\,dt\ll D$.
Each error is $O_B(\ell^{-B})$, and
$\ell=\log x+O(1/x)$.
\end{proof}

\begin{theorem}\label{w:th:matrix}
For every $N$ the largest eigenvalue $\lambda_N$ of $R_N$
satisfies $\lambda_N\le\log N$, strictly for $N>1$. As
$N\to\infty$ one has
\begin{equation}\label{w:eq:matasymp}
   \lambda_N=L-\gamma+\frac{\gamma^2+2\gamma_1}{L}
                    +o(1/L).
\end{equation}
The unit vector $a^{(0)}_n=(nH_N)^{-1/2}$, where
$H_N=\sum_{n\le N}1/n$, attains this expansion through
the displayed terms.
\end{theorem}
\begin{proof}
The finite bound follows from \eqref{w:eq:matform} and
Lemma~\ref{w:lem:matdelta}. Equality forces $b$ constant by
connectedness of the graph. For $N>1$ the term with $m=1$
then forces this constant to vanish. For the trial vector
the divisor identity gives
\begin{equation}\label{w:eq:mattrial}
 (a^{(0)})^*R_N a^{(0)}
   =\frac{2}{H_N}\sum_{n\le N}\frac{\log n}{n}
   =L-\gamma+\frac{\gamma^2+2\gamma_1}{L}+O(L^{-2}).
\end{equation}
Here $H_N=L+\gamma+O(1/N)$ and the error in the defining
limit for $\gamma_1$ is $O(L/N)$, by sum-integral comparison
on the decreasing tails.

\smallhead{Averaging at the upper end}
Take $a$ to be either the trial vector or a unit maximizing
vector, depending on $N$. Put $E=E_N(b)$.
By \eqref{w:eq:matform} and \eqref{w:eq:mattrial}, $E=O(1)$.
For a real function $h$ on $[1,\infty)$ put
\[
 V_h(a)=\sum_{m\le N}|a_m|^2 h(x_m),\qquad
 (Kh)(x)=(\log x)h(x)
        +\sum_{k\le x}\frac{\Lambda(k)}{k}h(x/k).
\]
If $|h(x)|\le C_h(1+\log x)^{-2}$ for all $x\ge1$,
then $K|h|$ is bounded.
Indeed the sum of $\Lambda(k)/k$ over each interval
$r\le\log(x/k)<r+1$ is bounded independently of $x$ and
the integer $r\ge0$, by \eqref{w:eq:matcheb}. We claim that
\begin{equation}\label{w:eq:mataverage}
          L V_h(a)=V_{Kh}(a)+O_h(\sqrt E+E).
\end{equation}
Split $L=\log x_n+\log n$ in the $n$th term. Expanding
$\log n$ by divisors gives the exact difference
\[
 L V_h(a)-V_{Kh}(a)
   =\sum_{mk\le N}\frac{\Lambda(k)}{mk}h(x_{mk})
               \big(|b_{mk}|^2-|b_m|^2\big).
\]
Writing $b_{mk}=b_m+(b_{mk}-b_m)$, the square of the
difference costs at most $\sup|h|\,E$. The mixed term is
bounded by $2\sqrt{E\,V_{K(h^2)}(a)}$ by Cauchy--Schwarz,
which proves the claim for every unit vector. In particular
$V_h(a)=O_h(1/L)$ whenever $E=O(1)$.
Taking $h$ to be the indicator of $[1,R]$ gives
\begin{equation}\label{w:eq:matboundary}
     \sum_{N/R\le m\le N}|a_m|^2=O_R(1/L)\qquad(R>1\ \text{fixed}).
\end{equation}

\smallhead{Iterating the average}
We record the precision with which $K$ replaces a function by
its integral. Write
\[
 I(f)=\int_1^\infty f(y)\,\frac{dy}{y},\qquad
 (Uf)(x)=\sum_{k\le x}\frac{\Lambda(k)}{k} f(x/k),
 \qquad Kf=(\log x)f+Uf .
\]
Consider real functions $f$ for which $f(e^t)=O_B((1+t)^{-B})$
for every $B>0$ and whose
total variation on $1\le x\le e^t$ grows at most polynomially
in $1+t$. This class contains $g$ by
Lemma~\ref{w:lem:primeweightdecay} and the monotonicity of $A$.
It is closed under products and multiplication by $\log x$.
We claim that it also contains $Uf-I(f)$ and $Kf-I(f)$
whenever it contains $f$.

Indeed for $x=e^t$ we have
\[
 (Uf)(e^t)=\int_{[0,t]}f(e^{t-v})\,dA(e^v).
\]
On $[0,t/2]$ both $dA(e^v)$ and $dv$ have mass $O(1+t)$,
while the integrand is $O_B((1+t)^{-B})$ for every $B$.
On $(t/2,t]$ the difference of the two measures is
$d(g(e^v))$. Its mass on every subinterval has the same rapid
bound, by the lemma, also with either endpoint included.
Partial summation therefore bounds the error of replacing
$dA(e^v)$ by $dv$ on this half by
\[
 O_B\left((1+t)^{-B}
      \left(\sup|f|+\operatorname{Var}_{[1,e^t]}f\right)\right).
\]
This bound follows first for step functions by telescoping
and then by uniform step approximation of functions of bounded
variation, retaining their values at jumps. The integral against
$dv$ over $[0,t]$ differs from $I(f)$ by a rapidly decreasing
tail. Finally
the variation of $Uf$ up to $e^t$ is at most
$A(e^t)(|f(1)|+\operatorname{Var}_{[1,e^t]}f)$, by extending $f$
by zero below $1$ in each summand. This proves the claim.

\smallhead{Energy of a maximizing vector}
Write $\Delta V_f=V_f(a)-V_f(a^{(0)})$ and
$D_f(a)=L V_f(a)-V_{Kf}(a)$. We have $D_f(a^{(0)})=0$.
With $h=Kg-I(g)$ the identity becomes
\[
      L\Delta V_g=\Delta V_h+D_g(a).
\]
For a unit maximizer, \eqref{w:eq:matform} gives
\[
  0\le \lambda_N-(a^{(0)})^*R_Na^{(0)}=\Delta V_g-E .
\]
As $E=O(1)$, applying \eqref{w:eq:mataverage} to $h$ gives
$\Delta V_h=O(L^{-1})$. Applying the error estimate to $g$
now gives
\[
 E\le \Delta V_g\ll L^{-2}+L^{-1}\sqrt E .
\]
Thus $E=O(L^{-2})$ and $\Delta V_g=O(L^{-2})$.
Together with \eqref{w:eq:mattrial} this proves
\eqref{w:eq:matasymp}.

In fact $I(g)=\gamma^2+2\gamma_1$. Indeed the trial vector
gives $L V_g(a^{(0)})=I(g)+V_h(a^{(0)})=I(g)+O(L^{-1})$.
On the other hand $V_g(a^{(0)})=(a^{(0)})^*R_Na^{(0)}-L+\gamma$
by \eqref{w:eq:matform}, so \eqref{w:eq:mattrial} gives the value.
\end{proof}

\subsection{The gain over the harmonic vector}

In the variables $b_m$ the trial vector is constant on every
edge. It incurs no energy. The first improvement comes from
varying $b_m$ near the cutoff, where the discrepancy $g(x_m)$
can be large. Its size is governed by the following integral.

\begin{addedthm}\label{w:th:matrixgain}
Let
\[
 C=\gamma^2+2\gamma_1,\qquad
 J=\int_1^\infty \big(A(x)-\log x+\gamma\big)^2\,\frac{dx}{x}.
\]
Then $0<J<\infty$ and
\[
 \lambda_N=L-\gamma+\frac{C}{L}
                   +\frac{J-\gamma C}{L^2}+O(L^{-3}).
\]
The normalized vector proportional to
$a^{(0)}_m(1+g(x_m)/L)$ attains this expansion.
Its gain over $a^{(0)}$ is $J/L^2+O(L^{-3})$.
\end{addedthm}
\begin{proof}
The integral converges by Lemma~\ref{w:lem:primeweightdecay}
and is positive since $g(x)=\gamma-\log x$ on $[1,2)$.
For any unit vector with $E=O(L^{-2})$,
\eqref{w:eq:mataverage} gives $V_f(a)=O_f(L^{-1})$ for every
$f$ in the class used above. With $h=Kg-I(g)$, apply this
estimate to $Kh-I(h)$. It gives
\[
  L\Delta V_h=\Delta V_{Kh-I(h)}+D_h(a)=O(L^{-1}).
\]
Consequently $\Delta V_g=D_g(a)/L+O(L^{-3})$.

Write $w_{mk}=\Lambda(k)/(mk)$, $d_{mk}=b_{mk}-b_m$,
$g_m=g(x_m)$ and sum over $mk\le N$. In $D_g(a)/L$ the terms
$w_{mk}g_{mk}|d_{mk}|^2/L$ contribute $O(E/L)=O(L^{-3})$.
Completing the square on each edge yields
\[
\begin{aligned}
 a^*R_Na-(a^{(0)})^*R_Na^{(0)}
 &=\Delta V_g-E\\
 &=\frac{V_{U(g^2)}(a)}{L^2}
   -\sum_{mk\le N}w_{mk}
      \left|d_{mk}-\frac{g_{mk}}{L}b_m\right|^2
   +O(L^{-3}).
\end{aligned}
\]
Here $V_{U(g^2)}(a)=J+O(L^{-1})$ because $U(g^2)-J$
belongs to our class. This proves the upper bound for the
gain, since the maximizing vector satisfies the energy bound.

For the converse take $b_m=c_N(1+g_m/L)$ with $c_N>0$
chosen to give $\norm{a}_2=1$ for large $N$.
Boundedness of $g$ gives $c_N^2 H_N=1+O(L^{-1})$.
The error on an edge is exactly
\[
 d_{mk}-\frac{g_{mk}}{L}b_m
       =-\frac{c_Ng_m}{L}\left(1+\frac{g_{mk}}{L}\right).
\]
Its weighted square sum is
$O(L^{-2}V_{Ag^2}(a^{(0)}))=O(L^{-3})$ by
\eqref{w:eq:mataverage}, since $A(x)\le\log x$.
Moreover $U(g^2)$ is bounded, so the weighted square sum of
$g_{mk}b_m/L$ is $O(L^{-2})$. The triangle inequality now
gives $E=O(L^{-2})$ for this vector too. The completed square
therefore gives the matching gain. Finally expanding the first
equality of \eqref{w:eq:mattrial} one term further gives
\[
   (a^{(0)})^*R_Na^{(0)}
   =L-\gamma+\frac{C}{L}-\frac{\gamma C}{L^2}+O(L^{-3}),
\]
which proves the stated expansion.
\end{proof}

The identity \eqref{w:eq:matform} extends to vectors $a_n$ in
a complex Hilbert space, with squared norms on the edges.
Expanding in an orthonormal basis of their span gives
\[
 2\operatorname{Re}\sum_{mk\le N}\frac{\Lambda(k)}{\sqrt k}
       \langle a_m,a_{mk}\rangle
       \le\lambda_N\sum_{n\le N}\norm{a_n}^2 .
\]
This allows different
test functions at the translates $\log n$ once the overlaps
have been reduced to exact integer ratios.

\secmark{Weil positivity on separated logarithmic intervals}{Weil positivity}\label{w:sec:weil}

The Euler form of Section~\ref{w:sec:energy} is defined on a
compact group. The Weil form for the zeta function lives on
the real line. The point of the matrix in
Section~\ref{w:sec:matrix} is that it occurs \emph{exactly}
in the latter problem for the supports below. Its diagonal
estimate alone would leave uncontrolled interactions between
different intervals at infinity. We bound those interactions
by the same divisor energy.

\subsection{Normalization and statement}

For $f\in C_c^\infty(\R,\C)$ write
\[
  \widehat f(t)=\int_\R f(x)e^{-itx}\,dx,\qquad
  R_f(u)=\int_\R f(x+u)\overline{f(x)}\,dx,\qquad
  M=\norm{f}_2^2 .
\]
We use the additive form of the classical explicit formula
and Weil's criterion \cite{WeilRef,CCWeil}. Put
\begin{align}
  {\cal P}(f)&=2\operatorname{Re}\sum_{k\ge2}
           \frac{\Lambda(k)}{\sqrt k}R_f(\log k),\label{w:eq:primeW}\\
  {\cal A}(f)&=2\operatorname{Re}
       \big(\widehat f(i/2)\overline{\widehat f(-i/2)}\big)
    +\int_\R\left(\operatorname{Re}\psi(1/4+it/2)-\log\pi\right)
                    |\widehat f(t)|^2\,\frac{dt}{2\pi},\label{w:eq:infW}\\
  {\cal W}(f)&={\cal A}(f)-{\cal P}(f).\label{w:eq:Weilform}
\end{align}
Thus the pole contribution belongs to $\mathcal A$. The
factor $\log\pi$ corresponds to the completed factor
$\pi^{-s/2}\Gamma(s/2)$. More explicitly, writing
$z_\rho=(\rho-\tfrac12)/i$ for the nontrivial zeros with
multiplicity, the formula is
\begin{equation}\label{w:eq:zeroside}
 \mathcal W(f)=\sum_\rho\widehat f(z_\rho)\,
                   \overline{\widehat f(\overline{z_\rho})}.
\end{equation}
Here $\psi=\Gamma'/\Gamma$. The conjugation in the second
factor is essential when $z_\rho$ is nonreal. We give the
argument, including the converse with two moments, to specify
exactly which normalization and which test space enter our
interval estimates.

\smallhead{Continuation and the contours}
Put $Z(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$ and
$\vartheta(x)=\sum_{n\in\Z}e^{-\pi n^2x}$. The Fourier series
of the periodized Gaussian at zero gives
$\vartheta(x)=x^{-1/2}\vartheta(1/x)$, since the coefficient
at $n$ is $x^{-1/2}e^{-\pi n^2/x}$. Splitting the Mellin
integral of $(\vartheta-1)/2$ at $1$ therefore gives
\[
 Z(s)=\frac{1}{s(s-1)}
  +\frac12\int_1^\infty(\vartheta(x)-1)
                (x^{s/2}+x^{(1-s)/2})\,\frac{dx}{x}.
\]
It follows that $Z(1-s)=Z(s)$ and that
$\Xi(s)=s(s-1)Z(s)$ is entire with $\Xi(0)=1$. On
$|s|\le R$, $R\ge2$, its logarithmic maximum is
$O(R\log R)$, by the exponential bound on $\vartheta(x)-1$
and integration of $e^{-\pi x}x^{(R+1)/2}$. Jensen's
formula on the disc of radius $2R$ bounds the number of zeros
in the smaller disc by $O(R\log R)$. They are the nontrivial
zeros, counted with multiplicity, by the Euler product, the
symmetry and the nonvanishing on $\Re s=1$ proved in
Lemma~\ref{w:lem:primeweightdecay}.

For clarity, the following elementary estimate suffices on
the horizontal sides. Take $T$ large and a radius
$4T<R<5T$ avoiding the zeros. Divide $\Xi$ by the product of
the factors $R(s-\rho)/(R^2-\bar\rho s)$ for $|\rho|<R$.
The quotient has a holomorphic logarithm $g$ on the disc,
with $\Re g\le C R\log R$ by the boundary values and
$\Re g(0)\ge0$. The Poisson formula for the nonnegative
harmonic function $C R\log R-\Re g$ gives
$|g'|=O(\log R)$ on $|s|\le R/2$ by differentiating its
kernel, whose derivatives there are $O(1/R)$ against normalized
angle measure. Logarithmic differentiation of the factors gives
\[
 \frac{\Xi'}{\Xi}(s)
       =\sum_{|\rho|<R}\frac1{s-\rho}+O(\log R)
        \qquad(|s|\le R/2)
\]
away from the zeros, since each reflected pole contributes
$O(1/R)$. Choose $T'\in[T,T+1]$ at distance at least
$T^{-2}$ from all the ordinates and their negatives in this
sum. The excluded lengths total $O(\log T/T)$. Thus $Z'/Z$
has at most polynomial growth on the segments at heights
$\pm T'$ between $-1$ and $2$.

\smallhead{The explicit formula}
Put $H(z)=\widehat f(z)\overline{\widehat f(\bar z)}$ and
$D(s)=H((s-\tfrac12)/i)$. These transforms have rapid decay
in their respective horizontal and vertical strips of bounded
width by repeated integration by parts. The zero sum in
\eqref{w:eq:zeroside} is absolutely convergent. Integrate
$D(s)Z'(s)/Z(s)$ on the rectangles just constructed, use the
symmetry on the left side, and let the heights tend to infinity.
The residues at the two poles have negative sign, giving
\[
 \sum_\rho D(\rho)=D(0)+D(1)+
 \frac1{2\pi i}\int_{\Re s=2}
       \big(D(s)+D(1-s)\big)\frac{Z'}{Z}(s)\,ds .
\]
The two evaluations give the pole contribution in
\eqref{w:eq:infW}. Move the integral of
$\tfrac12(\psi(s/2)-\log\pi)$ to $\Re s=1/2$.
There are no intervening poles and the logarithmic growth
bound follows from the integral for $\log z-\psi(z)$ in
Lemma~\ref{w:lem:localpole}. Changing $t$ to $-t$ in one
term gives the multiplier of \eqref{w:eq:infW}.
For $\zeta'/\zeta$ expand $-\sum_{k\ge2}\Lambda(k)k^{-s}$
on the original line. Absolute convergence permits integration
term by term. For each fixed $k$ move the integral to the
middle line. Fourier inversion of $H(t)=|\widehat f(t)|^2$
gives $k^{-1/2}(R_f(-\log k)+R_f(\log k))$ for the two
transforms against $k^{-s}$. Only finitely many of these
terms survive. This gives $-\mathcal P(f)$ and proves
\eqref{w:eq:zeroside}.

\smallhead{The two global conditions}
If every $z_\rho$ is real, the sum is nonnegative. Conversely
suppose $z=z_\rho$ is nonreal. Then $\bar z$ has the same
multiplicity $m$ by the two symmetries. Take a smooth compactly
supported function of integral one and dilate it to have
sufficiently small support about zero. Its transform is then
nonzero at $z,\bar z$. By polynomial interpolation multiply
that transform by a polynomial to get a transform $H_0$
with value $1$ at $z,\bar z$ and zero at $\pm i/2$.
There are only finitely many other zero frequencies $w$ with
$|H_0(w)|\ge1/2$. Choose a polynomial $P$ vanishing on them
with $P(z)=1$ and $P(\bar z)=-1$. For each integer $j\ge1$,
$P H_0^j$ is the Fourier transform of a compactly supported
smooth function by differentiation and convolution. Both pole
moments vanish. In \eqref{w:eq:zeroside} the chosen pair
contributes $-2m$. Every other term tends to zero and the
sum of the remaining terms tends to zero by rapid decay in
the strip and the zero count above. Indeed a term vanishes
if either frequency is exceptional, and otherwise both
factors $H_0$ have modulus less than $1/2$.
This proves the converse of the Weil criterion with the
two moment conditions, as in \cite[Proposition C.1]{CCWeil}.
The supports can grow with $j$.

The weights in \eqref{w:eq:primeW} occur in
\eqref{w:eq:radialenergy} and the gamma multiplier in
\eqref{w:eq:complexarch}. The following theorem is uniform
in the diameter of a particular disconnected support.

\begin{theorem}\label{w:th:packet}
Let $N\ge1$ and $0<h\le 1/(16N)$. Let $f$ be supported in
a common translate of
\[
              \bigcup_{n=1}^N [\log n,\log n+h] .
\]
There are no restrictions on its moments or on the relations
between its restrictions to different intervals. Write
$f_n$ for these restrictions translated back to $[0,h]$,
put $b_n=\sqrt n\, f_n$, and use $E_N$ of
\eqref{w:eq:matform} with coefficients in $L^2[0,h]$. Then
\begin{equation}\label{w:eq:packbound}
   \mathcal W(f)\ \ge\ \tfrac13\norm{f}_2^2
                                    +\tfrac34 E_N(b).
\end{equation}
\end{theorem}

The interval length tends to zero as the range of centres
grows. The problem differs from fixing one window and
allowing all functions on that window, as for example
in \cite{Chuk}. No verification of zeros is used.

\subsection{Exact prime overlaps and an upper-end estimate}

We can drop the common translation by \eqref{w:eq:primeW}--\eqref{w:eq:infW}.
Even for $h\le\log(1+1/N)$ the only overlapping terms
in $R_f(\log k)$ have centres $\log m$ and $\log(mk)$.
Indeed two different positive integers, one of them
at most $N$, have logarithms at distance at least
$\log(1+1/N)$. An endpoint overlap has measure zero.
The intervals themselves are disjoint up to endpoints.
Consequently
\begin{equation}\label{w:eq:packetprime}
   (\log N) M-\mathcal P(f)
      = E_N(b)+\sum_{n\le N}\delta(N/n)\norm{f_n}_2^2
      \ge E_N(b).
\end{equation}
For $H_N=\sum_{m\le N}1/m$ a second estimate will be useful,
\begin{equation}\label{w:eq:packetmass}
     B_*=\frac{H_N}{N}\sum_{n\le N}\norm{b_n}_2^2
           \ \le\ 2 E_N(b)+(1+4\log 2) M.
\end{equation}
Indeed, by $\log n=\sum_{k\mid n}\Lambda(k)$,
\[
 \frac1N\sum_{n\le N}(\log n)\norm{b_n}_2^2
   \le 2E_N(b)+\frac2N\sum_{m\le N}\Psi(N/m)\norm{b_m}_2^2 .
\]
Use $\norm{b_{mk}}^2\le2\norm{b_{mk}-b_m}^2+2\norm{b_m}^2$
and $1/N\le1/(mk)$ in the first term. Apply
\eqref{w:eq:matcheb} in the second. Finally
$H_N-\log n\le1+\log(N/n)\le N/n$, which proves
\eqref{w:eq:packetmass}.

\subsection{The archimedean kernel including the poles}

For $u>0$ put
\[
           w(u)=\frac{2}{e^{2u}-1},\qquad
           k(u)=w(u)e^{-u/2}.
\]
The following identity incorporates the pole contribution
before any estimates are made,
\begin{equation}\label{w:eq:packetkernel}
\begin{split}
 \mathcal A(f)={}&-(\gamma+\log\pi)M+
         \int_0^\infty w(u)\big(M-e^{-u/2}
                      \operatorname{Re}R_f(u)\big)\,du\\
     &+2\int_0^\infty e^{u/2}\operatorname{Re}R_f(u)\,du .
\end{split}
\end{equation}
For $\Re z>0$, expanding $(1-x)^{-1}$ and integrating
the differences of powers gives
\[
 \int_0^1\frac{1-x^{z-1}}{1-x}\,dx
   =\sum_{j\ge0}\left(\frac1{j+1}-\frac1{j+z}\right)
   =\psi(z)+\gamma .
\]
Dominated convergence applies to the partial geometric sums,
and the last identity is the logarithmic derivative of Euler's
limit for $\Gamma$ with the harmonic sum subtracted
\cite[5.9.16]{DLMF}. Put $x=e^{-2u}$. Plancherel gives the
integrand
\[
  \frac{2e^{-2u}M-2e^{-u/2}\operatorname{Re}R_f(u)}{1-e^{-2u}} .
\]
The pole term adds $2(e^{u/2}+e^{-u/2})\operatorname{Re}R_f(u)$.
Collecting terms gives \eqref{w:eq:packetkernel}. These
operations are justified by rapid decay in frequency,
the bound $1-\cos(tu)\le t^2 u^2/2$ at zero and the compact
support of $R_f$.

\begin{lemma}\label{w:lem:packetone}
For $g$ supported on $[0,h]$ one has
\[
 \mathcal A(g)\ge
 \left(\log(1/h)-\gamma-\log(2\pi)
    +e^{-5h/2}\log 2-h(e^{h/2}-1)\right)\norm{g}_2^2 .
\]
\end{lemma}
\begin{proof}
Put $m=\norm{g}_2^2$. The part of the first integral
in \eqref{w:eq:packetkernel} above $h$ is
$-m\log(1-e^{-2h})\ge m\log(1/(2h))$. On $(0,h)$ its
integrand is at least $e^{-5h/2}(m-\operatorname{Re}R_g(u))/u$
since $k(u)\ge e^{-5h/2}/u$. The inequality
$2\operatorname{Re}(a\bar b)\le|a|^2+|b|^2$ on the overlap
gives
\[
 m-\operatorname{Re}R_g(u)\ \ge\
   \tfrac12\left(\int_0^u+\int_{h-u}^h\right)|g(x)|^2\,dx .
\]
After integration with $du/u$ the weight at $x$ is
$\tfrac12\log(h^2/(x(h-x)))\ge\log 2$.
Finally replacing $e^{u/2}$ by one in the last integral,
with the factor two included, gives $|\int g|^2$. The
absolute error is at most $(e^{h/2}-1)\norm{g}_1^2$,
bounded by $h(e^{h/2}-1)m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w:th:packet}]
Write $c=Nh\le1/16$, $E=E_N(b)$ and $d_n=\norm{b_n}_2$.
For a pair of different intervals, with indices $m<n$, the
displacement in \eqref{w:eq:packetkernel} is
$u=\log(n/m)+x-y$ for $0\le x,y\le h$. We have
\[
  2e^{u/2}\le 2e^{h/2}\sqrt{n/m},\qquad
  k(u)=\frac{e^{-3u/2}}{\sinh u}
          \le\frac{1}{2\sinh(u/2)}
          \le\frac{e^{h/2}\sqrt{mn}}{(1-c)(n-m)}.
\]
For the last bound use monotonicity and
$n e^{-h}-m\ge n-m-nh\ge(1-c)(n-m)$.
Also $\norm{f_n}_1\le\sqrt{h/n}\,d_n$. Thus the total
absolute contribution from different intervals is at most
\[
 h e^{h/2}\sum_{m<n}d_m d_n
       \left(\frac2m+\frac1{(1-c)(n-m)}\right)
 \le c e^{h/2}\left(2\sqrt{B_*M}+\frac{B_*}{1-c}\right).
\]
Indeed $\sum d_n\le(N\sum d_n^2)^{1/2}$ and
$\sum d_m/m\le\sqrt{H_N M}$. For the other sum use
$2d_m d_n\le d_m^2+d_n^2$ and the harmonic sum.

By $2\sqrt{B_*M}\le B_*/2+2M$ and \eqref{w:eq:packetmass}
the last bound is at most
\[
 c e^{h/2}\left[
    \left(\tfrac12+\frac1{1-c}\right)
              (2E+(1+4\log 2)M)+2M\right]
       \ \le\ \tfrac14 E+\tfrac{11}{20}M .
\]
On each interval Lemma~\ref{w:lem:packetone} gives at least
$\log N+9/10$ times the squared norm. For both numerical
bounds it suffices to use $0.693<\log 2<0.694$,
$\gamma<0.58$, $\log(2\pi)<1.84$,
$e^{1/32}<1.033$ and $e^{-5/32}>0.85$.
Adding the single-interval estimates, subtracting the
cross bound and applying \eqref{w:eq:packetprime} gives
\[
       \mathcal W(f)\ge \tfrac7{20}M+\tfrac34 E.
\]
This proves the claim.
\end{proof}

\secmark{Positivity up to the full spacing}{Full spacing}\label{w:sec:spacing}

We now allow all widths in the range of the exact prime
calculation \eqref{w:eq:packetprime}. Write $I_n=[\log n,\log n+h]$
and $U_{N,h}=\bigcup_{n\le N} I_n$. A common translate makes
no difference. Throughout this section
\begin{equation}\label{w:eq:spacing}
               0<h\le h_N=\log(1+1/N).
\end{equation}
Two local pole conditions give positivity at every level.
One ordinary mean per interval suffices for $\log N\ge100$.
For $\log N\ge620$ we can also retain the harmonic profile,
leaving $N-1$ scalars to be tested. The explicit thresholds
use the prime sum estimate of Ramaré \cite{RamPsi}. We give
a separate argument for the qualitative assertions.

\subsection{Two moments on each interval}

\begin{lemma}\label{w:lem:localpole}
Suppose $f$ is supported on finitely many intervals with
disjoint interiors and lengths at most $h\le\log 2$. Suppose on
each interval $I$ we have
\begin{equation}\label{w:eq:localpole}
           \int_I e^{x/2}f(x)\,dx=\int_I e^{-x/2}f(x)\,dx=0 .
\end{equation}
Then
\[
           \mathcal A(f)\ge(\log(1/h)-h^2/8)M .
\]
\end{lemma}
\begin{proof}
The pole term vanishes. We first give a lower bound for
the multiplier, valid also near zero. For $\Re z>0$ the
logarithmic derivative of Euler's limit for $\Gamma$ gives
\[
 \log z-\psi(z)=\int_0^\infty \frac{1-\{x\}}{(x+z)^2}\,dx .
\]
Indeed on each unit interval the integral is the difference
between the left endpoint value of $1/(x+z)$ and its integral.
The constant $1/2$ in the numerator contributes $1/(2z)$.
The remainder has continuous primitive
$\{x\}(1-\{x\})/2$, bounded by $1/8$. Integrating by parts
and using $|x+z|^2\ge x^2+|z|^2$ bounds the absolute value
of its contribution by $1/(4|z|^2)$. At $z=1/4+it/2$
we obtain, with $D=t^2+1/4$,
\begin{equation}\label{w:eq:diglower}
 \left|\Re\psi(z)-\log\pi-\tfrac12\log D+\log(2\pi)\right|
                      \le \frac{3}{2D}.
\end{equation}

Write $f=v'+v/2$ on each $I=[a,b]$ by setting
$v(x)=e^{-x/2}\int_a^x e^{y/2}f(y)\,dy$. By the first
moment $v$ is zero at both endpoints. Extended by zero
these functions give one $H^1$ function. By the second moment
and integration by parts $\int_I e^{-x/2}v(x)\,dx=0$.
With $c$ the midpoint of $I$, subtract $e^{-(x-c)/2}$
from $1$ in the expression for the average of $v$.
The norm of the constant projection on $I$ is at most
$(e^{h/4}-1)\norm{v}_{L^2(I)}\le(h/3)\norm{v}_{L^2(I)}$.
The periodic Poincar\'e inequality, obtained by deleting the
constant Fourier coefficient, gives after summation
\[
  (1-h^2/9)\norm v_2^2
       \le \frac{h^2}{4\pi^2}\norm{v'}_2^2
       \le \frac{h^2}{4\pi^2} M .
\]
The last step uses $M=\norm{v'}_2^2+\norm v_2^2/4$.

For $M>0$ use the probability measure
$|\widehat f(t)|^2\,dt/(2\pi M)$. Then
$\mathbb E(D^{-1})=\norm v_2^2/M$ by Plancherel.
By convexity of $-\log$ and \eqref{w:eq:diglower},
\[
 \frac{\mathcal A(f)}{M}
 \ge \log(1/h)+\tfrac12\log(1-h^2/9)
                 -\frac{3h^2}{8\pi^2(1-h^2/9)} .
\]
The two last terms are at least $-h^2/8$, by
$-\log(1-y)\le y/(1-y)$ and $h<0.7$.
\end{proof}

\begin{theorem}\label{w:th:fullpole}
Under \eqref{w:eq:spacing}, let $f$ be supported on $U_{N,h}$
and satisfy \eqref{w:eq:localpole} on every $I_n$. Then
\begin{align}
 \mathcal W(f)&\ge
    (h/2-h^2/8)M+E_N(b)+\sum_{n\le N}\delta(N/n)\norm{f_n}_2^2,
                                              \label{w:eq:fullpole}\\
 \mathcal W(f)&\ge
       \big(\log(1/h)-h^2/8-\lambda_N\big)M .\label{w:eq:fullpoleasym}
\end{align}
In particular the second lower bound is at least
$(\gamma-o(1))M$ uniformly in these widths as $N\to\infty$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{w:lem:localpole} and \eqref{w:eq:packetprime}.
Since $1/N\ge e^h-1\ge he^{h/2}$, we have
$\log(1/h)\ge\log N+h/2$. This gives the first inequality.
For the second use the Hilbert space estimate of
Section~\ref{w:sec:matrix} and then \eqref{w:eq:matasymp}.
\end{proof}

\subsection{The cost of a zero average}

Let $\mathcal L$ be the operator on polynomials on $[0,1]$
given by
\[
        \mathcal L g(x)=\frac12\int_0^1
                    \frac{g(x)-g(y)}{|x-y|}\,dy .
\]
We use the associated nonnegative quadratic form on smooth
functions, denoted by $\langle\mathcal Lg,g\rangle$.
Define $V(x)=-\frac12\log(x(1-x))$.

\begin{lemma}\label{w:lem:localmean}
For smooth $g$ on $[0,1]$ of integral zero,
\[
   \langle\mathcal Lg,g\rangle+\int_0^1V(x)|g(x)|^2\,dx
               \ \ge\ (\tfrac54+\log 2)\norm g_2^2 .
\]
\end{lemma}
\begin{proof}
The operator is symmetric by exchanging $x$ and $y$. Its
value on $x^j$ is a polynomial of degree at most $j$ with
leading coefficient $H_j=\sum_{l=1}^j1/l$, by dividing
$x^j-y^j$ by $x-y$ on each side of the diagonal. Thus the
orthogonal polynomials obtained from $1,x,x^2,\ldots$ are
eigenvectors with eigenvalues $H_j$. The corresponding
lower bounds hold on smooth functions by polynomial
approximation in $C^1$, obtained by approximating the
derivative and integrating.

Put $y=2x-1$. Then $V-\log 2=-\tfrac12\log(1-y^2)$. Split by reflection
into even and odd functions of $y$. The even part has
integral zero, hence eigenvalue bound $H_2=3/2$. On the odd
part write $g=a\ell+r$, where $\ell=\sqrt3\,y$ has norm one
and $r$ is orthogonal to it. The form of $\mathcal L$ is
at least $\norm g_2^2+(5/6)\norm r_2^2$ by $H_3=11/6$.
Put $\eta=1/4$, $A=5/6-\eta=7/12$ and
$B=-\tfrac12\log(1-z)$ with $z=y^2$. Pointwise,
\[
       A|r|^2+B|g|^2\ge\frac{AB}{A+B}|a\ell|^2
                         \ge\frac{5z}{12}|a\ell|^2 .
\]
For the second inequality it suffices to show
\[
       -\log(1-z)-\frac{35z}{6(7-5z)}\ge0 \qquad(0\le z<1).
\]
Its derivative has the sign of $(15z-7)(10z-7)$. The value
at zero is zero and the value at $7/10$ is
$\log(10/3)-7/6>0$, as is seen by keeping the first two
terms of the series for $2\operatorname{arctanh}(7/13)$.
The last pointwise bound integrates to $|a|^2/4$ since
$|\ell|^2=3z$ and $\int_0^1 z^2\,dx=1/5$. Together with
$\eta\norm r_2^2$ this gives the claimed improvement on the
odd subspace. The even estimate is stronger.
\end{proof}

For a smooth function on a closed interval we use its zero
extension in $\mathcal A$ and $R_g$. This permits jumps at the
endpoints. Indeed integration by parts gives
$\widehat g(t)=O_g((1+|t|)^{-1})$, so the logarithmically weighted
Fourier integral converges. In \eqref{w:eq:packetkernel} the
correlation differs from its value at zero by $O_g(u)$ near zero.
The kernel identity extends by convolving the zero extension with
a smooth approximate identity. The Fourier transforms have the
same decay bound, and the correlations are convolutions of a
Lipschitz function with uniformly bounded $L^1$ kernels.
Thus dominated convergence applies to both sides.

Write
\[
  \mathcal J(g)=\langle\mathcal L g,g\rangle+
                     \int_0^1 V(x)|g(x)|^2\,dx .
\]
Rescale from $[0,1]$ to $[0,h]$ by
$g_h(x)=h^{-1/2}g(x/h)$. For $0<h\le1/3$ we have
\begin{equation}\label{w:eq:localexpansion}
\begin{split}
 \mathcal A(g_h)
 ={}&\big(\log(1/h)-\gamma-\log(2\pi)\big)\norm g_2^2
                  +\mathcal J(g)+r_h(g),\\
 &\hspace{15mm}|r_h(g)|\le 2h\norm g_2^2 .
\end{split}
\end{equation}
Indeed, in \eqref{w:eq:packetkernel} the terms in $\norm g_2^2$
from the regular part of $w$ combine by
\[
  \int_0^h(w(u)-1/u)\,du+\int_h^\infty w(u)\,du=-\log(2h).
\]
The remaining singular integral is
\[
 \int_0^1\frac{\norm g_2^2-\Re R_g(s)}s\,ds=\mathcal J(g).
\]
To see this, expand the squared difference on the overlap.
It contributes $\frac14\iint |g(x)-g(y)|^2/|x-y|\,dx\,dy$.
The two complementary end intervals give the weight $V$.
The exact remainder is
\[
 r_h(g)=\int_0^h\big(1/u-k(u)+2e^{u/2}\big)
                              \Re R_{g_h}(u)\,du .
\]
From $1/u-1\le w(u)=\coth u-1\le1/u$ and $k(u)=e^{-u/2}w(u)$
we have $0\le 1/u-k(u)\le3/2$. The multiplier in parentheses
is at most $4$ for $u\le1/3$. By symmetry and Fubini,
$\int_0^h|R_{g_h}(u)|\,du\le\norm{g_h}_1^2/2\le h\norm g_2^2/2$.
This proves \eqref{w:eq:localexpansion}.

\subsection{One moment on each interval}

Write $L=\log N$, $c=Nh\le1$, $H=H_N$, and set
\[
 g_n(x)=\sqrt h\,f_n(hx),\qquad s_n=\int_0^1g_n(x)\,dx,\qquad
 a_n=\norm{g_n}_2=\norm{f_n}_2 .
\]
Here $f_n$ is translated to $[0,h]$ as in
Theorem~\ref{w:th:packet}. Put $b_n=\sqrt n\,f_n$,
$E=E_N(b)$ and $M=\sum_n a_n^2$.

For both bounds below we use the error
\[
 \varepsilon(L)=\frac{9.32}{L-4.14}
        +\big(4+L+2\sqrt{1+L}\big)e^{-L}\qquad(L\ge100).
\]
The two summands come from the divisor energy and the
interaction of the intervals, respectively.

\begin{theorem}\label{w:th:fullmean}
Under \eqref{w:eq:spacing} suppose that $f$ is supported
on $U_{N,h}$ and that $\int_{I_n}f=0$ for every $n$.
For $L\ge100$ we have
\begin{equation}\label{w:eq:fullmean}
   \mathcal W(f)\ \ge\
    \left(\log(1/c)+\frac54-\log\pi-\varepsilon(L)\right)M .
\end{equation}
In particular the coefficient is positive for $L\ge100$,
uniformly up to $h=h_N$.
\end{theorem}
\begin{proof}
We first keep the means arbitrary. The estimates will then
apply also when the means lie on the line generated by the
trial vector of Section~\ref{w:sec:matrix}.

\smallhead{The contribution of distinct intervals}
Set
\[
 T_1=\sum_{n\le N}\frac nN a_n^2,\qquad
 B(s)=h\Re\sum_{m<n}
   \left(2\sqrt{n/m}-k(\log(n/m))\right)s_n\overline{s_m}.
\]
We claim that
\begin{equation}\label{w:eq:crossmean}
 \left|\mathcal A(f)-\sum_n\mathcal A(f_n)-B(s)\right|
 \le 3.56T_1+\frac{H+2\sqrt H}{N}M .
\end{equation}
For $m<n$ put $z=\log(n/m)$, $d=n-m$ and $t=x-y$
with $x,y\in[0,h]$. By \eqref{w:eq:packetkernel} the interaction
is the real part of the integral of
\[
  \big(2e^{(z+t)/2}-k(z+t)\big) f_n(x)\overline{f_m(y)} .
\]
Freezing the kernel at $t=0$ gives precisely the summand of $B(s)$.
Since $|e^{t/2}-1|\le h$ and $\norm{f_n}_1\le\sqrt h\,a_n$,
the error for the exponential is at most
\[
 2h^2\sum_{m<n}\sqrt{n/m}\,a_na_m
       \le 2h^2 N\sqrt H\,M\le 2\sqrt H\,M/N .
\]

For the singular kernel, $u\coth u\le1+u^2$ for $u>0$,
by differentiating $(1+u^2)\sinh u-u\cosh u$. Hence
\[
 u^2|k'(u)|\le e^{-3u/2}(1+3u/2+u^2)\le1,\qquad
 |k(z+t)-k(z)|\le\frac{|t|}{z(z+t)} .
\]
For adjacent pairs $z\ge h$ gives the majorant
$(h/z)/(h+x-y)$ almost everywhere. After reflection in $y$
the kernel $1/(x+y)$ has operator norm at most $\pi$ by
the Schur test with weight $x^{-1/2}$, since
$\int_0^\infty y^{-1/2}/(x+y)\,dy=\pi x^{-1/2}$.
Write $\sigma=(m+n)/2$. Convexity of $1/t$ on $[m,n]$
gives $z\ge d/\sigma$. Thus the total cost of adjacent pairs
is at most
\[
 \frac{\pi}{N}\sum_{n=2}^N (n-\tfrac12)a_na_{n-1}
 \le\pi T_1
\]
by $2ab\le a^2+b^2$, collecting the two weights at each
interior index. For $d\ge2$ we have $z-h\ge(d-1)/\sigma$.
Use $\norm{x-y}_{L^2([0,h]^2)}=h^2/\sqrt6$ and
$h^2\sigma^2\le\sigma/N$ to bound a pair by
\[
             \frac{\sigma a_m a_n}{\sqrt6\,N d(d-1)} .
\]
Now $\sigma\le\sqrt{mn}+d/2$. For fixed $d$ the sum of
$\sqrt{mn}\,a_m a_n/N$ is at most $T_1$ by Cauchy--Schwarz,
and the sum of $a_m a_n$ is at most $M$. Summing first
$1/(d(d-1))$ and then $1/(d-1)$ bounds the nonadjacent pairs
by $(T_1+H M/(2N))/\sqrt6$. Since $\pi+1/\sqrt6<3.56$,
this proves \eqref{w:eq:crossmean}.

\smallhead{A joint bound for the two errors}
Return to $x_n=N/n$ and $K$ from Section~\ref{w:sec:matrix}.
Write $V_u=\sum_n a_n^2u(x_n)$ and
\[
 q(x)=\max\{\gamma-\delta(x),0\},\qquad Q(x)=q(x)+3.56/x .
\]
By \eqref{w:eq:packetprime},
\[
 LM-\mathcal P(f)\ge E+\gamma M-V_q,\qquad
                     V_Q=V_q+3.56T_1 .
\]
We show that $Q\le4.14$ and $KQ\le9.32$. Lemma~\ref{w:lem:matdelta}
and the estimate of Ramaré \cite[Corollary, p.~114]{RamPsi}
give $q(1)=\gamma$ and, for $y>0$,
\[
 q(e^y)\le\min(0.58,1.833/y^2)\le
              u(y):=0.58\min(1,4/y^2).
\]
Set $u(0)=0.58$. For fixed $x\ge1$ the continuous function
$D(t)=u(\log(x/t))/t$ on $(0,x]$ is decreasing since
$u+u'\ge0$ on both smooth pieces. By partial summation,
\eqref{w:eq:matcheb} and $\lim_{t\downarrow0}tD(t)=0$,
\[
 \sum_{k\le x}\frac{\Lambda(k)}k q(x/k)
 \le\sum_{k\le x}\Lambda(k)D(k)
 \le 2\log2\int_0^x D(t)\,dt
 =2\log2\int_0^\infty u(y)\,dy=4.64\log 2 .
\]
The other term in $Kq$ is at most $\sup_{y\ge0}yu(y)=1.16$.
For $v(x)=1/x$, \eqref{w:eq:matcheb} gives
$Kv=(\log x+\Psi(x))/x\le2\log2$. Consequently
$KQ\le1.16+(4.64+7.12)\log2<9.32$.

Now split $L=\log x_n+\log n$ and expand $\log n$ by divisors.
This gives the exact identity
\[
 L V_Q=V_{(\log x)Q}+
   \sum_{mk\le N}\frac{\Lambda(k)}{mk}Q(x_{mk})\norm{b_{mk}}_2^2 .
\]
On each edge write $b_{mk}=b_m+d$ and put $v=Q(x_{mk})$.
Completing a square gives
\[
 v\norm{b_m+d}_2^2-L\norm d_2^2
       \le\frac{Lv}{L-v}\norm{b_m}_2^2 .
\]
As the diagonal term $V_{(\log x)Q}$ is nonnegative, we obtain
\[
   V_Q-E\le\frac{V_{KQ}}{L-4.14}\le\frac{9.32}{L-4.14}M .
\]
The same calculation works with any uniform bounds for $Q$
and $KQ$ when $L$ exceeds the former bound.

Combining \eqref{w:eq:localexpansion} and \eqref{w:eq:crossmean}
with the last estimate yields, still for arbitrary means,
\[
 \mathcal W(f)\ge
 \big(\log(1/c)-\log(2\pi)-\varepsilon(L)+h\big)M
        +\sum_n\mathcal J(g_n)+B(s).
\]
Indeed $3h+(H+2\sqrt H)/N\le(4+L+2\sqrt{1+L})e^{-L}$,
leaving the displayed $hM$ for the next argument. When all
means vanish, $B(s)=0$ and Lemma~\ref{w:lem:localmean}
proves \eqref{w:eq:fullmean}. The function $\varepsilon$
is decreasing and $\varepsilon(100)<0.098<5/4-\log\pi$.
\end{proof}

\subsection{Allowing the harmonic profile of the means}

In the presence of a nonzero mean, add its squared modulus
to the form. A slightly smaller constant will suffice.

\begin{lemma}\label{w:lem:restored}
For every smooth $g$ on the unit interval,
\[
   \mathcal J(g)+\left|\int_0^1 g\right|^2
       \ \ge\ (29/25+\log 2)\norm g_2^2 .
\]
\end{lemma}
\begin{proof}
The form respects reflection about $1/2$. Apply
Lemma~\ref{w:lem:localmean} to the odd part. For the even
part put $y=|2x-1|$ and write $u(y)=g((1+y)/2)$, with
Lebesgue measure on $[0,1]$ in $y$. Let $P=(3y^2-1)/2$,
so $\norm P_2^2=1/5$. On the orthogonal complement of
$1,P$ the even polynomial degrees are at least four, with
eigenvalue at least $H_4=25/12$. The mean square raises
the constant eigenvalue to $1$, and the eigenvalue on $P$
is $3/2$. Since $V(x)=\log2-\tfrac12\log(1-y^2)$, it suffices
to show
\begin{equation}\label{w:eq:ranktwo}
 \int_0^1 W(y)|u|^2\,dy\ \ge\
    \frac{13}{12}\left|\int_0^1u\right|^2+
             \frac{35}{12}\left|\int_0^1Pu\right|^2 ,
\end{equation}
where
\[
  W(y)=a-\tfrac12\log(1-y^2),\qquad
  a=\frac{25}{12}-\frac{29}{25}=\frac{277}{300}.
\]

Put $b=29/50$. We claim that $1/W(y)\le1/a-by^2$ on
$0\le y<1$. With $z=y^2$ expand
\[
 (1/a-bz)\big(a-\tfrac12\log(1-z)\big)-1
      =z(d_1+d_2z+d_3z^2)+\sum_{j\ge4}d_jz^j ,
\]
where $d_1=1/(2a)-ba$ and
$d_j=1/(2ja)-b/(2(j-1))$ for $j\ge2$.
The quadratic is positive since
\[
     1000d_1>5,\qquad 1000|d_2|<20,\qquad
     1000d_3>35,\qquad 4\cdot5\cdot35>20^2 .
\]
For $j\ge4$, $ab<3/4\le(j-1)/j$ gives $d_j>0$.
This proves the claim.

Set $v=(1,P)^t$ and $D=\diag(12/13,12/35)$. Direct
integration using $\int_0^1y^2P=2/15$ and
$\int_0^1y^2P^2=11/105$ gives
\[
 G=D-\int_0^1(1/a-by^2)vv^t\,dy
 =\begin{pmatrix}
  12/13-1/a+b/3&2b/15\\
  2b/15&12/35-1/(5a)+11b/105
 \end{pmatrix}.
\]
Thus $1000G_{11}>33$, $0<1000G_{12}<78$ and
$1000G_{22}>187$. Since $33\cdot187>78^2$, $G$ is
positive definite and $\int_0^1 vv^t/W\le D$. For
$t=\int_0^1vu$, weighted Cauchy--Schwarz gives
\[
 |\eta^*t|^2\le(\eta^*D\eta)\int_0^1W|u|^2\,dy
                                  \qquad(\eta\in\C^2).
\]
Taking $\eta=D^{-1}t$ proves \eqref{w:eq:ranktwo}.
\end{proof}

\begin{theorem}\label{w:th:restored}
Under \eqref{w:eq:spacing} suppose that $f$ is supported on
$U_{N,h}$ and for one complex number $\alpha$ we have
\begin{equation}\label{w:eq:meanprofile}
                s_n=\frac{\alpha}{\sqrt{n H_N}}\qquad(n\le N).
\end{equation}
For $L=\log N\ge100$ we have
\begin{equation}\label{w:eq:restored}
 \mathcal W(f)\ge
 \left(\log(1/c)+c-1+\frac{29}{25}-\log\pi-\varepsilon(L)\right)M .
\end{equation}
In particular the coefficient is positive for $L\ge620$,
including $h=h_N$.
\end{theorem}
\begin{proof}
The expansion \eqref{w:eq:crossmean} separates the interaction
of the means. Under \eqref{w:eq:meanprofile} the singular part
simplifies by
\[
 \frac{k(\log(n/m))}{\sqrt{mn}}
   =\frac{2m^2}{n(n^2-m^2)}
   =\frac1{n-m}+\frac1{n+m}-\frac2n .
\]
Over $m<n\le N$ the sums of $2/m$, $1/(n-m)$ and $2/n$ are
$2NH-2N$, $NH-N$ and $2(N-H)$, respectively. Therefore
\begin{equation}\label{w:eq:crossall}
 B(s)=\frac{h}{H}\left(NH+N-2H-\sum_{m<n\le N}
                   \frac1{n+m}\right)|\alpha|^2 .
\end{equation}
The remaining sum lies between $0$ and $N-H$, so
\[
 (c-h)|\alpha|^2\le B(s)\le(c+c/H)|\alpha|^2 .
\]
The positive exponential term in the kernel supplies the sum
of $2/m$ and is essential here.

Apply Lemma~\ref{w:lem:restored} in the bound for arbitrary
means at the end of the proof of Theorem~\ref{w:th:fullmean}.
The cost is $\sum_n|s_n|^2=|\alpha|^2\le M$. Since $c\le1$,
\[
              B(s)-|\alpha|^2\ge(c-1)M-hM .
\]
Absorbing $hM$ as indicated there proves \eqref{w:eq:restored}.
Finally $\log(1/c)\ge 1-c$ and
$\varepsilon(620)<0.01514<29/25-\log\pi$. For example one
can use $\pi<3.1416$ and the first nine terms of the exponential
series at $1.1448$ to obtain $\log\pi<1.1448$.
\end{proof}

\smallhead{Which estimates need an explicit prime sum bound}
For the two conclusions for all sufficiently large $N$ we
can dispense with the numerical bound from \cite{RamPsi}.
Lemma~\ref{w:lem:primeweightdecay} gives
$q(e^y)\le C\min(1,4/y^2)$ with a fixed constant $C$.
The same partial summation gives bounded $KQ$ and $Q$.
The square estimate therefore gives $V_Q-E\le C'M/L$
for a fixed $C'$ and all large $L$. Both limiting local constants exceed $\log\pi$.
The reduction using two moments per cell needs only
\eqref{w:eq:matcheb} and Lemma~\ref{w:lem:matdelta}
from the prime estimates.

\smallhead{Sharpness of the logarithmic scale}
For fixed $0<c<1$ and $h=c/N$ take
$g_n=g/\sqrt{nH_N}$ with $g\in C_c^\infty(0,1)$ of norm
one. The support condition holds for all large $N$. The
energy $E_N(b)$ vanishes and \eqref{w:eq:mattrial} gives
$\mathcal P(f)=\log N-\gamma+O(1/\log N)$. Here $T_1=1/H_N$,
so the error in \eqref{w:eq:crossmean} tends to zero.
Use \eqref{w:eq:localexpansion} and \eqref{w:eq:crossall}
with $\alpha=\int_0^1g$ to obtain
\[
 \lim_{N\to\infty}\mathcal W(f)
      =\mathcal J(g)-\log(2\pi c)+c\left|\int_0^1 g\right|^2 .
\]
It holds also at $h=h_N$ with $c=1$ on the right, since
$Nh_N\to1$. In particular the prime contribution and the
archimedean contribution both have leading term $\log N$.
Taking $g$ of zero integral shows why the leading coefficient
in a lower bound for the archimedean term matters even after
the dominant mean has been removed.

\subsection{The remaining finite forms}

For a fixed $U=U_{N,h}$ complete the smooth tests supported
in $U$ in the Hilbert norm
\[
 \norm f_{\log}^2=\int_\R(1+\log(1+|t|))
                           |\widehat f(t)|^2\,\frac{dt}{2\pi}.
\]
Denote this space by $\mathcal H_U$ and the Hermitian
polarization of $\mathcal W$ by $\mathcal W(f,g)$, linear
in the first variable. Let $T$ be the vector of the $2N$
moments in \eqref{w:eq:localpole}. For $\log N\ge100$
we can take the $N$ ordinary means in
Theorem~\ref{w:th:fullmean}. For $\log N\ge620$ it suffices
to take the $N-1$ components
$\sqrt n\,s_n-s_1$ for $2\le n\le N$ by
Theorem~\ref{w:th:restored}. Write $d$ for the number of
components chosen.

\begin{corollary}\label{w:cor:residual}
For each of these choices there are unique $u_i\in\mathcal H_U$
with $T u_i=e_i$ and $\mathcal W(u_i,\ker T)=0$. Then
\[
 \mathcal W(f)=\mathcal W\left(f-\sum_i (Tf)_i u_i\right)
                +(Tf)^*\,S_U\,(Tf),\qquad
           (S_U)_{ij}=\mathcal W(u_j,u_i).
\]
The first term dominates a positive multiple of
$\norm{f-\sum_i(Tf)_i u_i}_{\log}^2$ for fixed $U$.
Positivity on all tests in $U$ is equivalent to
$S_U\ge0$.
\end{corollary}
\begin{proof}
The moment map is bounded and onto. Smooth tests in the
interior of each interval realize the prescribed moments by
linear independence of the weights, followed in the last
case by a surjective linear map on the means. This also supplies a
continuous right inverse with smooth values. Approximating
and subtracting the error by this right inverse proves
density of smooth elements of the kernel in the kernel.

By \eqref{w:eq:diglower} the multiplier differs from
$\log(1+|t|)$ by a bounded function. The pole terms and the
finite prime sum are bounded in $L^2$ for fixed support.
Thus $\mathcal W$ is continuous here and
$\mathcal W(f)\ge\norm f_{\log}^2-C_U\norm f_2^2$.
On $\ker T$ combine a small positive multiple of this
estimate with the remaining fraction of \eqref{w:eq:fullpole},
\eqref{w:eq:fullmean} or \eqref{w:eq:restored}. This gives coercivity. By the Riesz
representation theorem on the kernel with this inner
product, subtract from each smooth lift of $e_i$ the unique
element of the kernel representing its pairing there.
This gives the $u_i$. Orthogonality proves the identity.
Use density for the converse on smooth tests.
\end{proof}

The entries of $S_U$ require solving a variational problem.
In particular they are not the entries of $R_N$. The same
argument gives a reduction for a general compact interval
of length $L>0$. After translation let the interval be $[0,L]$.
Put
\[
 C(L)=\min\left\{2\sum_{2\le k\le e^L}\frac{\Lambda(k)}{\sqrt k},
                    \ L+2(\log 2)e^{L/2}\right\}.
\]
Both entries bound $\mathcal P(f)/M$ for nonzero $f$. The first
follows by Cauchy--Schwarz. For the second let $P$ denote the
symmetric sum of the two translations by $\pm\log k$ with
coefficient $\Lambda(k)/\sqrt k$, using zero extension.
For $w(x)=e^{-x/2}+e^{-(L-x)/2}$ on the interval we have
\[
 \begin{split}
 (Pw)(x)={}&e^{-x/2}\{A(e^{L-x})+\Psi(e^x)\}\\
           &+e^{-(L-x)/2}\{A(e^x)+\Psi(e^{L-x})\}.
 \end{split}
\]
Lemma~\ref{w:lem:matdelta} bounds the $A$ terms by $Lw(x)$.
By \eqref{w:eq:matcheb} the remaining terms total at most
$2(\log2)e^{L/2}w(x)$. The weighted Schur bound follows
by integrating $2|f(x)f(y)|\le |f(x)|^2w(y)/w(x)
+|f(y)|^2w(x)/w(y)$ on the translated pairs.

Divide into $m$ equal cells with $h=L/m\le\log 2$ and
$\log(1/h)-h^2/8>C(L)$.
With both pole moments on each cell, Lemma~\ref{w:lem:localpole}
now gives the needed coercivity by the same argument. The
lemma applies even across the interior boundaries, since the
primitive vanishes there. Thus one obtains a $2m$-dimensional
residual form for this interval. This elementary choice of $m$
can be extremely large. Proving positivity of the residual
forms on an exhaustion of the line would give the full Weil
criterion. The reduction alone gives no such sign.

\subsection{Bounds by trial functions and the two global moments}

One can bound the unknown form on both sides without finding
the exact minimizing extensions $u_i$. This also separates
the two global pole conditions from their local counterparts.

\begin{proposition}\label{w:prop:certificate}
In the notation of Corollary~\ref{w:cor:residual} suppose
$\mathcal W(k)\ge b\norm k_2^2$ on $\ker T$, with $b>0$.
Choose any smooth lifts $v_i$ of the standard basis vectors.
For each one form the function $r_i$ on $U$ given by
\begin{align*}
 r_i(x)={}&\mathcal F^{-1}\!
   \left[\big(\Re\psi(1/4+it/2)-\log\pi\big)
                                          \widehat v_i(t)\right](x)\\
 &+ e^{-x/2}\widehat v_i(i/2)+e^{x/2}\widehat v_i(-i/2)\\
 &-\sum_{2\le l\le\exp(\operatorname{diam}U)}
      \frac{\Lambda(l)}{\sqrt l}
        \big(v_i(x+\log l)+v_i(x-\log l)\big).
\end{align*}
Use zero extension for the translations. Let $\Pi$ be the
orthogonal projection in $L^2(U)$ onto the kernel of the
same moment map there. Put $G_{ij}=\mathcal W(v_j,v_i)$
and $D_{ij}=\langle\Pi r_j,\Pi r_i\rangle_{L^2(U)}$. Then
\begin{equation}\label{w:eq:certificate}
                  G-b^{-1}D\ \le\ S_U\ \le\ G
\end{equation}
in the order of Hermitian matrices.
\end{proposition}
\begin{proof}
The first term belongs to $L^2$ by \eqref{w:eq:diglower}
and rapid decay. Plancherel and the two translations give
$\mathcal W(v_i,k)=\langle r_i,k\rangle$ first on smooth
tests and then by density. For $v=\sum x_i v_i$ and
$k\in\ker T$ we have
\[
  \mathcal W(v+k)\ \ge\ x^*Gx
    -2\norm{\textstyle\sum_i x_i\Pi r_i}_2\norm k_2
    +b\norm k_2^2\ \ge\ x^*(G-b^{-1}D)x .
\]
The infimum over $k$ equals $x^*S_Ux$ by orthogonality.
Taking $k=0$ gives the other inequality.
\end{proof}

For the interval of length $L$ split into $m$ cells as above,
one may take
\[
  b=\log(1/h)-h^2/8-C(L) .
\]
Write $x_j^+,x_j^-$ for the two moments on the $j$th cell.
For the Weil criterion it suffices to restrict $S_U$ to
the subspace
\begin{equation}\label{w:eq:globalconstraints}
               \sum_{j=1}^m x_j^+=\sum_{j=1}^m x_j^-=0 .
\end{equation}
Indeed this is precisely the vanishing of the two global
pole moments. For the Mellin convention
$\widetilde g(s)=\int_0^\infty g(u)u^s\,du/u$, take
$g(u)=u^{-1/2}f(\log u)$. Then
$\widetilde g(0)=\widehat f(-i/2)$ and
$\widetilde g(1)=\widehat f(i/2)$. The converse of the criterion with these conditions is
proved after \eqref{w:eq:zeroside}, in the convention of
\cite[Proposition C.1]{CCWeil} with excluded set $\{0,1\}$.
Density under the two constraints follows by
the same correction with smooth lifts used in
Corollary~\ref{w:cor:residual}. Consequently positivity of
these restrictions of dimension $2m-2$ along any nested
exhaustion by intervals is equivalent to the Riemann
hypothesis. Inequality~\eqref{w:eq:certificate} supplies a
sufficient lower test on each interval. Its lower matrix
depends on the chosen lifts, whereas $S_U$ and the two
constraints depend only on the form and the moment map.

\clearpage
\appendix
\phantomsection
\addcontentsline{toc}{part}{\protect\textbf{Appendices}}
\secmark{Recovering Witt lines by the Dwork logarithm}{The Dwork logarithm}\label{c:sec:dwork}

The separation in Section~\ref{c:sec:comparison} admits an additive
description at each prime. One can recover all coefficients of
a Witt line, including its Hodge--Tate weight, from a logarithm
of its Galois cocycle on the untruncated chart. The prime class
of Section~\ref{c:sec:log} has zero image under the same logarithm.

Fix $p$, put $A=\cA_p$ with the mixed $(p,\xi_p)$-topology,
and use $\Sigma,F,\mathcal I_\Sigma$ of Section~\ref{c:sec:formal}.
As in Section~\ref{c:sec:derived} write
\[
  G=G^{(p)}\times\Gamma,\qquad
  \Gamma=\Delta\times\Gamma_0,\qquad
  \Gamma_0=1+p^r\Z_p,\qquad \gamma=1+p^r,
\]
where $r=1$ for odd $p$ and $r=2$ for $p=2$.
Use the ring of Laurent series
\[
 \mathcal E=
  \left\{\sum_{m\in\Z}a_mX^m:\ a_m\in\Z_p,\quad
                       a_m\longrightarrow0\ \text{as }m\to-\infty\right\}.
\]
As a ring this is the $p$-completion of $\Z_p[[X]][1/X]$.
Give it the inverse limit topology in which a neighbourhood
of zero prescribes $a_m\equiv0\bmod p^s$ for all $m<k$,
with $s,k\ge1$. In particular $X^k$ tends to zero as $k$
tends to infinity.

\begin{theorem}\label{c:th:dwork}
There is an identification
\[
       H^1_{\cts}(G,A)\simeq\Z_p\oplus\mathcal E
\]
under which $\ph$ acts by $(1,X)$ on the two summands.
Consider the Dwork logarithm
\[
        \ell_\ph:A^\times\longrightarrow A,\qquad
        u\longmapsto\frac1p\log\frac{u^p}{\ph(u)} .
\]
Write $D_\Sigma$ for the composite
\[
  \Pic(\Sigma)\xrightarrow{\ \mathrm{res}\ }
      H^1_{\cts}(G,A^\times)
        \xrightarrow{\ \ell_\ph\ } H^1_{\cts}(G,A).
\]
For the continuous map $\Phi$ defined by the series in
\eqref{c:eq:drinfeld}, one has
\begin{equation}\label{c:eq:dworkimage}
        D_\Sigma\big(\Phi(f)\big)=
     \left(0,\frac{\log\gamma}{p^r}(1-X^{-1})f(X)\right).
\end{equation}
The image of $D_\Sigma$ in the second summand is
$X^{-1}\Z_p[[X]]$, and the relative classes give $\Z_p[[X]]$.
In particular restriction is split injective as a map
of abelian groups. The logarithm kills the image of
$[\kappa_p]$ in $H^1_{\cts}(G,A^\times)$.
\end{theorem}

We first prove \eqref{c:eq:dworkimage} using only the construction
of $\Phi$. This will prove its injectivity independently of the
relations computed in Section~\ref{c:sec:pic}.

\subsection{The additive calculation}

\smallhead{A presentation by group algebras}
Put $O=\Z[\mu_d:p\nmid d]$. We claim that
\begin{equation}\label{c:eq:groupchart}
 A=\lim_{s,k} A(s,k),\qquad
 A(s,k)=(O/p^s)[\Q_p/p^k\Z_p],
\end{equation}
with discrete rings on the right. Write $T^a$ for a group
basis element. The action of $G^{(p)}$ is on the coefficients
and $\Gamma$ acts by exponent multiplication. Frobenius raises
the roots in $O$ to the $p$th power and multiplies exponents
by $p$.

Indeed $\Z[1/p]/p^k\Z=\Q_p/p^k\Z_p$, so $T^a$ can always
be read with a representative $a\in\Z[1/p]$. The ring on the right
of \eqref{c:eq:groupchart} is therefore the completion of
$O[\Z[1/p]]$ at $(p,T-1)$. The ideals $(p^s,T^{p^k}-1)$
are cofinal with the powers by binomial expansion and
nilpotence of $T-1$ modulo $(p,T^{p^k}-1)$.
The limit is $p$-torsion free with the expected reductions
modulo $p^s$. To see this take first the $p$-completion at
fixed $k$, consisting of coefficient families tending to zero
outside finite subsets. Then take the limit in $k$ in the
multiplication-by-$p^s$ sequences, using surjectivity of the
transition maps.

Modulo $p$ this ring is perfect, since $O/p$ is perfect and
multiplication by $p$ carries the exponent group at level $k$
isomorphically to that at level $k+1$. Here
$\bar\xi_p=(T^{1/p}-1)^{p-1}$, so the reduction is complete
for $\bar\xi_p$. Its quotient by $\bar\xi_p$ is $B/p$ under
$T^{1/p^i}\mapsto\zeta_{p^i}$. This follows already before
completion by the cyclotomic tensor product at coprime
conductors and
$\Phi_{p^i}(Y)=\Phi_p(Y^{p^{i-1}})$ for $i\ge1$.
Completion preserves this quotient by regularity of
$\bar\xi_p$ before completion. Hence the perfect reduction
identifies with $\lim_{\mathrm{Frob}} B/p$. The strict
$p$-ring theorem as in \eqref{c:eq:ainf} proves
\eqref{c:eq:groupchart}, with the indicated actions, since
the compatible $p$-power roots identify the Teichm\"uller lifts.
The ideals $(p,T-1)$ and $(p,\xi_p)$ give the same topology.

\smallhead{Orbits and the limit}
At each discrete stage remove $G^{(p)}$ by the finite \'etale
trace argument of Section~\ref{c:sec:derived}. This leaves
$\Gamma$ acting on $(\Z/p^s)[\Q_p/p^k\Z_p]$. These invariant
modules have surjective transitions, so the reduction to
$\Gamma$ is compatible with taking derived limits.
Split off the constants by the augmentation $T^a\mapsto1$.
The augmentation ideal has permutation basis $T^a-1$ for
$a\ne0$. For $\Gamma_0$ its degree-zero invariants have basis
the orbit sums and its degree-one coinvariants have basis
the orbits, by evaluation at $\gamma$. Higher cohomology
vanishes by the two-term calculation of Section~\ref{c:sec:derived}.

An exponent $a\ne0$ has valuation $m<k$. Its orbit is specified
by $m$ and the unit part modulo $p^{\min(k-m,r)}$. Its length
is $p^{\max(k-m-r,0)}$. On invariants the transition from
$k'\ge k+s+r$ is zero modulo $p^s$. Indeed an orbit projecting
to a nonzero exponent covers its image with multiplicity
divisible by $p^s$, while exponents projecting to zero give
$T^0-1=0$. On coinvariants each orbit generator maps to the
generator of the projected orbit or to zero, and the maps
are surjective.

To make the passage to the limit explicit, let $C_i$ be the
$\Gamma_0$-cochain complex on the augmentation ideal at
$s=k=i$. This diagonal is cofinal. The transition maps are
surjective on cochains by lifting their finitely many values
on clopen pieces. The Milnor sequence is therefore
\[
 0\longrightarrow\varprojlim\nolimits^1_i H^{q-1}(C_i)
   \longrightarrow H^q(\varprojlim_i C_i)
   \longrightarrow\varprojlim_i H^q(C_i)\longrightarrow0 .
\]
For $H^0$, the map to any fixed stage is zero from sufficiently
high stages by the orbit multiplicities above. Thus its limit
and first derived limit both vanish. The $H^1$ transitions are
surjective, so the first derived limit vanishes here as well.
Only degree one remains.

For fixed $m$ and $k\ge m+r$ the labels form the regular
$\Delta$-set. Consequently this degree-one module is
$\mathcal E[\Delta]$. Indeed for fixed $s,k$ only finitely
many $m<k$ contribute modulo $p^s$. The coefficients at
shorter orbits are obtained by summing along the projection
of labels. Conversely these prescriptions reconstruct every
compatible system, using level $k+r$ to read all stabilized
labels below $k$.

Apply the finite group resolution of $\Delta$ to the limiting
complex. This computes the continuous cohomology for $\Gamma$
by the direct product calculation of
Section~\ref{c:sec:derived}. Since $\mathcal E[\Delta]$ is a
coinduced module, its higher $\Delta$-cohomology vanishes.
The invariants give $\mathcal E$ by recording the common
coefficient of each label, without dividing by the order of
$\Delta$ even at $2$. Frobenius increases $m$ by one. The
constants contribute $\Hom_{\cts}(\Gamma,\Z_p)=\Z_p$ in degree
one, with trivial Frobenius. This proves the asserted additive
calculation.

\subsection{The logarithm of the ideal class}

By the Frobenius congruence, $u^p/\ph(u)=1+py$ with $y\in A$.
The series for $\ell_\ph(u)$ has coefficients
$(-1)^{i+1}p^{i-1}/i$ on $y^i$ for $i\ge1$. They are integral
and tend to zero, including at $2$. The map carries products
to sums and commutes with $G$ and $\ph$. It is continuous in
the mixed topology. Indeed the value of $y$ in $A(s,k)$
requires only the unit at level $(s+1,k)$, by division by $p$
at fixed $k$. The logarithm annihilates Teichm\"uller units.
The formula after \eqref{c:eq:primecocycle} writes $\kappa_p$
as a Teichm\"uller cocycle times a unit coboundary, proving
the vanishing in the theorem.

For $g\in\Gamma$ let $h_g(T)=(T^g-1)/(T-1)$, defined by the
binomial series at $1$. The cocycle of $\mathcal I_\Sigma$
in the frame $\xi_p$ is trivial on $G^{(p)}$ and on $\Gamma$ is
\[
     a_g=\frac{g(\xi_p)}{\xi_p}
          =\frac{h_g(T)}{h_g(T^{1/p})},\qquad
     \ell_\ph(a_g)=(1-\ph^{-1})\ell_\ph(h_g(T)).
\]
It remains to compute the Laurent part of
\[
  L(T)=\ell_\ph(h_\gamma(T))
      =\frac1p\log\frac{h_\gamma(T)^p}{h_\gamma(T^p)}
                  \ \in\Z_p[[T-1]].
\]
At every group algebra level this series uses only exponents
in $\Z/p^k\Z\subset\Q_p/p^k\Z_p$. In addition
\[
           \prod_{\lambda^p=1}h_\gamma(\lambda T)=h_\gamma(T^p),
           \qquad
           \sum_{\lambda^p=1}L(\lambda T)=0.
\]
The product follows by permuting the roots since $p\nmid\gamma$.
For the sum, work at fixed $k$ in the cyclic group algebra
$\Z_p[\zeta_p][T]/(T^{p^k}-1)$, where the factors are units,
and take logarithms of the ratios defining $L$.
The sum multiplies the coefficient of $T^a$ by $p$ if $p\mid a$
and kills it otherwise. By torsion-freeness the coefficients
at multiples of $p$ vanish. Hence only $m=0$ can contribute
to the Laurent part.

At $k=r$ the unit exponents are individual $\Gamma_0$-orbits.
The value of $L$ at $1$ is $(1-1/p)\log\gamma$, its value at
each primitive $p$th root is $-(\log\gamma)/p$, and at either
primitive fourth root when $p=2$ it is zero. Fourier inversion
on the cyclic group of order $p^r$ gives coefficient
$(\log\gamma)/p^r$ at every unit exponent. These coefficients
are unchanged by the augmentation splitting. Applying
$1-\ph^{-1}$ cancels the constant component and gives
\eqref{c:eq:dworkimage} for $f=1$. Frobenius compatibility of
the chart gives the formula on integral polynomials.

\smallhead{Passage to formal lines}
A line pulled back to the formal chart admits a compatible
basis. Indeed each $A(s,k)$ is a nilpotent thickening of
$B/p$ via the quotient by $(p,\xi_p)$, and $B/p$ has trivial
Picard group as a filtered colimit of Artinian rings. Bases
lift through the successive nilpotent kernels along a cofinal
diagonal. The arrows at every finite stage are continuous
by the Witt coordinate description of Theorem~\ref{c:th:atlas}.
Thus the resulting cocycle is continuous and its class
independent of the bases. Since $\xi_p$ is nilpotent on
$A(s+1,k)$, the logarithmic class at $(s,k)$ depends only
on the line at a finite level $\Sigma_{n,s+1}$. To determine
all Laurent coefficients with $m<k$ modulo $p^s$, use this
observation with $k+r$ in place of $k$, so that all the labels
in question have stabilized. The constant component is read
by augmentation and evaluation at $\gamma$. This proves
continuity for the inverse limit topology of
Section~\ref{c:sec:formal} on the source and the stated
coefficient topology on the target.

\smallhead{Recovery of the coefficients}
At every order $n$ only the constant term and powers $X^a$
with $p^a<n$ can contribute to $\Phi(f)$, by the
trivializations $c_{p^a}$ for $a>0$. Thus the composite
$D_\Sigma\Phi$ is continuous on the coefficient product.
So is the right hand side of \eqref{c:eq:dworkimage}.
Density of integral polynomials now proves the formula for
all $f\in\Z_p[[X]]$.

Put $u=(\log\gamma)/p^r\in\Z_p^\times$. The leading term of
$\log(1+p^r)$ has valuation $r$ and the remaining terms have
strictly larger valuation by our choice of $r$. Since
$1-X^{-1}=X^{-1}(X-1)$ and $X-1$ is a unit of $\Z_p[[X]]$,
the map
\[
     (b,\eta)\longmapsto
     \frac{\sum_{m\ge-1}\eta_m X^m}{u(1-X^{-1})},
     \qquad \eta=\sum_m\eta_m X^m ,
\]
takes values in $\Z_p[[X]]$ and is a left inverse to
$D_\Sigma\Phi$. In particular $\Phi$ is injective.

Now use the surjectivity of $\Phi$ proved in
Section~\ref{c:sec:formal}. The image of $D_\Sigma$ in the
Laurent summand is $X^{-1}\Z_p[[X]]$. Relative classes have
zero constant coefficient in the source of $\Phi$, hence
give $\Z_p[[X]]$ in that summand. Composing the displayed
left inverse with $\ell_\ph$ on the input side and $\Phi$ on
the output side gives a retraction of restriction. This
finishes the proof of Theorem~\ref{c:th:dwork}.
\hfill$\square$

The splitting is additive. A Frobenius-equivariant retraction
is impossible, since $\ph$ acts invertibly on the chart while
$F^*$ is the one-sided shift on $\Pic(\Sigma)$.

\clearpage
\secmark{From the graph equation to an untilt divisor}{Graphs at an untilt}\label{l:sec:graph}

Section~\ref{sec:conductor} associates a modification to
the ideal of an intersection. Here we retain the equation
of the graph as well. There are two distinct notions of
order at a prime. In
$\Z_p[[Z]]$ one measures divisibility of the coefficients by $p$.
At an untilt one measures divisibility by a generator $\xi$ of the
kernel of Fontaine's map. The integer $p$ is invertible in $\Bd$,
so the second order of $p$ is zero. We need a construction that
converts the first order into the second.

\smallhead{The graph}
Take $F\in1+Z\Z[[Z]]$ with $F(Z)=1-Z+O(Z^2)$. In the graph
chart with invertible coordinate $U=1-Y$, put
\[
 d_F=F(Z)/U-1,\qquad
 \psi_n^*(Z,U)=(Z^n,U^n),\qquad
 f_n(F)=\left.\psi_n^*d_F\right|_{d_F=0}
       =\frac{F(Z^n)}{F(Z)^n}-1 .
\]
The graph comparison of the earlier paper on framed shtukas
\cite[Definition 1.2 and \S1.2]{FS} is the rational ratio $\psi_n^*d_F/d_F$. One intersects the two equations
before taking any such ratio. Here $\cont$ denotes the ideal
generated by the coefficients, whose positive generator is used
in \cite[\S1.2]{FS}. For $n>1$ we recover
\begin{equation}\label{l:eq:graphdeg}
 \cont(f_n(F))=(e_n),\qquad
 e_n=\begin{cases}
 p& n=p^r,\ r\ge1,\\
 1& n\text{ has at least two distinct prime factors}.
 \end{cases}
\end{equation}
The arithmetic degree is $\log e_n=\Lambda(n)$.
This follows by stabilization in \eqref{eq:trunc},
using \cite[Theorem~11.4]{AG}. The proof
below identifies a generator at a specified untilt.

\smallhead{The local coefficient ring}

Fix $p$. Let $C$ be an algebraically closed complete extension of
$\Q_p$, normalized by $v_p(p)=1$, and put
\[
 A=\Ai(\OO_C)=W(\OO_{C^\flat}),\qquad
 \theta:A\twoheadrightarrow\OO_C,\qquad
 \ph=W(\operatorname{Frob}_{\OO_{C^\flat}}).
\]
Here $W$ denotes $p$-typical Witt vectors. Fix a compatible system
$\epsilon=(1,\zeta_p,\zeta_{p^2},\ldots)$ of primitive roots, and put
\[
 t_p=[\epsilon^{1/p}],\qquad z_p=1-t_p,\qquad
 \xi_p=\frac{\ph(z_p)}{z_p}=1+t_p+\cdots+t_p^{p-1}.
\]
Brackets denote Teichmüller lifts. We have
$\ker\theta=(\xi_p)$ and $\theta\ph^r(\xi_p)=p$ for $r\ge1$
by \cite[Example 3.16]{BMS}. Write $\xi=\xi_p$.
The ring $\Bd$ is the $\xi$-adic completion of $A[1/p]$.

A finite free Breuil--Kisin--Fargues (BKF) module here is a finite
free $A$-module with an isomorphism
$\Phi:(\ph^*M)[1/\xi]\to M[1/\xi]$. We use
\cite[Definition 11.4.3 and Theorem 11.4.5]{SW}, where this gives a
shtuka with one leg at $C$. The convention in
\cite[Definition 4.22]{BMS} shifts the leg to $\ph(\xi)$.
For an effective comparison, meaning $\Phi(\ph^*M)\subseteq M$, put
\[
 \ell_C(M)=\len_{\Bd}\operatorname{coker}(\Phi\otimes_A\Bd)
           =\ord_\xi\det\Phi .
\]
An effective line with multiplier a unit times $\xi^k$ has length
$k$. Its contribution on the arithmetic base is defined to be
$k\log p$. The factor $\log p$ comes from the arithmetic normalization.

\subsection{Specializing at a generic point}
A substitution of a small number for $Z$ would charge the order of
vanishing at the origin. We need the valuation at the vertical
generic point instead. In this appendix only, $B$ denotes
the series ring $\Z_p[[Z]]$. Put $\sigma Z=Z^p$, with
$\sigma$ fixing $\Z_p$. Let $k$ be an algebraic closure of
$\F_p((Z))$ and take $C$ to be the completed algebraic closure
of $W(k)[1/p]$.

\begin{lemma}\label{l:lem:generic}
There is a Frobenius-equivariant embedding
$\iota:B\hookrightarrow W(k)\hookrightarrow A$ such that
\[
 v_p(\theta\iota(f))=\min_i v_p([Z^i]f)
 \qquad(0\ne f\in B).
\]
\end{lemma}
\begin{proof}
Apply the ghost recursion of Section~\ref{c:sub:wittsection}
to the $p$-torsion-free ring $B$ with Frobenius lift $\sigma$.
Compose its section $B\to W_p(B)$ with the map on Witt
vectors induced by $B\to\F_p[[Z]]\to k$. This is the special
case of Witt adjunction in \cite[Remark 2.7]{BS} needed here.
The resulting map $B\to W(k)$ intertwines $\sigma$ and Witt
Frobenius and has the prescribed reduction. A series of content
$(p^j)$ is $p^j$ times a series with nonzero reduction, proving
injectivity and the valuation formula in $W(k)$. Embed $k$ in
$\OO_{C^\flat}$ using the compatible Teichmüller lifts of
$x,x^{1/p},\ldots$ in $W(k)$ reduced modulo $p$.
On $W(k)$ the composite with $\theta$ is the original inclusion
into $\OO_C$, first on Teichmüller elements and then by completeness.
\end{proof}
In particular $\iota$ is defined on the entire series ring. The
construction never sums a power series at a $p$-adic unit.

\begin{theorem}[The actual graph equation]\label{l:th:actual}
For $F=1-Z+O(Z^2)$ in $B$, choose $w\in\OO_{C^\flat}^\times$
with $w^\sharp=\theta\iota(F)$, using a tower of $p$-power roots.
On the Laurent chart $B[U,U^{-1}]$ send $U$ to $[w]$. Then
\[
 D=\iota(F)/[w]-1\quad\text{generates }\ker\theta,\qquad
 \theta\ph^r(D)=\theta\iota(f_{p^r}(F))\quad(r\ge1).
\]
The line with comparison multiplier $D$ is effective of length one.
Moreover $A/(D,\ph^r D)\simeq\OO_C/(p)$.
\end{theorem}
\begin{proof}
The map on the chart commutes with the $p$th power lift.
It sends the original equation to $D\in\ker\theta$. Write
$D=\xi H$. The formula for $\theta\ph^r D$ follows from
$\ph^r[w]=[w]^{p^r}$. At $r=1$, $f_p(F)$ is divisible by $p$
by Frobenius reduction and its linear coefficient is $p$.
Lemma~\ref{l:lem:generic} gives $v_p(\theta\ph D)=1$. Since
$\theta\ph\xi=p$, $\theta\ph H$ is a unit. The map $\theta\ph$
is local, so $H$ is a unit of $A$. For every $r\ge1$ it follows
that $\theta\ph^r D$ is $p$ times a unit. Quotienting first by
$D$ proves the assertion.
\end{proof}

\smallhead{The completed graph chart}
The same specialization is defined on the underlying power series
ring. Indeed $Y=1-F(Z)/(1+d_F)$ gives an invertible formal change of
coordinates $\Z_p[[Z,Y]]=B[[d_F]]$. Map $\sum_i a_i d_F^i$ to
$\sum_i\iota(a_i)D^i$. This converges in the weak topology on $A$,
since the image of $D$ modulo $p$ is topologically nilpotent. The
map is continuous for the $(p,d_F)$-adic topology on the source.
It intertwines the Frobenius lifts by continuity, since
\[
 \psi_p^*d_F=(1+f_p(F))(1+d_F)^p-1\in(p,d_F).
\]
Since $\iota(Z)$ is a unit, the map is discontinuous for the
$(Z,Y)$-adic topology. This is precisely where passage to the
generic point of the vertical graph enters.

Theorem~\ref{l:th:actual} proves the prime-power case of \eqref{l:eq:graphdeg} locally.
For $n=p^r u$ with $p\nmid u$ and $u>1$, reduction gives
$f_n(F)\equiv f_u(F)(Z^{p^r})\pmod p$, whose first nonzero
coefficient is $u$ in degree $p^r$. This proves
\eqref{l:eq:graphdeg} in full. Over the nondiscrete $\OO_C$ the
quantity in the intersection calculation is the valuation of a
generator of the Fitting ideal. One should not take the ordinary
module length of $\OO_C/(p)$.

\smallhead{One leg and its translate}
The multiplier $D$ gives a one-leg module. The original rational
comparison becomes $\ph^r(D)/D$ and has a zero and a pole at
translated legs. These are different objects. A quick way to see
the distinction is to evaluate $\ph^r(D)$ at $\theta$, where it is
nonzero. Thus replacing the original ratio by a one-leg matrix is
a passage to a constituent of its divisor.

\subsection{All branches of a pair of graphs}
Write $m=p^a u$, $n=p^b v$, $p\nmid uv$. In the formal
neighborhood of $U=1$, the reduced branch of
$U^m=F(Z^m)$ is $U=c_u=\overline F(Z^u)^{1/u}$. The root is
chosen with constant coefficient one. It has expansion
$1-u^{-1}Z^u+\cdots$. In particular $c_u\ne c_v$ for $u\ne v$.
The reduction of the equation has multiplicity $p^a$ on this branch.

\begin{proposition}[Incidence as a BKF length]\label{l:prop:pair}
Let $m\ne n$. On a common branch, orient the pair by $a<b$.
A direct sum over the lifts of this branch gives an effective
module with length
\[
 I_p(m,n)=\ind_{u=v}\,p^{\min(a,b)} .
\]
For $m=n$ the special-fibre multiplicity convention gives $p^a$.
\end{proposition}
\begin{proof}
There are exactly $p^a$ roots $w_0$ of
$w_0^m=\theta\iota(F(Z^m))$ with residue $c_u$.
Indeed the $m$ distinct roots in characteristic zero differ by
$\mu_m$, whose reduction onto $\mu_u$ has kernel of size $p^a$.
Choose $w^\sharp=w_0$ for each and put
$D_j=\iota(F(Z^j))/[w]^j-1$. Then $D_m$ generates $(\xi)$ by
the proof of Theorem~\ref{l:th:actual}, since
$\theta\ph D_m=\theta\iota(f_p(F)(Z^m))$ has valuation one.
For $u=v$ we have $D_n=\ph^{b-a}D_m$. The valuation of $\theta D_n$
is one on every lift. Take one line of multiplier $D_m$ per lift.
For $u\ne v$ the residue of $D_n$ is nonzero, since a series
of constant coefficient one satisfying the second reduced equation
would equal $c_v$. In this case take no common summands.

For comparison, in the unperfected intersection with $u=v$, the
second equation modulo the first is $f_{p^{b-a}}(F)(Z^m)$ up to a
unit. Its quotient by $p$ is nonzero on the reduced generic branch.
Thus the local intersection ideal equals $(p,U^m-F(Z^m))$ there,
of length $p^a$. On the diagonal this argument is replaced by
counting the original $p^a$ branches with multiplicity.
\end{proof}
For $u=v$ this is exactly the multiplier
$p^{\min(a,b)}$ in the product of two steps on a typical
block in Section~\ref{sec:conductor}. The filtration in Proposition~\ref{prop:branchfiltration}
relates this count of lifts to the comparison length $a+1$
of the difference ideal.

\subsection{Factorization over distinct untilts}\label{l:sec:carry}
Keep the lifts of Theorem~\ref{l:th:actual} and put $R=1+D$.
For the label $F^{p^j}$ use the lift $w^{p^j}$. Its equation becomes
\begin{equation}\label{l:eq:legs}
 R^{p^j}-1=D\prod_{s=1}^j\Phi_{p^s}(R),
\end{equation}
where $\Phi_d$ denotes the cyclotomic polynomial. The single order
at $\ker\theta$ of the whole product is just one. We now show
where the other $j$ units of degree occur.

\begin{proposition}\label{l:prop:legs}
The $j+1$ factors in \eqref{l:eq:legs} define distinct degree-one
untilt divisors on the same perfectoid base. Each contributes
one to $v_p(\theta\ph^r(R^{p^j}-1))$ for every $r\ge1$.
\end{proposition}
\begin{proof}
Write $Q_s=\Phi_{p^s}(R)$ for $s>0$. Modulo $p$ its image is
$\overline D^{\,p^{s-1}(p-1)}$, nonzero and topologically nilpotent
because $D$ generates $(\xi)$. Write $Q_s=[q_s]+p u_s$.
The residue map $A\to W(k)$ sends $\xi$ to $p$, hence $D$ to
$pH_0$ with $H_0$ a unit. The residue of $H_0$ is obtained by
applying inverse residue Frobenius to the reduction of
$\theta\ph(D)/p$. Indeed $D=\xi H$ and $H_0$ is the image of
$H$, while $\theta\ph(D)/p=\theta\ph(H)$.
In particular $\overline{H_0}^{\,p}=\overline{f_p(F)/p}=Z+\cdots$
and $\bar H_0\ne-1$.
Thus for all primes $v_p((1+pH_0)^p-1)=2$ by the binomial
formula, and further $p$th powers increase the valuation by one.
This also checks the exceptional first squaring at $p=2$.
The image of $Q_s$ in $W(k)$ has valuation one. As $q_s$ maps
to zero in $k$, we conclude that $u_s$ is a unit.
Thus $Q_s/u_s=p+[q_s]/u_s$ satisfies the degree-one primitive criterion of
\cite[Definition 6.2.9 and Theorem 6.2.11]{SW}. Distinct factors
give distinct legs since the images of $R$ have distinct orders
in the corresponding untilts.

Finally $\theta\ph^r(R)=1+pH_r$ with $H_r$ a unit whose residue
is nonconstant, by the displayed formula of Theorem~\ref{l:th:actual}
and the cocycle
$f_{p^r}(F)\equiv f_p(F)(Z^{p^{r-1}})\pmod {p^2}$.
The same binomial calculation gives valuation $j+1$ for
$\theta\ph^r(R^{p^j}-1)$ and one for each factor.
\end{proof}

The separate factors give genuine one-leg lines, each at its own
untilt. Their product is a modification with several legs.
On the original special fibre $\overline F^{\,p^j}-1$ has order
$p^j$ in $Z$. Replacing $F$ by $F^u$ for a positive integer $u$
prime to $p$ changes its first coefficient to $-\bar u$ at
degree $p^j$. The leg count remains $j+1$ by the same argument
with linear coefficient $-u$. The first coefficient distinguishes
residues that the count alone cannot distinguish.

\subsection{Returning to the single parameter}\label{l:sec:line}
Return to the disc $R=\Z[[h]]$, with $q=1+h$ and
$\psi_s(q)=q^s$. Write $[s]_q=(q^s-1)/(q-1)$ and
$J=h/\log(1+h)$. For a positive integer $d$, the line
$\cL(d)$ of \cite[Theorem~3.1]{AG} is the rank-one comparison
system of profile $(v_p(d))_p$. Write $\tau_s(d)$ for its
multiplier at $s$. We compare it with the line of
Section~\ref{sec:conductor}.
\begin{proposition}\label{l:th:global}
The positive line $\cL(d)$ has
\[
  (\tau_s(d))=\prod_{\ell\mid d,\ \ell\ {\rm prime}}
           \big([\ell^{v_\ell(s)}]_q\big)^{v_\ell(d)}.
\]
At $q=t_p$ its $p$-comparison is isomorphic to $M_p((d))$.
For $d>1$ there is no simultaneous trivialization over
$\Frac \Z[[q-1]]$.
\end{proposition}
\begin{proof}
The ideal formula follows by iterating the prime comparison
and using \cite[(2.1)]{AG}. At the prime $p$, the rational
normalization $B_0$ of \cite[(3.1)]{AG} satisfies
\[
 \tau_p(d)=p^{v_p(d)}\psi_p(B_0)/B_0,\qquad
 B_0=J^{v_p(d)}V,\qquad V\in1+h\Z_p[[h]] .
\]
The formula $\psi_p J/J=[p]_q/p$ gives
$\tau_p(d)=[p]_q^{v_p(d)}\psi_p V/V$.
After specialization $V(t_p)$ is a unit and a change of basis
removes its ratio. The resulting multiplier $\xi_p^{v_p(d)}$
is precisely that of the ideal line.
If $\tau_s(d)=\psi_s b/b$ over the fraction field, the
constant term would be $s^{\ord_h b}$. Taking a prime away
from $d$ forces $\ord_h b=0$, a contradiction at a prime
dividing $d$.
\end{proof}
For $d=e_n$ and $n=p^r$ even the line of
Theorem~\ref{l:th:actual} has this local isomorphism type.
Indeed a unit multiple of $\xi_p$ differs by a Frobenius
coboundary. To solve $\ph(y)/y=u$ for $u\in A^\times$,
first solve $\bar y^{p-1}=\bar u$ in $\OO_{C^\flat}^\times$.
Correction by $1+p^k x$ at step $k\ge1$ requires
$\bar x^p-\bar x=c$ in $\OO_{C^\flat}$, solvable by
algebraic closure and integrality. Take the $p$-adic limit.
The isomorphism forgets the frame and the chosen lift $w$.
In particular it need not descend the graph equation itself.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{\protect\numberline{}References}
\end{document}